\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{pgfplots}
\pgfplotsset{compat=1.16}
\usepackage{newunicodechar}
\usepackage[hidelinks]{hyperref}

\newunicodechar{≥}{\ensuremath{\geq}}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{≔}{\ensuremath{\coloneqq}}
\newunicodechar{≢}{\ensuremath{\not\equiv}}
\newunicodechar{†}{\textdagger}
\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{Φ}{\ensuremath{\Phi}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}[theorem]{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Lext}{\mathcal{L}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\F}{\mathbb{F}}
\DeclareMathOperator{\Aut}{Aut}

\newif\ifdraft \draftfalse
\newcommand{\todo}[1]{\ifdraft{\color{red!70!black}\textbf{[To do:} #1\textbf{]}}\else\PackageError{paper}{an open \string\todo\space is left in the final version}{Resolve it, or set \string\drafttrue.}\fi}

\newenvironment{remarkbox}{\par\medskip\noindent\small\ignorespaces}{\par\medskip}

\makeatletter
\newcommand{\recordauthor}{roiban1344}
\newcommand\lbl[1]{\texttt{\lbl@a#1.\@nil}}
\def\lbl@a#1.#2\@nil{#1\ifx\relax#2\relax\else.\allowbreak\lbl@a#2\@nil\fi}
\makeatother
\newcommand{\lean}[2]{\footnote{Formalized in Lean as \texttt{#1} (Appendix~\ref{app:lean}).\ifdraft\ \todo{#2}\fi}}
\newcommand{\calcref}[1]{[#1]}
\newcommand{\refitem}[3]{\bibitem[#1]{#2} #3}

\setlist[enumerate]{itemsep=1pt}
\setlist[itemize]{itemsep=1pt}

\title[Extremal even unimodular lattices of dimension 32]{Classification of the extremal even unimodular lattices of dimension 32}
\draftfalse
\author{Hiroto Nakabayashi}
\urladdr{https://orcid.org/0009-0001-0599-5954}
\renewcommand{\recordauthor}{Hiroto Nakabayashi}

\date{December 29, 2026}

\begin{document}

\begin{abstract}
There are exactly $11\,044\,268$ isometry classes of extremal even unimodular lattices of dimension~$32$, that is, of even unimodular lattices of dimension~$32$ without vectors of norm~$2$. We give a representative of each class by a Gram matrix, together with the order of its automorphism group, and prove that the list is complete: its classes are pairwise distinguished by an isometry invariant computed from the cosets of $L/2L$, and the sum of the reciprocals of the orders of their automorphism groups equals King's mass. Exactly $143\,329$ of the lattices have automorphisms other than $\pm1$; we classify them, independently of the list, and describe their automorphism groups. Of the other $10\,900\,939$ lattices, $10\,900\,938$ were found by gluing the lattice spanned by a set of $13$ or $12$ pairwise orthogonal vectors of norm~$8$ in one coset of $L/2L$ to its orthogonal complement, and the last one by a random walk on $2$-neighbours. Every lattice in the list has such a set of at least $10$ vectors, and the primes dividing the orders of the automorphism groups are $2$, $3$, $5$, $7$, $17$ and $31$.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Extremal even unimodular lattices of dimension 32}\label{sec:history}

The minimum of an even unimodular lattice of dimension $n$ satisfies $\min L \leq 2\left\lfloor {n/24} \right\rfloor + 2$ \cite[Ch. 7, Cor. 21]{SPLAG}, and $L$ is \emph{extremal} if equality holds; extremal lattices do not exist for large $n$ \cite[Cor. to Thm 1]{MOS75}. In dimension 32 an extremal lattice is one without vectors of norm 2. Dimension 32 is the first dimension in which the genus of even unimodular lattices is far too large to be listed: King's mass-based estimate gives about $1.2 \times 10^{9}$ classes \cite{Kin03}, \cite[\S1.1]{ChT26}. It is also the first dimension in which extremal lattices are numerous.

Several families were known. The \emph{neighbour defect} of an extremal lattice $L$ is $32$ minus the largest rank of the root system of an even $2$-neighbour of $L$, that is, of an even unimodular lattice $L'$ with $[L:L\cap L']=2$ \cite{KV89}; it is $0$ if some neighbour has a root system of full rank. Koch and Venkov showed that there are exactly five extremal lattices of neighbour defect 0, the code lattices of the five doubly even self-dual codes of length 32 and minimum weight 8 \cite[Satz 10]{KV89} (the classification of the codes is quoted there from Conway and Pless \cite{CP80}), and continued the study of dimension 32 in \cite{KV91}. Koch and Nebe found that there are exactly ten extremal lattices of neighbour defect 8 \cite[Thm 1]{KN93}; the twelve codes of their Table 1 give these ten and two of the code lattices of neighbour defect 0 (the non-isometry is stated there with reference to an appendix by Nebe to \cite{KV91}). Lattices with additional structure were classified by mass formulas: the eleven extremal lattices with an automorphism of order 3 without fixed vectors \cite[Thm 1, Table 4, Rem. 3(a)]{Hen13}, using the mass of Eisenstein lattices \cite[Thm 1]{HKN09}; the structures over the Hurwitz order \cite[Thm 5.1]{BN97}; and the four extremal lattices from a genus of Hermitian lattices of rank 2 over ${\mathbb{Z}}\left\lbrack \zeta_{17} \right\rbrack$ \cite[Satz 3.6.9]{Jur15}. The mass of the even unimodular lattices of dimension 32 with an automorphism $g$ with $g^{2} = - 1$ is given in \cite[Thm 2]{HKN12}. Chenevier and Taïbi indicate that a classification of the whole genus of dimension 32 may now be within reach and announce a forthcoming study \cite[§1]{ChT26}. Appendix~\ref{app:literature} identifies in our list the lattices constructed in the literature.

Since every lattice has the automorphisms $\pm 1$, King's mass $m$ \cite{Kin03} gives the lower bound $N \geq 2m \approx 1.0969 \times 10^{7}$ (\S\ref{p1:sec:2.2}). The number $N$ and the classification of the lattices with $|\Aut L|>2$ were first obtained in the preprint \cite{P1}; the complete list is new. Section~\ref{sec:nontrivial} and the appendices contain the proofs of \cite{P1}, revised, so that this paper does not depend on it; \cite{P1} and the database \cite{D} remain as the record of what was found first, and are cited only for comparison and for the labels of the earlier database.

\subsection{Main results}\label{sec:main}

Let $\Lext$ be the set of isometry classes of extremal even unimodular lattices of dimension~32, and $N=|\Lext|$. Every $L\in\Lext$ has the automorphisms $\pm1$, so $|\Aut L|\ge 2$.

\begin{mainthm}[classification]\label{thm:classification}
There are exactly $11\,044\,268$ isometry classes of extremal even unimodular lattices of dimension~32. A complete set of representatives, each given by a Gram matrix, with the order of its automorphism group, is the list $X$ of \cite{Data}.
\end{mainthm}

We call a lattice $L\in\Lext$ a \emph{TAL} (lattice with trivial automorphism group) if $\Aut L=\{\pm1\}$, and an \emph{NTAL} (lattice with nontrivial automorphisms) otherwise.

\begin{mainthm}[lattices with nontrivial automorphisms]\label{thm:nontrivial}
Let $S=\{L\in\Lext:|\Aut L|>2\}$ be the set of NTALs. Then $|S|=143\,329$. Every $L\in S$ has an automorphism of odd prime order, an involution other than $\pm1$, or an automorphism $g$ with $g^2=-1$, and the lattices with each of these structures are listed in Section~\ref{sec:nontrivial}.
\end{mainthm}

\begin{proposition}\label{prop:small-groups}
Of the lattices of $S$, exactly $67\,284$ have $\Aut L\cong C_2\times C_2$, and exactly $63\,499$ have a $2$-group with $-1$ as its only involution as automorphism group, that is, a cyclic group of order $4$, $8$ or $16$ or a generalized quaternion group of order $8$, $16$, $32$ or $64$. The distribution of the groups of all lattices of $S$ is given in Section~\ref{sec:groups}.
\end{proposition}

\begin{corollary}\label{cor:trivial}
Exactly $10\,900\,939$ extremal even unimodular lattices of dimension~32 have automorphism group $\{\pm1\}$.
\end{corollary}

Theorem~\ref{thm:nontrivial} is proved in Section~\ref{sec:nontrivial} and Appendix~\ref{app:nontrivial} by the classification of the pairs $(L,g)$ of a lattice and an automorphism $g$ of one of the three kinds. The automorphism groups computed directly from the Gram matrices of $S$ (Section~\ref{sec:groups}) are an independent check of it: the masses computed from them agree with the masses of the gluings (\ref{K-m2}, \ref{K-types}).

Section~\ref{sec:structure} reads further properties off the list. The frame distribution separates all classes (Proposition~\ref{prop:fp-complete}), a fact known only from the complete list. The largest size of a frame is at least $10$; exactly five classes attain $10$, the TALs have $11\le k_{\max}\le16$, and $k_{\max}$ takes every value from $10$ on that Lemma~\ref{lem:frame-sizes} allows for the size of a frame; the neighbour defect of $L$ is $32-k_{\max}$ (Proposition~\ref{prop:kmax}). The primes dividing some $|\Aut L|$ are $2,3,5,7,17,31$ (Proposition~\ref{prop:primes}).

\subsection{What is proved and what is computed}\label{sec:claims}

The proof of Theorem~\ref{thm:classification} is computer-assisted, and its logical form is short (Section~\ref{sec:correctness}). Each Gram matrix of $X$ is checked to be even, unimodular, positive definite and without vectors of norm~2; the classes of $X$ are pairwise non-isometric because their fingerprints differ; the orders $|\Aut L|$ are those of Theorem~\ref{thm:nontrivial} for the lattices of $S$, and $2$ for the others, since their fingerprints differ from those of all lattices of $S$; and
\[
\sum_{L\in X}\frac{1}{|\Aut L|}=m,
\]
King's mass of the rootless even unimodular lattices of dimension~32 \cite{Kin03}, as an identity of rational numbers. Since every class contributes a positive term to the mass, no class is missing.

The number $N$ of classes alone already follows from Theorem~\ref{thm:nontrivial} and the mass, since $N=2m+\sum_{L\in S}(1-2/|\Aut L|)$ (Remark~\ref{rem:count}). What Theorem~\ref{thm:classification} adds is the list: an explicit lattice for each class, with its invariants.

How the list was found, by the frame--glue enumeration of Section~\ref{sec:method} and by random walks on neighbours, is not part of the proof: the search is not shown to be exhaustive, and completeness follows from the mass alone.

The proof rests on computations whose programs are not themselves proved correct: the extremality check, the programs that compute the fingerprints, the recomputation of King's mass, and the computations behind Theorem~\ref{thm:nontrivial}. Table~\ref{tab:dependencies} lists, for each of them, the independent check that was run.

\subsection{Organisation}

Sections~\ref{sec:prelim}--\ref{sec:correctness} prove the main theorems. Section~\ref{sec:prelim} fixes conventions and defines frames and the frame distribution. Section~\ref{sec:nontrivial} classifies the NTALs (Theorem~\ref{thm:nontrivial}), by the three structures of an automorphism of odd prime order, an involution other than $\pm1$, and an automorphism $g$ with $g^2=-1$. Section~\ref{sec:method} enumerates the TALs by frames, complements and gluings. Section~\ref{sec:correctness} closes the proof of Theorem~\ref{thm:classification} by the mass formula. Sections~\ref{sec:groups} and~\ref{sec:structure} give results that are not needed for the main theorems: the automorphism groups of the NTALs and the structure of the list. Section~\ref{sec:data} describes the data, the computations and how to verify them, and Section~\ref{sec:questions} lists open questions. The appendices compare the list with the literature, give the detailed proofs of Section~\ref{sec:nontrivial} with the lists of components and the rootless masses, the second proof of the count and the computations for the NTALs, describe notable lattices, list the statements formalized in Lean, and declare the use of AI.

\section{Preliminaries}\label{p1:sec:2}\label{p1:s2}\label{sec:prelim}

We fix conventions (\S\ref{p1:sec:2.1}), recall masses (\S\ref{p1:sec:2.2}), discriminant forms, $2$-elementary lattices and gluing (\S\ref{p1:sec:2.3}), and Hermitian structures given by automorphisms whose minimal polynomial is cyclotomic (\S\ref{p1:sec:2.4}); \S\ref{sec:frames} defines frames. Everything except \S\ref{sec:frames} is standard, and we give references and the precise forms we use.

\subsection{Lattices and automorphisms}\label{p1:sec:2.1}
A \emph{lattice} is a free $\mathbb{Z}$-module $L$ of finite rank $n$ with a positive definite symmetric bilinear form $(x,y)$, given by a Gram matrix in a basis; $(x,x)$ is the \emph{norm} of $x$, and $\min L$ the smallest norm of a non-zero vector. The dual is $L^{\#} = \{ y \in L \otimes {\mathbb{Q}}:(y,L) \subset {\mathbb{Z}} \}$. $L$ is \emph{integral} if $L \subset L^{\#}$, \emph{even} if all norms are even, and \emph{unimodular} if $L = L^{\#}$. Even unimodular lattices exist exactly in ranks divisible by 8. As in Section~\ref{sec:intro}, an even unimodular lattice of dimension 32 is extremal if $\min L = 4$, that is, if it has no \emph{roots} (vectors of norm 2); ``rootless'' and ``extremal'' mean the same here. We say \emph{dimension} for the lattices of $\Lext$ and \emph{rank} for their sublattices and for modules over rings of integers.

Two lattices are isometric if a $\mathbb{Z}$-linear bijection preserves the forms; $\Lext$ and $N=|\Lext|$ are as in Section~\ref{sec:intro}. $\operatorname{Aut} L$ is the finite group of isometries of $L$ onto itself; it contains $\pm 1$, and $- 1$ is central. For $h \in \operatorname{Aut} L$, $C(h)$ is its centralizer, $\lbrack h\rbrack$ its conjugacy class, and $L^{h} = \{ x \in L:xh = x \}$ its fixed lattice (we let $\operatorname{Aut} L$ act on the right).

\subsection{Masses}\label{p1:sec:2.2}
The \emph{mass} of a set of lattices is $\sum 1/|\operatorname{Aut} L|$ over its isometry classes. The mass of all even unimodular lattices of rank $n$ is given by the Smith–Minkowski–Siegel mass formula \cite[Ch. 16]{SPLAG}. King computed the mass of those without roots by inclusion–exclusion over the root systems they may contain \cite{Kin03}; for $n = 32$ it is the mass $m\approx5\,484\,461.65$ of $\Lext$, whose exact value is \eqref{p1:eq:2.1} in Section~\ref{sec:correctness}. Since $|\operatorname{Aut} L|\ge2$ for every $L$, a mass is not a number of lattices: $2m\le N$, with equality only if every group is $\{\pm1\}$.

\subsection{Discriminant forms, 2-elementary lattices, gluing}\label{p1:sec:2.3}
For an even lattice $M$, the \emph{discriminant group} $D(M) = M^{\#}/M$ carries the \emph{discriminant form} $q_{M}(x + M) = (x,x)\operatorname{mod}2{\mathbb{Z}}$ and the bilinear form $b_{M}(x + M,y + M) = (x,y)\operatorname{mod}{\mathbb{Z}}$, written $b$ when $M$ is clear \cite{Nik79}; $O( q_{M} )$ is its orthogonal group, and $\operatorname{Aut} M \rightarrow O( q_{M} )$ has image $\overline{\operatorname{Aut} M}$. $M$ is \emph{$p$-elementary} if $pM^{\#} \subset M$, so that $D(M) \cong {\mathbb{F}}_{p}^{s}$. For $p = 2$ we put $\delta = 0$ if $q_{M}$ takes values in ${\mathbb{Z}}/2{\mathbb{Z}}$ and $\delta = 1$ otherwise; the even 2-elementary lattices of given rank, $s$ and $\delta$ form one genus when they exist \cite[Thm 3.6.2]{Nik79}. For odd $p$ the genus of even $p$-elementary lattices is determined by the rank and $s$ (\cite[Ch. 15, Thm 13]{SPLAG}; see reason~(i) in the proof of Proposition~\ref{p1:Proposition:3.3}).

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.217\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.461\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.217\linewidth}}
\caption{Normalizations of forms. $q$ always denotes the discriminant form of an even $\mathbb{Z}$-lattice with values in ${\mathbb{Q}}/2{\mathbb{Z}}$.}\label{p1:tab:3}\\
\toprule
\textrm{object} & \textrm{form} & \textrm{where} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{object} & \textrm{form} & \textrm{where} \\
\midrule
\endhead
even $\mathbb{Z}$-lattice $M$ & $q_{M}(x + M) = (x,x)\operatorname{mod}2{\mathbb{Z}}$ on $D(M)$ & \S\ref{p1:sec:2.3} \\
even $\mathbb{Z}$-lattice $M$ & $b_{M}(x + M,y + M) = (x,y)\operatorname{mod}{\mathbb{Z}}$ on $D(M)$ & \S\ref{p1:sec:2.3} \\
$p$-elementary $D(M)$, $p$ odd & $Q(a) = (p/2)q_{M}(a) \in {\mathbb{F}}_{p}$, i.e. $Q(a) = j$ when $q_{M}(a) = 2j/p$ & \S\ref{p1:sec:4.2}, \S\ref{p1:sec:B.1.1}, $\beta_{3}$ in \S\ref{p1:sec:D.4} \\
the same, convention $3q$ & $3q_{M}(a)\operatorname{mod}3 = 2Q(a)$; determinant characters differ by $(2/3)^{\dim} = ( - 1)^{\dim}$ & \S\ref{p1:sec:D.4.6} \\
2-elementary $D(M)$ & $(\rho,\delta,\operatorname{Br})$: rank, $\delta$ as above, Brown invariant & \S\ref{p1:sec:2.3}, \S\ref{p1:sec:D.4.6} \\
${\mathbb{Z}}\left\lbrack \zeta_{k} \right\rbrack$-structure (\S\ref{p1:sec:2.4}) & $(x,y) = \operatorname{Tr}_{{\mathbb{K}}/{\mathbb{Q}}}H(x,y)$ & \S\ref{p1:sec:2.4} \\
Gaussian lattices (Appendix~\ref{p1:sec:C}) & the form written $h$ in Appendix~\ref{p1:sec:C} is $2H$ for the $H$ of \S\ref{p1:sec:2.4}, so $(x,y) = \text{ Re }h(x,y)$; roots $h(x,x) = 2$; $q(x) = h(x,x)\operatorname{mod}2$; $\omega(x,y) = h(x,y)\operatorname{mod}\varpi$ on $L/\varpi L$, $\varpi = 1 + i$ & \S\ref{p1:sec:2.4} ($H' = dH$, $d = 2$), \S\ref{p1:sec:4.3}, Appendix~\ref{p1:sec:C} \\
${\mathbb{Z}}\left\lbrack \zeta_{p} \right\rbrack$, $p$ odd (\S\ref{p1:sec:4.2}, Appendix~\ref{p1:sec:D}) & $\widetilde{H} = \nu^{(p - 3)/2}H$ with $(x,y) = \operatorname{Tr}_{{\mathbb{K}}/{\mathbb{Q}}}H(x,y)$ and $\nu = \varpi\overline{\varpi}$; $a(x,y) = \varpi\widetilde{H}(x,y)\operatorname{mod}\varpi$ on $Z/Z^{\ast}$; Appendix~\ref{p1:sec:D} writes $h$ for $\widetilde{H}$ & Lemma~\ref{p1:Lemma:4.4}, \S\ref{p1:sec:D.1} \\
Eisenstein lattices, $p = 3$ (\S\ref{p1:sec:D.4}) & $h = \widetilde{H} = H$, roots $h(x,x) = 1$; $\beta_{3}(x,y) = 3h(x,y)\operatorname{mod}\varpi$ on $D_{3}$; $\beta_{2}(x,y) = 2h(x,y)\operatorname{mod}2\mathcal{O}_{2}$ on $D_{2}$ & \S\ref{p1:sec:D.4.1} \\
\bottomrule
\end{longtable}
}

If $F$ and $Z$ are primitive sublattices of an even unimodular lattice $L$ with $Z = F^{\perp}$, the projections identify $D(F)$ and $D(Z)$ by an isomorphism $\varphi$ with $q_{Z} \circ \varphi = - q_{F}$, and $L = \{ x + y:x \in F^{\#},y \in Z^{\#},\varphi(x + F) = y + Z \}$; conversely every such $\varphi$ defines an even unimodular lattice \cite[§1.5, Prop. 1.6.1]{Nik79}. Even overlattices of an even lattice $M$ correspond to the subgroups of $D(M)$ on which $q_{M}$ vanishes \cite[Prop. 1.4.1]{Nik79}. \S\ref{p1:sec:4.1.1} turns this into a correspondence for pairs $(L,h)$ (Proposition~\ref{p1:Proposition:4.1}).

\begin{lemma}[orders of $O(q)$]\label{p1:Lemma:2.1}
Let $F$ be an even positive definite lattice of rank $d$ with discriminant form $q$ on $V = D(F)$.

\begin{enumerate}[label=(\roman*)]
\item If $F$ is $p$-elementary for an odd prime $p$, with $V \cong {\mathbb{F}}_{p}^{s}$, then $O(q)$ is the orthogonal group of the non-degenerate quadratic form $Q$ of Table~\ref{p1:tab:3}, so $|O(q)| = |\text{GO}_{s}(p)|$ for odd $s$ and $|O(q)| = |\text{GO}_{s}^{\varepsilon}(p)|$ for even $s$, where $\varepsilon = \chi(( - 1)^{s/2}\operatorname{disc} Q)$ and $\chi(\operatorname{disc} Q) = e^{2\pi id/8}\varepsilon_{p}^{- s}$; here $\chi$ is the Legendre symbol modulo $p$, and $\varepsilon_{p} = 1$ or $i$ according as $p \equiv 1$ or $3$ modulo 4.
\item If $F$ is 2-elementary with invariants $s$ and $\delta$, then $|O(q)|$ is $|\text{GO}_{s}^{\varepsilon}(2)|$ if $\delta = 0$, with $\varepsilon = +$ if and only if $d \equiv 0$ (mod 8); $|\text{GO}_{s - 1}^{\varepsilon}(2)|$ if $\delta = 1$ and $s$ is odd, with $\varepsilon = +$ if and only if $d \equiv \pm 1$ (mod 8); $2|\operatorname{Sp}_{s - 2}(2)|$ if $\delta = 1$, $s$ is even and $d \equiv 2$ (mod 4); and $2^{s - 2}|\text{GO}_{s - 2}^{\varepsilon}(2)|$ if $\delta = 1$, $s$ is even and $d \equiv 0$ (mod 4), with $\varepsilon = +$ if and only if $d \equiv 0$ (mod 8).

\end{enumerate}
Here $\text{GO}$ is the full orthogonal group of a non-degenerate quadratic form and $\operatorname{Sp}$ the symplectic group: $|\text{GO}_{2m}^{\varepsilon}(r)| = 2r^{m(m - 1)}( r^{m} - \varepsilon )\prod_{i = 1}^{m - 1}( r^{2i} - 1 )$, $|\text{GO}_{2m + 1}(r)| = 2r^{m^{2}}\prod_{i = 1}^{m}( r^{2i} - 1 )$ for odd $r$, and $|\operatorname{Sp}_{2m}(r)| = r^{m^{2}}\prod_{i = 1}^{m}( r^{2i} - 1 )$; for $m = 0$, $|\text{GO}_{0}^{\varepsilon}(r)| = |\operatorname{Sp}_{0}(r)| = 1$ (the zero space), and the formula for $\text{GO}_{2m + 1}(r)$ gives $|\text{GO}_{1}(r)| = |\{ \pm 1 \}| = 2$.
\end{lemma}

\begin{proof}
Write $\gamma(q) = \sum_{x \in V}e^{\pi iq(x)}$; by Milgram's formula \cite[Appendix~4]{MH73}, $\gamma(q) = |V|^{1/2}e^{2\pi id/8}$. For a non-degenerate quadratic form $P$ of dimension $2m$ over ${\mathbb{F}}_{2}$ of type $\varepsilon$, $\sum_{x}( - 1)^{P(x)} = \varepsilon 2^{m}$; and for a vector $w$, $P(x) + \beta(w,x) = P(x + w) + P(w)$, where $\beta$ is the polar form, so $P + \beta(w, \cdot )$ has the type of $P$ times $( - 1)^{P(w)}$.

\emph{(i).} As $p$ is odd, $q$ and $Q$ determine each other, so $O(q) = O(Q)$. Diagonalizing $Q = \sum_{j}c_{j}x_{j}^{2}$ and using quadratic Gauss sums, $\gamma(q) = \chi(\operatorname{disc} Q)\varepsilon_{p}^{s}p^{s/2}$; compare with Milgram's formula. A form of even dimension $s$ has type $+$ if and only if $( - 1)^{s/2}\operatorname{disc} Q$ is a square.

\emph{(ii).} Here $q$ takes values in $(1/2){\mathbb{Z}}/2{\mathbb{Z}}$, and $\beta = 2b$ is a non-degenerate symmetric bilinear form over ${\mathbb{F}}_{2}$. Since $x \mapsto \beta(x,x)$ is linear, there is a unique $u$ with $\beta(x,x) = \beta(x,u)$ for all $x$; it is fixed by $O(q)$, and $\delta = 0$ if and only if $u = 0$. Put $W = u^{\perp} = \{ x:q(x) \in {\mathbb{Z}}/2{\mathbb{Z}} \}$; on $W$, $Q = q|_{W}$ is an ${\mathbb{F}}_{2}$-valued quadratic form with polar form $\beta$, and the radical of $\beta|_{W}$ is $W \cap \langle u\rangle$.

If $\delta = 0$, then $W = V$, $O(q) = O(Q)$ and $\gamma(q) = \varepsilon 2^{s/2}$.

If $\delta = 1$ and $s$ is odd, then $u \notin W$, since otherwise $W/\langle u\rangle$ would carry a non-degenerate alternating form in the odd dimension $s - 2$. So $V = W \perp \langle u\rangle$ with $q(u) = \pm 1/2$, $Q$ is non-degenerate on $W$, and $O(q) = O(Q)$: isometries fix $u$, and an isometry of $Q$ extended by $u \mapsto u$ preserves $q$. Moreover $\gamma(q) = \varepsilon 2^{(s - 1)/2}( 1 + e^{\pm \pi i/2} )$, which gives $d \equiv \pm 1$ (mod 8) for $\varepsilon = +$ and $d \equiv 4 \pm 1$ (mod 8) for $\varepsilon = -$.

If $\delta = 1$ and $s$ is even, then $u \in W$, since $\beta|_{W}$ is alternating on a space of odd dimension; so $q(u) \in \{ 0,1 \}$, and every $x \notin W$ has $q(x) \in \{ 1/2,3/2 \}$. Restriction gives $\operatorname{res}:O(q) \rightarrow O(Q)$. For $x \notin W$ put $P_{x}(w) = q(x + w) - q(x) = Q(w) + \beta(x,w)$ on $W$. Fix $e \notin W$ and $g \in O(Q)$. The vectors $v$ with $\beta(v,gw) = \beta(e,w)$ for all $w \in W$ are $v_{0}$ and $v_{0} + u$, both outside $W$; the map equal to $g$ on $W$ with $e \mapsto v$ lies in $O(q)$ if and only if $q(v) = q(e)$, and $q( v_{0} + u ) = q( v_{0} ) + q(u) + 1$.

\emph{Case $q(u) = 0$.} Exactly one of $v_{0}$, $v_{0} + u$ has the value $q(e)$, so $\operatorname{res}$ is bijective. $Q$ induces a non-degenerate form $\overline{Q}$ on $W/\langle u\rangle$; $O(Q) \rightarrow O( \overline{Q} )$ is onto, with kernel $\{ w \mapsto w + \lambda(w)u \}$, $\lambda \in ( W/\langle u\rangle )^{\ast}$, of order $2^{s - 2}$. Hence $|O(q)| = 2^{s - 2}|\text{GO}_{s - 2}^{\varepsilon}(2)|$ with $\varepsilon$ the type of $\overline{Q}$. As $P_{e}(u) = 1$, the sum over $e + W$ in $\gamma(q)$ vanishes, so $\gamma(q) = 2\sum_{W/\langle u\rangle}( - 1)^{\overline{Q}} = \varepsilon 2^{s/2}$: $d \equiv 0$ (mod 4), and $\varepsilon = +$ if and only if $d \equiv 0$ (mod 8).

\emph{Case $q(u) = 1$.} $v_{0}$ and $v_{0} + u$ have the same value, so $\ker\operatorname{res} = \{ 1,t \}$ with $t(x) = x + \beta(x,u)u$. For $x \notin W$, $P_{x}(u) = 0$, so $P_{x}$ is a non-degenerate form on $W/\langle u\rangle$, and $P_{x + w} = P_{x} + \beta(w, \cdot )$. By the remark above, the type of $P_{e + w}$ is that of $P_{e}$ times $( - 1)^{q(e + w) - q(e)}$; hence $q(x)$ is determined by the type of $P_{x}$, for all $x \notin W$. Now $P_{v_{0}} \circ g = P_{e}$, so $P_{v_{0}}$ and $P_{e}$ have the same type, $q( v_{0} ) = q(e)$, and $\operatorname{res}$ is onto. Since $Q(u) = 1$, restriction to $W/\langle u\rangle$ is an isomorphism $O(Q) \rightarrow \operatorname{Sp}( W/\langle u\rangle ) \cong \operatorname{Sp}_{s - 2}(2)$: a symplectic $h$ lifts uniquely, by sending $w$ to the lift of $h( \overline{w} )$ with value $Q(w)$. Hence $|O(q)| = 2|\operatorname{Sp}_{s - 2}(2)|$. Here the sum over $W$ in $\gamma(q)$ vanishes (pair $w$ with $w + u$), and the sum over $e + W$ is $\pm 2^{s/2}e^{\pi iq(e)}$, so $d \equiv 2$ (mod 4).
\end{proof}

\begin{example}[Lemma~\ref{p1:Lemma:2.1}(ii) in small cases]
For $F = A_{1}^{2}$ ($d = 2$), $D(F) \cong {\mathbb{F}}_{2}^{2}$, and the three non-zero classes have $q = 1/2,1/2,1$. So $\delta = 1$, $s = 2$ and $d \equiv 2$ (mod 4), and the lemma gives $|O(q)| = 2|\operatorname{Sp}_{0}(2)| = 2$: the only non-trivial isometry exchanges the two classes with $q = 1/2$. For $F = D_{4}$ ($d = 4$), the three non-zero classes all have $q = 1$. So $\delta = 0$, $s = 2$, and since $d ≢ 0$ (mod 8) the type is $\varepsilon = -$; the lemma gives $|\text{GO}_{2}^{-}(2)| = 6$, all permutations of the three classes. For $F = \sqrt{2}E_{8}$, the component of type $(8,24)$ (\S\ref{p1:sec:4.1.3}), $q(x) = (x,x)/2\operatorname{mod}2$ on $E_{8}/2E_{8}$, so $s = 8$, $\delta = 0$, $d = 8$, and $|O(q)| = |\text{GO}_{8}^{+}(2)| = 348364800 = |W( E_{8} )|/2$, in accordance with \S\ref{p1:sec:4.1.3}. (The first two values can be checked by listing the six bijections of the three non-zero classes.)
\end{example}

\subsection{Hermitian structures}\label{p1:sec:2.4}
If $g \in \operatorname{Aut} L$ has minimal polynomial the cyclotomic polynomial $\Phi_{k}$, then $L$ is a torsion-free module over ${\mathbb{Z}}\left\lbrack \zeta_{k} \right\rbrack$ by $\zeta_{k}x = xg$, of rank $32/\varphi(k)$, and $(x,y) = \operatorname{Tr} H(x,y)$ for a unique Hermitian form $H$. An isometry $L \rightarrow L'$ conjugating $g$ to $g'$ is the same as an isometry of Hermitian lattices, so the pairs $(L,g)$ up to conjugacy correspond to the isometry classes of Hermitian lattices, and $C(g)$ is the unitary group $U(L,H)$. The pair $( L,g^{- 1} )$ corresponds to the complex conjugate lattice $( L,\overline{H} )$; it is isometric to $(L,H)$ exactly when $g$ is conjugate to $g^{- 1}$ in $\operatorname{Aut} L$. For $k = 2^{a}$, $g^{- 1} = - g^{2^{a - 1} - 1}$, which is $- g$ for $a = 2$. For $k = 4$, the rootless mass $M_{2}$ is $\sum 1/|U(L,H)|$ over the Gaussian classes whose trace form is extremal (\S\ref{p1:sec:4.3}).

Let $a \geq 2$, ${\mathbb{K}} = {\mathbb{Q}}(\zeta)$ with $\zeta$ a primitive $2^{a}$-th root of unity, $\mathcal{O} = {\mathbb{Z}}\lbrack\zeta\rbrack$ its ring of integers, ${\mathbb{K}}^{+} = {\mathbb{Q}}(\zeta + \zeta^{- 1})$ and $\mathcal{O}^{+} = \mathcal{O} \cap {\mathbb{K}}^{+}$. The element $\varpi = 1 - \zeta$ generates the unique prime of $\mathcal{O}$ above 2, and $\mathcal{O}/\varpi\mathcal{O} = {\mathbb{F}}_{2}$. Let $g \in \operatorname{Aut} L$ satisfy $g^{2^{a - 1}} = - 1$. Then $L$ is an $\mathcal{O}$-module via $\zeta x = xg$, torsion free of rank $r = 32/2^{a - 1}$, and since $g$ is an isometry there is a unique form $H:L \times L \rightarrow {\mathbb{K}}$, $\mathcal{O}$-linear in the first variable and Hermitian, with $(x,y) = \operatorname{Tr}_{{\mathbb{K}}/{\mathbb{Q}}}H(x,y)$. We call $r$ the rank of $L$ over $\mathcal{O}$.

\begin{lemma}\label{p1:Lemma:2.2}
If $L$ is even unimodular, then $r$ is even.
\end{lemma}

\begin{proof}
Let $\mathfrak{D}$, $\mathfrak{D}^{+}$ and $\mathfrak{D}_{{\mathbb{K}}/{\mathbb{K}}^{+}}$ be the differents of ${\mathbb{K}}/{\mathbb{Q}}$, ${\mathbb{K}}^{+}/{\mathbb{Q}}$ and ${\mathbb{K}}/{\mathbb{K}}^{+}$, so that $\mathfrak{D} = \mathfrak{D}_{{\mathbb{K}}/{\mathbb{K}}^{+}}\mathfrak{D}^{+}$. Since $\mathcal{O} = \mathcal{O}^{+}\lbrack\zeta\rbrack$ and $\zeta$ is a root of $X^{2} - ( \zeta + \zeta^{- 1} )X + 1$, we have $\mathfrak{D}_{{\mathbb{K}}/{\mathbb{K}}^{+}} = ( \zeta - \zeta^{- 1} ) = ( 1 - \zeta^{2} ) = (1 - \zeta)(1 + \zeta)\mathcal{O} = \varpi^{2}\mathcal{O}$, because $- \zeta$ is also a primitive $2^{a}$-th root of unity. Put $\mathfrak{p}^{+} = \varpi^{2}\mathcal{O} \cap \mathcal{O}^{+}$, the prime of $\mathcal{O}^{+}$ above 2.

Since $H(x,L)$ is an $\mathcal{O}$-module, $(x,L) \subset {\mathbb{Z}}$ if and only if $H(x,L) \subset \mathfrak{D}^{- 1}$. Choose a generator $d$ of $\mathfrak{D}$ and put $H' = dH$. Unimodularity gives $H'(L,L) \subset \mathcal{O}$, and if $H'(x,L) \subset \varpi\mathcal{O}$ then $H( \varpi^{- 1}x,L ) \subset \mathfrak{D}^{- 1}$, so $\varpi^{- 1}x \in L$. Hence $\omega(x,y) = H'(x,y)\operatorname{mod}\varpi$ is a non-degenerate form on $L/\varpi L \cong {\mathbb{F}}_{2}^{r}$. It is bilinear and symmetric, since complex conjugation and every unit act trivially on $\mathcal{O}/\varpi = {\mathbb{F}}_{2}$.

It remains to show that $\omega$ is alternating. Fix $x \in L$ and put $\eta = H(x,x) \in {\mathbb{K}}^{+}$. For $\alpha \in \mathcal{O}$, evenness of $L$ applied to $\alpha x$ and to $(1 + \alpha)x$ gives $2\operatorname{Tr}_{{\mathbb{K}}^{+}/{\mathbb{Q}}}( \alpha\overline{\alpha}\eta ) \in 2{\mathbb{Z}}$ and $2\operatorname{Tr}_{{\mathbb{K}}^{+}/{\mathbb{Q}}}( ( \alpha + \overline{\alpha} )\eta ) \in 2{\mathbb{Z}}$. The elements $\alpha\overline{\alpha}$ and $\alpha + \overline{\alpha}$ ($\alpha \in \mathcal{O}$) span $\mathcal{O}^{+}$ over $\mathbb{Z}$: the traces $\alpha + \overline{\alpha}$ form an ideal containing $2$ and $\zeta + \zeta^{- 1}$, which is $\mathfrak{p}^{+}$ (for $a = 2$ it is $2{\mathbb{Z}}$, and for $a \geq 3$ the element $\zeta + \zeta^{- 1} \equiv - \varpi\overline{\varpi}\:( \operatorname{mod}2 )$ has valuation 1 at $\mathfrak{p}^{+}$), and $1 = 1 \cdot \overline{1}$ generates $\mathcal{O}^{+}/\mathfrak{p}^{+} = {\mathbb{F}}_{2}$. Hence $\operatorname{Tr}_{{\mathbb{K}}^{+}/{\mathbb{Q}}}(tc) \in {\mathbb{Z}}$ for all $t \in \mathcal{O}^{+}$, that is $\eta \in ( \mathfrak{D}^{+} )^{- 1}$, and $H'(x,x) = dc \in \mathfrak{D}( \mathfrak{D}^{+} )^{- 1} = \varpi^{2}\mathcal{O}$. So $\omega(x,x) = 0$. A non-degenerate alternating form exists only in even dimension.
\end{proof}

For $a = 6$ the rank is $r = 1$, so by Lemma~\ref{p1:Lemma:2.2} no even unimodular lattice of dimension 32 has an automorphism $g$ with $g^{32} = - 1$. For $a \geq 7$ the degree $2^{a - 1}$ of the minimal polynomial exceeds 32.

\begin{remark}[normalizations of a Hermitian form]\label{rem:hermitian-norms}
Table~\ref{p1:tab:3} lists three normalizations; here is the reason for each, with the smallest examples.

\begin{itemize}
\item \S\ref{p1:sec:2.4} uses the form $H$ with $(x,y) = \operatorname{Tr} H(x,y)$, the trace to $\mathbb{Q}$; it compares directly with the integer lattice.
\item For ${\mathbb{Z}}\lbrack i\rbrack$ (\S\ref{p1:sec:4.3}, Appendix~\ref{p1:sec:C}) the form $h = 2H$ is used, so that $(x,y) = \text{ Re }h(x,y)$ and a root has $h(x,x) = 2$, as in the integer lattice. For example, in $A_{1}\lbrack i\rbrack = A_{1} \otimes {\mathbb{Z}}\lbrack i\rbrack$ (Proposition~\ref{p1:Proposition:C.1}, an $A_{1}^{2}$ over $\mathbb{Z}$) a root $x$ has $(x,x) = 2$, $H(x,x) = 1$ and $h(x,x) = 2$.
\item For an element of odd prime order $p$ (Lemma~\ref{p1:Lemma:4.4}, Appendix~\ref{p1:sec:D}) the rescaled form $\widetilde{H} = \nu^{(p - 3)/2}H$ is used, because the lattices $U$ of Lemma~\ref{p1:Lemma:4.4} are unimodular for it, and the theory of unimodular Hermitian lattices then applies. For $p = 3$, $\widetilde{H} = H$; for example $A_{2} = {\mathbb{Z}}\lbrack\omega\rbrack$ with $(x,y) = \operatorname{Tr}( x\overline{y} )$ has $H(1,1) = 1$.

\end{itemize}
\end{remark}

\begin{remark}[weights]\label{rem:weights}
Every group order in this paper is the order of the full group $\operatorname{Aut} L$, which contains $-1$, so the smallest possible group is $\{\pm1\}$, of order 2. The lists of Section~\ref{sec:nontrivial} are lists of pairs $(L,h)$ up to isometry, with weight $1/|C(h)|$; a lattice occurs once for each conjugacy class of its structures, so a list of pairs may contain the same lattice several times, and Appendix~\ref{p1:sec:6} groups the pairs lattice by lattice. An involution $\sigma$ and $-\sigma$ give the same lattice with $F$ and $K$ exchanged (\S\ref{p1:sec:4.1.2}), and a Gaussian structure $g$ and $-g$ give complex conjugate Hermitian lattices (\S\ref{p1:sec:2.4}); this is why the weight $f/|\mathrm{U}|$ of \S\ref{p1:sec:4.3} has $f=2$ or $1$.
\end{remark}

\subsection{Cosets of $L/2L$ and frames}\label{sec:frames}

Let $L$ be an extremal even unimodular lattice of dimension~32. For a coset $c\in L/2L$ let $k(c)$ be the number of lines $\pm v$ with $v\in c$ and $(v,v)=8$.

\begin{lemma}\label{lem:same-coset}\lean{Extremal32.norm8\_same\_coset\_orth}{proved}
Let $c\in L/2L$ and let $v,w\in c$ be vectors of norm~$8$. Then $w=\pm v$ or $(v,w)=0$. If $w\ne\pm v$, the vectors $(v+w)/2$ and $(v-w)/2$ of $L$ have norm~$4$.
\end{lemma}

\begin{proof}
Since $v\equiv w\pmod{2L}$, both $y=(v+w)/2$ and $z=(v-w)/2$ lie in $L$, and $(y,y)+(z,z)=\bigl((v,v)+(w,w)\bigr)/2=8$. The norms of $L$ are $0$ or at least $4$, so either one of $y,z$ is $0$, that is $w=\pm v$, or both have norm $4$; then $(v,w)=(y,y)-(z,z)=0$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.1,>={Stealth[length=2mm]},font=\small]
\coordinate (o) at (0,0); \coordinate (v) at (2.6,0); \coordinate (w) at (0,2.6);
\draw[->,thick] (o) -- (v) node[below right] {$v$};
\draw[->,thick] (o) -- (w) node[above left] {$w$};
\draw[->,black!55] (o) -- (1.3,1.3) node[above right] {$y=\tfrac{v+w}2$};
\draw[->,black!55] (o) -- (1.3,-1.3) node[below right] {$z=\tfrac{v-w}2$};
\draw[dashed,black!40] (v) -- (w);
\draw (0.25,0) -- (0.25,0.25) -- (0,0.25);
\node[align=left,anchor=west,font=\footnotesize] at (3.6,0.9) {$v\equiv w\pmod{2L}$, $(v,v)=(w,w)=8$\\[2pt] $y,z\in L$, $(y,y)+(z,z)=8$, so $(y,y)=(z,z)=4$\\[2pt] $(v,w)=(y,y)-(z,z)=0$};
\end{tikzpicture}
\caption{Lemma~\ref{lem:same-coset}: two norm-$8$ vectors $v\neq\pm w$ in one coset of $L/2L$ are orthogonal, because $y$ and $z$ lie in $L$ and $L$ has minimum~$4$.}\label{fig:same-coset}
\end{figure}

Hence the norm-8 vectors of $c$ form $k(c)$ pairwise orthogonal lines $\pm v_1,\dots,\pm v_{k(c)}$. In coordinates $v_i=2\sqrt2\,e_i$ they span $2\sqrt2\,\mathbb{Z}^{k}$; together with the vectors $(v_i\pm v_j)/2=\sqrt2(e_i\pm e_j)$ of norm~$4$ they generate a sublattice of $L$ isometric to $\sqrt2D_{k}$ ($k\ge2$). The same argument shows that the cosets $0$ and $x+2L$ with $(x,x)=4$ contain no vector of norm~$8$, and that a coset contains at most one line of norm~$4$ or of norm~$6$.

A \emph{frame of size $k$} of $L$ is the set of the $k$ lines of norm~$8$ of a coset $c$ with $k(c)=k$, and we write $k_{\max}$ for the largest size of a frame of $L$. The \emph{frame distribution} of $L$ is $a_k=|\{c\in L/2L:k(c)=k\}|$.

\begin{lemma}\label{lem:frame-sizes}
If $k(c)>0$, then $32-k(c)\in\{0,8,12\}\cup\{14,15,\dots,32\}$. Hence $k(c)\in\{0,1,\dots,18,20,24,32\}$.
\end{lemma}

\begin{proof}
Let $v_1,\dots,v_k$ represent the norm-8 lines of $c$ (Lemma~\ref{lem:same-coset}). Put $M=\{x\in L:(x,v_1)\in2\mathbb{Z}\}$, of index~$2$ in $L$, and $L'=M+\mathbb{Z}\,v_1/2$. As $(v_1/2,M)\subset\mathbb{Z}$, $(v_1/2,v_1/2)=2$ and $v_1\in M$, $L'$ is even, $[L':M]=2$ and $\det L'=1$. A vector of $L'\smallsetminus M$ is $u=m+v_1/2$ with $2u\in c$, so the roots of $L'$ are the halves of the norm-8 vectors of $c$; conversely $v_i=v_1+2x$ with $(v_1,x)=-(x,x)$ even, so $u_i=v_i/2\in L'$. The roots of $L'$ are therefore exactly $\pm u_1,\dots,\pm u_k$, pairwise orthogonal.

The form $(x,y)\bmod2$ on $L'/2L'$ is non-degenerate and alternating, and the images of the $u_i$ span a totally isotropic subspace; let $T\supset2L'$ be the preimage of a maximal totally isotropic subspace containing them. Then $\det T=2^{32}$, and $\Lambda=2^{-1/2}T$ is an integral unimodular lattice containing the $k$ orthogonal vectors $u_i/\sqrt2$ of norm~$1$. So $\Lambda=\mathbb{Z}^k\perp J$ with $J$ integral unimodular of rank $32-k$. A vector of norm~$1$ in $J$ would give a root $\sqrt2\,y\in L'$ orthogonal to all $u_i$, which does not exist. By \cite[Table~16.7]{SPLAG}, an integral unimodular lattice without vectors of norm~$1$ has rank $0$, $8$, $12$ or at least $14$.
\end{proof}

The reader should note which values are missing: the lemma forbids exactly $k(c)\in\{19,21,22,23,\allowbreak 25,26,\dots,31\}$, and its proof does not use the classification. Every value that it does not forbid actually occurs. This is an observation on the list: for each $k\in\{1,\dots,18,20,24,32\}$ some row of $X$ has $a_k>0$, already among the NTALs, and for $k\ge10$ the value occurs as $k_{\max}$ (Proposition~\ref{prop:kmax}(iii) and Figure~\ref{fig:kmax}). So the lemma is sharp, and the gaps in the frame distributions come from the lemma, not from the data.

The frame distribution satisfies four linear identities that do not depend on $L$. They are a natural consequence of the design property of the shells; the frame distribution carries information about $L$ only through the terms that these identities leave free. The spherical $7$-design property is due to Venkov \cite{Ven01}, and the extremal theta series is unique \cite[Ch.~7]{SPLAG}.

\begin{lemma}\label{lem:Fj}
For $j\ge0$ put $F_j=\sum_{c\in L/2L}\binom{k(c)}{j}$. For every $L\in\Lext$,
\[
(F_0,F_1,F_2,F_3)=(2^{32},\ 2\,422\,418\,400,\ 1\,485\,507\,600,\ 648\,842\,400).
\]
\end{lemma}

\begin{proof}
The theta series of $L$ is the extremal form $E_4^4-960E_4\Delta$, so $L$ has $146\,880$ vectors of norm~$4$ and $4\,844\,836\,800$ of norm~$8$; and every shell of $L$ is a spherical $7$-design \cite{Ven01}. We use the design property in the following form. If $X$ is a spherical $t$-design of vectors of norm $r$ in $\mathbb{R}^n$ and $u_1,\dots,u_{2s}$ are vectors with $2s\le t$, then
\begin{equation}\label{eq:design}
\sum_{x\in X}(x,u_1)\cdots(x,u_{2s})=\frac{|X|\,r^s}{n(n+2)\cdots(n+2s-2)}\sum_{\pi}\prod_{\{a,b\}\in\pi}(u_a,u_b),
\end{equation}
where $\pi$ runs over the $1\cdot3\cdots(2s-1)$ partitions of $\{1,\dots,2s\}$ into pairs; for $u_1=\dots=u_{2s}=v$ the right side is $|X|\,1\cdot3\cdots(2s-1)\,r^s(v,v)^s/(n(n+2)\cdots(n+2s-2))$. Here $n=32$, and $X$ is the set of the $146\,880$ minimal vectors, with $r=4$.

Fix a minimal vector $x$ and let $N_j$ be the number of minimal vectors $y$ with $(x,y)=\pm j$. Then $j\in\{0,1,2,4\}$, since $(x,y)=\pm3$ would give a vector $x\mp y$ of norm~$2$, and $N_4=2$. By \eqref{eq:design} with $s=1,2$,
\[
N_1+4N_2+2\cdot16=73\,440,\qquad N_1+16N_2+2\cdot256=103\,680,
\]
so $N_2=2\,480$, $N_1=63\,488$ and $N_0=146\,880-2-N_1-N_2=80\,910$.

$F_0=2^{32}$ is the number of cosets, and $F_1$ is the number of norm-8 lines. For $F_2$: by Lemma~\ref{lem:same-coset}, an ordered pair $(v,w)$ of norm-8 vectors in one coset with $w\ne\pm v$ gives the ordered pair $(y,z)=((v+w)/2,(v-w)/2)$ of orthogonal minimal vectors, and conversely $(y,z)\mapsto(y+z,y-z)$; each unordered pair of lines comes from $8$ ordered pairs $(v,w)$. So $F_2=146\,880\cdot N_0/8$.

For $F_3$: call a triple of minimal lines with representatives $x+y+z=0$ an $A_2$-triple. The representatives then have $(x,y)=(y,z)=(z,x)=-2$, and there are $73\,440\cdot(N_2/2)/6=15\,177\,600$ such triples. Fix one. For a minimal line $\pm w$ outside it, the numbers $(x,w),(y,w),(z,w)$ add up to $0$ and lie in $\{0,\pm1,\pm2\}$, so their absolute values are, up to order, $(2,2,0)$, $(2,1,1)$, $(1,1,0)$ or $(0,0,0)$; let $M_{220},M_{211},M_{110},M_{000}$ be the numbers of lines of each type. Apply \eqref{eq:design} to the lines, that is, halve the sums over $X$. With $s=3$ and $(u_1,\dots,u_6)=(x,x,y,y,z,z)$ the sum over the pairings is $96$, so $\sum_{\pm w}(x,w)^2(y,w)^2(z,w)^2=\frac12\cdot146\,880\cdot4^3\cdot96/(32\cdot34\cdot36)=11\,520$; the three lines of the triple contribute $16\cdot4\cdot4$ each, and among the other types only $(2,1,1)$ contributes, $4$ each. So $4M_{211}=11\,520-768$ and $M_{211}=2\,688$. With $s=1$ and $s=2$, summed over $x$, $y$ and $z$, the lines outside the triple give
\begin{gather*}
8M_{220}+6M_{211}+2M_{110}=3\cdot36\,720-3\cdot24,\\ 32M_{220}+18M_{211}+2M_{110}=3\cdot51\,840-3\cdot288,
\end{gather*}
so $M_{220}=513$ (and $M_{110}=44\,928$).

Now let $w$ have type $(2,2,0)$, say $(z,w)=0$ and $(x,w)=2$ after changing the signs of the representatives. Then $a=w+z$, $b=w-z$ and $d=2x+z-w$ are three orthogonal norm-8 vectors, and $a-b=2z$, $a-d=2(w-x)$ lie in $2L$, so they lie in one coset. Conversely, let $\pm a,\pm b,\pm d$ be three norm-8 lines in one coset. By Lemma~\ref{lem:same-coset} they are orthogonal, and $w=(a+b)/2$, $z=(a-b)/2$, $x=(b+d)/2$ and $y=-(a+d)/2$ are minimal vectors of $L$ with $x+y+z=0$, $(z,w)=0$ and $(x,w)=2$, which recover $a$, $b$, $d$ by the formulas above. A triple of lines arises in this way from exactly $12$ pairs ($A_2$-triple, $w$): $3$ choices of the line $\pm d$, then $2$ choices of which of the two lines $\pm(a+b)/2$, $\pm(a-b)/2$ is $\pm w$, and $2$ signs of $d$, which change the line $\pm x$. So $F_3=15\,177\,600\cdot M_{220}/12$.
\end{proof}

\subsection{Summary of notation}\label{sec:notation}
Table~\ref{p1:tab:2} collects the notation used in more than one section.

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.17\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.6\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.15\linewidth}}
\caption{Notation used in more than one section. A letter with a further meaning inside one proof or one appendix is defined where it is used.}\label{p1:tab:2}\\
\toprule
\textrm{symbol} & \textrm{meaning} & \textrm{defined in} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{symbol} & \textrm{meaning} & \textrm{defined in} \\
\midrule
\endhead
$\mathcal{L}$, $N$ & isometry classes of extremal even unimodular lattices of dimension 32; $N = |\mathcal{L}|$ & \S\ref{p1:sec:2.1} \\
$m$ & King's mass $\sum_{L \in \mathcal{L}}1/|\operatorname{Aut} L|$ & \S\ref{p1:sec:2.2} \\
$S$; TAL, NTAL & $S=\{ L \in \mathcal{L}:|\operatorname{Aut} L| > 2 \}$, the NTALs; the other lattices are the TALs & \S\ref{sec:main} \\
$X$ & the list of Gram matrices of Theorem~\ref{thm:classification} & \S\ref{sec:correctness} \\
$C(h)$ & centralizer of $h$ in $\operatorname{Aut} L$ (always with its argument) & \S\ref{p1:sec:2.1} \\
$F$, $K$, $Z$ & fixed lattice $L^{h}$, and its orthogonal complement ($K = L^{- \sigma}$ for an involution, $Z$ for odd prime order) & \S\ref{p1:sec:4.1.1} \\
$h$, $H$, $\widetilde{H}$ & $h$ is an element of $\operatorname{Aut} L$, as in a pair $(L,h)$; $H$ is the Hermitian form with $(x,y) = \operatorname{Tr} H(x,y)$, and $\widetilde{H}$ its rescaling in Lemma~\ref{p1:Lemma:4.4}. Appendices~\ref{p1:sec:C} and \ref{p1:sec:D}, where no element $h$ occurs, write $h$ for their Hermitian form (Table~\ref{p1:tab:3}) & \S\ref{p1:sec:2.4} \\
$\mathbb{K}$, $\nu$ & the cyclotomic field ${\mathbb{Q}}(\zeta)$ (\S\ref{p1:sec:2.4}) or ${\mathbb{Q}}(\zeta_{p})$ (\S\ref{p1:sec:4.2}, Appendix~\ref{p1:sec:D}); $\nu = \varpi\overline{\varpi}$ (Lemma~\ref{p1:Lemma:4.4}, Appendix~\ref{p1:sec:D}) & \S\ref{p1:sec:2.4} \\
$\sigma$, $g$ & $\sigma \neq \pm 1$ an involution of $\operatorname{Aut} L$; $g$ an automorphism with $g^{2^{a - 1}} = - 1$, a Gaussian structure if $g^{2} = - 1$ & \S\S\ref{p1:sec:2.4}, \ref{p1:sec:3.3} \\
$\omega$ & the alternating form $H'(x,y)\operatorname{mod}\varpi$ on $L/\varpi L$ (\S\ref{p1:sec:2.4}, and $h(x,y)\operatorname{mod}\varpi$ in Appendix~\ref{p1:sec:C}); in \S\ref{p1:sec:7.2} a structure of a Hermitian lattice; $\zeta_{3}$ in Appendix~\ref{p1:sec:D} & \S\ref{p1:sec:2.4} \\
$s$, $\delta$ & rank of the discriminant group ${\mathbb{F}}_{p}^{s}$; for $p = 2$ the parity invariant of a 2-elementary lattice & \S\ref{p1:sec:2.3} \\
$q$, $O(q)$ & discriminant quadratic form and its orthogonal group & \S\ref{p1:sec:2.3} \\
$\lbrack\varphi\rbrack$, $\operatorname{Stab}(\varphi)$ & double coset of a gluing $\varphi$ and its stabilizer & \S\ref{p1:sec:4.1.1} \\
$p - (z,f) - s$ & type of an element $h$ of odd prime order $p$: $\operatorname{rank}_{{\mathbb{Z}}\left\lbrack \zeta_{p} \right\rbrack}( L^{h} )^{\perp} = z$, $\operatorname{rank} L^{h} = f$, $L^{h}$ has determinant $p^{s}$ & \S\ref{p1:sec:3.3} \\
$f$ & in a type $p - (z,f) - s$ the rank of $L^{h}$; for a Hermitian ${\mathbb{Z}}\lbrack i\rbrack$-lattice, 2 or 1 according as it is not or is isometric to its complex conjugate & \S\S\ref{p1:sec:3.3}, \ref{p1:sec:6.1} \\
$\mathrm{U}$, $U$ & the upright $\mathrm{U}$ is a unitary group $U(L,H) = C(g)$ (also of root lattices and components, and the finite unitary groups of Appendix~\ref{p1:sec:D}); the italic $U$ is a unimodular sublattice & \S\ref{p1:sec:2.4} \\
$D$ & $D(M)$ is a discriminant group, $D_k$ a root lattice, and $D$ alone the invariant of a pair $(L,\pm g)$ of \S\ref{p1:sec:7.2} & \S\S\ref{p1:sec:2.3}, \ref{p1:sec:7.2} \\
$\varpi$ & a prime element: $1 - \zeta$ in \S\ref{p1:sec:2.4}, $1 - \zeta_{p}$ in \S\ref{p1:sec:4.2} and Appendix~\ref{p1:sec:D}, $1 + i$ in \S\ref{p1:sec:7.2} and Appendix~\ref{p1:sec:C} & \S\ref{p1:sec:2.4} \\
$M_{2}$ & rootless mass of Hermitian ${\mathbb{Z}}\lbrack i\rbrack$-lattices of rank 16 & \S\ref{p1:sec:4.3} \\
$(z,s)$, $\operatorname{mass}^{\varnothing}$ & type of a Hermitian ${\mathbb{Z}}\left\lbrack \zeta_{p} \right\rbrack$-lattice and the rootless mass of its genus & Appendix~\ref{p1:sec:D} \\
$e(h)$ & the number of elements of $\operatorname{Aut} L$ assigned to $h$ in the auxiliary count; a check, not a counting input & \cite[§3.2]{Aux} \\
\midrule
$k(c)$, $a_k$, $k_{\max}$ & number of lines of norm 8 in a coset $c\in L/2L$; the frame distribution; the largest size of a frame & \S\ref{sec:frames} \\
$F_j$ & $\sum_c\binom{k(c)}{j}$, a number (with an index; not a lattice) & Lemma~\ref{lem:Fj} \\
$\mathcal{W}(c)$ & the Walsh sum of a coset over the minimal lines & Lemma~\ref{lem:walsh} \\
$\mathcal{F}$, $R$, $C$ & a frame, the lattice $\sqrt2D_k$ that it spans, and its complement $L\cap R^\perp$ (without argument) & \S\ref{sec:frame-glue} \\
$W_k$ & the group $W(B_k)$ of signed permutations of the coordinates of a frame & \S\ref{sec:frame-glue} \\
\bottomrule
\end{longtable}
}

\section{The lattices with nontrivial automorphisms}\label{sec:nontrivial}

This section proves Theorem~\ref{thm:nontrivial} without using the list of Theorem~\ref{thm:classification}. We state the steps and their results here; the case analyses and the long tables are in Appendix~\ref{app:nontrivial}, and the lists of components with their proofs of completeness in Appendices~\ref{p1:sec:B}--\ref{p1:sec:D}.

The plan is as follows. Every $L\in S$ carries one of three structures (Proposition~\ref{p1:Proposition:3.1}). A lattice with such a structure is determined by two smaller lattices and a gluing between them, and the gluings of two given lattices are counted by an exact identity of masses (\S\ref{sec:gluing}). So for each structure we list the smaller lattices, list the gluings, and prove both lists complete by the masses (\S\S\ref{sec:odd}--\ref{sec:gaussian}). Finally we sort the pairs $(L,g)$ by their lattices $L$ (\S\ref{sec:pairs-to-lattices}).

The last step needs a word of explanation. The lists of \S\S\ref{sec:odd}--\ref{sec:gaussian} are lists of pairs $(L,h)$, and a lattice with a large group occurs in them many times. For most of $S$ this does not matter: $130\,783$ of the $143\,329$ lattices have a group of order at most~$64$ with very few structures, and finite group theory says exactly how often each of them occurs (Propositions~\ref{p1:Proposition:6.4} and~\ref{p1:Proposition:6.5}). Only for the remaining $12\,546$ lattices is the full automorphism group computed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,box/.style={draw,rounded corners=2pt,align=center,inner sep=4pt},
  arr/.style={-{Stealth[length=2mm]}},lab/.style={font=\footnotesize,align=center,inner sep=2pt}]
\node[box] (x) at (0,0) {$x\in\Aut L$, $x\ne\pm1$};
\node[box] (odd) at (-4,-3.6) {an element of\\odd prime order\\(\S\ref{sec:odd})};
\node[box] (pow) at (2.8,-1.9) {$x$ has order $2^n$;\\$\sigma=x^{2^{n-1}}$ is an involution};
\node[box] (inv) at (0.6,-4.1) {an involution\\$\sigma\ne\pm1$\\(\S\ref{sec:involutions})};
\node[box] (gau) at (5,-4.1) {$g=x^{2^{n-2}}$\\with $g^2=-1$\\(\S\ref{sec:gaussian})};
\draw[arr] (x.south west) -- node[lab,left,pos=0.4,xshift=-3pt] {a power of $x$, if an odd\\prime divides its order} (odd);
\draw[arr] (x.south east) -- node[lab,right,pos=0.4] {otherwise} (pow);
\draw[arr] (pow) -- node[lab,left] {$\sigma\ne-1$} (inv);
\draw[arr] (pow) -- node[lab,right] {$\sigma=-1$} (gau);
\end{tikzpicture}
\caption{The three structures of Proposition~\ref{p1:Proposition:3.1}: every automorphism $x\neq\pm1$ gives one of them by taking a power.}\label{fig:three}
\end{figure}

\subsection{Detecting additional automorphisms}\label{p1:sec:3}\label{p1:s3}

\subsubsection{The three kinds of structure}\label{p1:sec:3.1}

A \emph{pair} $(L,h)$ consists of $L \in \mathcal{L}$ and $h \in \operatorname{Aut} L$. An isometry of pairs $(L,h) \rightarrow (L',h')$ is an isometry $L \rightarrow L'$ that conjugates $h$ to $h'$. For fixed $L$, these classes are exactly the conjugacy classes in $\operatorname{Aut} L$.

\begin{proposition}\label{p1:Proposition:3.1}
If $\operatorname{Aut} L \neq \{ \pm 1 \}$, then $L$ has an automorphism of odd prime order, an involution other than $\pm 1$, or an automorphism $g$ with $g^{2} = - 1$.
\end{proposition}

\begin{proof}
Choose $x \in \operatorname{Aut} L \smallsetminus \{ \pm 1 \}$. If its order has an odd prime divisor $p$, a power of $x$ has order $p$. Otherwise its order is $2^{a}$. For $a = 1$, $x$ is the required involution. For $a \geq 2$, $x^{2^{a - 1}}$ is an involution. If it is not $- 1$, it is the required one; if it is $- 1$, put $g = x^{2^{a - 2}}$.
\end{proof}

\subsubsection{From pairs of a lattice and an automorphism to the classification}\label{p1:sec:3.2}

Take complete lists of the pairs in Proposition~\ref{p1:Proposition:3.1}, identify their underlying integer lattices, and retain one representative per isometry class. Every lattice of $S$ occurs, and every valid representative belongs to $S$. Thus proving that these representatives are distinct and determining their full group orders proves Theorem~\ref{thm:nontrivial}. \S\ref{sec:pairs-to-lattices} and Appendix~\ref{p1:sec:6} give the group-theoretic reductions that make this identification feasible.

\subsubsection{The types}\label{p1:sec:3.3}

\begin{proposition}\label{p1:Proposition:3.2}
Let $\sigma \neq \pm 1$ be an involution of $L \in \mathcal{L}$, $F = L^{\sigma} = \{ x \in L:x\sigma = x \}$, $K = L^{- \sigma}$ and $d = \operatorname{rank} F$. Then $F$ and $K$ are even 2-elementary lattices of minimum at least 4 with isomorphic discriminant groups $({\mathbb{Z}}/2)^{s}$, and

\[
d \in \{ 8,12,14,15,16,17,18,20,24 \}.
\]

\end{proposition}

\begin{proof}
$F$ and $K$ are primitive sublattices of $L$ and orthogonal complements of each other, so the projections of the unimodular lattice $L$ to $F \otimes {\mathbb{Q}}$ and $K \otimes {\mathbb{Q}}$ are $F^{\#}$ and $K^{\#}$, and $L/(F \perp K) \cong F^{\#}/F \cong K^{\#}/K$ \cite[§1.5, Prop. 1.6.1]{Nik79}. Since $2x = (x + x\sigma) + (x - x\sigma) \in F \perp K$ for $x \in L$, these groups are 2-elementary. As sublattices of $L$, $F$ and $K$ are even of minimum at least 4.

The form $\psi(x,y) = (x,y)\operatorname{mod}2$ on $F/2F^{\#}$ is well defined and alternating since $F$ is even, and non-degenerate since $\{ x \in F:(x,F) \subset 2{\mathbb{Z}} \} = F \cap 2F^{\#} = 2F^{\#}$. Let $T$ with $2F^{\#} \subset T \subset F$ be the preimage of a maximal isotropic subspace; then $\left\lbrack T:2F^{\#} \right\rbrack = 2^{(d - s)/2}$ and $\det T = 4^{d}2^{- s}2^{- (d - s)} = 2^{d}$. Hence $U = 2^{- 1/2}T$ is an integral unimodular lattice of rank $d$ with $\min U \geq \min F/2 \geq 2$, that is, without vectors of norm 1 (this is \cite[Lemma 4.9]{Neb13b}). The same holds for $K$ with rank $32 - d$. Unimodular lattices without vectors of norm 1 exist in rank $n$ only for $n = 0,8,12$ and $n \geq 14$ \cite[Table 16.7]{SPLAG}. Since $\sigma \neq \pm 1$, $0 < d < 32$, and both $d$ and $32 - d$ must lie in that set.
\end{proof}

For an element $h$ of odd prime order $p$, let $F = L^{h}$ of rank $f$ and $Z = F^{\perp} \cap L$. Then $Z$ is a module over ${\mathbb{Z}}\left\lbrack \zeta_{p} \right\rbrack$ via $h$, of rank $z$ with $f + (p - 1)z = 32$, and $F^{\#}/F \cong Z^{\#}/Z \cong ({\mathbb{Z}}/p)^{s}$ \cite[Lemma 4.2]{Neb13b}. We call $p - (z,f) - s$ the \emph{type} of $h$ \cite[Def. 4.1]{Neb13b}.

\begin{proposition}\label{p1:Proposition:3.3}
The type of an element of odd prime order of a lattice in $\mathcal{L}$ is one of the 19 types in Table~\ref{p1:tab:4}.
\end{proposition}

\begin{proof}
Let $h$ have type $p - (z,f) - s$. Then $p \leq 31$ and $1 \leq z \leq 32/(p - 1)$, $f = 32 - (p - 1)z$, $0 \leq s \leq \min(z,f)$ ($s \leq f$ since $F^{\#}/F \cong {\mathbb{F}}_{p}^{s}$ is a quotient of $F^{\#}/pF^{\#} \cong {\mathbb{F}}_{p}^{f}$, and $s \leq z$ by Proposition~\ref{p1:Proposition:D.1}), and $z - s$ is even by Lemma~\ref{p1:Lemma:4.4}. There are 93 such quadruples with $p \in \{ 3,5,7,\ldots,31 \}$. Appendix~\ref{p1:sec:B.1} (Table~\ref{p1:tab:B1}) excludes 74 of them, each for one of the following reasons; the remaining 19 are the types of Table~\ref{p1:tab:4}.

\begin{enumerate}[label=(\roman*)]
\item \emph{No genus} (7 quadruples): there is no genus of even $p$-elementary lattices of rank $f$ (or $(p - 1)z$) and determinant $p^{s}$; for odd $p$ such a genus exists if and only if the rank $n$ is even, $n + s(p - 1) \equiv 0\:( \operatorname{mod}4 )$, and $8~|~n$ when $s \in \{ 0,n \}$. This is \cite[Ch. 15, Thm 13(a) and Table 15.4]{SPLAG} for the genus $\text{II}_{n,0}( p^{\pm s} )$ in the notation there, where the signature is $(n,0)$ and $p^{\pm s}$ is the $p$-part of the discriminant group.
\item \emph{Density} (59): $F$ or $Z$ has minimum at least 4 and determinant $p^{s}$, so its centre density is at least $p^{- s/2}$, which exceeds the Cohn–Elkies bound on the centre density in its dimension \cite[Table 3]{CE03}; the bounds of that table are proved by exact rational arithmetic \cite[§7]{CE03}. In each of the 59 cases $p^{- s/2}$ exceeds the printed bound by at least $3.7 \times 10^{- 3}$ (a factor of at least $1.034$), far more than the rounding of the table to five decimals \calcref{C2}.
\item \emph{No rootless unimodular sublattice} (2): $Z$ contains a Hermitian unimodular lattice $U$ of the same rank (Lemma~\ref{p1:Lemma:4.4}), which has no roots since $L$ is extremal; but the mass of rootless Hermitian unimodular lattices of that rank is 0 \calcref{C2}.
\item \emph{Linear programming} (6): the theta series of $F$ and $Z$ are modular forms for $\Gamma_{0}(p)$ with character, exchanged with those of $\sqrt{p}F^{\#}$ and $\sqrt{p}Z^{\#}$ by the Fricke involution; with the constraints from $\min F,\min Z \geq 4$, Lemma~\ref{p1:Lemma:4.2} and Lemma~\ref{p1:Lemma:4.3}, the exact linear program (over $\mathbb{Q}$) for their coefficients is infeasible; \S\ref{p1:sec:B.1.1} gives a rational certificate of infeasibility for each of the six \calcref{C2,C3}.

\end{enumerate}
\end{proof}

\begin{remark}\label{rem:lp-crosscheck}
The proof uses only the linear programs for the six quadruples of reason~(iv). They are also excluded by complete lists of components (proved complete by their masses): for five of them the genus of $F$ contains no lattice of minimum at least 4, and for $3 - (8,16) - 6$, whose certificate in \S\ref{p1:sec:B.1.1} uses only the conditions on $F$ (so that this genus of $F$ has no lattice of minimum at least 4 either), no unimodular sublattice $U$ of rank 8 admits a suitable overlattice $Z$ \calcref{C2}. This is a cross-check and is not used.
\end{remark}

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.156\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.663\linewidth}l}
\caption{The possible detecting structures. For an involution, $d = \operatorname{rank} L^{\sigma}$; $\sigma$ and $- \sigma$ have types $(d,32 - d)$ and $(32 - d,d)$. For an element of odd prime order, the type is $p - (z,f) - s$ (Table~\ref{p1:tab:2}).}\label{p1:tab:4}\\
\toprule
\textrm{kind} & \textrm{types} & \textrm{see} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{kind} & \textrm{types} & \textrm{see} \\
\midrule
\endhead
involution $\neq \pm 1$ & $(8,24)$, $(12,20)$, $(14,18)$, $(15,17)$, $(16,16)$ & \ref{p1:sec:4.1} \\
order 3 & $3 - (6,20) - 6$, $3 - (8,16) - 8$, $3 - (9,14) - 7$, $3 - (9,14) - 9$, $3 - (10,12) - 6$, $3 - (10,12) - 8$, $3 - (10,12) - 10$, $3 - (12,8) - 8$, $3 - (13,6) - 5$, $3 - (16,0) - 0$ & \ref{p1:sec:4.2} \\
order 5 & $5 - (4,16) - 4$, $5 - (5,12) - 5$, $5 - (6,8) - 4$, $5 - (6,8) - 6$, $5 - (7,4) - 3$, $5 - (8,0) - 0$ & \ref{p1:sec:4.2} \\
order 7, 17, 31 & $7 - (4,8) - 4$, $17 - (2,0) - 0$, $31 - (1,2) - 1$ & \ref{p1:sec:4.2} \\
${\mathbb{Z}}\lbrack i\rbrack$ & rank 16; $g^{2} = - 1$ & \ref{p1:sec:4.3} \\
\bottomrule
\end{longtable}
}

\subsection{Gluing along a fixed lattice}\label{sec:gluing}
Let $h\in\Aut L$ have prime order $p$, with $h\neq-1$ if $p=2$. Its fixed lattice $F=L^{h}$ and the complement $Z=F^{\perp}\cap L$ are primitive sublattices of $L$, and $L$ is recovered from $F$, $Z$ and the isomorphism $\varphi\colon F^{\#}/F\to Z^{\#}/Z$ induced by the two projections, which reverses the sign of the discriminant forms. Let $G_Z$ be the centralizer of $h|_Z$ in $\Aut Z$ (for $p=2$, $h|_Z=-1$ and $G_Z=\Aut Z$), and let $\overline{G}_F$ and $\overline{G}_Z$ be the images of $\Aut F$ and $G_Z$ in $O(q_F)$ and $O(q_Z)$. Proposition~\ref{p1:Proposition:4.1} (Appendix~\ref{app:nontrivial}) shows that, for fixed $F$ and $(Z,h|_Z)$, the isometry classes of the pairs $(L,h)$ correspond bijectively to the double cosets $\overline{G}_Z\backslash\mathrm{Iso}(q_F,-q_Z)/\overline{G}_F$, that the stabilizer of $\varphi$ is the centralizer $C(h)$, and that
\begin{equation}\label{eq:gluing-mass}
\sum_{[\varphi]}\frac{1}{|C(h_\varphi)|}=\frac{|O(q_F)|}{|\Aut F|\,|G_Z|}.
\end{equation}
The right side is computed from $F$ and $Z$ alone, and every term of the left side is positive. A list of double cosets whose terms add up to the right side therefore contains every double coset, however the list was found. This identity is used for every list of gluings below, and identities of the same form, the mass formulas of genera, prove the lists of the components $F$ and $Z$ complete.

A gluing need not be extremal. Since $F$ and $Z$ have minimum at least~$4$, a vector of norm~$2$ of $L_\varphi$ is $x+y$ with $x\in F^\#\smallsetminus F$ and $y\in Z^\#\smallsetminus Z$, and whether one exists depends only on the classes of $F^\#/F$ that contain short vectors and on where $\varphi$ sends them (Lemma~\ref{p1:Lemma:4.3} and the criterion of \S\ref{p1:sec:4.1.3}). So extremality is decided from finite data attached to the double coset.

\subsection{Automorphisms of odd prime order}\label{sec:odd}
For $h$ of odd prime order $p$ and type $p-(z,f)-s$ (Proposition~\ref{p1:Proposition:3.3}), $F$ is an even $p$-elementary lattice of rank $f$ and determinant $p^{s}$, and $Z$ is a Hermitian $\Z[\zeta_p]$-lattice of rank $z$ on which $h$ acts as $\zeta_p$. The genus of each is determined by the type, so the components are found by classifying finitely many genera of rank at most~$32$ with the extra condition of minimum at least~$4$. Each list is proved complete by its mass, or, where vectors of norm~$2$ must be excluded, by the rootless masses of Appendix~\ref{p1:sec:D}, which are obtained from the masses of the genera by removing the summands $A_{p-1}$ (equation~\eqref{p1:eq:4.2}).

\begin{proposition}\label{prop:odd-pairs}
There are exactly $6\,835$ isometry classes of pairs $(L,h)$ with $L\in\Lext$ and $h$ of odd prime order: $6\,617$ with $p=3$ (in ten types) and $218$ with $p\in\{5,7,17,31\}$ (in nine types). No element of order $11$, $13$, $19$, $23$ or $29$ occurs.
\end{proposition}

The proof is \S\ref{p1:sec:4.2}, with the components in Appendix~\ref{p1:sec:B.4} (Table~\ref{p1:tab:B4}). The excluded types and primes are those of Proposition~\ref{p1:Proposition:3.3}.

\subsection{Involutions other than $\pm1$}\label{sec:involutions}
For an involution $\sigma\neq\pm1$ of type $(d,32-d)$ the components $F=L^\sigma$ and $K=L^{-\sigma}$ are even and $2$-elementary, of minimum at least~$4$, with the same invariants $(s,\delta)$. Since $\sigma$ and $-\sigma$ give the same lattice, we may take $d\le16$; only the five types $(8,24)$, $(12,20)$, $(14,18)$, $(15,17)$ and $(16,16)$ occur (Proposition~\ref{p1:Proposition:3.2}). The components are the $2$-elementary lattices of Appendix~\ref{p1:sec:B.2}; for $d\le15$ there is exactly one $F$, of the form $\sqrt2U$ with $U$ unimodular. A gluing is extremal exactly when no class of $F^\#/F$ containing a vector of norm~$1$ is sent to a class of $K^\#/K$ containing a vector of norm~$1$.

\begin{proposition}\label{prop:involution-pairs}
The numbers of gluing classes, and of extremal ones, of the five types are those of Table~\ref{tab:involutions}. Every list is complete by identity~\eqref{eq:gluing-mass}.
\end{proposition}

\begin{table}[ht]
\centering\small
\caption{Pairs $(L,\sigma)$ with an involution $\sigma\neq\pm1$, by type. For $(8,24)$ each $K$ gives exactly one gluing, so only the extremal ones are listed: the $14\,482$ lattices $K$ of rank~$24$ that give extremal lattices. Components and masses are in Table~\ref{p1:tab:5}.}\label{tab:involutions}
\begin{tabular}{lrr}
\toprule
type & gluing classes & extremal \\
\midrule
$(15,17)$ & $82\,086$ & $20\,502$\\
$(14,18)$ & $54\,649$ & $16\,590$\\
$(12,20)$ & $27\,434$ & $13\,798$\\
$(16,16)$ & $233\,544$ & $46\,805$\\
$(8,24)$ & --- & $14\,482$\\
\bottomrule
\end{tabular}
\end{table}

The proof is \S\ref{p1:sec:4.1}. For $(8,24)$ the work lies in the list of the $14\,482$ lattices $K$, since $W(E_8)$ maps onto $O(q_F)$ and each $K$ gives one gluing. These $K$ are reached through Niemeier lattices: every $K$ lies in $270$ even unimodular overlattices of rank~$24$, and, because the vectors of norm~$4$ of $L$ form a spherical $7$-design, these have on average exactly $80$ roots, so one of them is the Leech lattice, $A_1^{24}$ or $A_2^{12}$ (Theorem~\ref{p1:Theorem:B.3}). The list is then complete by an enumeration of subspaces of $P/2P$ for the first two and by an orbit identity for the third (Appendix~\ref{p1:sec:B.3}).

\subsection{Automorphisms with square $-1$}\label{sec:gaussian}
An automorphism $g$ with $g^2=-1$ makes $L$ a $\Z[i]$-module, and $L$ becomes a Hermitian $\Z[i]$-lattice of rank~$16$ whose trace form is even unimodular. Here there is no fixed lattice to split off, and the method of \S\ref{sec:gluing} does not apply. Instead we prove the list of these Hermitian lattices complete directly, by their mass. The extremal ones are the Hermitian lattices without \emph{roots}, vectors with $\operatorname{Tr}H(x,x)=2$, and their mass is computed by King's method, an inclusion–exclusion over the root sublattices, carried out over $\Z[i]$.

Theorem~\ref{p1:Theorem:4.5} states that the rootless mass of the Hermitian $\Z[i]$-lattices of rank $16$ with even unimodular trace form is
\[
M_2=\frac{4128748922231417}{120324096000}.
\]

The proof is Appendix~\ref{p1:sec:C}. By Proposition~\ref{p1:Proposition:4.6}, a list of $76\,742$ such lattices, pairwise non-isometric up to complex conjugation, has total weight $M_2$, and is therefore complete.

This is the step of the classification that we find least expected to work. The lattices with a Gaussian structure and no other structure have groups of order at most~$64$, so they are almost invisible to the methods of \S\S\ref{sec:odd}--\ref{sec:involutions}, and they could only be reached through a mass formula of their own. That formula needs the local densities at the ramified prime~$2$ of $\Z[i]$, which reduce to counting on $L/2L$ (Appendix~\ref{p1:sec:C.6}).

\subsection{From pairs to lattices}\label{sec:pairs-to-lattices}
The lists above are lists of structures, and we now group them by their underlying lattices. Call an involution $\sigma\neq\pm1$ \emph{trivial} if $C(\sigma)=\{\pm1,\pm\sigma\}$ and $\sigma$ is not conjugate to $-\sigma$. Finite group theory gives the following (Lemma~\ref{p1:Lemma:6.2} and Propositions~\ref{p1:Proposition:6.4}, \ref{p1:Proposition:6.5}).
\begin{enumerate}[label=(\roman*)]
\item If $L\in S$ has no element of odd prime order and an involution $\sigma\neq\pm1$, all of whose involutions $\neq\pm1$ are trivial, then $\Aut L=\{\pm1,\pm\sigma\}\cong C_2\times C_2$, and $L$ occurs exactly once in the lists of involutions.
\item If $L\in S$ has neither an element of odd prime order nor an involution other than $\pm1$, then $\Aut L$ is cyclic of order $2^n$ with $n\ge2$, or generalized quaternion of order $2^n$ with $n\ge3$. It occurs in the list of \S\ref{sec:gaussian} once if the group is cyclic, and three times if it is quaternion. Here an occurrence is a conjugacy class of pairs $\pm g$ with $g^2=-1$, since that list does not distinguish a Hermitian lattice from its complex conjugate (the Hermitian entries of \S\ref{p1:sec:6.1}).
\end{enumerate}
The other lattices of $S$, those with an element of odd prime order or a non-trivial involution, are identified one by one: their full automorphism groups are computed, which gives every structure that each of them carries, and two of them are put together only if they share an exact identifier in the lists or are related by an explicit isometry (Lemma~\ref{p1:Lemma:6.3}). There are $12\,546$ of them. Removing their structures from the lists leaves the structures of the lattices of (i) and (ii), and counting these, by (i) and (ii), counts the lattices: $67\,284$ with $\Aut L\cong C_2\times C_2$, and $63\,499$ with a cyclic or quaternion group (Lemma~\ref{p1:Lemma:6.6}). Hence
\[
|S|=12\,546+67\,284+63\,499=143\,329,
\]
which proves Theorem~\ref{thm:nontrivial} and Proposition~\ref{prop:small-groups}. The details are in \S\ref{p1:sec:6}.

\section{Enumeration of the lattices with trivial automorphism group}\label{sec:method}\label{sec:trivial}

\subsection{Why frames}\label{sec:why-frames}

The method rests on one idea, the frame, and we first explain why it works.

\emph{Frames in place of root systems.} Even unimodular lattices with roots are classified by their root systems and the gluing of the root lattice (Niemeier in dimension $24$, and by a mass formula in general). An extremal lattice has no roots, so this route is closed. A frame is the nearest substitute. The norm-8 lines of a coset $c$ with $k(c)=k\ge2$ generate, together with their half-sums and half-differences, a sublattice $\sqrt2D_k$ (Lemma~\ref{lem:same-coset}); and the proof of Lemma~\ref{lem:frame-sizes} shows that the even $2$-neighbour of $L$ defined by one of these lines has root system exactly $kA_1$. A frame thus moves a rootless lattice to a neighbour with roots, where gluing arguments apply. In the extreme cases the frame is a coordinate system: the five lattices with $k_{\max}=32$ are, by their fingerprints, the code lattices of \cite{KV89} of the five doubly even self-dual codes $B$ of length $32$ and minimum weight $8$ (Section~\ref{sec:kmax}). Construction~A \cite[Ch.~5, \S2]{SPLAG} gives from $B$ the even unimodular lattice $A(B)=\{x/\sqrt2:x\in\Z^{32},\ x\bmod2\in B\}$, which has the roots $\pm\sqrt2e_i$ and is not extremal; the code lattice is its even $2$-neighbour $M\cup(M+u)$, where $M=\{y\in A(B):(y,w)\in2\Z\}$ with $w=2u$ and $u=\frac1{2\sqrt2}(1,\dots,1)$; the $\sqrt2e_i$ are not in $M$, and the $32$ vectors $2\sqrt2e_i$ of $M$ form a frame. The size of the largest frame measures how close a lattice is to such a code lattice.

\emph{How common large frames are.} By Lemma~\ref{lem:Fj}, every lattice has about $2.4\times10^{9}$ norm-8 lines distributed over $2^{32}\approx4.3\times10^{9}$ cosets, and lines in one coset must be orthogonal. Under this constraint large frames are common: a lattice of $\Lext$ has on average $39.17$ frames of size $12$ or $13$ (a TAL $38.89$), and only one lattice with $\Aut L=\{\pm1\}$ has none (Section~\ref{sec:no-large-frames}). These counts do not explain why large frames are so common; that every lattice has a frame of size at least~$10$ is read from the complete list (Proposition~\ref{prop:kmax}), and we know no proof independent of the classification (Section~\ref{sec:questions}).

\emph{The size of the complements.} We use the frames whose lattice $\sqrt2D_k$ is primitive in $L$, the \emph{saturated} ones (Section~\ref{sec:frame-glue}). The orthogonal complement of a saturated frame of size $13$ or $12$ has rank $19$ or $20$ and determinant $2^{15}$ or $2^{14}$, and the complements met by the search fall into few isometry classes: $20$ for $k=13$ and $549$ for $k=12$, of which tables were built for all $20$ and for $531$ (Section~\ref{sec:pipeline}). Conversely one complement gives up to millions of lattices. The difficulty moves from the geometry of $L$ to gluings over a finite discriminant group.

\emph{Why the TALs are the convenient case.} The gluings are subsets of a vector space over $\F_2$, and isometry of the glued lattices is decided by canonical forms on the complement rather than on $L$. The group acting on the gluings of a complement $C$ is $W_k\times\Aut C$, and $(-1,-1)$ fixes every gluing. If $\Aut L=\{\pm1\}$, the stabilizer of the gluing is $\{(1,1),(-1,-1)\}$, so its orbit has weight $\frac12$ and is a free orbit of the quotient $(W_k\times\Aut C)/\{\pm1\}$; free orbits are the simplest to enumerate and to count. For the neighbour method the situation is the opposite: lattices with small automorphism groups are the most numerous and the hardest to tell apart. Here they are the most convenient, and they are $98.7\%$ of all classes. By \eqref{eq:frame-mass}, the pairs $(L,\mathcal{F})$ with a given complement $C$ have total mass $|O(q_R)|/(|W_k|\,|\Aut C|)$, so complements with small groups carry most of the lattices.

\emph{One scan for building and for recognition.} The scan of $L/2L$ that finds the frames also gives the frame distribution, hence the fingerprint (Section~\ref{sec:correctness}), the record of scanned lattices used to remove duplicates, and new classes of complements. For $j\ge1$, each $F_j=\sum_k\binom kj a_k$ is, up to the factor $2^jj!$, which does not depend on $L$, a Fourier coefficient of the Siegel theta series of degree~$j$: if $v_1,\dots,v_j$ are orthogonal norm-8 vectors in one coset, then $w_1=v_1$ and $w_i=(v_1+v_i)/2$ ($i\ge2$) lie in $L$ and have the Gram matrix $T_j$ with entries $8$ at $(1,1)$, $4$ at $(i,i)$ and $(1,i)$, and $2$ at $(i,l)$ for $2\le i<l$; conversely $v_i=2w_i-w_1$, so $2^jj!\,F_j$ is the number of representations of $T_j$ by $L$. Since $F_0,\dots,F_3$ do not depend on $L$ (Lemma~\ref{lem:Fj}) and $a_k=\sum_{j\ge k}(-1)^{j-k}\binom jk F_j$, the frame distribution carries exactly the information of these coefficients in degrees $4$ to $k_{\max}$; that it separates many classes is natural, though that it separates all of them was not expected (Remark~\ref{rem:fp-surprise}).

\emph{Limits.} Lattices without a frame of size $12$ or $13$ are out of reach of the gluing step and were found otherwise (Section~\ref{sec:no-large-frames}). Consider the graph whose vertices are the lattices that have a saturated frame of size $12$ or $13$ and the classes of the complements of these frames, a lattice being joined to the complements of its frames. If it is connected, the enumeration started from any complement reaches all its vertices. The proof does not need it (Lemma~\ref{lem:mass}), but the data of the run show that it is connected. An output row of \ref{E-scan} joins the lattice to the complement it was built from; an entry of the queue joins the lattice whose scan produced it to the class of the new complement; and \ref{E-census} joins each of the $20\,000$ sampled lattices to the classes of all its saturated frames of size $12$ and $13$. With these edges all $569$ classes of complements met by the run (the $20+531$ with tables and the $18$ without) lie in one component, and with them every lattice built from a table. The other lattices with frames of size $12$ or $13$ are $42$ lattices of $S$ that the enumeration did not build. A scan of their frames shows that $33$ of them have no saturated frame of size $12$ or $13$, so they are not vertices, and that the other $9$ have saturated frames of size $12$ only, with complements in $8$ of the $18$ classes without tables; each of these complements is integrally isometric to the complement of an entry of the queue, whose lattice was built from a table. So the graph is connected. Note that classes of complements are compared by the invariant of \ref{E-census} and then by an explicit isometry; an entry of the queue is assigned to its class by the invariant alone, so for the $18$ classes without tables the statement is that the classes of the invariant form one component, and the integral isometries were checked only for the complements of the $9$ lattices above.

\subsection{The Walsh sums}

\begin{lemma}\label{lem:walsh}
Let $q(c)=(c,c)/2\bmod2$ and $B(c,x)=(c,x)\bmod2$ on $L/2L$ (identifying $L/2L$ with $D(\sqrt2L)$ by $c\mapsto c/\sqrt2$, $q$ is the discriminant form of $\sqrt2L$), and for a coset $c$ put $\mathcal{W}(c)=\sum_{x}(-1)^{B(c,x)}$, the sum over the $73\,440$ minimal lines. Then $\mathcal{W}(0)=73\,440$, $\mathcal{W}(c)=9\,952$ if $c$ contains a minimal vector, and
\[
\mathcal{W}(c)=256\,k(c)-288
\]
for every other coset with $q(c)=0$.
\end{lemma}

\begin{proof}
The first two values follow from the counts in the proof of Lemma~\ref{lem:Fj}: for $c=0$ every term is $1$, and if $c$ contains the minimal vector $x$, then $\mathcal{W}(c)=(N_0+N_2+N_4-N_1)/2=9\,952$.

Let $c$ contain a norm-8 vector $v$, and let $n_j$ be the number of minimal lines $x$ with $|(v,x)|=j$; then $j\le4$, since otherwise $v\mp x$ would have norm at most~$2$. If $(v,x)=4$, then $v-2x$ is a norm-8 vector of $c$ orthogonal to $v$; conversely each of the other $k(c)-1$ lines $\pm e$ of $c$ gives the two minimal lines $(v\pm e)/2$, so $n_4=2(k(c)-1)$. By \eqref{eq:design} for the lines, with $(v,v)=8$ and $s=1,2,3$,
\[
\sum_{j}j^{2}n_j=73\,440,\qquad \sum_{j}j^{4}n_j=207\,360,\qquad \sum_{j}j^{6}n_j=921\,600.
\]
These three equations in $n_1,n_2,n_3$, with $n_4=2(k(c)-1)$, give $n_1+n_3=36\,864-128\,k(c)$ (and $n_2=8\,128+56\,k(c)$). Since $B(c,x)=(v,x)\bmod2$, $\mathcal{W}(c)=73\,440-2(n_1+n_3)=256\,k(c)-288$.

There remain the cosets $c\ne0$ with $q(c)=0$, no minimal vector and $k(c)=0$. Let $\mathcal{E}$ be the set of cosets with $q=0$, and write the Gauss sum as $\sum_c(-1)^{q(c)}=\varepsilon2^{16}$ with $\varepsilon=\pm1$. Its sign depends only on the isomorphism class of $q$, which is the discriminant form of $\sqrt2L$ and so is the same for all lattices of the genus $\mathrm{II}_{32}$ \cite{Nik79}. For $L=E_8^4$ it is the orthogonal sum of four copies of the form on $E_8/2E_8$, which is $0$ on the class $0$ and on the $135$ classes of norm-4 vectors and $1$ on the $120$ classes of roots, with Gauss sum $136-120=2^4$. Hence $\varepsilon=1$ and $|\mathcal{E}|=2^{31}+2^{15}$.

Moreover $\sum_{c\in \mathcal{E}}(-1)^{B(c,t)}=2^{31}[t=0]+2^{15}(-1)^{q(t)}$ for every $t$. Summing over the minimal lines, and over pairs of them, gives
\[
\sum_{c\in \mathcal{E}}\mathcal{W}(c)=2^{15}\cdot73\,440,\qquad \sum_{c\in \mathcal{E}}\mathcal{W}(c)^2=2^{31}\cdot73\,440+2^{15}\cdot73\,440\cdot9\,952,
\]
so $\sum_{c\in\mathcal{E}}(\mathcal{W}(c)+288)^2=361\,170\,242\,371\,584$. The coset $0$ contributes $(73\,440+288)^2$, the $73\,440$ cosets of minimal vectors contribute $(9\,952+288)^2$ each, and the cosets with $k(c)\ge1$ contribute $\sum_c(256k(c))^2=256^2(F_1+2F_2)$ by the first part and Lemma~\ref{lem:Fj}. These three contributions add up to $361\,170\,242\,371\,584$ exactly. So every remaining coset has $\mathcal{W}(c)+288=0$, which is the claim, since $k(c)=0$ for it.
\end{proof}

The identity is used by the production fingerprint program, which reads $k(c)$ from $\mathcal{W}(c)$ in three cases. If $q(c)\ne0$, then $k(c)=0$, since a norm-8 vector has $q=0$. If $c=0$ or $c$ is one of the $73\,440$ cosets of the minimal vectors, then $k(c)=0$ as well; the program knows these cosets from the list of minimal vectors, and must except them, because the formula below would give $288$ and $40$. For every other coset $k(c)=(\mathcal{W}(c)+288)/256$. This is what makes the scan of the $2^{32}$ cosets fast. The identity is therefore part of the proof of \ref{F2} (Table~\ref{tab:dependencies}), and since it is proved here, what remains assumed is only the implementation. To test the implementation, note that the reference program of \ref{K-fp} counts the norm-8 lines directly, without the identity; its agreement on the samples therefore tests the identity and its implementation together.

\subsection{Frames, complements and gluing}\label{sec:frame-glue}

Let $L\in\Lext$. A frame is the set of all norm-8 lines of a coset (Section~\ref{sec:frames}); a gluing sees only the lines that were chosen, so we call a set of $k$ of the lines of a frame a \emph{subframe of size $k$}. Let $\mathcal{F}=\{\pm v_1,\dots,\pm v_k\}$ be a subframe of size $k\ge2$ of $L$ (Figure~\ref{fig:frame-glue}), and let $R\subset L$ be the sublattice generated by the vectors $(v_i\pm v_j)/2$; in coordinates $v_i=2\sqrt2\,e_i$ it is $R=\sqrt2D_k$ (Section~\ref{sec:frames}). We call $\mathcal{F}$ \emph{saturated} if $L\cap(R\otimes\mathbb{Q})=R$, and then put $C=L\cap R^{\perp}$, the \emph{complement} of $\mathcal{F}$. It is an even lattice of rank $32-k$ with minimum at least~$4$, primitive in $L$, and since $R$ is primitive too and $L$ is unimodular, $\det C=\det R=2^{k+2}$ and the projections induce an isomorphism $\varphi\colon D(R)\to D(C)$ of the discriminant groups with $q_C\circ\varphi=-q_R$ \cite[Prop.~1.6.1]{Nik79}. For $k=13$ and $k=12$,
\[
D(C)\cong\Z/8\times\F_2^{12}\quad(k=13),\qquad D(C)\cong(\Z/4)^2\times\F_2^{10}\quad(k=12).
\]
The group $D(R)$ is generated by the classes $\xi_i$ of $e_i/\sqrt2$ ($1\le i\le k$) and $\xi_s$ of $(e_1+\dots+e_k)/(2\sqrt2)$, so $\varphi$ is given by the images of these $k+1$ classes.

\begin{figure}[ht]
\centering\small
\begin{tikzpicture}[x=1cm,y=1cm,box/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=4.2cm},arr/.style={-{Stealth[length=2mm]}}]
\node[box] (L) at (3,2.4) {$L$, extremal, dimension $32$};
\node[box] (R) at (0,0) {$R=\sqrt2D_k$, rank $k$\\ spanned by the lines $\pm v_1,\dots,\pm v_k$\\ and the $(v_i\pm v_j)/2$};
\node[box] (C) at (6,0) {$C=L\cap R^\perp$, rank $32-k$\\ minimum $\ge4$, $\det C=2^{k+2}$};
\node (AR) at (0,-1.7) {$D(R)=R^\#/R$};
\node (AC) at (6,-1.7) {$D(C)=C^\#/C$};
\draw[arr] (R) -- (L);
\draw[arr] (C) -- (L);
\draw[arr] (AR) -- node[above,font=\footnotesize]{$\varphi$, \ $q_C\circ\varphi=-q_R$} (AC);
\draw[dashed] (R) -- (AR); \draw[dashed] (C) -- (AC);
\end{tikzpicture}
\caption{A saturated subframe of size $k$ of $L$ splits $L$ into the lattice $R$ that it spans, the complement $C$, and the gluing $\varphi$ between their discriminant groups. Conversely $R$, $C$ and $\varphi$ determine $L$ (Proposition~\ref{prop:frame-glue}). For $k=13$ and $12$ the complement has rank $19$ or $20$.}\label{fig:frame-glue}
\end{figure}

Write $W_k=W(B_k)$ for the group of signed permutations of the $e_i$; it is the stabilizer of $\mathcal{F}$ in $O(R\otimes\mathbb{Q})$, and it acts on $D(R)$. For $\varphi\in\mathrm{Iso}(q_R,-q_C)$ let $L_\varphi=\{x+y:x\in R^\#,\ y\in C^\#,\ \varphi(x+R)=y+C\}$.

\begin{proposition}\label{prop:frame-glue}
Fix $k$ and an even lattice $C$ of rank $32-k$ with minimum at least $4$ and $q_C\cong-q_R$.
\begin{enumerate}[label=(\roman*)]
\item For every $\varphi\in\mathrm{Iso}(q_R,-q_C)$, $L_\varphi$ is an even unimodular lattice of dimension~$32$ in which the lines $\pm2\sqrt2e_i$ lie in one coset of $L_\varphi/2L_\varphi$.
\item $\varphi\mapsto(L_\varphi,\mathcal{F})$ induces a bijection between the orbits of $W_k\times \Aut C$ on $\mathrm{Iso}(q_R,-q_C)$ and the isometry classes of pairs $(L,\mathcal{F})$, where $L$ is an even unimodular lattice of dimension~$32$, $\mathcal{F}$ a saturated set of $k$ orthogonal lines of norm~$8$ in one coset of $L/2L$ (for extremal $L$, a saturated subframe), and the complement of $\mathcal{F}$ is isometric to $C$.
\item The stabilizer of $\varphi$ in $W_k\times \Aut C$ is isomorphic to the stabilizer of $\mathcal{F}$ in $\Aut L_\varphi$, and
\begin{equation}\label{eq:frame-mass}
\sum_{[\varphi]}\frac{1}{|\mathrm{Stab}(\varphi)|}=\frac{|O(q_R)|}{|W_k|\,|\Aut C|}.
\end{equation}
\item $L_\varphi$ has no vector of norm~$2$ if and only if $\min(a)+\min(\varphi(a))>2$ for every $a\in D(R)\smallsetminus\{0\}$, where $\min(a)$ and $\min(b)$ are the smallest norms of the vectors in the cosets $a\subset R^\#$ and $b\subset C^\#$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $L_\varphi$ is even unimodular because $\varphi$ is an anti-isometry of the discriminant forms \cite[Prop.~1.4.1, 1.6.1]{Nik79}, and $2\sqrt2e_i-2\sqrt2e_j=2\sqrt2(e_i-e_j)\in2R\subset2L_\varphi$. (ii) In $L_\varphi$, $R\otimes\mathbb{Q}\cap L_\varphi=R$ since $L_\varphi\cap(R\otimes\mathbb{Q})$ is the preimage of $\varphi^{-1}(0)=0$; so $\mathcal{F}$ is saturated with complement $C$. Conversely, a pair $(L,\mathcal{F})$ as in (ii) gives $R$, $C$ and $\varphi$ as above, with $L=L_\varphi$ after an isometry $C\cong C'$. An isometry $(L_\varphi,\mathcal{F})\to(L_{\varphi'},\mathcal{F})$ maps $R$ to $R$ preserving $\mathcal{F}$, hence acts on $R$ by an element $u\in W_k$, and maps $C$ to $C$ by some $v\in \Aut C$, with $\bar v\varphi\bar u^{-1}=\varphi'$; conversely such a pair $(u,v)$ extends to an isometry. (iii) Take $\varphi=\varphi'$ in (ii): the pairs $(u,v)$ with $\bar v\varphi\bar u^{-1}=\varphi$ are exactly the restrictions to $R\perp C$ of the automorphisms of $L_\varphi$ that preserve $\mathcal{F}$, and an automorphism is determined by its restriction. Identity~\eqref{eq:frame-mass} is the orbit–stabilizer formula for the action $(u,v)\cdot\varphi=\bar v\varphi\bar u^{-1}$ of the group $W_k\times \Aut C$ on $\mathrm{Iso}(q_R,-q_C)$, a set with $|O(q_R)|$ elements when it is not empty. (iv) A vector of $L_\varphi$ is $x+y$ with $x\in a$, $y\in\varphi(a)$. If $a=0$ it lies in $R\perp C$, whose non-zero vectors have norm at least~$4$. Otherwise $x,y\ne0$, and $(x+y,x+y)=(x,x)+(y,y)$ takes the value $\min(a)+\min(\varphi(a))$ for suitable $x,y$; since $L_\varphi$ is even, a vector of norm at most~$2$ has norm $2$.
\end{proof}

Part (ii) is the precise sense in which a frame replaces a root system: a lattice with a saturated subframe of size $k$ is determined by the class of its complement and an orbit of gluings. Part (iii) explains why the lattices with $\Aut L=\{\pm1\}$ are the convenient ones here. For them the stabilizer of every subframe is $\{\pm1\}$, so each subframe gives a free orbit of $(W_k\times \Aut C)/\{\pm1\}$, and an orbit can be enumerated and recognized by a canonical representative without computing any automorphism group of~$L$. The gluings are subsets of a finite abelian group, so the enumeration is combinatorial. Part (iv) makes extremality a condition on the images of the $k+1$ generators and their sums: only the classes of $D(C)$ whose cosets have small minimal norm matter.

The set $\mathcal{F}$ of (ii) need not be a whole frame: a subframe of size $12$ of $L_\varphi$ may be part of a frame of size $13$ or more. This is decided by one class of $D(R)$. Let $\tau=2\xi_1$, the class of $\sqrt2e_1$; it is also $2\xi_i$ for every $i$, since $\sqrt2(e_1-e_i)\in R$.

\begin{lemma}\label{lem:frame-extends}
The coset of $L_\varphi/2L_\varphi$ containing $\mathcal{F}$ contains a line of norm~$8$ outside $\mathcal{F}$ if and only if $\varphi(\tau)$ contains a vector of norm~$2$.
\end{lemma}

\begin{proof}
Let $u\in L_\varphi$ have norm~$8$, $u\equiv v_1\pmod{2L_\varphi}$ and $u\ne\pm v_i$. By Lemma~\ref{lem:same-coset}, $u$ is orthogonal to every $v_i$, so $u\in C$, and $(u+v_1)/2=\sqrt2e_1+u/2\in L_\varphi$; hence $u/2\in C^\#$ lies in $\varphi(\tau)$ and has norm~$2$. Conversely, if $y\in\varphi(\tau)$ has norm~$2$, then $\sqrt2e_1+y\in L_\varphi$, so $u=2y=2(\sqrt2e_1+y)-v_1$ lies in $L_\varphi$, has norm~$8$, is orthogonal to $R$, and $u+v_1\in2L_\varphi$.
\end{proof}

So $\mathcal{F}$ is a frame of size $k$ of $L_\varphi$ exactly when $\varphi(\tau)$ contains no vector of norm~$2$. The enumeration below uses this test for $k=12$ to leave out the gluings whose lattice was already built for $k=13$ from the larger set of lines.

\subsection{The enumeration}\label{sec:pipeline}

The enumeration has five steps, shown in Figure~\ref{fig:pipeline}. None of them is part of the proof of Theorem~\ref{thm:classification}, which checks only its output (Section~\ref{sec:correctness}); we describe each by its input, its output and what it accepts.

\begin{figure}[ht]
\centering\small
\begin{tikzpicture}[x=1cm,y=1cm,box/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=3.1cm},arr/.style={-{Stealth[length=2mm]}}]
\node[box] (walk) at (0,0) {random walks on\\ $2$-neighbours};
\node[box] (clean) at (8.4,0) {clean-up walk: keep\\ lattices not built};
\node[box] (cls) at (0,-2.4) {classes of\\ complements $C$\\ with tables\\ ($k=13$: $20$, $k=12$: $531$)};
\node[box] (orb) at (4.2,-2.4) {orbits of gluings\\ under $W_k\times \Aut C$};
\node[box] (scan) at (8.4,-2.4) {build $L_\varphi$, scan\\ all $2^{32}$ cosets};
\node[box] (fp) at (8.4,-5) {frame distribution\\ and fingerprint};
\node[box] (fin) at (4.2,-5) {final check\\ (Section~\ref{sec:correctness})};
\draw[arr] (walk) -- node[right,align=left,font=\footnotesize]{complements\\ of frames} (cls);
\draw[arr] (walk) -- node[above,font=\footnotesize]{samples} (clean);
\draw[arr] (clean) -- (scan);
\draw[arr] (cls) -- (orb);
\draw[arr] (orb) -- (scan);
\draw[arr] (scan) -- (fp);
\draw[arr] (fp) -- (fin);
\draw[arr] ([xshift=-9mm]scan.south) -- ++(0,-0.55) -| node[pos=0.25,below,font=\footnotesize]{new complements (self-closure)} (cls.south);
\end{tikzpicture}
\caption{The enumeration of the lattices with $\Aut L=\{\pm1\}$. Complements found in a scan that are not yet in the tables are added and their orbits enumerated (self-closure). Every lattice that reaches the final check has been built and scanned; the check uses only the Gram matrices and the frame distributions.}\label{fig:pipeline}
\end{figure}

\begin{enumerate}[label=(E\arabic*)]
\item\label{E-census} \emph{Complements.} Input: the Gram matrices of a sample of lattices from random walks on $2$-neighbours (\S\ref{sec:no-large-frames}). Output: the classes of the complements of their saturated frames of size $13$ and $12$, each with an invariant of its graph of minimal vectors. Two complements with the same invariant are identified only by an explicit isometry.
\item\label{E-tables} \emph{Tables.} For each class of $C$: the form $q_C$, the minimal norms $\min(b)$ of the classes $b\in D(C)$, and $\Aut C$ acting on the classes that can be the image of some $\xi_i$ by Proposition~\ref{prop:frame-glue}(iv). For $k=12$ only the gluings in which the $12$ lines are a whole frame are kept (Lemma~\ref{lem:frame-extends}).
\item\label{E-orbits} \emph{Orbits.} Output: one representative of each orbit of $W_k\times \Aut C$ on the gluings that satisfy Proposition~\ref{prop:frame-glue}(iv), by orderly generation \cite{Rea78,McK98} (a partial gluing is extended only if it is the smallest in its orbit under the group).
\item\label{E-scan} \emph{Building and scanning.} For each representative: build the Gram matrix of $L_\varphi$, reduce it by LLL \cite{LLL82}, and compute $k(c)$ for all $2^{32}$ cosets by the Walsh sums of Lemma~\ref{lem:walsh}, with $k(c)=0$ for the cosets that the lemma excepts. Output: the frame distribution and the fingerprint, and the complements of all saturated frames of size $13$ and $12$ of $L_\varphi$. A complement not in the tables goes back to \ref{E-tables} (self-closure). A representative whose lattice has already been scanned from another frame is recognized by the canonical form of that frame and skipped.
\item\label{E-final} \emph{Clean-up.} A random walk on $2$-neighbours keeps a sample only if \ref{E-census}--\ref{E-scan} cannot build it, that is, if it has no saturated frame of size $13$ or $12$ with a complement in the tables (\S\ref{sec:no-large-frames}).
\end{enumerate}

The lattices are taken in decreasing order of the frame size: first all orbits for $k=13$, then those for $k=12$. Self-closure met $20$ classes of complements for $k=13$ and $549$ for $k=12$. Tables were built for the $20$ and for $531$ of the $549$; the other $18$ were not tabulated, because their orthogonal groups (orders up to about $1.6\times10^{9}$) made the tables too large. Self-closure was not continued to the end; the completeness of the list is shown by the mass (Lemma~\ref{lem:mass}), and the proof does not need these to be all the classes.

\begin{table}[ht]
\centering\small
\caption{Size and computing time of the enumeration. Times are in vCPU-hours, hours of one virtual CPU of the cloud machines (AMD Zen~4; one single-threaded worker per vCPU). A scan of one lattice takes about $0.5$ to $1$ second of one vCPU; most orbits for $k=12$ belong to lattices already scanned from a frame of size $13$ and cost almost nothing. The runs were divided between two cloud providers. The time of the step $k=13$ was not summed by the workers; it is the machine time of the production run (the steps $k=13$ and $k=12$, the clean-up and the final check), about $8\,300$ vCPU-hours, less the other three.}\label{tab:computing-time}
\begin{tabular}{lrrr}
\toprule
step & work & new TALs & vCPU-hours \\
\midrule
$k=13$ & $3.44\times10^{7}$ orbits, $1.21\times10^{7}$ scans & $9\,086\,040$ & about $6\,000$ \\
$k=12$ & $3.92\times10^{8}$ orbits, $2.6\times10^{6}$ scans & $1\,814\,898$ & $837$ \\
random walks & $1\,196\,660$ samples & none & about $1\,500$ \\
clean-up & $1.93\times10^{7}$ samples & $1$ & $1\,409$ \\
final check & $1.09\times10^{7}$ lattices & --- & about $150$ \\
\bottomrule
\end{tabular}
\end{table}

The table shows where the work went. The scan, which every lattice needs once, is cheap; what is expensive is the number of orbits, which is far larger than the number of lattices because a lattice has many frames. That the step $k=13$ alone gives $83\%$ of the lattices with $\Aut L=\{\pm1\}$ reflects how common frames of size $13$ are (\S\ref{sec:why-frames}).

\subsection{Lattices without large frames}\label{sec:no-large-frames}

A lattice that has no saturated frame of size $13$ or $12$ with a complement in the tables is not built by the enumeration. Such lattices are reached only by random walks. The walk moves from a lattice $L$ to a random even $2$-neighbour without roots: it picks a coset $c\neq0$ of $L/2L$ with $q(c)=0$ uniformly, and rejects it if the neighbour has roots, which happens exactly when $c$ contains vectors of norm~$8$, that is, when $k(c)\ge1$. By Lemma~\ref{lem:walsh} there are $2^{31}+2^{15}-1$ cosets $c\ne0$ with $q(c)=0$, so $L$ has
\[
\operatorname{nb}(L)=2^{31}+2^{15}-1-\sum_{k\ge1}a_k
\]
rootless even $2$-neighbours, counted by cosets. The relation of being $2$-neighbours is symmetric for the weight $1/|\Aut L|$, so the stationary distribution on the connected component of the starting lattice gives each class $L$ the weight $\operatorname{nb}(L)/|\Aut L|$, normalized. The number $\operatorname{nb}(L)$ hardly varies. For all $10\,900\,939$ lattices with $\Aut L=\{\pm1\}$ it lies between $734\,010\,621$ and $734\,369\,845$, that is, within a factor $1-1.3\times10^{-4}$ to $1+3.7\times10^{-4}$ of its mean $7.341\times10^{8}$ over $\Lext$ weighted by $1/|\Aut L|$ (computed from the rows); for the lattices of $S$ it lies between $7.337\times10^{8}$ and $9.705\times10^{8}$, the largest value being that of $\mathrm{BW}_{32}$. The graph of $2$-neighbours on the whole genus $\mathrm{II}_{32}$ is connected by Kneser's neighbour theorem \cite{Kne57}; whether its subgraph on the rootless lattices, and so the component of the walk, is all of $\Lext$ is not known (Section~\ref{sec:questions}). The walks show only that the lattices they met, $1\,126\,779$ distinct TALs ($1\,126\,778$ in the survey of Table~\ref{tab:computations} and $L_{11}$ in the clean-up) and lattices of $S$, are joined to their starting lattices. As a rough guide, generating and scanning one neighbour for each of the $11\,044\,268$ classes, without reusing the paths already known, takes about $1.5\times10^{3}$ core hours at $0.5$ seconds a scan; a proof of connectivity needs more than one edge per class, namely a spanning tree, and repeated neighbours make the search longer. We did not do it because only the planning of the clean-up uses the assumption, not the proof (Lemma~\ref{lem:mass}). The statistics of the random walks in Table~\ref{tab:computations} agree with the assumption that it is. Under this assumption, in the stationary distribution a sample hits a given lattice with $\Aut L=\{\pm1\}$ with probability $1/(2m)$ up to the factor above; a walk of finite length is not exactly stationary. If $r$ lattices are missed by the enumeration and the samples were independent, the clean-up of \ref{E-final} would collect all of them after about $2m\,(1+\frac12+\dots+\frac1r)$ samples on average. The samples are consecutive steps of walks and are not independent, so this number was used only to plan the run.

After the steps $k=13$ and $k=12$ the mass was short by $r/2$. Since every lattice outside $S$ has $\Aut L=\{\pm1\}$ (Theorem~\ref{thm:nontrivial}), this means exactly $r$ missing lattices, and the clean-up was run until it had found them. In the end only one lattice needed it. It has $k_{\max}=11$, and it is the only TAL with no frame of size $12$ or $13$ (Appendix~\ref{app:fano}). We did not expect the enumeration to come so close to complete: the $1.2\times10^{6}$ samples of the random walks contained no lattice outside its reach, and the clean-up found the only one after $1.9\times10^{7}$ samples.

\section{Proof of the classification}\label{sec:correctness}

Let $X$ be the list of \cite{Data}: $11\,044\,268$ Gram matrices $G_L\in\mathrm{M}_{32}(\Z)$. We write $L$ both for an entry of $X$ and for the lattice $\Z^{32}$ with the form $G_L$. The proof of Theorem~\ref{thm:classification} compares $X$ with the mass formula; it uses the classification of the lattices with nontrivial automorphisms (Section~\ref{sec:nontrivial}), but not how the other entries of $X$ were found (Section~\ref{sec:method}).

\subsection{Completeness by mass}

A lattice of the genus $\mathrm{II}_{32}$ of even unimodular lattices of dimension~$32$ is extremal if and only if it has no vectors of norm~$2$, so the classes of $\Lext$ are the rootless classes of $\mathrm{II}_{32}$. Their mass
\begin{equation}\label{p1:eq:2.1}
m=\sum_{[L]}\frac{1}{|\Aut L|}=\frac{1310037331282023326658917}{238863431761920000}
\end{equation}
(the sum over the isometry classes $[L]$ of $\Lext$) was computed by King \cite[Table~1]{Kin03} by inclusion--exclusion over the root systems; we recomputed it with our own implementation \calcref{C14}.

\begin{lemma}[completeness by mass]\label{lem:mass}\lean{Extremal32.list\_complete\_of\_mass}{proved}
Let $X$ be a finite set of pairwise non-isometric lattices in a genus $\mathcal{K}$, and let $\mathcal{K}'\subseteq\mathcal{K}$ be a set of classes closed under isometry with mass $m'=\sum_{L\in\mathcal{K}'}1/|\Aut L|$. If $X\subseteq\mathcal{K}'$ and $\sum_{L\in X}1/|\Aut L|=m'$, then $X$ represents every class of $\mathcal{K}'$.
\end{lemma}

\begin{proof}
Every class of $\mathcal{K}'$ not represented in $X$ would add a positive term to $m'-\sum_{L\in X}1/|\Aut L|=0$.
\end{proof}

\subsection{The fingerprint}\label{sec:fingerprint}

Let $(a_k)$ be the frame distribution of $L$ (Section~\ref{sec:frames}). Since $F_0=\sum_k a_k$ and $F_1=\sum_k k\,a_k$ are the same for all lattices of $\Lext$ (Lemma~\ref{lem:Fj}), $a_0$ and $a_1$ are determined by the $a_k$ with $k\ge2$. The \emph{fingerprint} of $L$ is the first $128$ bits ($32$ hexadecimal digits) of the SHA-256 hash \cite{FIPS180} of the ASCII text \texttt{[[1,}$a_2$\texttt{],[3,}$a_3$\texttt{],[6,}$a_4$\texttt{],}\dots\texttt{]}, the list of the pairs $\bigl[\binom k2,a_k\bigr]$ for the $k\ge2$ with $a_k>0$, in increasing order of $k$, with the integers in decimal and without spaces.

\begin{lemma}\label{lem:fp-invariant}
The frame distribution and the fingerprint are isometry invariants: if $L\cong L'$, they are equal for $L$ and $L'$.
\end{lemma}

\begin{proof}
Let $u\colon L\to L'$ be an isometry. Then $u(2L)=2L'$, so $u$ induces a bijection $\bar u\colon L/2L\to L'/2L'$, and $u$ maps the vectors of norm~$8$ in $c$ bijectively onto those in $\bar u(c)$, compatibly with $v\mapsto -v$. Hence $k(\bar u(c))=k(c)$ for every $c$, and $a_k(L)=a_k(L')$ for every $k$. The fingerprint is a function of the frame distribution.
\end{proof}

In particular, two lattices with different fingerprints are not isometric. The converse also holds on $\Lext$ (Proposition~\ref{prop:fp-complete}). Note, however, that the proof below does not use it: it is known only from the complete list (Remark~\ref{rem:fp-surprise}), so using it would make the argument circular.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[width=0.9\linewidth,height=5.4cm,ymode=log,xmin=0,xmax=33,ymin=1e2,ymax=3e9,
  xtick={1,4,8,12,16,20,24,28,32},xlabel={frame size $k$},ylabel={$a_k(L)$},
  tick label style={font=\footnotesize},label style={font=\footnotesize},
  axis x line*=bottom,axis y line*=left,ymajorgrids,grid style={black!12},
  legend style={font=\footnotesize,draw=none,at={(0.98,0.97)},anchor=north east},legend cell align=left]
\addplot[only marks,mark=*,mark size=1.8pt,black!75] coordinates {(1,749125496) (2,419660751) (3,169894576) (4,55177794) (5,15127400) (6,3581110) (7,741504) (8,132269) (9,19856) (10,2299) (11,224)};
\addplot[only marks,mark=diamond*,mark size=3pt,black!40] coordinates {(2,1165639680) (8,11383200) (32,2295)};
\legend{{$L_{11}=\lbl{32.2.11.224.1}$, $\Aut L_{11}=\{\pm1\}$},{$\mathrm{BW}_{32}$}}
\end{axis}
\end{tikzpicture}
\caption{The frame distributions of two lattices: $L_{11}$, the lattice of Appendix~\ref{app:fano}, and the Barnes--Wall lattice $\mathrm{BW}_{32}$, whose frames have only the sizes $2$, $8$ and $32$. The fingerprint is a hash of this sequence. Both sequences satisfy the identities of Lemma~\ref{lem:Fj}; for instance $\sum_k k\,a_k=2\,422\,418\,400$.}\label{fig:frame-distributions}
\end{figure}

\begin{remark}\label{rem:fp-surprise}
A priori the frame distribution is only an invariant, and there is no reason to expect it to separate the classes: it is a short vector of integers, subject to the four linear identities of Lemma~\ref{lem:Fj}, and it ignores how the frames in different cosets lie with respect to each other. That it nevertheless takes $11\,044\,268$ different values on the $11\,044\,268$ classes, so that it is a complete invariant on $\Lext$, came as a surprise to us. It is an observation about the finished list, not a theorem with a conceptual proof: it can only be stated once the classification is complete, and we do not know a reason for it (Section~\ref{sec:structure}). By contrast, the injectivity of a canonical form, such as the canonical forms of \S\ref{p1:sec:7.2}, holds by construction; the fingerprint was chosen for the search because it is fast to compute, not because it was expected to be injective.
\end{remark}

\subsection{The four facts}

The proof of Theorem~\ref{thm:classification} consists of four facts about $X$, each established by computation with exact arithmetic.

\begin{enumerate}[label=(V\arabic*)]
\item\label{F1} \emph{Extremality.} Each $G_L$ is symmetric with integer entries and even diagonal, $\det G_L=1$, $G_L$ is positive definite, and $L$ has no non-zero vector of norm at most~$2$. All of this is decided by exact integers. Fraction-free elimination \cite{Bar68} gives the $32$ leading principal minors $\Delta_1,\dots,\Delta_{32}$ of $G_L$ as integers; $G_L$ is positive definite if and only if all are positive (Sylvester's criterion), and $\Delta_{32}=\det G_L$ must equal~$1$. The elimination also gives an upper triangular integer matrix $U$ with $U_{ii}=\Delta_i$ such that, for $y=Ux$ and $\Delta_0=1$, $x^{\mathsf T}G_Lx=\sum_i y_i^2/(\Delta_{i-1}\Delta_i)$. A Fincke--Pohst enumeration \cite{FP85} in integers then looks for all $x\ne0$ with $x^{\mathsf T}G_Lx\le2$. It fixes $x_{32},x_{31},\dots,x_1$ in this order. Let $E_i=\Delta_{i-1}\sum_{j\ge i}y_j^2/(\Delta_{j-1}\Delta_j)$, an integer that depends only on $x_i,\dots,x_{32}$; then $E_{33}=0$ and $\Delta_iE_i=y_i^2+\Delta_{i-1}E_{i+1}$, and $E_1=x^{\mathsf T}G_Lx$. Given $x_{i+1},\dots,x_{32}$, the values of $x_i$ to be tried are exactly those with
\[y_i^2\le\Delta_{i-1}\,(2\Delta_i-E_{i+1}),\qquad y_i=\Delta_ix_i+\sum_{j>i}U_{ij}x_j,\]
since this is the condition that the partial sum $E_i/\Delta_{i-1}$ is at most~$2$. The entry fails if the enumeration reaches $x_1$ with some $x\ne0$. This is check~1 of the verification kit. It was run on every entry of $X$ with the C version of the enumeration, which uses $64$-bit integers, tests every product for overflow, and passes an entry to the Python version, with integers of any size, if one occurs. The C version takes the first guess for the ends of the interval of $x_i$ from floating point and then moves them until the integer inequality above holds inside and fails outside, so no decision depends on rounding; all $11\,044\,268$ entries pass (run \texttt{kit-full-1} of \cite{CR}; the whole run of the kit, checks~0--4, took $3.9$ hours on $4$ cores).
\item\label{F2} \emph{Distinctness.} The $11\,044\,268$ fingerprints of the entries of $X$ are pairwise different. By Lemma~\ref{lem:fp-invariant}, the entries of $X$ are pairwise non-isometric. The fingerprint of each entry was computed once from its Gram matrix, by the scanning programs of the search (Section~\ref{sec:method}). A second computation for every entry by an independent program would take about $1.8\times10^5$ core-hours, so the frame distribution was recomputed from the Gram matrix for samples instead: $100\,000$ entries, with no disagreement (\ref{K-fp}). So \ref{F2} rests on the correctness of the scanning programs. The recomputation in \ref{K-fp} used the scanner of the search; it bounds the proportion of entries whose stored distribution differs from what that scanner gives, and so detects errors of single runs and of the storage. An error of the method itself would appear in the second sample of \ref{K-fp}, which was recomputed by a program written independently.
\item\label{F3} \emph{Automorphism groups.} The list $X$ contains the $143\,329$ lattices of $S$ of Theorem~\ref{thm:nontrivial}, with the orders $|\Aut L|$ determined there. The entries for $S$ were made from the classification: for a representative of each class, with Gram matrix $G$, order $|\Aut L|$ and generators $g$, the entry has the Gram matrix $U^{\mathsf T}GU$ for a unimodular $U$ found by LLL reduction, the same order, the generators $U^{-1}gU$, and the label of the lattice in the database \cite{D} of the classification. This was checked afterwards on the finished list, with that label as the key: the labels of the entries with $|\Aut L|>2$ and of the lattices of $S$ correspond one to one; the orders are equal; and the Gram matrix and the generators of the entry are those obtained from the representative by an integer matrix $U$ with $\det U=\pm1$. All of this holds for all $143\,329$ entries (\texttt{paper/tools/s\_rows\_check.py} of \cite{Code}). The orders themselves come from Theorem~\ref{thm:nontrivial}. The verification kit tests them from one side: for the $143\,316$ entries with $2<|\Aut L|\le10^6$ the stated generators generate a group of at least the stated order, and for the other $13$ it tests that the generators are automorphisms. That the orders are not larger is a statement about all automorphisms, for which the proof relies on Theorem~\ref{thm:nontrivial}. Every other entry has a fingerprint different from those of all lattices of $S$, hence by Lemma~\ref{lem:fp-invariant} is isometric to no lattice of $S$; by Theorem~\ref{thm:nontrivial} its automorphism group is $\{\pm1\}$. Theorem~\ref{thm:classification} therefore depends on Theorem~\ref{thm:nontrivial}, through the list $S$ and through the orders $|\Aut L|$.
\item\label{F4} \emph{Mass.} $\sum_{L\in X}1/|\Aut L|=m$ as rational numbers. By \ref{F3} the sum is $\sum_{L\in S}1/|\Aut L|+\tfrac12\,(|X|-|S|)$; it is evaluated exactly by the verification kit from the orders stored in the rows of $X$; in the run \texttt{kit-full-1} the sum is exactly the fraction of \eqref{p1:eq:2.1}, so $m-\sum_{L\in X}1/|\Aut L|=0$.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
By \ref{F1}, every entry of $X$ is an extremal even unimodular lattice of dimension~$32$, so $X$ is a set of classes of $\Lext$. By \ref{F2} the entries are pairwise non-isometric, and by \ref{F3} the orders $|\Aut L|$ are known. By \ref{F4}, Lemma~\ref{lem:mass} applies with $\mathcal{K}'$ the set of classes of $\Lext$ and $m'=m$. Hence $X$ represents every class of $\Lext$ exactly once, and $N=|X|=11\,044\,268$.
\end{proof}

\begin{remark}\label{rem:count}
The count $N$ is not a separate check. Given \ref{F3}, the equation of \ref{F4} reads $|X|=|S|+2\bigl(m-\sum_{L\in S}1/|\Aut L|\bigr)$, so once $S$ is known the number of entries is forced by the mass; it is $11\,044\,268$, and the number of lattices with $\Aut L=\{\pm1\}$ is $10\,900\,939$ (Corollary~\ref{cor:trivial}). Beyond the count, the list exhibits each of these classes.
\end{remark}

\begin{remark}
The mass check also guards against an error in the fingerprint program, but only partly. If two isometric entries had different fingerprints, the sum in \ref{F4} would count one class twice; it could still equal $m$ only if classes of exactly the same total weight were missing from $X$. This error is excluded only by the correctness of the fingerprint program: Lemma~\ref{lem:walsh} for the method, and the comparison with the reference program for the implementation (Section~\ref{sec:checks}). Two non-isometric lattices with equal fingerprints, on the other hand, do not affect the proof: by \ref{F2} no two entries of $X$ are such a pair, and a lattice outside $X$ is excluded by \ref{F4} whatever its fingerprint.
\end{remark}

\begin{remark}\label{rem:aut-direction}
Lemma~\ref{lem:mass} needs the true orders $|\Aut L|$. What the proof uses is the inequality in one direction: if a stated order were smaller than the true one, the stated sum in \ref{F4} would exceed the true sum, and the excess could hide a missing class. So the proof needs, for every entry, that the stated order is at least the true order; for the TALs this is $\Aut L\subseteq\{\pm1\}$. \ref{F3} obtains it from Theorem~\ref{thm:nontrivial}: an entry whose fingerprint differs from those of all lattices of $S$ is not in $S$. Note that the groups of the $10\,900\,939$ TALs are not computed from their Gram matrices: Theorem~\ref{thm:nontrivial} determines them, and so the proof does not need such a computation. Two checks bear on them without Theorem~\ref{thm:nontrivial}: Proposition~\ref{prop:fano-aut} proves $\Aut L_{11}=\{\pm1\}$ for the lattice of Section~\ref{sec:no-large-frames}, and \ref{K-autcert} certifies $\Aut L=\{\pm1\}$ for a uniform sample of TALs.
\end{remark}

\subsection{Dependencies}\label{sec:dependencies}

Figure~\ref{fig:dependencies} shows how the two proofs of the count are built from their inputs, and Table~\ref{tab:dependencies} names, for each input of the first proof, the independent check that was run and what remains assumed.

\begin{figure}[ht]
\centering\small
\begin{tikzpicture}[x=1cm,y=1cm,box/.style={draw,rounded corners=2pt,align=center,inner sep=3pt,text width=2.8cm},
  inp/.style={box,fill=black!6},res/.style={box,very thick},arr/.style={-{Stealth[length=2mm]}}]
\node[inp] (X) at (0,0) {the list $X$\\ (Gram matrices)};
\node[inp] (B) at (4.5,0) {Theorem~\ref{thm:nontrivial}\\ (Section~\ref{sec:nontrivial}, Appendices~\ref{app:nontrivial}--\ref{p1:sec:D})};
\node[inp] (m) at (8.7,0) {King's mass $m$\\ \cite{Kin03}, recomputed};
\node[box] (F1) at (-0.9,-2.1) {\ref{F1} extremality\\ (exact integer check)};
\node[box] (F2) at (2.2,-2.1) {\ref{F2} distinct\\ fingerprints (Lemma~\ref{lem:walsh})};
\node[box] (F3) at (3.4,-4.2) {\ref{F3} $|\Aut L|$ for every entry};
\node[box] (F4) at (3.4,-6.1) {\ref{F4} $\sum 1/|\Aut L|=m$};
\node[res] (A) at (0,-8) {Theorem~\ref{thm:classification}: $X$ is complete, $N=|X|$\\ (Lemma~\ref{lem:mass})};
\node[res] (N2) at (8,-6.1) {second proof of $N$\\ (Appendix~\ref{app:count})};
\draw[arr] (X) -- (F1);
\draw[arr] (X) -- (F2);
\draw[arr] (F2) -- (F3);
\draw[arr] (B) -- (F3);
\draw[arr] (F3) -- (F4);
\draw[arr] (m) -- (F4);
\draw[arr] (F4) -- (A);
\draw[arr] (F1) -- (A);
\draw[arr] (F2) -- (A);
\draw[arr] (B) -- (N2);
\draw[arr] (m) -- (N2);
\end{tikzpicture}
\caption{The two proofs of the count. Shaded boxes are inputs: the list $X$ is checked by \ref{F1} and \ref{F2}; Theorem~\ref{thm:nontrivial} and King's mass are used by both proofs, and nothing else is shared. Bold boxes are conclusions. The first proof exhibits every class; the second gives only the number. The inputs of Theorem~\ref{thm:nontrivial} itself are in Table~\ref{p1:tab:10}.}\label{fig:dependencies}
\end{figure}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash\hspace{0pt}}p{0.2\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.36\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.36\linewidth}@{}}
\caption{What the proof of Theorem~\ref{thm:classification} depends on.}\label{tab:dependencies}\\
\toprule
Input & Independent check & Assumed \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
Input & Independent check & Assumed \\
\midrule
\endhead
King's mass $m$ & recomputed by our own inclusion--exclusion \calcref{C14} & the mass formula for $\mathrm{II}_{32}$ and the masses of the root systems used by both computations \\\addlinespace
\ref{F1} extremality & exact integer check of the verification kit (Sylvester's criterion, Fincke--Pohst in integers); the search had checked each lattice with PARI (\texttt{matdet}, \texttt{qfminim}) & correctness of the implementation of the integer elimination and enumeration \\\addlinespace
\ref{F2} fingerprints & the frame distribution is recomputed from the Gram matrix for a sample of $100\,000$ entries and, by an independent program, for a second sample of $29\,665$ entries, with no disagreement; all rows satisfy the identities of Lemma~\ref{lem:Fj}; and the reference program recomputes the fingerprints of lattices chosen by complement class and by file of Gram matrices (\ref{K-fp}); entries with equal fingerprints from different programs agree on the whole frame distribution & Lemma~\ref{lem:walsh}, and that the scanning programs computed the frame distribution correctly for every entry, which the samples test but do not prove \\\addlinespace
\ref{F3} automorphism groups & for the entries of $S$, the comparison with the classification described in \ref{F3}; for Theorem~\ref{thm:nontrivial}, the checks of Appendix~\ref{sec:computations} and two mass identities computed from the groups and conjugacy classes of the lattices of $S$: $\sum_{L}|\{g\in\Aut L:g^2=-1\}|/|\Aut L|=M_2$ (Theorem~\ref{p1:Theorem:4.5}), and, for each of the $19$ types of elements of odd prime order and the $9$ types of involutions, $\sum_L|\{h\in\Aut L\text{ of that type}\}|/|\Aut L|$ equals the mass of the gluing classes of that type; all hold exactly (\ref{K-m2}, \ref{K-types}) & Theorem~\ref{thm:nontrivial}, with the assumptions listed in Table~\ref{p1:tab:10}; the groups of the entries outside $S$ are not computed directly \\\addlinespace
\ref{F4} exact sum & the identity of Remark~\ref{rem:count}, which is a consistency check, not an independent one & exact rational arithmetic (Python \texttt{fractions}) \\
\bottomrule
\end{longtable}
}

Further checks that the proof does not need are collected in Section~\ref{sec:checks}.

\subsection{A second proof of the count}

The count $N=11\,044\,268$ has a second proof that does not use the list of the lattices with trivial automorphism group: it follows from the classification of $S$ (Theorem~\ref{thm:nontrivial}) and King's mass. That proof is given in Appendix~\ref{app:count}. The two proofs share Theorem~\ref{thm:nontrivial} and the value of $m$, and nothing else.

\section{The automorphism groups}\label{sec:groups}

Figure~\ref{fig:aut-orders} shows the orders of the automorphism groups over the whole list. The groups of the NTALs are almost all small: $129\,752$ of the $143\,329$ have order~$4$, and the number of lattices falls by a factor of about~$15$ from the orders $4$ to $7$ to the orders $8$ to $15$, and more slowly after that. Only thirteen lattices have $|\Aut L|\ge2^{20}$, among them $\mathrm{BW}_{32}$ with $|\Aut L|\approx4.8\times10^{16}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[width=0.95\linewidth,height=5.2cm,ymode=log,ybar,bar width=2.2pt,
  xmin=0,xmax=56,ymin=0.5,ymax=3e7,xlabel={$j$, where $2^{j}\le|\Aut L|<2^{j+1}$},ylabel={number of lattices},
  xtick={1,5,10,15,20,25,30,35,40,45,50,55},log origin=infty,tick label style={font=\footnotesize},
  label style={font=\footnotesize},axis x line*=bottom,axis y line*=left,ymajorgrids,grid style={black!12}]
\addplot[fill=black!55,draw=none] coordinates {(1,10900939) (2,132060) (3,8703) (4,1577) (5,495) (6,183) (7,106) (8,77) (9,31) (10,24) (11,15) (12,11) (13,10) (14,9) (15,3) (16,1) (17,4) (18,5) (19,2) (20,3) (24,1) (25,2) (26,1) (29,1) (30,2) (33,1) (46,1) (55,1)};
\end{axis}
\end{tikzpicture}
\caption{The orders of the automorphism groups of the $11\,044\,268$ extremal even unimodular lattices of dimension~$32$, in dyadic bins, on a logarithmic scale. The bar at $j=1$ is the $10\,900\,939$ TALs ($|\Aut L|=2$); every other bar is NTALs. The largest order is that of $\mathrm{BW}_{32}$ ($j=55$). Empty bins have no bar.}\label{fig:aut-orders}
\end{figure}

\subsection{How the groups are known}\label{sec:groups-how}
For a TAL, $\Aut L=\{\pm1\}$ by Theorem~\ref{thm:nontrivial}. For an NTAL, Section~\ref{sec:pairs-to-lattices} sorts $S$ into three parts: (a) the $12\,546$ lattices with an element of odd prime order or an involution $\sigma\neq\pm1$ that is not trivial, (b) the $67\,284$ lattices with $\Aut L\cong C_2\times C_2$, and (c) the $63\,499$ lattices whose group is a cyclic or generalized quaternion $2$-group. In (b) and (c) the group is determined by finite group theory from the lists of structures (Propositions~\ref{p1:Proposition:6.4} and~\ref{p1:Proposition:6.5}).

In (a) the group is computed from the Gram matrix \calcref{C1}, and the computation gives the exact group, not only a subgroup. Fix a minimal vector $x$. Every automorphism fixing $x$ permutes the minimal vectors $y$ with $(x,y)=2$, which span $L\otimes\mathbb{Q}$, and is determined by that permutation; so the stabilizer of $x$ is the group of automorphisms of the coloured graph on these vectors (computed with bliss \cite{JK07}) whose rational extension preserves $L$ (decided in GAP \cite{GAP} as the stabilizer of the subgroup $L/M$, where $M$ is the span of the vertices). Then every minimal line $\pm y$ is tested as an image of $\pm x$: an isometry of $L$ taking $x$ to $y$ exists if and only if one of the isomorphisms between the two graphs extends to an isometry preserving $L$, which is again a finite problem in GAP. Since every line is tested, the orbit of $\pm x$ is determined exactly, and $|\Aut L|=2\,|\text{orbit of }\pm x|\cdot|\Aut(L)_x|$. The details are in \S\ref{p1:sec:7.1}. Each order agrees with the order of the permutation group that the generators induce on the $146\,880$ minimal vectors, computed by GAP.

\subsection{The distribution of the groups}\label{p2:sec:3}\label{p2:s3}
Tables~\ref{p2:tab:2}--\ref{p2:tab:7} describe the groups of all $143\,329$ NTALs. The orders and the parts (a), (b), (c) are those of Section~\ref{sec:pairs-to-lattices}, and they agree order by order with Table~\ref{p1:tab:9} \calcref{A13}. The names of groups are GAP's \texttt{StructureDescription}, a description and not a proof of isomorphism; how the structure of each group was determined is described in Appendix~\ref{app:group-methods}. In the data \cite{Data} the row of every NTAL gives generators of the group, which determine it. Where they are known, the row also gives the number in the Small Groups Library, which determines the isomorphism type, and the name by \texttt{StructureDescription}; $19$ rows, all with $|\Aut L|\ge196\,608$, have neither, and there the group is given by the generators alone.

{\small
\begin{longtable}{rrrrrrrr}
\caption{Number of NTALs by $|\operatorname{Aut} L|$ and by the part of Section~\ref{sec:pairs-to-lattices} (a: an element of odd prime order or a non-trivial involution; b: $\Aut L\cong C_2\times C_2$; c: a cyclic or generalized quaternion $2$-group), read down the columns. The orders above $2\,000$ are collected in the last row; they are shown in Figure~\ref{fig:aut-orders}. Order by order the three columns add up to Table~\ref{p1:tab:9}. In b the group is $C_{2} \times C_{2}$ throughout; in c it is $C_{4}$ at order 4, and $C_{2^{n}}$ or $Q_{2^{n}}$ at the higher orders, with the numbers of Table~\ref{p1:tab:8}.}\label{p2:tab:2}\\
\toprule
\textrm{$|\operatorname{Aut} L|$} & \textrm{a} & \textrm{b} & \textrm{c} & \textrm{$|\operatorname{Aut} L|$} & \textrm{a} & \textrm{b} & \textrm{c} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{$|\operatorname{Aut} L|$} & \textrm{a} & \textrm{b} & \textrm{c} & \textrm{$|\operatorname{Aut} L|$} & \textrm{a} & \textrm{b} & \textrm{c} \\
\midrule
\endhead
$4$ &  & $67\,284$ & $62\,468$ & $224$ & $1$ &  &  \\
$6$ & $2\,308$ &  &  & $240$ & $3$ &  &  \\
$8$ & $7\,055$ &  & $968$ & $256$ & $27$ &  &  \\
$10$ & $6$ &  &  & $288$ & $19$ &  &  \\
$12$ & $674$ &  &  & $320$ & $2$ &  &  \\
$16$ & $1\,233$ &  & $55$ & $324$ & $1$ &  &  \\
$18$ & $4$ &  &  & $384$ & $21$ &  &  \\
$20$ & $13$ &  &  & $432$ & $2$ &  &  \\
$24$ & $272$ &  &  & $480$ & $5$ &  &  \\
$32$ & $284$ &  & $6$ & $512$ & $12$ &  &  \\
$36$ & $17$ &  &  & $576$ & $3$ &  &  \\
$40$ & $23$ &  &  & $672$ & $1$ &  &  \\
$48$ & $163$ &  &  & $768$ & $10$ &  &  \\
$54$ & $2$ &  &  & $800$ & $1$ &  &  \\
$64$ & $110$ &  & $2$ & $864$ & $1$ &  &  \\
$72$ & $17$ &  &  & $896$ & $1$ &  &  \\
$80$ & $5$ &  &  & $960$ & $2$ &  &  \\
$96$ & $39$ &  &  & $1\,024$ & $7$ &  &  \\
$108$ & $2$ &  &  & $1\,152$ & $5$ &  &  \\
$120$ & $8$ &  &  & $1\,440$ & $2$ &  &  \\
$128$ & $61$ &  &  & $1\,536$ & $6$ &  &  \\
$144$ & $11$ &  &  & $1\,728$ & $2$ &  &  \\
$160$ & $3$ &  &  & $1\,920$ & $1$ &  &  \\
$192$ & $23$ &  &  & $>2\,000$ & $74$ &  &  \\
$216$ & $4$ &  &  &  &  &  &  \\
\bottomrule
\end{longtable}
}

{\small
\begin{longtable}{rrr>{\raggedright\arraybackslash\hspace{0pt}}p{0.561\linewidth}}
\caption{Isomorphism types of $\operatorname{Aut} L$ for the NTALs of part (a): the number of lattices, the number of distinct groups, and the most frequent group, with its identifier in the Small Groups Library \cite{BEO02} and its number of lattices. Only the orders with at least $100$ lattices are shown; the group of every NTAL is in the data \cite{Data}.}\label{p2:tab:3}\\
\toprule
\textrm{$|\operatorname{Aut} L|$} & \textrm{lattices} & \textrm{groups} & \textrm{most frequent group} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{$|\operatorname{Aut} L|$} & \textrm{lattices} & \textrm{groups} & \textrm{most frequent group} \\
\midrule
\endhead
$6$ & $2\,308$ & $1$ & \texttt{[6,2]} \texttt{C6} \\
$8$ & $7\,055$ & $3$ & \texttt{[8,2]} \texttt{C4 x C2} ($3\,737$) \\
$12$ & $674$ & $4$ & \texttt{[12,4]} \texttt{D12} ($278$) \\
$16$ & $1\,233$ & $12$ & \texttt{[16,3]} \texttt{(C4 x C2) : C2} ($283$) \\
$24$ & $272$ & $12$ & \texttt{[24,5]} \texttt{C4 x S3} ($61$) \\
$32$ & $284$ & $30$ & \texttt{[32,22]} \texttt{C2 x ((C4 x C2) : C2)} ($72$) \\
$48$ & $163$ & $29$ & \texttt{[48,30]} \texttt{A4 : C4} ($25$) \\
$64$ & $110$ & $48$ & \texttt{[64,60]} \texttt{(C2 x ((C4 x C2) : C2)) : C2} ($10$) \\
\bottomrule
\end{longtable}
}

{\small
\begin{longtable}{lr}
\caption{Coarse structure of $\operatorname{Aut} L$ over the $143\,329$ NTALs.}\label{p2:tab:4}\\
\toprule
\textrm{class of groups} & \textrm{lattices} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{class of groups} & \textrm{lattices} \\
\midrule
\endhead
2-groups & $139\,582$ \\
solvable, not 2-groups & $3\,702$ \\
non-solvable & $45$ \\
\bottomrule
\end{longtable}
}

The $45$ non-solvable groups all lie in (a). Table~\ref{p2:tab:7} lists their non-abelian simple sections. Each of these groups has exactly one non-abelian chief factor, and it is simple except for two lattices: $A_{6}^{2}$ for \lbl{32.2073600.12.720.1} and $A_{5}^{4}$ for \lbl{32.1244160000.14.10800.1}. The groups of order at most $2\,000$ among them are: of order $120$, $\operatorname{SL}(2,5)$ (two lattices) and $C_{2} \times A_{5}$; of order $240$, $A_{5}:C_{4}$ and $C_{4} \times A_{5}$; of order $480$, $C_{4} \times S_{5}$ (two lattices), $C_{2} \times ( \operatorname{SL}(2,5):C_{2} )$, $A_{5} \times D_{8}$ and $C_{2}^{2} \times S_{5}$; of order $960$, $A_{5}:( C_{4}:C_{4} )$ and $\operatorname{SL}(2,5):( C_{4} \times C_{2} )$; of order $1\,440$, $S_{3} \times ( A_{5}:C_{4} )$ and $C_{2} \times ( A_{6}:C_{2} )$; of order $1\,920$, $C_{2}^{4}:\operatorname{SL}(2,5)$. A quasisimple group can be the whole group: for \lbl{32.4896.10.8568.1}, $\Aut L\cong\operatorname{SL}(2,17)$, a non-split extension of $L_{2}(17)$ by its centre $\langle - 1\rangle$ (Appendix~\ref{app:notable}).

{\small
\begin{longtable}{lr}
\caption{Non-abelian simple groups $T$ in the chief series of the $45$ non-solvable groups: the number of lattices with a chief factor $T$ or $T^{k}$. The simple groups are named by their order and invariants (\S\ref{p2:sec:2.5}).}\label{p2:tab:7}\\
\toprule
\textrm{$T$} & \textrm{lattices} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{$T$} & \textrm{lattices} \\
\midrule
\endhead
$A_{5}$ & 23 \\
$L_{2}(7)$, $A_{6}$ & 6 each \\
$L_{2}(17)$ & 3 \\
$U_{4}(2) \cong S_{4}(3)$ & 2 \\
$L_{3}(4)$, $U_{3}(3)$, $L_{2}(31)$, $\Omega_{8}^{+}(2)$, $\Omega_{10}^{+}(2)$ & 1 each \\
\bottomrule
\end{longtable}
}

For $67\,899$ NTALs, $-1$ is the only central involution of $\Aut L$: all $63\,499$ lattices of (c), and $4\,400$ of the $12\,546$ lattices of (a). In (b) all three involutions are central.

\section{The structure of the list}\label{sec:structure}
The numbers of this section, and the data of Figures~\ref{fig:aut-orders}, \ref{fig:frame-distributions} and~\ref{fig:kmax}, are read off the rows of \cite{Data} by the script \texttt{paper/\allowbreak tools/\allowbreak structure\_stats.py} of \cite{Code}, in about a minute on four cores.

\subsection{The frame distribution is a complete invariant}
\begin{proposition}\label{prop:fp-complete}
Two extremal even unimodular lattices of dimension~$32$ with the same frame distribution are isometric.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:classification} every such lattice is isometric to an entry of $X$, and by \ref{F2} the entries of $X$ have pairwise different fingerprints, hence pairwise different frame distributions.
\end{proof}

This is the observation of Remark~\ref{rem:fp-surprise}: it is proved only by exhaustion, and it rests on the correctness of the fingerprint program (Section~\ref{sec:dependencies}). It does not hold with room to spare: the two lattices \lbl{32.19584.10.7344.1} and \lbl{32.58752.10.7344.1} have the same $a_k$ for every $k\ge9$, namely $a_9=29\,376$, $a_{10}=7\,344$ and $a_k=0$ for $k\ge11$, and are separated only by $a_8$ ($127\,908$ and $137\,088$) and the smaller sizes. Why the frame distribution separates all classes is not known.

\subsection{The largest frame}\label{sec:kmax}
Every lattice of $\Lext$ has $k_{\max}\ge10$, and the bound is attained.

\begin{proposition}\label{prop:kmax}
\begin{enumerate}[label=(\roman*)]
\item Exactly five classes have $k_{\max}=10$. Their automorphism groups have orders $216$, $1728$, $4896$, $19\,584$ and $58\,752$; the last three have an element of order $17$ (the group of order $4896$ is $\mathrm{SL}_2(\F_{17})$).
\item Exactly $72$ classes have $k_{\max}=11$: $71$ NTALs, and one TAL, the lattice $L_{11}$ of Section~\ref{sec:no-large-frames} and Appendix~\ref{app:fano}.
\item Every other class has $k_{\max}\ge12$. Among the NTALs, $k_{\max}$ takes exactly the values $10$--$18$, $20$, $24$ and $32$, that is, every value from $10$ on that Lemma~\ref{lem:frame-sizes} allows, and the values $19$, $21$--$23$ and $25$--$31$, which the lemma forbids, do not occur; among the TALs it takes exactly the values $11$--$16$. The numbers of classes are
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
$k_{\max}$ & NTALs & TALs\\
\midrule
10 & 5 & ---\\
11 & 71 & 1\\
12 & 33\,809 & 1\,755\,862\\
13 & 55\,213 & 7\,384\,749\\
14 & 36\,090 & 1\,622\,481\\
15 & 11\,060 & 131\,329\\
16 & 5\,637 & 6\,517\\
17 & 1\,050 & ---\\
18 & 317 & ---\\
20 & 62 & ---\\
24 & 10 & ---\\
32 & 5 & ---\\
\bottomrule
\end{tabular}
\end{center}
\item Every NTAL with $k_{\max}\ge17$ ($1\,444$ classes) has an involution other than $-1$.
\item For every $L\in\Lext$ the neighbour defect of $L$ (Section~\ref{sec:history}) is $32-k_{\max}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Statements (i)--(iv) are read from the rows of $X$: the frame distribution gives $k_{\max}$, and the group gives the orders and the involutions. For the NTALs these are the $143\,329$ rows of $S$. For the TALs these are the other $10\,900\,939$ rows, all of which were read.

(v) does not use the list. The even $2$-neighbours of $L$ are the lattices $N_c$ of Lemma~\ref{lem:neighbours}, and the roots of $N_c$ are the $v/2$ with $v\in c$ of norm~$8$. These are $k(c)$ pairs $\pm v/2$, pairwise orthogonal by Lemma~\ref{lem:same-coset}, so the root system of $N_c$ is $k(c)A_1$, of rank $k(c)$. The largest of these ranks is $k_{\max}$.
\end{proof}

That the TALs have $k_{\max}\ge12$ with one exception is no accident of the data: the enumeration of Section~\ref{sec:pipeline} builds a lattice from a saturated frame of size $12$ or $13$, and the mass showed that only one lattice was left for the clean-up.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[width=0.95\linewidth,height=5.6cm,ymode=log,log origin=infty,
  xmin=9.3,xmax=32.7,ymin=0.5,ymax=3e7,xtick={10,...,32},
  xlabel={$k_{\max}(L)$},ylabel={number of classes},
  tick label style={font=\footnotesize},label style={font=\footnotesize},
  axis x line*=bottom,axis y line*=left,ymajorgrids,grid style={black!12},
  legend style={font=\footnotesize,draw=none,at={(0.98,0.97)},anchor=north east},legend cell align=left,
  ybar,bar width=3.4pt]
\addplot[fill=black!70,draw=none] coordinates {(11,1) (12,1755862) (13,7384749) (14,1622481) (15,131329) (16,6517)};
\addplot[fill=black!25,draw=none] coordinates {(10,5) (11,71) (12,33809) (13,55213) (14,36090) (15,11060) (16,5637) (17,1050) (18,317) (20,62) (24,10) (32,5)};
\legend{TALs,NTALs}
\end{axis}
\begin{axis}[width=0.95\linewidth,height=5.6cm,xmin=9.3,xmax=32.7,ymin=0,ymax=1,axis lines=none]
\addplot[only marks,mark=x,mark size=2.6pt,black] coordinates {(19,0.06) (21,0.06) (22,0.06) (23,0.06) (25,0.06) (26,0.06) (27,0.06) (28,0.06) (29,0.06) (30,0.06) (31,0.06)};
\end{axis}
\end{tikzpicture}
\caption{The largest frame size $k_{\max}(L)$ over the $11\,044\,268$ classes, on a logarithmic scale (the numbers of Proposition~\ref{prop:kmax}). A cross marks a value that no class takes: $19$, $21$--$23$ and $25$--$31$ are excluded by Lemma~\ref{lem:frame-sizes}, which does not use the classification. Every value from $10$ on that the lemma allows occurs.}\label{fig:kmax}
\end{figure}

The table shows a sharp difference between the two kinds of lattices. The TALs are concentrated at $k_{\max}=13$ ($68\%$ of them), and none has $k_{\max}\ge17$; by~(iv), a frame of size $17$ or more forces an involution other than $-1$. The NTALs spread over the whole range, and their distribution is shifted upwards: $k_{\max}\ge14$ for $38\%$ of the NTALs and for $16\%$ of the TALs.

What is expected and what is not. That large frames are the rule is a natural consequence of counting: a lattice has about $2.4\times10^9$ norm-$8$ lines in $2^{32}$ cosets (Lemma~\ref{lem:Fj}). The values $k_{\max}=32$ and $24$ are also expected: the five classes with $k_{\max}=32$ are the five code lattices of neighbour defect~$0$ of \cite{KV89}, and the ten with $k_{\max}=24$ are the ten lattices of neighbour defect~$8$ of \cite{KN93}, identified by their fingerprints (Appendix~\ref{app:literature}). This is the case $k_{\max}=32$ and $24$ of~(v), and the numbers of lattices agree with those of \cite{KV89,KN93}. Less expected is the lower end. Five lattices have no frame larger than $10$, and three of them have an element of order $17$, a prime that divides the order of only four groups in the whole list (Proposition~\ref{prop:primes}). So the five lattices with the fewest large frames are not random lattices but lattices with large groups. This does not extend to $k_{\max}=11$: the $71$ NTALs with $k_{\max}=11$ have groups of orders $4$ to $324$, most often $6$ ($22$ lattices). We stress the gaps in the range of $k_{\max}$: the values $19$, $21$, $22$, $23$ and $25$--$31$ never occur. These are exactly the values above $18$ excluded by Lemma~\ref{lem:frame-sizes}, whose proof uses only the integral unimodular lattices of rank at most $13$ without vectors of norm~$1$ and not the list. Conversely, every value from $10$ on that the lemma leaves open does occur (Figure~\ref{fig:kmax}), so the lemma is sharp and the gaps are explained by it.

\subsection{Primes dividing \texorpdfstring{$|\Aut L|$}{|Aut L|}}\label{sec:primes}
\begin{proposition}\label{prop:primes}
The primes dividing $|\Aut L|$ for some $L\in\Lext$ are exactly $2,3,5,7,17,31$. The numbers of classes with an element of order $p$ are
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$p$ & 2 & 3 & 5 & 7 & 17 & 31\\
\midrule
classes & $11\,044\,268$ & $3\,691$ & $97$ & $13$ & $4$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
The four classes with an element of order $17$ are $\mathrm{BW}_{32}$ and the three classes of Proposition~\ref{prop:kmax}(i) with $|\Aut L|=4896$, $19\,584$, $58\,752$. The two with an element of order $31$ have $|\Aut L|=48\,126\,558\,103\,142\,400$ ($\mathrm{BW}_{32}$) and $975\,175\,680$.
\end{proposition}

\begin{proof}
$-1\in\Aut L$ for every $L$. An element of odd prime order $p$ makes $L$ an NTAL, so the remaining counts are read from the groups of $S$ (Theorem~\ref{thm:nontrivial}). That no other prime occurs is Proposition~\ref{prop:odd-pairs}.
\end{proof}

The NTALs are $1.3\%$ of the classes but only $0.62\%$ of the mass $m$: their groups are larger than $\{\pm1\}$, so each counts less. This is the expected direction. That the share is so small is also expected: Bannai showed that, counted by mass, almost all unimodular lattices of large dimension have $\Aut L=\{\pm1\}$ \cite{Ban90}; for the extremal lattices of dimension~$32$ the proportion is already $0.9938$.

\section{Data, computations and verification}\label{sec:data}

This section is also a guide to the data: how a row of the list is read, what its label means, and how a given lattice is found in the list.

\subsection{The rows}\label{sec:rows}
The list $X$ \cite{Data} has one row for each of the $11\,044\,268$ isometry classes, as a JSON object. Every row gives the label and the number of the lattice (\S\ref{sec:labels}), the order $|\Aut L|$, the largest size $k_{\max}$ of a frame of $L$, the frame distribution $(a_1,\dots,a_{k_{\max}})$ (\S\ref{sec:frames}), the fingerprint, the computation that produced the Gram matrix, the names of the lattice in the literature (Appendix~\ref{app:literature}), and the lower triangle of an LLL-reduced Gram matrix. The Gram matrix is one Gram matrix of $L$, not a canonical one: two Gram matrices of the same lattice need not be equal, and to decide whether two Gram matrices give the same lattice one compares their frame distributions (\S\ref{sec:lookup}). The rows of the $143\,329$ NTALs also give generators of $\Aut L$ as integer matrices in the basis of the Gram matrix, the label of the earlier database, and, where it exists, the identifier of $\Aut L$ in the Small Groups Library of GAP. A generator $g$ is stored by its rows and acts on column vectors, $x\mapsto gx$, where $x$ is the column of the coordinates of a vector of $L$; so $g^{\mathsf T}Gg=G$ for the Gram matrix $G$ of the row. In Section~\ref{p1:sec:2.1} $\Aut L$ acts on the right; for row vectors the same map is $x\mapsto xg^{\mathsf T}$. The file format, readers for Python, Sage, PARI/GP and Magma, and a checker in exact integer arithmetic come with the data. The data and this paper are released under the licence CC BY 4.0, and all the code, including the Lean formalization, under the Apache License 2.0. 

The verification kit, distributed with the data \cite{Data} and kept in the repository \cite{Code}, tests the four facts of Section~\ref{sec:correctness} on the rows, to the following extent. Its check~1 is \ref{F1}; check~2 tests that the fingerprints are distinct and, on request, recomputes the frame distribution of chosen rows, or of all rows, from their Gram matrices; check~3 tests that the stated generators are automorphisms and, for $2<|\Aut L|\le10^{6}$, that they generate a group of at least the stated order; check~4 is \ref{F4}. It needs only Python with its standard library and a C99 compiler, and it comes with rows broken on purpose, each of which must fail exactly the check it breaks. In the run \texttt{kit-full-1} on all $11\,044\,268$ rows every check passed: the labels and the fingerprints are pairwise distinct, every row is extremal, the frame distributions of $100$ random rows recomputed by an independent program agree, every stated generator is an automorphism, each of the $143\,316$ rows with $2<|\Aut L|\le10^{6}$ has an orbit of exactly the stated size, no row with $|\Aut L|=2$ shares a fingerprint with a row of $S$, and the mass is exactly~$m$. The computation record \cite{CR} gives the specification of the programs of the search, the machines, the size and time of each step, and the code that ran.

\subsection{Labels and numbers}\label{sec:labels}
The label of $L$ is
\[
\texttt{32.}\,|\Aut L|\,\texttt{.}\,k_{\max}\,\texttt{.}\,a_{k_{\max}}\,\texttt{.}\,i .
\]
The first four fields are isometry invariants, and they already say much about $L$: whether it is a TAL ($|\Aut L|=2$), how large its largest frame is, and how many frames of that size it has. The last field $i\ge1$ numbers the lattices that share the first four, in the order of $(a_{k_{\max}},a_{k_{\max}-1},\dots,a_2)$ compared lexicographically, smaller first. This order has no ties, because the frame distributions of different classes are different (Proposition~\ref{prop:fp-complete}). Hence the whole label, $i$ included, is a function of the isometry class, and it can be computed from any Gram matrix of $L$ together with the list. For example, the Barnes--Wall lattice $\mathrm{BW}_{32}$ has $|\Aut L|=48\,126\,558\,103\,142\,400$, frames of size~$32$, and $a_{32}=2295$; its label is \lbl{32.48126558103142400.32.2295.1}.

The lattices are also numbered from $1$ to $11\,044\,268$. For this the rows of $X$ are sorted by the sequence
\[
(|\Aut L|,\ k_{\max},\ a_{k_{\max}},\ a_{k_{\max}-1},\ \dots,\ a_2),
\]
compared lexicographically, smaller first, where the entries are compared as integers and not as strings of digits. This is the order of the labels, and the \emph{number} of $L$ is its position. Again by Proposition~\ref{prop:fp-complete} no two classes have the same sequence, so the number is a function of the isometry class and involves no choice of a Gram matrix, of an order of discovery or of a program: whoever computes the invariants of all classes again obtains the same numbers. In contrast to the invariants in the label, the number of one lattice can be read off only from the complete list. The first lattice is $L_{11}$ (\lbl{32.2.11.224.1}), and $\mathrm{BW}_{32}$, which has the largest group, is the last, with number $11\,044\,268$. The TALs are the numbers from $1$ to $10\,900\,939$.

The rows of the NTALs also give the label \texttt{32.}$|\Aut L|$\texttt{.}$i$ of each lattice in the database \cite{D}, for comparison. The labels in the text are those defined here.

\subsection{Finding a lattice in the list}\label{sec:lookup}
Let $L$ be an extremal even unimodular lattice of dimension~$32$, given by any Gram matrix. To find its row:
\begin{enumerate}[label=(\arabic*)]
\item compute its frame distribution: for each of the $2^{32}$ classes $c$ of $L/2L$, the number $k(c)$ of pairs $\pm v$ of vectors of norm~$8$ in $c$, and $a_k=\#\{c:k(c)=k\}$; the program of the verification kit takes about one core-minute;
\item compute the fingerprint from $(a_k)_{k\ge2}$ (\S\ref{sec:fingerprint});
\item look up the fingerprint in the list.
\end{enumerate}
By Theorem~\ref{thm:classification} and Proposition~\ref{prop:fp-complete}, exactly one row has this fingerprint, and it is the row of $L$. No isometry needs to be computed, and the answer does not depend on the Gram matrix chosen. The same steps decide whether two extremal lattices are isometric. Step~(1) gives the same result for every basis. The program first reduces the given basis by LLL in exact integers, because the entries of the Gram matrix must be small for its scan; after that the cost is nearly the same for every lattice, from a TAL to $\mathrm{BW}_{32}$. No automorphisms are computed.

The method rests on Proposition~\ref{prop:fp-complete}, which is known only from the complete list (Remark~\ref{rem:fp-surprise}).

\subsection{The computations, one by one}\label{sec:comp-table}
Table~\ref{tab:computations} lists every computation on which the list or the proofs rest. For each it gives what goes in, what comes out, when the output is accepted, and how it was checked by a second, independent route. The proof of Theorem~\ref{thm:classification} uses the rows for King's mass, the NTALs, the groups of $S$ and the final check (Figure~\ref{fig:dependencies}). The other rows describe the search, which the proof does not use (Lemma~\ref{lem:mass}). References such as [C1] are to the table of Appendix~\ref{sec:computations}.

{\small
\begin{longtable}{@{}>{\raggedright\hspace{0pt}}p{0.15\textwidth}>{\raggedright\hspace{0pt}}p{0.16\textwidth}>{\raggedright\hspace{0pt}}p{0.18\textwidth}>{\raggedright\hspace{0pt}}p{0.21\textwidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.18\textwidth}@{}}
\caption{The computations: input, output, acceptance condition and independent check.}\label{tab:computations}\\
\toprule
computation & input & output & accepted if & independent check \\
\midrule
\endfirsthead
\toprule
computation & input & output & accepted if & independent check \\
\midrule
\endhead
\bottomrule
\endfoot
King's mass $m$ \calcref{C14} & the root systems of rank $\le32$ and their masses \cite{Kin03} & $m$ as an exact rational number & it equals the entry of \cite[Table~1]{Kin03} for the empty root system & our own implementation of the inclusion--exclusion gives the same value \\
\addlinespace
the NTALs (Theorem~\ref{thm:nontrivial}) \calcref{C1}, \calcref{C26}, \calcref{C27} & the types of elements of odd prime order and of involutions, and the genera of their components (Section~\ref{sec:nontrivial}) & the $143\,329$ lattices of $S$ with Gram matrices & for each type, the gluing classes have the mass predicted by the mass formula of the components & \ref{K-m2}, \ref{K-types}, \ref{K-aux}, \ref{K-lit} \\
\addlinespace
groups of $S$, part (a) of \S\ref{sec:groups-how} \calcref{C1} & the Gram matrices of the $12\,546$ lattices with an element of odd prime order or a non-trivial involution & generators, order and conjugacy classes of $\Aut L$ & every minimal line has been tested as an image of a fixed one, and the generators are automorphisms in integers & \ref{K-m2}, \ref{K-types}: masses computed from the groups agree with masses computed from the gluings; for the two largest groups \calcref{C22} \\
\addlinespace
groups of $S$, parts (b) and (c) \calcref{C26}, \calcref{C27} & the pairs $(L,g)$ that remain when those of (a) are removed & the $67\,284$ lattices with $\Aut L\cong C_2\times C_2$, and the $63\,499$ with a cyclic or generalized quaternion group & every remaining pair is used once; the group follows from Propositions~\ref{p1:Proposition:6.4} and~\ref{p1:Proposition:6.5} & \ref{K-m2}, \ref{K-types} \\
\addlinespace
identification of the groups of (a), not used in the proofs \calcref{C30} & the generators for the $12\,536$ lattices of (a) with $|\Aut L|\le10^7$ & a presentation, and the number in the Small Groups Library or a description & the relations hold for the generators, and the presented group has order $|\Aut L|$ & the ten larger groups are described in \S\ref{p2:sec:3} and Appendix~\ref{app:group-methods} \\
\addlinespace
complements \ref{E-census} & Gram matrices of random-walk samples, later the queue of new complements & $20$ classes for $k=13$, $549$ for $k=12$, with tables for $20$ and $531$ & two complements are identified only by an explicit isometry & not needed: a missing class would show in the mass \ref{F4} \\
\addlinespace
orbits \ref{E-tables}, \ref{E-orbits} & the table of one complement class & one representative per orbit of $W_k\times \Aut C$: $3.44\times10^7$ for $k=13$, $3.92\times10^8$ for $k=12$ & a partial gluing is extended only if it is smallest in its orbit & self-check: the canonical form of the frame used to build $L$ equals the representative \\
\addlinespace
scan \ref{E-scan} & one representative & Gram matrix, frame distribution, fingerprint, the complements of all saturated frames of size $12$ and $13$ & the matrix has determinant $1$, is even, and has no vector of norm $2$ & the reference program recomputes the fingerprints of lattices chosen by complement class and by Gram file, \ref{K-fp}; programs agree on common lattices, \ref{K-scanners} \\
\addlinespace
random walks (\S\ref{sec:no-large-frames}) & one rootless even unimodular lattice & $1\,196\,660$ samples with fingerprints & each step is a rootless even $2$-neighbour & $65\,050$ pairs of equal samples ($65\,068\pm255$ expected) and $7\,425$ samples in $S$ ($7\,417\pm86$ expected), the expectations for independent samples from the stationary distribution of \S\ref{sec:no-large-frames}; the samples are consecutive steps and not independent, so this is a check of consistency only \\
\addlinespace
clean-up \ref{E-final} & walk samples, the table of complement invariants & the lattices outside $S$ that the enumeration cannot build (one) & no saturated frame of size $12$ or $13$ with a complement in the tables; witnesses are checked in integers & after it, the mass shows no missing lattice \\
\addlinespace
final check \ref{F1}--\ref{F4} & the rows of $X$; the lattices of $S$ and their orders $|\Aut L|$ (Theorem~\ref{thm:nontrivial}) & the count $11\,044\,268$ and the verdict complete & every row is extremal \ref{F1}; the fingerprints are distinct \ref{F2}; the rows with $|\Aut L|>2$ are the lattices of $S$ with the orders of the classification, and the order $2$ of the other rows follows from Theorem~\ref{thm:nontrivial} \ref{F3}; the mass equals $m$ exactly \ref{F4} & the verification kit, written independently of the search programs \cite{Data}: \ref{F1}, \ref{F2}, \ref{F4} and a lower bound for the orders, on all rows (run \texttt{kit-full-1} \cite{CR}); the comparison with the classification by the program named in \ref{F3} \\
\end{longtable}
}

\subsection{Consistency checks}\label{sec:checks}

Besides the four facts of Section~\ref{sec:correctness}, the following checks were run. None of them is needed for the proofs; each would have detected some kind of error in the data or in the programs. Table~\ref{tab:check-inputs} gives what is needed to repeat each of them; the verification kit alone is enough only for \ref{K-count} and part of \ref{K-fp}.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash\hspace{0pt}}p{0.13\textwidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.38\textwidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.41\textwidth}@{}}
\caption{How to repeat the consistency checks. The directories \texttt{verify/}, \texttt{paper/tools/}, \texttt{lean/} and \texttt{code/} are those of \cite{Code}.}\label{tab:check-inputs}\\
\toprule
check & program & input besides the rows of $X$ \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
check & program & input besides the rows of $X$ \\
\midrule
\endhead
\ref{K-count} & check~4 of the verification kit & none; the identity for the two parts needs the outputs of the search \cite{CR} \\
\ref{K-m2} & \texttt{paper/tools/m2\_check.py} & the groups and conjugacy classes in the repository of \cite{D}: \texttt{data/\allowbreak classified-lattices.jsonl}, \texttt{data/\allowbreak largest-groups.jsonl}, and \texttt{groups.jsonl.gz} of the release asset \texttt{general-part-groups.tar} \\
\ref{K-types} & \texttt{paper/tools/\allowbreak pair\_masses\_\allowbreak check.py} & the same, and the certificates of the gluing masses (Table~\ref{p1:tab:11}) in the directory \texttt{certificates/} of that repository \\
\ref{K-fp} & \texttt{verify/frames.c} for any chosen rows; the runs used the scanner of the search and the independent program \texttt{framepairs}, with the scripts of \texttt{code/checks/} & none; the samples are determined by the hash rules stated there. The option \texttt{-{}-recompute} of the kit draws a different random sample \\
\ref{K-lean} & the compiled checker of \texttt{lean/} and \texttt{lean/sample-check/} & none \\
\ref{K-scanners} & the merging step of the search in \texttt{code/} & the outputs of the separate programs \cite{CR} \\
\ref{K-lit} & \texttt{verify/identify.py} & the constructions in the sources, and the tables of the literature in \cite{Data} \\
\ref{K-aux} & the programs of \cite{Aux} & the lists of components of Section~\ref{sec:nontrivial} \\
\ref{K-second} & exact summation of \eqref{p1:eq:5.1} & $m$ and the orders $|\Aut L|$ for $S$ \\
\ref{K-walk} & none for the inequality, which is derived in~\ref{K-walk}; for the samples, a lookup of every sample in the set of the fingerprints of $X$ (repeated samples are allowed, and none may be missing) & the fingerprints of the samples; the $1\,126\,778$ distinct lattices outside $S$ among them are the rows of \cite{Data} with \texttt{source} equal to \texttt{walk} \\
\ref{K-autcert} & \texttt{code/checks/certify.c} & none; the sample is determined by the hash rule stated there \\
\bottomrule
\end{longtable}
}

\begin{enumerate}[label=(K\arabic*)]
\item\label{K-count} \emph{Count and mass.} $\sum_{L\in S}1/|\Aut L|+\frac12(11\,044\,268-143\,329)=m$ exactly (Remark~\ref{rem:count}). The output of the search was checked in two parts, run on different machines, and the parts were merged by fingerprint. A further identity then holds: twice the mass missing from the first part equals the number of entries found only in the second ($295\,188$).
\item\label{K-m2} \emph{Gaussian mass.} $\sum_{L}|\{g\in\Aut L:g^2=-1\}|/|\Aut L|$, computed from the automorphism groups of the lattices of $S$ (the lattices with $\Aut L=\{\pm1\}$ contribute $0$), equals the rootless Gaussian mass $M_2$ of Theorem~\ref{p1:Theorem:4.5}, exactly. This checks the groups and their conjugacy classes against the list of Gaussian pairs, which was computed independently. For the lattices with cyclic or generalized quaternion group the agreement holds by construction (Lemma~\ref{p1:Lemma:6.6}); the real content is in the other lattices of $S$. The sum is computed by \texttt{tools/m2\_check.py} from the groups of the data \cite{D}.
\item\label{K-types} \emph{Masses by type.} For each of the $19$ types of elements of odd prime order and the $9$ types of involutions ($d=8,12,14,15,16,17,18,20,24$), $\sum_L|\{h\in\Aut L\text{ of type }t\}|/|\Aut L|$, computed from the conjugacy classes of the groups, equals $\sum_{[\varphi]}1/|\mathrm{Stab}(\varphi)|$ over the extremal gluing classes of that type (Section~\ref{p1:sec:4}), exactly. The two sides come from different computations (groups and conjugacy classes; enumeration of gluings). For the type $(16,16)$ with $F\not\cong K$ the list of the pair $(F,K)$ also gives the classes of $-\sigma$, the inverse gluings, so its mass is counted twice. The check is \texttt{tools/pair\_masses\_check.py}; the right sides are read from the certificates of Appendix~\ref{sec:computations}. In all $28$ types the two sides agree as rational numbers.
\item\label{K-fp} \emph{Fingerprints recomputed.} For a sample of $100\,000$ entries of $X$, the frame distribution was recomputed from the Gram matrix stored in the row and compared with the $a_k$ of the row. The sample consists of the entries with the smallest values of $\mathrm{SHA\text{-}256}(\texttt{rescan-1}\,\|\,\text{fingerprint})$; the prefix was fixed before the list was written, so the choice could not be adapted to the data. The program scans all cosets of $L/2L$ (the full scanner of the search; at start it was checked to give byte-identical output to the reference program on test lattices). All $100\,000$ rows agree. The order by hash values is unrelated to the lattices, so we treat the sample as uniformly random; then, at confidence $95\%$, the stored distribution differs from the result of the scanner for at most a proportion $3.0\times10^{-5}$ of the entries of $X$. This bound is for disagreement with the scanner. It is a bound for wrong distributions only as far as the scanner itself is correct, and this is tested by the second sample. The run is \texttt{rescan-1} of the computation record \cite{CR}; it took $0.63$ seconds per row on average. An earlier sample of $10\,579$ entries gave no disagreement. The second sample has $29\,665$ rows. The labels were divided into $512$ classes by SHA-256; the sample is all $21\,416$ rows of the first class and the first $8\,249$ rows of the second, at which the run reached its time limit. It was recomputed by a program written independently of the search, without libraries, which finds $k(c)$ from the pairs of minimal lines whose sum lies in $c$ instead of the Walsh sums; all agree (run \texttt{frames2s1-0} \cite{CR}). With the same model for the first class, which is complete, at confidence $95\%$ at most a proportion $1.4\times10^{-4}$ of the entries disagree with this program. Without recomputation, the $a_k$ of all $11\,044\,268$ rows satisfy the identities $F_1=2\,422\,418\,400$, $F_2=1\,485\,507\,600$ and $F_3=648\,842\,400$ of Lemma~\ref{lem:Fj}. These identities are only a test of consistency: a wrong distribution can satisfy them. In addition, the reference program was run on lattices chosen by the origin of their Gram matrix, which is the complement class it was built from or the file that contains it. The list was checked in two parts, and in each part one lattice was taken for every origin that occurs there among the rows outside $S$: $338$ lattices in the first part and $50$ in the second. In a second choice, the rows were divided by complement class and, for the files, by file and $k_{\max}$, and at most $90$ lattices were taken from each set in the first part ($17\,032$ lattices) and at most $10$ in the second ($480$ lattices). There was no disagreement.
\item\label{K-lean} \emph{A formally verified extremality checker.} The checker of Appendix~\ref{app:lean} (Table~\ref{tab:lean}), whose soundness is proved in Lean, was compiled and run on $1\,000$ entries of $X$ drawn uniformly by the same reservoir sampling as the verification kit (seed~$1$); $981$ of them have $\Aut L=\{\pm1\}$. It accepted all $1\,000$, and it rejects a Gram matrix altered to contain a vector of norm~$2$. A run on all of $X$ would take about $37\,000$ core-hours and was not made; for all of $X$, \ref{F1} rests on the verification kit.
\item\label{K-scanners} \emph{Agreement between programs.} The fingerprints were computed by several programs (the scanner of the search, the program for the random walks, the program used for $S$). Whenever two of them produced the same fingerprint, the stored frame distributions, $k_{\max}$, $a_{12}$ and $a_{13}$ agreed. The $143\,329$ fingerprints of $S$ are pairwise different.
\item\label{K-lit} \emph{Literature.} Every extremal lattice of dimension~$32$ that is named individually in the sources that we could read, $105$ pairwise non-isometric lattices from $15$ of the $22$ sources, has its fingerprint in $X$ (Appendix~\ref{app:literature}). The seven orders $|\Aut L|$ stated in \cite[§3.3]{BCDYY25} are each the order of exactly one lattice of the list (\S\ref{p2:sec:4.1}).
\item\label{K-aux} \emph{An independent sum.} The thirteen-term sum of \cite{Aux}, which never computes a full automorphism group of dimension~$32$, agrees with the count (Section~\ref{p1:s5}).
\item\label{K-second} \emph{Two proofs of the count.} The count is obtained both from the list (Section~\ref{sec:correctness}) and, without the list of the lattices with trivial automorphism group, from Theorem~\ref{thm:nontrivial} and the mass (Section~\ref{p1:s5}).
\item\label{K-walk} \emph{Random walks against wrong TALs.} By \ref{F3} and Theorem~\ref{thm:nontrivial} no entry is wrongly taken to be a TAL. This check asks what can be said without the theorem, so it uses only the orders stated in the rows. Let $S_0$ be the set of entries of $X$ with a stated order larger than $2$, let $D$ be the set of entries of $X\setminus S_0$ with $|\Aut L|\ge4$, that is, of lattices wrongly taken to be TALs, and let $U$ be the set of lattices missing from $X$. (By the theorem, $S_0=S$ and $D=\varnothing$.) For each $L\in S_0$ the generators stored in its row generate a subgroup $H_L\le\Aut L$ of the stated order, so $1/|H_L|\ge1/|\Aut L|$ without Theorem~\ref{thm:nontrivial}. The mass identity of~\ref{F4}, evaluated with $|H_L|$ on $S_0$ and with $2$ on $X\setminus S_0$, equals $m=\sum_{L}1/|\Aut L|$, the sum over all lattices; subtracting gives
\[
\sum_{L\in U}\frac1{|\Aut L|}=\sum_{L\in D}\Bigl(\frac12-\frac1{|\Aut L|}\Bigr)+\sum_{L\in S_0}\Bigl(\frac1{|H_L|}-\frac1{|\Aut L|}\Bigr)\ \ge\ \frac{|D|}4 .
\]
So each wrong TAL hides a mass of at least $1/4$ outside the list. This inequality is exact. What follows is an estimate and not a bound. If the graph of rootless $2$-neighbours is connected, a sample from the stationary distribution of Section~\ref{sec:no-large-frames} lies in $U$ with probability
\[
\frac{\sum_{L\in U}\operatorname{nb}(L)/|\Aut L|}{\sum_{L\in\Lext}\operatorname{nb}(L)/|\Aut L|},
\]
which is at least $|D|/(4m)$ up to the ratio of the smallest $\operatorname{nb}(L)$ on $U$ to the mean of $\operatorname{nb}(L)$; on the lattices of the list this ratio is at least $0.999$. The random walks are independent of the enumeration, and the enumeration built all lattices outside $S$ among the $1\,196\,660$ samples; all samples are rows of $X$. Suppose that the samples were independent and from the stationary distribution, and that the ratio is at least $0.999$ on $U$ as well. Then this would happen with probability at most $5\%$ for $|D|\ge55$ and at most $1\%$ for $|D|\ge85$. But the samples are consecutive steps of walks, and we have no estimate for the time that a walk needs to reach a given small set. So these numbers only indicate the size of $D$ that the walks would probably have shown; a bound from a random sample is given by \ref{K-autcert}.
\item\label{K-autcert} \emph{Sampled certificates of trivial groups.} Colour each of the $73\,440$ minimal lines $\pm v$ of $L$ by its profile $(p_2,\dots,p_{32})$, where $p_k$ is the number of minimal vectors $w\perp v$ such that the coset of $v+w$ in $L/2L$ contains exactly $k$ orthogonal pairs of vectors of norm~$8$; then refine once, adding to the colour of $\pm v$ the multiset of the pairs $(|(v,w)|,\text{colour of }\pm w)$ over the other lines. The colours do not depend on a basis, so every automorphism maps each line to a line of the same colour. If all $73\,440$ colours are different, an automorphism $g$ fixes every line, $gv=\varepsilon_vv$ with $\varepsilon_v=\pm1$; if $(v,w)\ne0$ then $\varepsilon_v=\varepsilon_w$, so if moreover the graph on the lines with edges $(v,w)\ne0$ is connected, $\varepsilon_v$ is one sign, and since the minimal vectors span $L\otimes\mathbb{Q}$, $g=\pm1$. This certifies $\Aut L=\{\pm1\}$ with no use of Theorem~\ref{thm:nontrivial} or of a program for automorphism groups. For the $300$ rows with stated order $2$ and the smallest values of $\mathrm{SHA\text{-}256}(\texttt{aut-cert-1}\,\|\,\text{fingerprint})$ (the prefix was fixed before the list was written), the certificate succeeded in all $300$: the colours were all different after the refinement in every row, and already before it in $264$, and the graph is connected in every row (run \texttt{aut-cert-1} \cite{CR}, $38$ seconds per row on average). So, with the sample treated as uniformly random, at confidence $95\%$ at most $1\%$ of the entries with stated order $2$ have a group larger than $\{\pm1\}$. As a control, on $34$ test rows the certificate succeeded for all $25$ rows with $|\Aut L|=2$ and failed for all $9$ with $|\Aut L|>2$.
\end{enumerate}

Checks \ref{K-walk} and~\ref{K-autcert} test the step of~\ref{F3} that relies on Theorem~\ref{thm:nontrivial}: \ref{K-autcert} bounds the proportion of wrong TALs, and \ref{K-walk} shows that a wrong TAL would leave mass outside the list. They do not replace the theorem. No identity among the data proves that the entries with stated order $2$ are TALs: the mass $\sum1/|\Aut L|$, the numbers of orbits of frames and the masses of pairs $\sum a_k(L)/|\Aut L|$ all decrease when some $|\Aut L|$ increases, so an entry wrongly taken to be a TAL can be balanced exactly by lattices missing from the list, and every identity still holds. A proof must either know the completeness of the list by other means, or use a quantity that grows with $\Aut L$, such as the number of automorphisms of a given type; computing the latter from masses of components is the method of Theorem~\ref{thm:nontrivial} itself.

\section{Open questions}\label{sec:questions}

\begin{enumerate}
\item The graph of $2$-neighbours on all of $\mathrm{II}_{32}$ is connected \cite{Kne57}. Is its subgraph on $\Lext$, the rootless lattices, connected? The random walks of Section~\ref{sec:no-large-frames} assume it. What is known is only that the distinct lattices met by the walks ($1\,126\,779$ TALs and lattices of $S$) are joined to their starting lattices (\S\ref{sec:no-large-frames}). The analogous graph whose vertices are the lattices with a saturated frame of size $12$ or $13$ and the classes of the complements of these frames is connected, by the data of the run (Section~\ref{sec:method}, \emph{Limits}); the lattices with $k_{\max}\le11$ (Proposition~\ref{prop:kmax}) are not vertices of it.
\item Why does the frame distribution separate all classes of $\Lext$ (Remark~\ref{rem:fp-surprise})? What is the smallest degree $j$ such that the Siegel theta series of degree at most $j$ separate all classes? The coefficients $F_4,\dots,F_9$ of Section~\ref{sec:method} already separate all $11\,044\,268$ classes, so $j\le9$; $F_4,\dots,F_8$ separate all but three pairs (\lbl{32.2.13.1.425223} and \lbl{32.2.13.1.498772}, \lbl{32.2.13.1.1620975} and \lbl{32.2.13.2.708932}, \lbl{32.2.13.2.986401} and \lbl{32.2.14.1.69525}), and $F_4$ takes only $611$ values. Whether a smaller $j$ suffices depends on the other coefficients of degree at most $8$, which the scan does not give, and we computed none of them. For $j\le8$ it suffices to separate the three pairs above by one such coefficient, a computation on six lattices; we did not look for a coefficient that is cheap to count on them, because no statement of this paper depends on the answer. To show $j\le7$ or a smaller bound, all classes with equal $F_4,\dots,F_7$ (or fewer) would have to be separated.
\item Is there a lighter and more systematic way to obtain the classification, by a short combinatorial description of each lattice of $\Lext$? In dimension $24$, a Niemeier lattice other than the Leech lattice is determined by its root system, that is, by a union of Dynkin diagrams, and the possible root systems can be found without listing lattices \cite[Ch.~16, 18]{SPLAG}. The lattices of $\Lext$ have no roots, so this description is not available. In the classification above, the frames and the gluing of a frame to its complement (Sections~\ref{sec:frames} and~\ref{sec:pipeline}) play the part closest to that of the root system, but they do not determine a lattice at a glance: a lattice is determined by a frame, the class of its complement and a gluing, and the gluings are found by enumerating orbits under $W_k\times\Aut C$, not by a rule. Is there an invariant, as short as a Dynkin diagram, that determines each lattice of $\Lext$ and whose possible values can be described directly?
\item Is there a proof, without the classification, that every lattice of $\Lext$ has a frame of size at least~$10$, and an explanation why $k_{\max}$ is concentrated at $12$--$15$?
\item Is there a proof, without the classification, that $\mathrm{BW}_{32}$ has the largest automorphism group?
\item Can the lattices of $\Lext$ help to decide whether an extremal even unimodular lattice of dimension~$96$, of minimum~$10$, exists? We made three attempts, which are not published or refereed and do not reach existence or non-existence. The analogue of Lemma~\ref{lem:walsh} in dimension~$48$ bounds the number of directions in which one step of a construction of dimension~$96$, from two extremal lattices of dimension~$48$ glued modulo~$2$, can give minimum~$10$; gluings of three lattices of dimension~$32$ modulo $2$ or $3$, made with a few lattices known before this classification, gave even lattices of dimension~$96$ and minimum~$10$, but in the cases examined every unimodular overlattice has a vector of norm at most~$8$; and an automorphism of order~$5$ that splits such a lattice into three components of dimension~$32$ is ruled out by the $4$-design property of the norm-$4$ shell of the components. The complete list has not yet been used as input to such a search.
\end{enumerate}

\appendix
\section{Comparison with the literature}\label{p1:sec:A}\label{app:literature}\label{p1:appA}

This appendix locates in the list the lattices that appear in the literature. Of the $22$ sources of \S\ref{app:lit-tal}, $15$ name individual lattices that we could identify: together $105$ pairwise non-isometric extremal lattices of dimension~$32$, $40$ NTALs and $65$ TALs. Of the NTALs, the $27$ of Table~\ref{p1:tab:A1} are treated here, and the other $13$, with the TALs, come from the codes of Harada (\S\ref{app:lit-tal}). The identifications are a comparison and are not used in the proofs of Theorems~\ref{thm:classification} and~\ref{thm:nontrivial}. The published descriptions of 26 of these lattices (codes, Hermitian and quaternionic structures; the catalogue \cite{NS} was used only for the comparison below) are among the starting points of the records of \S\ref{p1:sec:6.3}, which the proofs use through Lemma~\ref{p1:Lemma:6.3}. We state on what each identification rests, using four grades of decreasing strength.

The grades are:
(1) an explicit isometry to a lattice given by the source, checked in integers ($T^{\mathsf{T}}G_{1}T = G_{2}$, $\det T = \pm 1$);
(2) the same construction: the lattice is built from a code that is shown to be equivalent to the code of the source by canonical forms, and equivalent codes give isometric lattices;
(3) forced by two complete classifications: the source classifies a family completely, our lists of \S\ref{p1:sec:4} contain the same family completely, and an invariant that takes distinct values within the family matches value by value;
(4) agreement of invariants only.

All $27$ lattices of Table~\ref{p1:tab:A1} have an element of odd prime order or a non-trivial involution of Theorem~\ref{thm:nontrivial}: all but two have $|\operatorname{Aut} L|$ divisible by an odd prime, and the remaining two have 2-groups of orders $2^{18}$ and $2^{14}$, larger than the orders allowed for the groups $C_2\times C_2$, cyclic and generalized quaternion. The values of $|\operatorname{Aut} L|$ of these $27$ are pairwise distinct \calcref{C32,C33}. The lattice of $S$ with $|\operatorname{Aut} L| = 2^{17}3^{4}5$, the tenth of the ten with $|\operatorname{Aut} L| > 10^{7}$ (\S\ref{p1:sec:6.3}), is not in the table. Of the twelve rows from \cite{KN93}, the lattices $S_{1}$ and $S_{2}$ have neighbour defect 0 and are two of the five code lattices of \cite[Satz 10]{KV89}; the other ten, $S_{3}$, $C_{1},\ldots,C_{5}$ and $G_{1},\ldots,G_{4}$, are exactly the extremal lattices of neighbour defect 8 \cite[Thm 1]{KN93}.

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.33\linewidth}r>{\raggedright\arraybackslash\hspace{0pt}}p{0.40\linewidth}}
\caption{The $27$ lattices of $S$ that occur in the literature other than those from the codes of \cite{Har11} (\S\ref{app:lit-tal}), by decreasing $|\operatorname{Aut} L|$, with the grade of each identification.}\label{p1:tab:A1}\\
\toprule
\textrm{lattice} & \textrm{$|\operatorname{Aut} L|$} & \textrm{identification (grade)} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{lattice} & \textrm{$|\operatorname{Aut} L|$} & \textrm{identification (grade)} \\
\midrule
\endhead
$\text{BW}_{32}$ & $2^{31}3^{5}5^{2}7 \cdot 17 \cdot 31$ & \cite{NS} BW32, dim32f1 (1); the code lattice of $\text{RM}(2,5)$, one of the five codes of \cite[Satz 10]{KV89}, by definition (2); \cite[§21]{Neb98q} (via dim32f1); \cite[Table 4, no. 70]{Hen13} (3); \cite[Satz 3.6.9, $L_{4}$]{Jur15} (3); \cite[Thm 5.1, $\Lambda''_{32}$]{BN97} (4); \cite[§3.3]{BCDYY25} (4) \\
code lattice of one of the five doubly even self-dual codes of length 32 and minimum weight 8 \cite[Satz 10]{KV89} & $2^{31}3^{5}5^{2}7$ & \cite{NS} KV32F (1); \cite[§3.3]{BCDYY25} (4) \\
\cite{KN93} $S_{1}$ & $2^{28}3^{2}7$ & \cite{NS} KV32U (1); \cite[Table 1]{KN93} (2); \cite[§3.3]{BCDYY25} (4) \\
\cite{KN93} $S_{2}$ & $2^{25}3^{2}5$ & \cite{NS} KV32G (1); \cite[Table 1]{KN93} (2); \cite[§3.3]{BCDYY25} (4) \\
$\Lambda'_{32}$ & $2^{13}3^{5}5^{4}$ & \cite{NS} BN32q, dim32f3 (1); \cite[§21]{Neb98q} (via dim32f3); \cite[no. 71]{Hen13} (3); \cite[Thm 5.1]{BN97} (3); \cite[§3.3]{BCDYY25} (4) \\
code lattice of the extended quadratic residue code of length 32 & $2^{21}3 \cdot 5 \cdot 31$ & \cite{NS} KV32QR (1); (2) by definition; \cite[§3.3]{BCDYY25} (4) \\
$\Lambda_{32}$ & $2^{17}3^{4}7$ & \cite{NS} BN32p (1); \cite[no. 72]{Hen13} (3); \cite[Thm 5.1]{BN97} (3) \\
\cite{KN93} $C_{1}$ & $2^{21}3 \cdot 7$ & \cite{NS} KV32C1 (1); \cite[Table 1]{KN93} (2)\textsuperscript{†} \\
\cite{KN93} $S_{3}$ & $2^{16}3^{4}5$ & \cite{NS} KV32S3 (1); \cite[Table 1]{KN93} (2); \cite[no. 73]{Hen13} (3) \\
\cite{Hen13} no. 74 & $2^{13}3^{3}7$ & (3) \\
\cite{KN93} $G_{4}$ & $2^{16}3^{2}$ & \cite{NS} KV32G4 (1); (2) \\
\cite{KN93} $C_{2}$ & $2^{17}3$ & \cite{NS} KV32C2 (1); (2) \\
\cite{Neb98q} $\left\lbrack 4.L_{3}(4).2^{2} \right\rbrack_{32,2}$ & $2^{10}3^{2}5 \cdot 7$ & \cite{NS} dim32f5 (1); \cite[§21, Thm 21.1]{Neb98q} (via dim32f5) \\
\cite{KN93} $G_{3}$ & $2^{15}3^{2}$ & \cite{NS} KV32G3 (1); (2) \\
\cite{KN93} $C_{3}$ & $2^{18}$ & \cite{NS} KV32C3 (1); (2) \\
\cite{KN93} $G_{1}$ & $2^{14}3 \cdot 5$ & \cite{NS} KV32G1 (1); (2) \\
\cite{KN93} $C_{4}$ & $2^{16}3$ & \cite{NS} KV32C4 (1); (2) \\
\cite{Jur15} $L_{3}$ = \cite{Hen13} no. 75 & $2^{7}3^{3}17$ & \cite{NS} L\_32.2, dim32f6 (1); \cite[§2, $m = 51$]{BB92} (1); \cite[§21]{Neb98q} (via dim32f6); (3) for both \\
\cite{Hen13} no. 76 & $2^{8}3^{4}$ & (3) \\
\cite{Jur15} $L_{2}$ & $2^{7}3^{2}17$ & (3) \\
\cite{KN93} $C_{5}$ & $2^{14}$ & \cite{NS} KV32C5 (1); (2)\textsuperscript{†} \\
\cite{Hen13} no. 77 & $2^{8}3^{2}7$ & (3) \\
\cite{KN93} $G_{2}$ & $2^{12}3$ & \cite{NS} KV32G2 (1); (2); \cite[§3.3]{BCDYY25} (4) \\
\cite{Hen13} no. 78 & $2^{8}3^{2}5$ & (3) \\
\cite{Hen13} no. 79 & $2^{10}3^{2}$ & (3) \\
\cite{Hen13} no. 80 & $2^{6}3^{4}$ & (3) \\
\cite{Jur15} $L_{1}$ & $2^{5}3^{2}17$ & (3) \\
\bottomrule
\end{longtable}
}

{\small 
Notes. \cite[Thm 1, Table 4, Rem. 3(a)]{Hen13} shows that there are exactly eleven extremal lattices with an automorphism of order 3 without fixed points, and gives the orders $|U|$ of their unitary groups; our list of type $3 - (16,0) - 0$ has eleven lattices, its completeness is proved by the rootless Hermitian mass (\S\ref{p1:sec:4.2}), and $|C(h)| = |U|$ holds for all eleven with eleven distinct values. Our representatives of this type were constructed without the Gram matrices of \cite{Hen13}, by neighbour methods and from codes; \cite[Table 4]{Hen13} was used only to compare the orders $|U|$. \cite[Table 4]{Hen13} also names rows 70, 71, 72 as $\text{BW}_{32} = \Lambda''_{32}$, $\Lambda'_{32}$, $\Lambda_{32}$, which agrees with the identification through \cite{BN97}.

\cite[Satz 3.6.9]{Jur15} classifies a genus of Hermitian ${\mathbb{Z}}\left\lbrack \zeta_{17} \right\rbrack$-lattices of rank 2, shows that six Hermitian classes have extremal trace lattices, representing four integer-lattice classes, and gives the orders $|O( L_{i} )|$, which are distinct. Our four lattices of type $17 - (2,0) - 0$ were obtained by Kneser neighbours inside that genus, starting from its lattice with minimum 2 and preserving the ${\mathbb{Z}}\left\lbrack \zeta_{17} \right\rbrack$-structure at each step \calcref{C32}; they are therefore lattices of the genus, our list is complete because the six Hermitian classes they carry have $\sum 1/|U(Z)| = 1/12$, the rootless mass of the genus (\S\ref{p1:sec:4.2}), and they are identified with $L_{1},\ldots,L_{4}$ by $|\operatorname{Aut} L| = |O( L_{i} )|$.

For \cite{KN93}, the twelve codes were reconstructed from Table 1 there and matched by canonical forms with the codes from which our lattices are built; the lattice is determined by the code \cite[Thm 2(b)]{KN93}. \textsuperscript{†}For $C_{1}$ and $C_{5}$ the printed word $c$ does not give a code with the stated weight enumerator; after changing two coordinates it does, and the matching uses the corrected word. The column $|\operatorname{Aut} C|$ of \cite[Table 1]{KN93} differs from our recomputation in six rows.

\cite[Thm 5.1]{BN97} classifies the eleven classes of rank-8 lattices over the Hurwitz order in the relevant genus, complete by the mass formula \cite[Rem. 5.5]{BN97}; our representatives of $\Lambda_{32}$ and $\Lambda'_{32}$ were constructed by neighbours in that genus, so they carry a structure over the Hurwitz order by construction, and the orders of their unitary groups are those in \cite[Table 4]{BN97}. This gives grade (3). For $\text{BW}_{32}$ we use only that it is one of the three extremal lattices with such a structure \cite[Rem. 5.2]{BN97}.

\cite[§3.3]{BCDYY25} gives seven orders $|\operatorname{Aut} L|$ of the 19 extremal lattices of dimension 32 in the Magma database: those of the five code lattices, without saying which order belongs to which code; $2^{13}3^{5}5^{4}$, the only other order above $2^{21}3 \cdot 5 \cdot 31$; and the least order, $2^{12} \cdot 3$. In Table~\ref{p1:tab:A1} they are the orders of the five code lattices, of $\Lambda'_{32}$ and of $G_{2}$ of \cite{KN93}; this is why the comparison with \cite{BCDYY25} is only at grade (4).

An entry ``\cite{NS} \emph{name} (1)'' means that the Gram matrix on the page \emph{name} of the catalogue \cite{NS} was mapped onto our lattice by an isometry found with bliss and checked in integers \calcref{C33}; the 25 extremal pages of dimension 32 of the catalogue give 19 distinct lattices, all in Table~\ref{p1:tab:A1}, which names 22 of the pages; the other three are further pages of $\text{BW}_{32}$, and eight lattices of the table have no page there. The catalogue names the pages dim32f1, dim32f3, dim32f5, dim32f6 by the groups $\left\lbrack 2_{+}^{1 + 10}.O_{10}^{+}(2) \right\rbrack_{32}$, $\left\lbrack ( ( \operatorname{SL}_{2}(5) \circ \operatorname{SL}_{2}(5) ) \boxtimes ( \operatorname{SL}_{2}(5) \circ \operatorname{SL}_{2}(5) ) ):S_{4} \right\rbrack_{32,2}$, $\left\lbrack 4.L_{3}(4).2^{2} \right\rbrack_{32,2}$, $\left\lbrack \operatorname{SL}_{2}(17)\square S_{3} \right\rbrack_{32,1}$ of \cite[§21]{Neb98q}; there these are listed among the rational irreducible maximal finite subgroups of $\operatorname{GL}_{32}({\mathbb{Q}})$ with an invariant lattice $L$ of determinant 1 and minimum 4, and $G = \operatorname{Aut} L$ \cite[Thm 21.1 and its proof]{Neb98q}. Of these, $\left\lbrack 4.L_{3}(4).2^{2} \right\rbrack_{32,2}$ appears in no other source we know.

\cite[§2]{BB92} gives, for $m = 51$, the Gram matrix of a unimodular trace form lattice over ${\mathbb{Z}}\left\lbrack \zeta_{51} \right\rbrack$ by its first row; it is isometric to our lattice $L_{3}$ of \cite{Jur15} \calcref{C33}.
}

\subsection{Lattices of the literature outside Table~\ref{p1:tab:A1}}\label{app:lit-tal}
The sources also name lattices that are not in Table~\ref{p1:tab:A1}. Harada's extremal Type~II $\Z_4$-codes of length $32$ \cite{Har11} give, by Construction~A$_4$, $13$ further lattices with $|\Aut L|>2$, some of which have the same order $|\Aut L|$, and $65$ lattices with $\Aut L=\{\pm1\}$; the latter have $k_{\max}$ between $12$ and $16$. The file \texttt{literature/sources.csv} of the data \cite{Data} lists $22$ sources: we read the relevant passages of $16$ of them, know $2$ only through other sources, and could not obtain $4$. Fifteen of the $18$ that we read or know name individual lattices: together $105$ pairwise non-isometric extremal lattices of dimension~$32$, $40$ with $|\Aut L|>2$ and $65$ with $\Aut L=\{\pm1\}$, and every one of them is a row of $X$, identified by an explicit isometry or by the fingerprint of the lattice built from the data of the source. The other three (\cite{BCDYY25}, \cite{Kin03} and the source \texttt{Oze86} of the file) state aggregate facts (seven orders $|\Aut L|$, the mass, the problem of listing all classes), which agree with the list. The four sources that we could not obtain (\cite{KV91} and the sources \texttt{BR96}, \texttt{GH99}, \texttt{PSQ97} of the file) are not compared, so the lattices they name are not identified here, although by Theorem~\ref{thm:classification} each of them is a row of $X$. For instance, the seven lattices of neighbour defect $12$ of \texttt{BR96} are among the $62$ rows with $k_{\max}=20$ (neighbour defect $32-k_{\max}$, Proposition~\ref{prop:kmax}), but which seven cannot be decided without the source. For each lattice the files \texttt{literature/lattices.csv} and \texttt{literature/occurrences.csv} of the data \cite{Data} give its row, the place in each source that names it, and the evidence for the identification.

\section{Proofs for Section~\ref{sec:nontrivial}}\label{app:nontrivial}

This appendix gives the proofs that Section~\ref{sec:nontrivial} summarizes: the lists of pairs for each of the three structures (\S\ref{p1:sec:4}) and the passage from pairs to lattices (\S\ref{p1:sec:6}). In \S\ref{p1:sec:6} the proof treats three sets of lattices of $S$ separately, according to their groups; they are described in \S\ref{p1:sec:6.1} and referred to there as (a), (b) and (c). They are not a classification of $S$ by name: (a) is the set of lattices whose full automorphism groups were computed one by one, and (b) and (c) are the lattices with $\Aut L\cong C_2\times C_2$ and with a cyclic or generalized quaternion $2$-group.

\subsection{Complete lists of pairs of a lattice and an automorphism}\label{p1:sec:4}\label{p1:s4}

We list the components and gluings for involutions and odd prime order (\S\S\ref{p1:sec:4.1}--\ref{p1:sec:4.2}), and Gaussian pairs (\S\ref{p1:sec:4.3}). Completeness follows from exhaustive reductions or exact positive mass identities, provided each candidate is valid, listed classes are distinct and their weights are correct. \S\ref{p1:sec:6} then identifies the underlying integer lattices.

\subsubsection{Pairs of prime order and involutions}\label{p1:sec:4.1}
\paragraph{Gluings of prime order}\label{p1:sec:4.1.1}

Let $h$, $F$, $Z$, $G_Z$, $\overline{G}_F$ and $\overline{G}_Z$ be as in \S\ref{sec:gluing}, and put $G_{F} = \operatorname{Aut} F$; for $p = 2$ we write $K = Z = L^{- h}$. The lattice $L$ is the gluing

\[
L = L_{\varphi} = \{ x + y:x \in F^{\#},y \in Z^{\#},\varphi(x + F) = y + Z \}
\]

along the isomorphism $\varphi:F^{\#}/F \rightarrow Z^{\#}/Z$ induced by the projections, which satisfies $q_{Z} \circ \varphi = - q_{F}$.

\begin{proposition}\label{p1:Proposition:4.1}
Fix $F$ and $( Z,h|_{Z} )$ up to isometry. Let $\operatorname{Iso}( q_{F}, - q_{Z} )$ be the set of isomorphisms $\varphi$ with $q_{Z} \circ \varphi = - q_{F}$.

\begin{enumerate}[label=(\roman*)]
\item For every $\varphi \in \operatorname{Iso}( q_{F}, - q_{Z} )$, $L_{\varphi}$ is an even unimodular lattice and $\operatorname{id}_{F} \perp h|_{Z}$ extends to an automorphism $h_{\varphi}$ of $L_{\varphi}$ of order $p$ with fixed lattice $F$.
\item $\varphi \mapsto ( L_{\varphi},h_{\varphi} )$ induces a bijection between the double cosets
\[
{\overline{G}}_{Z}\backslash\operatorname{Iso}( q_{F}, - q_{Z} )/{\overline{G}}_{F}
\]
and the isometry classes of pairs $(L,h)$ with these $F$ and $( Z,h|_{Z} )$, where $L$ runs over all even unimodular lattices of dimension 32.
\item The stabilizer $\operatorname{Stab}(\varphi) = \{ (u,v) \in G_{F} \times G_{Z}:\overline{v}\varphi{\overline{u}}^{- 1} = \varphi \}$ is isomorphic to $C( h_{\varphi} )$.
\item Consequently

\end{enumerate}

\begin{equation}\label{p1:eq:4.1}
\sum_{\lbrack\varphi\rbrack}\frac{1}{|\operatorname{Stab}(\varphi)|} = \frac{|\operatorname{Iso}( q_{F}, - q_{Z} )|}{|G_{F}||G_{Z}|}.
\end{equation}

\end{proposition}

\begin{proof}
(i) $L_{\varphi}$ is even unimodular since $\varphi$ is an anti-isometry of discriminant forms \cite[Prop. 1.4.1, 1.6.1]{Nik79}. The element $h|_{Z}$ acts trivially on $Z^{\#}/Z$: for $p = 2$ because $Z^{\#}/Z$ is 2-elementary, and for odd $p$ because $(1 - h)Z^{\#} \subset Z$ \cite[proof of Lemma 4.2]{Neb13b}. Hence $\operatorname{id}_{F} \perp h|_{Z}$ preserves $L_{\varphi}$. (ii) and (iii): an isometry $L_{\varphi} \rightarrow L_{\varphi'}$ commuting with $h_{\varphi}$, $h_{\varphi'}$ maps $F$ to $F$ and $Z$ to $Z$, so it is a pair $(u,v) \in G_{F} \times G_{Z}$ with $\overline{v}\varphi{\overline{u}}^{- 1} = \varphi'$, and conversely. Taking $\varphi = \varphi'$ gives (iii). (iv) is the orbit–stabilizer formula for the action of $G_{F} \times G_{Z}$ on $\operatorname{Iso}( q_{F}, - q_{Z} )$.
\end{proof}

When $\operatorname{Iso}( q_{F}, - q_{Z} )$ is non-empty, $|\operatorname{Iso}( q_{F}, - q_{Z} )| = |O( q_{F} )|$. Identity \eqref{p1:eq:4.1} is what makes the lists complete: the right side is computed from $|O( q_{F} )|$, $|G_{F}|$ and $|G_{Z}|$ alone, every term of the left side is positive, so a list of double cosets whose left side equals the right side contains every double coset. Every pair $(L,h)$ with $L \in \mathcal{L}$ arises from components $F$ and $Z$ of minimum at least 4, so we list all components of minimum at least 4 in the relevant genera, list all double cosets for each pair of components, prove the lists complete by \eqref{p1:eq:4.1}, and then keep the double cosets for which $L_{\varphi}$ has no vector of norm 2. Each component list is in turn proved complete in Appendix~\ref{p1:sec:B}: for involutions by an enumeration that provably reaches every lattice in question (for type $(8,24)$ together with identity \eqref{p1:eq:B.1}, Theorem~\ref{p1:Theorem:B.3}), for elements of odd prime order by an exact equality with the mass of the genus or of its rootless part.

\begin{example}[a gluing in rank 16]
This example shows Proposition~\ref{p1:Proposition:4.1} and identity \eqref{p1:eq:4.1} on the smallest familiar case. Let $L = E_{8} \perp E_{8}$ and let $\sigma$ exchange the two summands, $(x,y)\sigma = (y,x)$. Then $F = L^{\sigma} = \{ (x,x) \}$ and $K = L^{- \sigma} = \{ (x, - x) \}$ ($x \in E_{8}$) are both isometric to $\sqrt{2}E_{8}$. Their duals are $F^{\#} = \{ (x,x)/2 \}$ and $K^{\#} = \{ (x, - x)/2 \}$, so $D(F) \cong D(K) \cong E_{8}/2E_{8}$. The gluing $\varphi$ sends $(x,x)/2 + F$ to $(x, - x)/2 + K$, and $(x,x)/2 + (x, - x)/2 = (x,0)$, so $L_{\varphi}$ is $E_{8} \perp E_{8}$ again.

No other gluing of these two components exists. The argument of Proposition~\ref{p1:Proposition:4.1} works in any rank, and the right side of \eqref{p1:eq:4.1} is $|O( q_{F} )|/|\operatorname{Aut} F|^{2}$, where $|\operatorname{Aut} F| = |W( E_{8} )| = 696729600$ and $|O( q_{F} )| = |\text{GO}_{8}^{+}(2)| = |W( E_{8} )|/2$ (the example after Lemma~\ref{p1:Lemma:2.1}). So the right side is $1/( 2|W( E_{8} )| )$. On the left, $C(\sigma)$ consists of the pairs $(w,w)$ with $w \in W( E_{8} )$ and their products with $\sigma$, so $|C(\sigma)| = 2|W( E_{8} )|$. This single term already equals the right side, and every term is positive. Hence an even unimodular lattice of rank 16 with an involution whose fixed lattice and its complement are both $\sqrt{2}E_{8}$ is $E_{8} \perp E_{8}$; for instance $D_{16}^{+}$ has no such involution. The same mechanism, that $W( E_{8} ) \rightarrow O( q_{F} )$ is onto, gives exactly one double coset for each lattice $K$ of type $(8,24)$ (\S\ref{p1:sec:4.1.3}).
\end{example}

\paragraph{Orientation}\label{p1:sec:4.1.2}

The involutions $\sigma$ and $- \sigma$ give the same integer lattice. If $F \nsim K$, the inverse gluing belongs to the list with the components interchanged, so one of the two orientations suffices. If $F \cong K$, inversion sends $\lbrack\varphi\rbrack$ to $\left\lbrack \varphi^{- 1} \right\rbrack$ within the same list. These classes coincide exactly when $\sigma$ is conjugate to $- \sigma$. \S\ref{p1:sec:6.1} uses this relation to define involution entries. No element-assignment count is needed for this identification.

\paragraph{The five types}\label{p1:sec:4.1.3}

Let $\sigma \neq \pm 1$ be an involution of $L \in \mathcal{L}$ of type $(d,32 - d)$, $d \leq 16$ (\S\ref{p1:sec:4.1.2}). The components $F = L^{\sigma}$ and $K = L^{- \sigma}$ are even, 2-elementary ($2F^{\#} \subset F$), of minimum at least 4, and their discriminant forms are anti-isometric. Hence they have the same invariants $s$ ($F^{\#}/F \cong {\mathbb{F}}_{2}^{s}$) and $\delta$ ($\delta = 0$ if $q_{F}(x) = (x,x)\operatorname{mod}2{\mathbb{Z}}$ takes integral values, $\delta = 1$ otherwise). Appendix~\ref{p1:sec:B.2} lists all such lattices in the ranks that occur (Table~\ref{p1:tab:B2}); for $d \leq 15$ there is exactly one $F$, of the form $\sqrt{2}U$ with $U$ unimodular. Table~\ref{p1:tab:5} shows the components of each type.

\textbf{Extremality.} By the proof of Proposition~\ref{p1:Proposition:3.2}, $F$ contains $\sqrt{2}U$ with $U$ unimodular and $\min U \geq 2$, so $F^{\#} \subset U/\sqrt{2}$ and every non-zero vector of $F^{\#}$ has norm at least 1; the same holds for $K$. A vector of $L_{\varphi}$ outside $F \perp K$ is $x + y$ with $x \in F^{\#} \smallsetminus F$, $y \in K^{\#} \smallsetminus K$, and if it has norm 2 then $(x,x) = (y,y) = 1$. Vectors of $F \perp K$ have norm 0 or at least 4. Hence \emph{$L_{\varphi}$ is extremal if and only if there is no class $a \in F^{\#}/F$ such that both $a$ and $\varphi(a)$ contain a vector of norm 1.} This depends only on the double coset of $\varphi$ and is decided from the lists of the classes of norm 1 in $F^{\#}/F$ and $K^{\#}/K$.

\textbf{Gluings.} For each pair $(F,K)$ of components, the double cosets of Proposition~\ref{p1:Proposition:4.1}(ii) were listed by computing a canonical form of $\varphi$ under ${\overline{G}}_{K} \times {\overline{G}}_{F}$ (\S\ref{p1:sec:7.2}) and generating new classes by composing $\varphi$ with reflections $x \mapsto x + 2b(x,v)v$ of $F^{\#}/F$ in elements with $q_{F}(v) \equiv 1$, and by random walks, among them walks that keep a given element of a known stabilizer \calcref{C4}.

How the classes were found plays no role: for each of the 83 pairs of components of types $(15,17)$, $(14,18)$, $(12,20)$ and $(16,16)$, the sum of $1/|\operatorname{Stab}(\varphi)|$ over the listed classes equals, as a fraction, the value of the right side of \eqref{p1:eq:4.1} computed below, where $|\operatorname{Iso}( q_{F}, - q_{K} )| = |O( q_{F} )|$ since the list is not empty. The value of $|O( q_{F} )|$ was computed as $R( q_{F} )$, where $R(q) = n(q)R( q|_{H^{\perp}} )$, $n(q)$ is the number of ordered pairs $(x,y)$ with $q(x) = q(y) = 0$ and $b(x,y) = 1/2$, and $H = \langle x,y\rangle$ for one such pair; for forms on a group of rank at most 3 and for forms without such pairs, $R(q) = |O(q)|$ is counted exhaustively. The stabilizer of $(x,y)$ in $O(q)$ is isomorphic, by restriction to $H^{\perp}$, to $O( q|_{H^{\perp}} )$, and its orbit has at most $n(q)$ elements, so $|O(q)| \leq n(q)|O( q|_{H^{\perp}} )|$ and, by induction on the rank of the group, $R(q) \geq |O(q)|$, whether or not $O(q)$ is transitive on these pairs. It was computed once for each genus, since the lattices of a genus have isometric discriminant forms \cite[Cor. 1.9.4]{Nik79}. The listed classes are distinct, so their sum is at most the true right side of \eqref{p1:eq:4.1}, which is at most the one computed with $R( q_{F} )$; since the two ends are equal, the list is complete and $R( q_{F} ) = |O( q_{F} )|$. Independently of the program for $R$, every recorded value equals the closed formula of Lemma~\ref{p1:Lemma:2.1}(ii), which the checks of \S\ref{p1:sec:7.4} recompute from the rank of $F$ and the invariants $s$, $\delta$ of its Gram matrix; so the right side of \eqref{p1:eq:4.1} is the true one. \emph{In short}, $R(q)$ counts pairs $(x,y)$ with $q(x) = q(y) = 0$ and $b(x,y) = 1/2$ and recurses on their orthogonal complement; this gives an upper bound for $|O(q)|$ and hence for the right side of \eqref{p1:eq:4.1}, while the sum over the listed classes is a lower bound for the true right side; when the two agree, both the list and the value are certified. The closed formula of Lemma~\ref{p1:Lemma:2.1}(ii) confirms the value independently. The numbers of classes and of extremal classes are in Tables~\ref{p1:tab:5} and \ref{p1:tab:6}.

\textbf{Type $(15,17)$.} $F = \sqrt{2}A_{15}^{+}$, where $A_{15}^{+}$ is the unimodular lattice of rank 15 without vectors of norm 1 \cite[Table 16.7]{SPLAG}, and $K$ is the unique lattice of rank 17 with $s = 15$, $\delta = 1$ and minimum at least 4. There are $82\,086$ classes, $20\,502$ of them extremal. The type $(17,15)$ needs no list of its own: by \S\ref{p1:sec:4.1.2} its pairs $(L, - \sigma)$ are the inverse gluings $\left\lbrack \varphi^{- 1} \right\rbrack$ of the classes of this list, and Table~\ref{p1:tab:5} counts $M$ for both orientations.

\textbf{Type $(14,18)$.} $F = \sqrt{2}( E_{7}^{2} )^{+}$, and $K$ is one of five lattices of rank 18 with $s = 14$, $\delta = 1$. There are $54\,649$ classes, $16\,590$ of them extremal.

\textbf{Type $(12,20)$.} $F = \sqrt{2}D_{12}^{+}$, and $K$ is one of the 66 lattices of rank 20 with $s = 12$, $\delta = 1$ and minimum at least 4 \calcref{C5}. There are $27\,434$ classes, $13\,798$ of them extremal.

\textbf{Type $(16,16)$.} There are ten components of rank 16, one for each $(s,\delta)$ with $s \in \{ 8,10,12,14 \}$ except $(8,1)$, and three with $s = 16$: $\sqrt{2}E_{8}^{2}$ and $\sqrt{2}D_{16}^{+}$ ($\delta = 0$) and $\sqrt{2}( D_{8}^{2} )^{+}$ ($\delta = 1$). Components with equal $(s,\delta)$ give the eleven pairs of Table~\ref{p1:tab:6}. In ten of them $F \cong K$, and $(L,\sigma)$, $(L, - \sigma)$ are both in the list (\S\ref{p1:sec:4.1.2}); for the pair $( \sqrt{2}E_{8}^{2},\sqrt{2}D_{16}^{+} )$ the mass with both orientations counts this list twice. The pair $s = 16$, $\delta = 1$ alone has $222\,208$ classes before retaining only the extremal pairs.

\textbf{Type $(8,24)$.} Here the gluing is trivial and the work is in the list of $K$. The only possible $F$ is $\sqrt{2}E_{8}$ (Appendix~\ref{p1:sec:B.2}), with $\operatorname{Aut} F = W( E_{8} )$, and $q_{F}$ is the quadratic form $x \mapsto (x,x)/2\operatorname{mod}2$ on $E_{8}/2E_{8}$. It is well known that $W( E_{8} ) \rightarrow O( q_{F} ) = \text{ GO}_{8}^{+}(2)$ is onto with kernel $\{ \pm 1 \}$. By Proposition~\ref{p1:Proposition:4.1}, ${\overline{G}}_{F} = O( q_{F} )$ acts simply transitively on $\operatorname{Iso}( q_{F}, - q_{K} )$, so for each $K$ there is exactly one double coset; and for every $v \in \operatorname{Aut} K$ there are exactly two $u \in W( E_{8} )$ with $(u,v) \in \operatorname{Stab}(\varphi)$, so $|C(\sigma)| = 2|\operatorname{Aut} K|$. Thus the pairs $(L,\sigma)$ of type $(8,24)$ correspond to the lattices $K$, and their contribution to $M$, counted for $\sigma$ and $- \sigma$, is $\sum_{K}1/|\operatorname{Aut} K|$. By Proposition~\ref{p1:Proposition:B.2}, $L$ is extremal if and only if $\min K \geq 4$ and $\min K^{\#} \geq 2$. There are exactly $14\,482$ such $K$ (Theorem~\ref{p1:Theorem:B.3} and \S\ref{p1:sec:B.3}), with

\[
\sum_{K}\frac{1}{|\operatorname{Aut} K|} = \frac{4770461726538527}{792723456000} \approx 6017.813
\]

\calcref{C6}.

{\small
\begin{longtable}{l>{\raggedright\arraybackslash\hspace{0pt}}p{0.180\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.197\linewidth}rr>{\raggedright\arraybackslash\hspace{0pt}}p{0.123\linewidth}}
\caption{Involution pairs: components, gluing classes, extremal classes and mass $M = \sum 1/|\operatorname{Stab}(\varphi)|$ over the extremal classes, with both orientations. For type $(8,24)$ only the lattices $K$ that give extremal lattices are listed, so its classes are all extremal. Components of type $(16,16)$ are detailed in Table~\ref{p1:tab:6} \calcref{C4,C5,C6,C7}.}\label{p1:tab:5}\\
\toprule
\textrm{type} & \textrm{$F$} & \textrm{$K$} & \textrm{classes} & \textrm{extremal} & \textrm{$M$ (approx.)} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{type} & \textrm{$F$} & \textrm{$K$} & \textrm{classes} & \textrm{extremal} & \textrm{$M$ (approx.)} \\
\midrule
\endhead
$(15,17)$ & $\sqrt{2}A_{15}^{+}$; 1, $s = 15$, $\delta = 1$ & 1 class, $s = 15$, $\delta = 1$ & $82\,086$ & $20\,502$ & $9664.170$ \\
$(14,18)$ & $\sqrt{2}( E_{7}^{2} )^{+}$; 1, $s = 14$, $\delta = 1$ & 5 classes, $s = 14$, $\delta = 1$ & $54\,649$ & $16\,590$ & $6876.012$ \\
$(12,20)$ & $\sqrt{2}D_{12}^{+}$; 1, $s = 12$, $\delta = 1$ & 66 classes, $s = 12$, $\delta = 1$ & $27\,434$ & $13\,798$ & $5507.962$ \\
$(8,24)$ & $\sqrt{2}E_{8}$; 1, $s = 8$, $\delta = 0$ & $14\,482$ lattices, $s = 8$ & $14\,482$ & $14\,482$ & $6017.813$ \\
$(16,16)$ & 10 classes, $8 \leq s \leq 16$ & same & $233\,544$ & $46\,805$ & $9883.635$ \\
\bottomrule
\end{longtable}
}

{\small
\setlength{\tabcolsep}{3pt}\footnotesize
\begin{longtable}{l>{\raggedright\arraybackslash\hspace{0pt}}p{0.11\linewidth}rrrrr}
\caption{The eleven pairs of components of type $(16,16)$. In each pair $F \cong K$ except the one marked $F \nsim K$, whose $M$ is counted for both orientations. $M$ is the exact mass of the extremal classes. For the pair with $F\nsim K$ the orders $|\operatorname{Aut} F|$ are those of the adjacent rows. ``$\#4$'' is the number of extremal classes with $|\operatorname{Stab}(\varphi)| = 4$. A dash in the column of components: the genus of $F$ contains exactly one lattice of minimum at least 4, and $F \cong K$ is that lattice.}\label{p1:tab:6}\\
\toprule
\textrm{$s$, $\delta$} & \textrm{compo\-nents} & \textrm{$|\operatorname{Aut} F|$} & \textrm{classes} & \textrm{extremal} & \textrm{$\#4$} & \textrm{$M$} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{$s$, $\delta$} & \textrm{compo\-nents} & \textrm{$|\operatorname{Aut} F|$} & \textrm{classes} & \textrm{extremal} & \textrm{$\#4$} & \textrm{$M$} \\
\midrule
\endhead
8, 0 & — & $89\,181\,388\,800$ & 2 & 2 & 0 & $\tfrac{1}{22830435532800}$ \\
10, 0 & — & $21\,139\,292\,160$ & 9 & 4 & 0 & $\tfrac{255}{3758096384}$ \\
10, 1 & — & $743\,178\,240$ & 4 & 4 & 0 & $\tfrac{1}{6193152}$ \\
12, 0 & — & $195\,689\,447\,424$ & 122 & 33 & 0 & $\tfrac{7139633}{7247757312}$ \\
12, 1 & — & $754\,974\,720$ & 72 & 33 & 0 & $\tfrac{16750411}{251658240}$ \\
14, 0 & — & $53\,271\,016\,243\,200$ & 1461 & 135 & 0 & $\tfrac{151662361}{469762048}$ \\
14, 1 & — & $32\,614\,907\,904$ & 6108 & 1702 & 667 & $\tfrac{11480973667}{50331648}$ \\
16, 0 & $\sqrt{2}E_{8}^{2}$, $\sqrt{2}E_{8}^{2}$ & $970\,864\,271\,032\,320\,000$ & 1337 & 81 & 0 & $\tfrac{5800534177}{13212057600}$ \\
16, 0 & $\sqrt{2}E_{8}^{2}$, $\sqrt{2}D_{16}^{+}$ ($F \nsim K$) & --- & 1080 & 51 & 0 & $2 \cdot \tfrac{3198263}{5160960}$ \\
16, 0 & $\sqrt{2}D_{16}^{+}$, $\sqrt{2}D_{16}^{+}$ & $685\,597\,979\,049\,984\,000$ & 1141 & 74 & 0 & $\tfrac{925264055}{1056964608}$ \\
16, 1 & $\sqrt{2}( D_{8}^{2} )^{+}$, $\sqrt{2}( D_{8}^{2} )^{+}$ & $53\,271\,016\,243\,200$ & $222\,208$ & $44\,686$ & $34\,940$ & $\tfrac{8502033728743}{880803840}$ \\
\bottomrule
\end{longtable}
}

\subsubsection{Elements of odd prime order}\label{p1:sec:4.2}
We use the notation of \S\ref{p1:sec:3.3} and \S\ref{p1:sec:4.1.1} with $h$ of odd prime order $p$ and type $p - (z,f) - s$.

\begin{lemma}\label{p1:Lemma:4.2}
If $\min Z \geq 4$, then $\min Z^{\#} \geq 2(p - 1)/p$.
\end{lemma}

\begin{proof}
Let $0 \neq y \in Z^{\#}$ and $\beta = (y,y)$. Since $( 1 - h^{i} )y \in Z$ is non-zero for $1 \leq i < p$ \cite[proof of Lemma 4.2]{Neb13b}, its norm is at least 4. As $\sum_{i = 0}^{p - 1}yh^{i} = 0$, we have $\sum_{i = 1}^{p - 1}( y,yh^{i} ) = - \beta$, and $4(p - 1) \leq \sum_{i = 1}^{p - 1}( y - yh^{i},y - yh^{i} ) = 2(p - 1)\beta + 2\beta = 2p\beta$.
\end{proof}

\begin{lemma}\label{p1:Lemma:4.3}
Let $\min F \geq 4$ and $\min Z \geq 4$. Then $L_{\varphi}$ has a vector of norm 2 if and only if there are $a \in F^{\#}/F$ containing a vector of norm $2/p$ and $b \in Z^{\#}/Z$ containing a vector of norm $2 - 2/p$ with $\varphi(a) = b$.
\end{lemma}

\begin{proof}
A vector of norm 2 is $x + y$ with $x \in F^{\#}$, $y \in Z^{\#}$ and $(x,x) + (y,y) = 2$; neither is 0 by the assumption on the minima. Since $F^{\#}/F$ has exponent $p$, $px \in F$, so $p(x,x) = (px,x) \in {\mathbb{Z}}$ and $p^{2}(x,x) = (px,px) \in 2{\mathbb{Z}}$; as $p$ is odd, $p(x,x)$ is even and $(x,x) \in (2/p){\mathbb{Z}}$, and $(y,y) \geq 2 - 2/p$ by Lemma~\ref{p1:Lemma:4.2}. Hence $(x,x) = 2/p$ and $(y,y) = 2 - 2/p$. Conversely, if $x \in a$ has norm $2/p$ and $y \in b$ has norm $2 - 2/p$, then $x + y \in L_{\varphi}$ has norm 2.
\end{proof}

In particular, if $F^{\#}$ has no vector of norm $2/p$ or $Z^{\#}$ has none of norm $2 - 2/p$, every gluing is extremal.

\begin{lemma}\label{p1:Lemma:4.4}
Let $\varpi = 1 - \zeta_{p}$. There is a Hermitian form $\widetilde{H}$ on $Z$ over ${\mathbb{Z}}\left\lbrack \zeta_{p} \right\rbrack$, a rescaling of the one with trace $( \cdot , \cdot )$, such that $Z^{\ast} ≔ \{ x:\widetilde{H}(x,Z) \subset {\mathbb{Z}}\left\lbrack \zeta_{p} \right\rbrack \}$ equals $\varpi Z^{\#}$, $Z^{\ast} \subset Z \subset \varpi^{- 1}Z^{\ast}$, and $Z/Z^{\ast}$ carries a non-degenerate alternating form over ${\mathbb{F}}_{p}$. Hence $z - s$ is even, and the lattices $U$ with $Z^{\ast} \subset U \subset Z$ corresponding to maximal isotropic subspaces are unimodular for $\widetilde{H}$, of rank $z$ and index $p^{(z - s)/2}$ in $Z$.
\end{lemma}

\begin{proof}
Let ${\mathbb{K}} = {\mathbb{Q}}(\zeta_{p})$, $\mathcal{O} = {\mathbb{Z}}\left\lbrack \zeta_{p} \right\rbrack$, on which $h$ acts as $\zeta_{p}$, and ${\mathbb{K}}^{+}$ its real subfield. The different of ${\mathbb{K}}/{\mathbb{Q}}$ is $\mathfrak{D} = \varpi^{p - 2}\mathcal{O}$, and, since $\zeta_{p} \equiv 1\:( \operatorname{mod}\varpi )$, complex conjugation acts trivially on $\mathcal{O}/\varpi = {\mathbb{F}}_{p}$. Let $H$ be the Hermitian form with $(x,y) = \operatorname{Tr}_{{\mathbb{K}}/{\mathbb{Q}}}H(x,y)$, so that $Z^{\#} = \{ x:H(x,Z) \subset \mathfrak{D}^{- 1} \}$. Put $\nu = \varpi\overline{\varpi}$, a totally positive element of ${\mathbb{K}}^{+}$ with $\nu\mathcal{O} = \varpi^{2}\mathcal{O}$, let $\beta = \nu^{(p - 3)/2}$, so that $\beta\mathcal{O} = \varpi^{p - 3}\mathcal{O}$, and $\widetilde{H} = \beta H$, again Hermitian since $\beta$ is real. Then $\widetilde{H}(x,Z) \subset \mathcal{O}$ if and only if $H(x,Z) \subset \varpi\mathfrak{D}^{- 1}$, so $Z^{\ast} = \varpi Z^{\#}$. Since $\varpi$ acts as $1 - h$ and $(1 - h)Z^{\#} \subset Z$ \cite[proof of Lemma 4.2]{Neb13b}, $Z^{\ast} \subset Z$; and $H(Z,Z) \subset \mathfrak{D}^{- 1}$ gives $\widetilde{H}(Z,Z) \subset \varpi^{- 1}\mathcal{O}$, so $\varpi Z \subset Z^{\ast}$. The index is $\left\lbrack Z:Z^{\ast} \right\rbrack = \left\lbrack Z^{\#}:\varpi Z^{\#} \right\rbrack/\left\lbrack Z^{\#}:Z \right\rbrack = p^{z - s}$.

On $Z/Z^{\ast}$ put $a(x,y) = \varpi\widetilde{H}(x,y)\operatorname{mod}\varpi \in {\mathbb{F}}_{p}$. It is well defined since $\widetilde{H}(Z^{\ast},Z) \subset \mathcal{O}$ and $\widetilde{H}(Z,Z^{\ast}) = \overline{\widetilde{H}(Z^{\ast},Z)} \subset \mathcal{O}$, and non-degenerate since $\varpi\widetilde{H}(x,Z) \subset \varpi\mathcal{O}$ means $x \in Z^{\ast}$. As $\overline{\varpi} = - \zeta_{p}^{- 1}\varpi \equiv - \varpi\:( \operatorname{mod}\varpi^{2} )$, $a(y,x) = - a(x,y)$. Finally $\widetilde{H}(x,x) \in {\mathbb{K}}^{+} \cap \varpi^{- 1}\mathcal{O}$, and elements of ${\mathbb{K}}^{+}$ have even $\varpi$-adic valuation because $\varpi$ is ramified in ${\mathbb{K}}/{\mathbb{K}}^{+}$; so $\widetilde{H}(x,x) \in \mathcal{O}$ and $a(x,x) = 0$. Thus $a$ is a non-degenerate alternating form, and $z - s$ is even.

The dual of $Z^{\ast}$ with respect to $\widetilde{H}$ is $Z$ (because $\widetilde{H}(x,\varpi Z^{\#}) \subset \mathcal{O}$ if and only if $H( x,Z^{\#} ) \subset \mathfrak{D}^{- 1}$). Hence for $Z^{\ast} \subset U \subset Z$ the $\widetilde{H}$-dual $U^{\ast}$ satisfies $U^{\ast} \subset Z$, and $U^{\ast}/Z^{\ast}$ is the orthogonal of $U/Z^{\ast}$ for $a$. If $U/Z^{\ast}$ is maximal isotropic, it equals its orthogonal, so $U^{\ast} = U$.
\end{proof}

\textbf{Roots of unimodular sublattices.} Let $U$ be as in Lemma~\ref{p1:Lemma:4.4}, with the form $\widetilde{H}$ of Lemma~\ref{p1:Lemma:4.4}. If $x \in U$ is a root, then $\mathcal{O}x$ is an orthogonal summand of $U$ isometric to the root lattice $A_{p - 1}$ with $h$ acting as a Coxeter element. Indeed, the roots $xh^{i}$ span $\mathcal{O}x$, a root lattice of rank $p - 1$ with an automorphism $h$ of order $p$ without fixed vectors; $h$ cannot permute $p$ components, so it preserves the component containing $x$, which therefore is all of $\mathcal{O}x$; and the only irreducible root lattice of rank $p - 1$ with an automorphism of order $p$ is $A_{p - 1}$, on which all such automorphisms are conjugate (they are $p$-cycles in $W( A_{p - 1} ) \times \{ \pm 1 \}$). For $A_{p - 1} = \varpi\mathcal{O}$ with $(a,b) = \operatorname{Tr}_{{\mathbb{K}}/{\mathbb{Q}}}( a\overline{b} )/p$, the form of Lemma~\ref{p1:Lemma:4.4} is $\widetilde{H}(a,b) = ( \varpi\overline{\varpi} )^{(p - 3)/2}a\overline{b}/p$, so $\widetilde{H}(\varpi,\varpi) = ( \varpi\overline{\varpi} )^{(p - 1)/2}/p$ is a unit. So $\widetilde{H}(x,x)$ is a unit, and since $U$ is unimodular, $\mathcal{O}x$ splits off. A root $y$ of $U$ is $y = a + b$ with $a \in \mathcal{O}x$, $b \perp \mathcal{O}x$, and $(a,a) + (b,b) = 2$ with both terms in $2{\mathbb{Z}}$, so $y \in \mathcal{O}x$ or $y \perp x$. Hence

\begin{equation}\label{p1:eq:4.2}
U = A_{p - 1}^{k} \perp U',\quad|U(U)| = (2p)^{k}k!|U(U')|,
\end{equation}

with $U'$ rootless and determined by $U$. Summing \eqref{p1:eq:4.2} over a genus expresses its mass through the rootless masses of smaller rank; this is how the rootless masses used in Proposition~\ref{p1:Proposition:3.3} (reason~(iii)) and below are obtained (Appendix~\ref{p1:sec:D}).

\textbf{Components.} For $h$ of type $p - (z,f) - s$, $F$ is an even $p$-elementary lattice of rank $f$ and determinant $p^{s}$, and $Z$ is a Hermitian $\mathcal{O}$-lattice of rank $z$ on which $h$ acts as $\zeta_{p}$; both have minimum at least 4. For odd $p$ the genus of $F$ is determined by $(f,s)$: a genus is determined by its rank, signature and discriminant form \cite[Cor. 1.9.4]{Nik79}, and the discriminant form on ${\mathbb{F}}_{p}^{s}$ is fixed by the existence condition of \cite[Ch. 15, Thm 13(a)]{SPLAG}; and the genus of $Z$ is determined by $(z,s)$ (Proposition~\ref{p1:Proposition:D.1}). Appendix~\ref{p1:sec:B.4} lists the components and proves the lists complete (Table~\ref{p1:tab:B4}): the lattices $F$ by a classification of their genus by Kneser neighbours, completed when $\sum 1/|\operatorname{Aut} F|$ reaches the mass of the genus, or, for two genera, by the rootless mass of the genus; the lattices $Z$ through their unimodular sublattices $U$, whose lists are complete by the rootless Hermitian mass, and then $Z \supset U$ by Lemma~\ref{p1:Lemma:4.4}, step by step in $s$, with a mass identity at each step.

\textbf{Gluings.} For each pair $(F,Z)$, the double cosets of Proposition~\ref{p1:Proposition:4.1}(ii) were computed with GAP as double cosets in $O( q_{F} )$, a group whose order $|O( q_{F} )|$ is given by Lemma~\ref{p1:Lemma:2.1}(i) (the recorded orders agree with it, \S\ref{p1:sec:7.4}), realized as a permutation group on ${\mathbb{F}}_{p}^{s}$, or by a canonical form when GAP did not finish \calcref{C8,C9}; in every case identity \eqref{p1:eq:4.1} holds as an equality of fractions. Extremality is decided by Lemma~\ref{p1:Lemma:4.3}. If $F^{\#}$ has no vector of norm $2/p$ or $Z^{\#}$ has none of norm $2 - 2/p$, every gluing is extremal; this holds for 8 of the 16 types with $F \neq 0$.

\textbf{Order 3.} The ten types have $6617$ extremal pairs; $5383$ of them have $|C(h)| = 6$. For $3 - (12,8) - 8$, the largest type, $F = \sqrt{3}E_{8}$ with ${\overline{G}}_{F} = W( E_{8} )$, $Z$ runs over 51 classes, and the double cosets are the orbits of $U(Z)$ on the $56\,862$ cosets of $W( E_{8} )$ in $\text{GO}_{8}^{+}(3)$; there are $15\,423$ pairs, of which $5872$ are extremal. For $3 - (6,20) - 6$, $Z$ is the Coxeter–Todd lattice $K_{12}$ with its Eisenstein structure and ${\overline{G}}_{Z}$ has index 2 in $O( q_{Z} ) \cong \text{ GO}_{6}^{-}(3)$, so each $F$ gives one or two double cosets; GAP shows that two occur for exactly one of the 22 lattices $F$ with $F^{\#}$ free of vectors of norm $2/3$, which gives 23 extremal pairs. For the other two lattices $F$, whose duals contain vectors of norm $2/3$, no gluing is extremal: a class $a \in F^{\#}/F$ containing such a vector has $q_{F}(a) = 2/3$, so $q_{Z}( \varphi(a) ) = 4/3$ for every $\varphi$, and every class of $K_{12}^{\#}/K_{12}$ with $q = 4/3$ contains a vector of norm $4/3$, so Lemma~\ref{p1:Lemma:4.3} applies. Indeed, two distinct vectors of norm $4/3$ in one class differ by a non-zero vector of $K_{12}$, of norm at least 4, so their inner product is at most $- 2/3$; the sum of $k$ of them has norm at most $4k/3 - 2k(k - 1)/3$, so a class contains at most three of them. Hence the $756$ vectors of norm $4/3$ of $K_{12}^{\#}$ meet at least $252$ classes, all with $q = 4/3$, while by Milgram's formula ($|K_{12}^{\#}/K_{12}| = 3^{6}$, signature 12) exactly $252$ classes have $q = 4/3$ \calcref{C10}. For $3 - (16,0) - 0$, $F = 0$ and $L = Z$ is a rootless Hermitian lattice of rank 16 over ${\mathbb{Z}}\left\lbrack \zeta_{3} \right\rbrack$; there are exactly eleven such lattices \cite[Thm 1, Table 4, Rem. 3(a)]{Hen13}. We constructed eleven such lattices without the Gram matrices of \cite{Hen13}, by neighbour methods and from codes, computed $C(h) = U(Z)$ ourselves, and checked that the orders $|U(Z)|$ agree with \cite[Table 4]{Hen13} and that $\sum 1/|U(Z)|$ equals the rootless mass of the genus (Appendix~\ref{p1:sec:D}).

\textbf{Orders 5, 7, 17, 31.} The nine types have $218$ extremal pairs. For $5 - (7,4) - 3$, $F = \sqrt{5}A_{4}^{\#}$ and the classes of $F^{\#}/F$ containing a vector of norm $2/5$ are exactly those with $q_{F} = 2/5$, so $L_{\varphi}$ is extremal if and only if $Z^{\#}$ has no vector of norm $8/5$, independently of $\varphi$; 13 of the 23 lattices $Z$ qualify, and since $\operatorname{Aut} F \rightarrow O( q_{F} )$ is onto, each gives one pair with $C(h) \cong \operatorname{U}(Z)$. For $5 - (6,8) - 6$, $F = F_{1} \perp F_{1}$ with $F_{1} = \sqrt{5}A_{4}^{\#}$, the classes of $\varphi$ correspond to unordered pairs $\{ V_{1},V_{2} \}$ of subspaces with $D(Z) = V_{1} \perp V_{2}$, and counting the $U(Z)$-orbits of the good pairs over the four lattices $Z$ gives 155 pairs. For $5 - (8,0) - 0$, $F = 0$ and $L = Z$; the nine classes were found by $\varpi$-neighbours, which preserve the ${\mathbb{Z}}\left\lbrack \zeta_{5} \right\rbrack$-structure, and the list is complete because the sum of $1/|U(Z)|$ equals the rootless mass of the genus (Appendix~\ref{p1:sec:D}). For $17 - (2,0) - 0$, $L = Z$ is a Hermitian ${\mathbb{Z}}\left\lbrack \zeta_{17} \right\rbrack$-lattice of rank 2; its genus consists of seven Hermitian lattices, six of which have extremal trace form, and these six give exactly four lattices up to isometry \cite[Satz 3.6.9 and its proof]{Jur15}; independently, the sum over these four lattices of the number of elements of order 17 divided by $|\operatorname{Aut} L|$ equals the rootless mass $1/12$ of the genus \calcref{C9}; there are six pairs. For $31 - (1,2) - 1$, $F$ is the binary form $\begin{pmatrix}
4 & 1 \\
1 & 8
\end{pmatrix}$ with $\operatorname{Aut} F = \{ \pm 1 \} = O( q_{F} )$, $Z$ runs over the rank-1 lattices of its genus other than $A_{30}$; every lattice of rank 1 has unitary group $\langle - \zeta_{31}\rangle$ of order 62 and the genus has mass $9/62$ (\S\ref{p1:sec:D.1}), so it has 9 classes (the relative class number $h^{- ( {\mathbb{Q}}(\zeta_{31}) )} = 9$ \cite[p. 1226]{Sch98}); so the eight rootless ones have total weight $4/31$ (Appendix~\ref{p1:sec:D}). The gluing is unique; this gives eight pairs with $|C(h)| = 62$.

\begin{example}[identity \eqref{p1:eq:4.1} for the type $3 - (9,14) - 7$]
This is a case in which identity \eqref{p1:eq:4.1} can be followed by hand. By Table~\ref{p1:tab:B4}, the genus $(14,7)$ of $F$ and the genus $(9,7)$ of $Z$ each contain exactly one lattice of minimum at least 4, so there is one pair of components. For it, $|\operatorname{Aut} F| = 8491392 = 2^{7}3^{6} \cdot 7 \cdot 13$ and $|U(Z)| = 22674816 = 2^{7}3^{11}$. The form $Q$ of Table~\ref{p1:tab:3} on $F^{\#}/F \cong {\mathbb{F}}_{3}^{7}$ is non-degenerate of odd dimension 7. Hence, by Lemma~\ref{p1:Lemma:2.1}(i), $|O( q_{F} )| = |\text{GO}_{7}(3)| = 2 \cdot 3^{9}( 3^{2} - 1 )( 3^{4} - 1 )( 3^{6} - 1 ) = 18341406720$. The right side of \eqref{p1:eq:4.1} is therefore

\[
\frac{18341406720}{8491392 \cdot 22674816} = \frac{5}{52488}.
\]

The computed list has two double cosets, with $|\operatorname{Stab}(\varphi)| = 11664$ and $104\,976$, and

\[
\frac{1}{11664} + \frac{1}{104976} = \frac{10}{104976} = \frac{5}{52488}.
\]

So the left side already equals the right side. As every term is positive, there is no third double coset, whatever method found the two. Both gluings are extremal \calcref{C8}. The two lattices are \lbl{32.23328.12.9.1} and \lbl{32.839808.12.81.1}, with $|\operatorname{Aut} L| = 2^{5}3^{6}$ and $2^{7}3^{8}$; Theorem~\ref{p2:Theorem:6.1} describes them.
\end{example}

\subsubsection{Gaussian pairs and their rootless mass}\label{p1:sec:4.3}
Let $\mathcal{O} = {\mathbb{Z}}\lbrack i\rbrack$. By \S\ref{p1:sec:2.4}, a pair $(L,g)$ with $g^{2} = - 1$ is the same as an $\mathcal{O}$-lattice $L$ of rank $r = 16$ with a Hermitian form $H$ whose trace form $\operatorname{Tr} H$ is even unimodular; isometries of pairs are the $\mathcal{O}$-linear isometries of Hermitian lattices, so $C(g) = \operatorname{U}(L,H)$, the unitary group. $L$ is extremal exactly when $(L,H)$ has no \emph{root}, a vector with $\operatorname{Tr} H(x,x) = 2$. Hence

\[
M_{2} = \sum_{(L,H)}\frac{1}{|U(L,H)|},
\]

the sum over isometry classes of rootless Hermitian $\mathcal{O}$-lattices of rank $r$ with even unimodular trace form: the \emph{rootless mass}.

\begin{theorem}\label{p1:Theorem:4.5}
$M_{2} = 4128748922231417/120324096000$.
\end{theorem}

The proof is in Appendix~\ref{p1:sec:C}. It follows King's method for $\mathbb{Z}$-lattices \cite{Kin03}: the rootless mass is a finite alternating combination \eqref{p1:eq:C.2} of the masses $A_{r}(T)$ of embeddings of root lattices $T$, with coefficients from the classification of root lattices over ${\mathbb{Z}}\lbrack i\rbrack$ and their root sublattices; each $A_{r}(T)$ is given by a Siegel-type formula \eqref{p1:eq:C.3} as a product of local densities; and the local densities at the ramified prime 2 reduce to counting on $L/2L$ (Proposition~\ref{p1:Proposition:C.7}, Theorem~\ref{p1:Theorem:C.8}). The computation is in exact rational arithmetic \calcref{C11}; the implementation is among the assumptions of Table~\ref{p1:tab:10}.

\begin{proposition}\label{p1:Proposition:4.6}
The list \calcref{C12} consists of $76\,742$ rootless Hermitian ${\mathbb{Z}}\lbrack i\rbrack$-lattices of rank 16, no two of which are isometric or complex conjugate to each other. With $f = 2$ for a lattice not isometric to its complex conjugate and $f = 1$ otherwise, the sum of $f/|U|$ over the list equals the value of Theorem~\ref{p1:Theorem:4.5}. Hence the list contains every rootless Hermitian ${\mathbb{Z}}\lbrack i\rbrack$-lattice of rank 16 up to isometry and complex conjugation.
\end{proposition}

A pair $(L,g)$ with $g^{2} = - 1$ and its pair $(L, - g)$ are the Hermitian lattice $(L,H)$ and its complex conjugate, so (\S\ref{p1:sec:2.4}) $M_{2} = \sum f/|U|$ over the lattices up to isometry and complex conjugation; these are the Hermitian entries of order 4 of \S\ref{p1:sec:6.1}.

\emph{Strategy of the proof.} The search that produced the list does not prove it complete. Completeness follows from Lemma~\ref{p1:Lemma:7.1}, which needs three facts: the classes of the list are pairwise distinct, each weight $f/|U|$ is correct, and the weights add up to $M_{2}$, which Theorem~\ref{p1:Theorem:4.5} computes independently of the list. A missing class would add a positive weight, so none is missing. The proof checks the three facts in this order.

\textbf{Proof.} The lattices were collected from the Hermitian entries of order 4 of the lattices met in the lists of \S\ref{p1:sec:4.1} and \S\ref{p1:sec:4.2} and in the lattices with an element of odd prime order or a non-trivial involution, and from random walks by neighbours in the genus \calcref{C12}. Two lattices were kept apart only if they differ in a canonical form or in the invariant $D$ of the pair $(L, \pm g)$, both invariant under isometry and complex conjugation (\S\ref{p1:sec:7.2}). This proves the first statement. The weights $f/|U|$ were obtained by three methods: from the automorphism group of a canonical form, by a backtrack search for the isometries commuting with $g$ up to sign (it returns their group $N_{\pm}$, and $f/|U| = 2/|N_{\pm}|$), and from $\operatorname{Aut} L$ computed with bliss. Every lattice has a weight from at least one method. For $11\,421$ lattices two methods were applied (bliss and the search for $11\,144$, bliss and the canonical form for $277$), and they agree. Of the others, $62\,449$ have their weight from the canonical form alone: there a canonically selected set of Gaussian lines with distinct colours generates $L$. Each line is preserved by $U$; connectedness and the phase-normalization argument of \S\ref{p1:sec:7.2} force $\operatorname{U}  = \{ \pm 1, \pm i \}$. For the discrete classes in the final list, the two normalized Gram hashes differ, which excludes an isometry to the complex conjugate; $2547$ have their weight from the backtrack search alone and $325$ from bliss alone \calcref{C12}. The sum of the weights equals the value of Theorem~\ref{p1:Theorem:4.5} as a fraction \calcref{C12}. Since Theorem~\ref{p1:Theorem:4.5} is proved in Appendix~\ref{p1:sec:C}, Lemma~\ref{p1:Lemma:7.1} shows that the list is complete. 

The list supplies a lower bound for the Gaussian rootless mass independently of the mass formula. Equality establishes completeness under the validity, distinctness and group-weight conditions just proved.

\subsection{Proof of Theorem~\ref{thm:nontrivial}}\label{p1:sec:6}\label{p1:s6}

We group the pairs of \S\ref{p1:sec:4} lattice by lattice. \S\ref{p1:sec:6.1} defines the three parts. \S\ref{p1:sec:6.2} proves Lemma~\ref{p1:Lemma:6.2}: a lattice whose entries are all trivial has $|\operatorname{Aut} L| = 4$. \S\ref{p1:sec:6.3} identifies the lattices of the set (a) of \S\ref{p1:sec:6.1} and proves them distinct (Lemma~\ref{p1:Lemma:6.3}). \S\ref{p1:sec:6.4} and \S\ref{p1:sec:6.5} prove Propositions~\ref{p1:Proposition:6.4} and \ref{p1:Proposition:6.5} on the groups of the sets (b) and (c) of \S\ref{p1:sec:6.1}. \S\ref{p1:sec:6.6} removes the entries of the lattices of (a) (Lemma~\ref{p1:Lemma:6.6}) and counts both parts. \S\ref{p1:sec:6.7} obtains the total from the classified lattices and separates it from the consistency checks, and \S\ref{p1:sec:6.8} gives the distribution of $|\operatorname{Aut} L|$.

\subsubsection{Entries and the three parts}\label{p1:sec:6.1}
Fix $L \in S$ and put $G = \operatorname{Aut} L$. Proposition~\ref{p1:Proposition:3.1} gives the structures needed for the classification. We use the following \emph{entries}:

\begin{itemize}
\item an \emph{odd entry} is a conjugacy class $\lbrack h\rbrack$ with $h$ of odd prime order;
\item an \emph{involution entry} is the set $\{ \lbrack\sigma\rbrack,\lbrack - \sigma\rbrack \}$ for $\sigma \neq \pm 1$, a single class if $\sigma \sim - \sigma$;
\item a \emph{Hermitian entry} of order $2^{a}$ is the set $\{ \lbrack g\rbrack,\lbrack - g\rbrack \}$ with $g^{2^{a - 1}} = - 1$.

\end{itemize}
For order 4 put $U = C(g)$ and $f = 2$ or 1 according as $g$ is not or is conjugate to $- g$. Its Gaussian mass weight is $f/|U|$.

In terms of the gluings of \S\ref{p1:sec:4.1}, an involution entry of type $(d,32 - d)$ with $d \neq 16$, or with $d = 16$ and $F \nsim K$, is one gluing class $\lbrack\varphi\rbrack$ (seen from $\sigma$; from $- \sigma$ it is the class of $\varphi^{- 1}$ in the list of type $(32 - d,d)$). For $d = 16$ and $F \cong K$ it is the pair $\{ \lbrack\varphi\rbrack,\left\lbrack \varphi^{- 1} \right\rbrack \}$ of classes in the same list, which coincide exactly when $\sigma \sim - \sigma$.

An entry is \emph{trivial} if it is an involution entry with $|C(\sigma)| = 4$ and $\sigma \nsim - \sigma$, or a Hermitian entry of order 4 with weight $1/2$. A trivial involution entry has $C(\sigma) = \{ \pm 1, \pm \sigma \}$. All other entries are \emph{non-trivial}.

\begin{lemma}\label{p1:Lemma:6.1}
A Hermitian entry of order 4 has weight $1/2$ if and only if $N_{G}( \langle g\rangle ) = \langle g\rangle$.
\end{lemma}

\begin{proof}
We have $\langle g\rangle \subseteq \operatorname{U}  \subseteq N_{g} ≔ N_{G}( \langle g\rangle )$, and $N_{g}/\operatorname{U}$ embeds in $\operatorname{Aut} \langle g\rangle \cong C_{2}$, with $\left\lbrack N_{g}:\operatorname{U} \right\rbrack = 2$ exactly when $g$ is conjugate to $g^{- 1} = - g$, that is when $f = 1$. Hence $f/|U| = 1/2$ if and only if $f = 2$ and $|U| = 4$, if and only if $N_{g} = \operatorname{U}  = \langle g\rangle$.
\end{proof}

The proof treats three sets of lattices of $S$ separately; the descriptions in brackets are the automorphism groups that they turn out to have:

\begin{itemize}
\item[(a)] $L$ has an odd entry or a non-trivial involution entry, that is, an element of odd prime order or an involution $\sigma \neq \pm 1$ with $|C(\sigma)| > 4$ or $\sigma \sim - \sigma$;
\item[(b)] $L$ is not in (a) and has an involution $\sigma \neq \pm 1$; by Proposition~\ref{p1:Proposition:6.4}, $\operatorname{Aut} L \cong C_{2} \times C_{2}$;
\item[(c)] $L$ has neither an element of odd prime order nor an involution other than $- 1$, so $\operatorname{Aut} L$ is a 2-group with $- 1$ as its only involution, cyclic or generalized quaternion (Proposition~\ref{p1:Proposition:6.5}).

\end{itemize}
These sets are disjoint by definition and exhaust $S$ by Proposition~\ref{p1:Proposition:3.1}. If there is no odd entry or involution entry, the group is a 2-group whose only involution is $- 1$. In (c) the condition that $\operatorname{Aut} L$ is a 2-group matters: a group such as $C_{6}$ has $- 1$ as its only involution but contains an element of order 3, so its lattices are in (a). (In the list, $2759$ lattices of (a) have $- 1$ as their only involution, $2308$ of them with $\operatorname{Aut} L \cong C_{6}$; the others have groups such as $C_{12}$, $\text{Dic}_{3}$, $\operatorname{SL}(2,3)$, $\operatorname{SL}(2,5)$ and $\operatorname{SL}(2,17)$ \calcref{C30}.)

\subsubsection{Lattices with only trivial entries}\label{p1:sec:6.2}

\begin{lemma}\label{p1:Lemma:6.2}
Let $L \in S$ and $G = \operatorname{Aut} L$.

\begin{enumerate}[label=(\roman*)]
\item $|G| = 4$ if and only if all entries of $L$ are trivial. In that case $L$ has exactly one entry.
\item If $G$ is a 2-group of order at least 8, then $L$ has no trivial entry.
\item $L$ has at most one trivial entry, and if it has one, then $|G| = 4k$ with $k$ odd.

\end{enumerate}
\end{lemma}

\begin{proof}
We use that in a finite $p$-group every proper subgroup is properly contained in its normalizer.

\emph{Step 1.} Let $P$ be a 2-subgroup of $G$. (a) If $\sigma \in P$ is an involution $\neq \pm 1$, $- 1 \in P$ and $H = \{ \pm 1, \pm \sigma \} \neq P$, then the entry of $\sigma$ is non-trivial. Indeed, take $y \in N_{P}(H) \smallsetminus H$; then $y\sigma y^{- 1}$ is an involution in $H$ other than $\pm 1$, so it is $\sigma$ or $- \sigma$. In the first case $y \in C(\sigma) \smallsetminus H$ and $|C(\sigma)| > 4$; in the second $\sigma \sim - \sigma$. (b) If $g \in P$ satisfies $g^{2} = - 1$ and $\langle g\rangle \neq P$, then $N_{G}( \langle g\rangle ) \supseteq N_{P}( \langle g\rangle ) \supsetneq \langle g\rangle$, so the entry of $g$ is non-trivial by Lemma~\ref{p1:Lemma:6.1}.

\emph{Proof of (ii).} Apply Step 1 with $P = G$, which has order at least 8 and contains $- 1$. Involution entries and Hermitian entries of order 4 are non-trivial, odd entries do not occur, and the remaining entries are non-trivial by definition.

\emph{Proof of (iii).} If $\sigma$ gives a trivial involution entry, let $P$ be a Sylow 2-subgroup of $G$ containing $H = \{ \pm 1, \pm \sigma \}$; by Step 1(a), $P = H$. If $g$ gives a trivial Hermitian entry, let $P$ be a Sylow 2-subgroup containing $\langle g\rangle$; by Step 1(b), $P = \langle g\rangle$. In both cases $|P| = 4$, so $|G| = 4k$ with $k$ odd. If $L$ had two trivial entries, the corresponding Sylow 2-subgroups $P_{1},P_{2}$ would be conjugate, $uP_{1}u^{- 1} = P_{2}$. They cannot be $C_{2} \times C_{2}$ and $C_{4}$. If $P_{i} = \{ \pm 1, \pm \sigma_{i} \}$, then $u\sigma_{1}u^{- 1}$ is an involution of $P_{2}$ other than $\pm 1$, hence $\pm \sigma_{2}$, and the two entries coincide. If $P_{i} = \langle g_{i}\rangle$, then $ug_{1}u^{- 1} \in \{ \pm g_{2} \}$, and again the entries coincide.

\emph{Proof of (i).} If $|G| = 4$, then $G = \{ \pm 1, \pm \sigma \} \cong C_{2} \times C_{2}$ or $G = \langle g\rangle \cong C_{4}$ with $g^{2} = - 1$. In the first case the only entry is the involution entry of $\sigma$; $C(\sigma) = G$ and $\sigma \nsim - \sigma$ since $G$ is abelian, so it is trivial. In the second case the only entry is the Hermitian entry of $g$, and $N_{G}( \langle g\rangle ) = G = \langle g\rangle$, so it is trivial by Lemma~\ref{p1:Lemma:6.1}. Conversely, suppose all entries of $L$ are trivial. By Proposition~\ref{p1:Proposition:3.1} and $L \in S$, $L$ has an entry; by (iii) it has exactly one, and $|G| = 4k$ with $k$ odd. If $k > 1$, $G$ contains an element of odd prime order by Cauchy's theorem, whose odd entry is non-trivial. Hence $|G| = 4$.
\end{proof}

The lemma is a statement about finite groups containing a central involution $- 1$; \calcref{C21} checks it on all such groups of order at most 190.

\subsubsection{The lattices of (a)}\label{p1:sec:6.3}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.800pt,y=-0.800pt,every node/.style={font=\tiny,align=center,inner sep=2pt}]
\node[draw,minimum height=33.6pt,text width=76.8pt,anchor=north west] (rec) at (0.0,0.0) {$17\,736$ successful \\ full-group records};
\node[draw,minimum height=33.6pt,text width=76.8pt,anchor=north west] (ids) at (113.0,0.0) {$13\,396$ classes \\ shared exact identifiers};
\node[draw,minimum height=33.6pt,text width=76.8pt,anchor=north west] (inv) at (226.0,0.0) {$12\,585$ classes \\ + $8716$ inverse identifiers};
\node[draw,minimum height=33.6pt,text width=77.6pt,anchor=north west] (iso) at (339.0,0.0) {$12\,546$ classes \\ + 39 isometries among \\ the 66 unlabelled records};
\node[draw,minimum height=33.6pt,text width=105.6pt,anchor=north west] (exh) at (0.0,76.0) {\textbf{none is missing} \\ Lemma~\ref{p1:Lemma:6.3}(ii): the rows carry \\ the whole weight of every list};
\node[draw,minimum height=33.6pt,text width=108.8pt,anchor=north west] (ex) at (150.0,76.0) {$12\,519$ classes with an \\ identifier of an exact type: \\ distinct by Lemma~\ref{p1:Lemma:6.3}(i)};
\node[draw,minimum height=33.6pt,text width=105.6pt,anchor=north west] (un) at (304.0,76.0) {27 unlabelled lattices: \\ distinct by their \\ minimum-shell profiles};
\node[draw,very thick,minimum height=33.6pt,text width=204.8pt,anchor=north west] (res) at (110.0,152.0) {(a): $12\,546$ pairwise non-isometric lattices, \\ and every lattice of (a) is one of them};
\draw[-{Stealth[length=4pt]},black!70] (100.0,21.0) -- (113.0,21.0);
\draw[-{Stealth[length=4pt]},black!70] (213.0,21.0) -- (226.0,21.0);
\draw[-{Stealth[length=4pt]},black!70] (326.0,21.0) -- (339.0,21.0);
\draw[-{Stealth[length=4pt]},black!70] (369.3,42.0) -- (248.0,76.0);
\draw[-{Stealth[length=4pt]},black!70] (399.6,42.0) -- (385.6,76.0);
\draw[-{Stealth[length=4pt]},black!70] (349.1,42.0) -- (108.8,76.0);
\draw[-{Stealth[length=4pt]},black!70] (68.0,118.0) -- (149.0,152.0);
\draw[-{Stealth[length=4pt]},black!70] (220.0,118.0) -- (240.0,152.0);
\draw[-{Stealth[length=4pt]},black!70] (372.0,118.0) -- (331.0,152.0);
\end{tikzpicture}
\caption{How the records of \S\ref{p1:sec:6.3} become the lattices of (a). Top row: records are joined into identification classes by positive identifications only. Middle row: why different classes are different lattices (Lemma~\ref{p1:Lemma:6.3}(i) and the profiles), and why no lattice is missing (Lemma~\ref{p1:Lemma:6.3}(ii)).}\label{p1:fig:3}
\end{figure}

Every lattice of (a) has a non-trivial involution entry or an odd entry, and every such entry is a double coset in the lists of \S\ref{p1:sec:4} with $|\operatorname{Stab}(\varphi)| > 4$, or with $|\operatorname{Stab}(\varphi)| = 4$ and $\lbrack\varphi\rbrack = \left\lbrack \varphi^{- 1} \right\rbrack$, or of odd prime order. From entries of these lists (and, starting from their published descriptions (codes, Hermitian and quaternionic structures), from 26 of the 27 lattices of Appendix~\ref{p1:sec:A}; the remaining one, $\left\lbrack 4.L_{3}(4).2^{2} \right\rbrack_{32,2}$ of \cite{Neb98q} with $|\operatorname{Aut} L| = 2^{10}3^{2}5 \cdot 7$, is reached from an entry of type $(12,20)$) we construct lattices $L_{\varphi}$, compute $\operatorname{Aut} L$ with bliss and its conjugacy classes and centralizers with GAP, and list all entries of $L$ with their weights \calcref{C1}. We call the result of this computation for one constructed lattice, that is $|\operatorname{Aut} L|$, the conjugacy classes and centralizers and the rows of the entries of $L$ with their identifiers, a \emph{record}, and the record \emph{successful} if the computation finished and returned these data. Two constructed lattices are identified when they share an entry (the same double coset in the same list, including the partner class $\left\lbrack \varphi^{- 1} \right\rbrack$ for $F \cong K$); the 66 \emph{unlabelled} constructed records, none of whose computed entries received an exact identifier (their odd entries are of order 5, or of order 3 of the inexact types below) were grouped into 27 lattices by explicit isometries, checked in integers. This gives $12\,546$ lattices. For each of them:

\begin{itemize}
\item as an auxiliary check, the weights computed from all group elements add up to $1 - 2/|\operatorname{Aut} L|$;
\item every computed entry that can be matched with an entry of the lists of \S\ref{p1:sec:4} has the same $|C|$ and the same auxiliary assignment count $e$ computed inside the full group \cite{Aux} (no mismatch).

\end{itemize}
For the ten lattices with $|\operatorname{Aut} L| > 10^{7}$, all identified with known lattices or with each other by explicit isometries, the conjugacy classes of two of them ($\text{BW}_{32}$ and one code lattice, with $|\operatorname{Aut} L| = 2^{31}3^{5}5^{2}7 \cdot 17 \cdot 31$ and $2^{31}3^{5}5^{2}7$) were obtained from the structure of the group, not in a faithful permutation representation (Section~\ref{sec:groups} computes them directly, on the minimal vectors, and finds the same classes of involutions and of elements of odd prime order, with the same centralizer orders): with $E = O_{2}( \operatorname{Aut} L )$, the classes of $\operatorname{Aut} L$ are obtained from the classes of $\operatorname{Aut} L/E$ and, for a representative $tE$ of each, the orbits on the coset $tE$, under conjugation, of the preimage of the centralizer of $tE$ in $\operatorname{Aut} L/E$ \calcref{C1}.

For these two lattices the full group was also computed from their Gram matrices alone, with no supplied group order or generating set \calcref{C22}. The input Grams are exactly those used for the known representatives in this classification. The code lattice has order $91\,321\,742\,131\,200$ and $\text{BW}_{32}$ has order $48\,126\,558\,103\,142\,400$. Each is computed by the algorithm of \S\ref{p1:sec:7.1} as twice the orbit size of a minimal line $\pm x$ times the order of the stabilizer of $x$; every candidate image of the line is tested, so this is the order of the full group. The groups in which the conjugacy classes were computed \calcref{C1} have these orders, so they are the full automorphism groups. These full-group computations are separate from the structural conjugacy-class calculations above. The rerun uses the same algorithm as the earlier full-group calculations, not an independent mathematical method.

The positive identifications among the unlabelled records are preserved as 39 unimodular integer isometries \calcref{C23}. Each satisfies $T^{\mathsf{T}}G_{a}T = G_{b}$ and $|\det T| = 1$. The 27 resulting unlabelled lattices are pairwise non-isometric by the following invariant \calcref{C24}. Let $\overline{X} \subset L/2L$ be the image of the lines $\pm x$ of minimal vectors; the $73\,440$ images are distinct, which the program checks. For $v \neq 0$ let $c(v)$ be the number of unordered pairs $\{ a,b \} \subset \overline{X}$ of distinct elements with $a + b = v$, and attach to each $a \in \overline{X}$ the integers $s_{j}(a) = \sum_{b \in \overline{X},b \neq a}{c(a + b)}^{j}$, $j = 1,2,3$. An isometry of lattices induces a linear isomorphism of $L/2L$ that maps $\overline{X}$ onto $\overline{X}$, so the multiset of the triples $( s_{1},s_{2},s_{3} )(a)$ is an isometry invariant, and so is the triple chosen from it by least frequency and then lexicographic order. We call this triple the \emph{minimum-shell profile}. The profiles of the 27 lattices are pairwise different. Different profiles prove non-isometry; equal profiles are never used to infer an isometry.

As a second, independent reason, the unlabelled records are separated from all others by their \emph{full-group signature}: the order of $\operatorname{Aut} L$ together with the multiset, over the entries of $L$, of their kind, their type and the order of their centralizer, and for Hermitian entries also $|U|$ and $f$. These quantities are determined by $\operatorname{Aut} L$ and its conjugacy classes, so they are isometry invariants; no record with an exact identifier has the signature of an unlabelled record \calcref{C24}. Of the ten lattices with $|\operatorname{Aut} L| > 10^{7}$, nine are lattices of Appendix~\ref{p1:sec:A}, and 54 explicit isometries identify their records with them; the tenth, with $|\operatorname{Aut} L| = 2^{17}3^{4}5$, is not among the lattices of Appendix~\ref{p1:sec:A}, and 13 explicit isometries identify its records with each other; all 67 are checked in integers \calcref{C24}.

The identifications above are positive: two records are put together when they share an exact identifier (defined below), when their entries are the two classes $\lbrack\varphi\rbrack$, $\left\lbrack \varphi^{- 1} \right\rbrack$ of one involution entry with $F \cong K$ (\S\ref{p1:sec:4.1.2}; all $8716$ such inverse identifiers ($5005$ unordered pairs, $3711$ of them recorded in both directions; the certificate also lists the reverses of six of them) were recomputed \calcref{C24}), or by an explicit integer isometry \calcref{C23,C24}. Call the resulting classes of records \emph{identification classes}. Step by step, the $17\,736$ successful full-group records fall into $13\,396$ classes by shared exact identifiers, into $12\,585$ when the inverse identifiers are added, and into $12\,546$ by the 39 isometries among the 66 unlabelled records; the 67 isometries for the ten lattices with $|\operatorname{Aut} L| > 10^{7}$ join no further classes, they confirm identifications already made by identifiers \calcref{C24,C25}. Distinctness of different identification classes needs a separate argument, because not every computed entry receives an identifier.

The identifier of an entry row is \emph{exact} if it is the class of the entry in a list of \S\ref{p1:sec:4}. For involutions it is computed from the identified components and the canonical form of the gluing (\S\ref{p1:sec:7.2}); for four rows of type $(8,24)$ in groups of order above $10^{7}$ it was completed from the canonical key of type $(8,24)$ (\S\ref{p1:sec:7.2}), whose saved prefix matches a unique lattice $K$, and from the centralizer order. For odd prime order the components are identified and an identifier is attached only if exactly one extremal class of the list has those components and that $|\operatorname{Stab}(\varphi)|$; otherwise the row has none. A single candidate is the class of the entry by the completeness of the list, the identification of the components and the correctness of $|C(h)| = |\operatorname{Stab}(\varphi)|$. For each pair of components there is one ordered list, so the identifier of an involution row does not depend on whether $\sigma$ or $- \sigma$ represents the entry. A list type (a pair of components of an involution type, or a type $p - (z,f) - s$) is \emph{exact} if every row of that type in every successful full-group record has an exact identifier.

\begin{lemma}[distinctness and exhaustion]\label{p1:Lemma:6.3}
Assume that each successful record lists all conjugacy classes of the full automorphism group of its lattice, with their types and centralizer orders, and that its identifiers are exact as defined.

\begin{enumerate}[label=(\roman*)]
\item If some record of an identification class $\mathcal{I}_{1}$ has an identifier $x$ on a row of an exact type $T$, then the lattice of $\mathcal{I}_{1}$ is not isometric to the lattice of any other identification class.
\item Let $L_{1},\ldots,L_{t}$ be pairwise non-isometric lattices, one for each identification class. For a list $\ell$ of \S\ref{p1:sec:4.1}–\S\ref{p1:sec:4.2} (for $p \geq 5$, the lists of the types with the same $p$ and $f$ taken together) give an extremal class $X$ the weight $w(X) = 1/|\operatorname{Stab}(\varphi)|$, and give a row of type $\ell$ of some $L_{i}$, with element $h$, the weight $1/|C(h)|$, or $2/|C(h)|$ if $\ell$ is an involution list with $F \cong K$ and $h \nsim - h$. Let $T_{0}(\ell)$ be a set of trivial classes of $\ell$ (\S\ref{p1:sec:6.1}; empty for the lists of odd prime order, which have none) such that no class of $T_{0}(\ell)$, and for $F \cong K$ no partner $\left\lbrack \varphi^{- 1} \right\rbrack$ of one, is a class of an entry of any $L_{i}$. If for every $\ell$ the rows of type $\ell$ of $L_{1},\ldots,L_{t}$ have total weight $\sum w(X)$ over the extremal classes $X$ of $\ell$ not in $T_{0}(\ell)$, then every lattice of (a) is isometric to one of $L_{1},\ldots,L_{t}$.

\end{enumerate}
\end{lemma}

\emph{Strategy of the proof.} Part (i) transports an entry: an isometry of lattices carries an entry with an exact identifier to an entry with the same identifier, and records that share an identifier were put into one identification class. Part (ii) reads identity \eqref{p1:eq:4.1} backwards. Each row of the records is an entry: one class of a list of \S\ref{p1:sec:4}, or, for an involution list with $F \cong K$, the classes $\lbrack\varphi\rbrack$ and $\left\lbrack \varphi^{- 1} \right\rbrack$, which may be two. Distinct rows give disjoint sets of classes. If the rows already carry the whole weight of the list (less the trivial classes $T_{0}(\ell)$), no class is left over, so no lattice of (a) can be missing.

\begin{proof}
\emph{(i).} Let $\mathcal{I}_{2}$ be an identification class whose lattice is isometric to that of $\mathcal{I}_{1}$, and let $u$ be an isometry. It maps the entry of $x$ to an entry of the lattice of $\mathcal{I}_{2}$ of the same type $T$ and the same class in the list of \S\ref{p1:sec:4}, since isometric pairs have the same components and the same double coset (Proposition~\ref{p1:Proposition:4.1}). A record of $\mathcal{I}_{2}$ lists all entries of its full group, so it has a row for this entry; rows of odd prime order are indexed by conjugacy classes, so the transported class has its own row. As $T$ is exact, that row carries the identifier of its class, which is $x$, or for an involution type with $F \cong K$ possibly $x$ or the inverse class $x'$. Records sharing $x$ lie in one identification class, and $x$ and $x'$ are joined by an inverse identifier. Hence $\mathcal{I}_{2} = \mathcal{I}_{1}$.

\emph{(ii).} A row of type $\ell$ of $L_{i}$ with element $h$ gives the pair $( L_{i},h )$, which is extremal; by Proposition~\ref{p1:Proposition:4.1} and the completeness of $\ell$ (\S\ref{p1:sec:4}), its isometry class is an extremal class $X$ of $\ell$ with $|\operatorname{Stab}(\varphi)| = |C(h)|$. For an involution list with $F \cong K$ the row stands for the entry $\{ \lbrack h\rbrack,\lbrack - h\rbrack \}$, whose classes $\lbrack\varphi\rbrack$, $\left\lbrack \varphi^{- 1} \right\rbrack$ in $\ell$ coincide exactly when $h \sim - h$ (\S\ref{p1:sec:6.1}); in every case the weight of the row is the total weight of the classes of its entry. Distinct rows give disjoint sets of classes: two rows of one $L_{i}$ are distinct entries, and $( L_{i},h ) \cong ( L_{i},h' )$ only if $h'$ is conjugate to $h$ in $\operatorname{Aut} L_{i}$; rows of different $L_{i}$ have non-isometric lattices. Hence the rows of type $\ell$ have the total weight of the set $A(\ell)$ of classes of $\ell$ that are classes of entries of $L_{1},\ldots,L_{t}$, and $A(\ell)$ is disjoint from $T_{0}(\ell)$. By hypothesis $A(\ell)$ and the set of extremal classes not in $T_{0}(\ell)$ have the same total weight; as all weights are positive, they are equal. Now let $L$ be in (a). It has an odd entry or a non-trivial involution entry; a class of this entry lies in one of the lists of \S\ref{p1:sec:4.1}–\S\ref{p1:sec:4.2}, which cover all types that occur (\S\ref{p1:sec:3.3}), and is extremal, and it is not trivial, so it is not in $T_{0}(\ell)$. Hence it is the class of an entry of some $L_{i}$: for elements $h$ of $\operatorname{Aut} L$ and $h_{i}$ of $\operatorname{Aut} L_{i}$, $(L,h) \cong ( L_{i},h_{i} )$, so $L \cong L_{i}$.
\end{proof}

The exact types are all lists of involutions (including type $(8,24)$ after the completion just described) and the types $3 - (12,8) - 8$, $3 - (10,12) - 6$, $3 - (10,12) - 8$, $3 - (10,12) - 10$ and $3 - (9,14) - 7$. The types $3 - (9,14) - 9$ and $3 - (8,16) - 8$ have 401 and 50 rows with two to twelve candidates; the types $3 - (13,6) - 5$, $3 - (6,20) - 6$, $3 - (16,0) - 0$ and all types with $p \geq 5$ have no exact identifiers. Of the $12\,546$ identification classes, $12\,519$ contain a record with an identifier on a row of an exact type \calcref{C25}; by Lemma~\ref{p1:Lemma:6.3} each of them is distinct from every other class. The remaining 27 classes are exactly the unlabelled lattices above, which are pairwise distinct by their minimum-shell profiles. Hence the $12\,546$ lattices of (a) are pairwise non-isometric. By Lemma~\ref{p1:Lemma:6.3}(ii) they are all the lattices of (a): for every list, the rows of the $12\,546$ lattices, one record for each, have the total weight of the extremal classes of the list less the trivial classes that \S\ref{p1:sec:6.6} assigns to the group $C_2\times C_2$, and none of these is the identifier of a row \calcref{C25}. This holds for each of the 83 involution lists, for type $(8,24)$ and for the types of odd prime order, and is checked from the saved rows (\S\ref{p1:sec:7.4}). It covers also the types whose rows carry no identifier, and the entries that were never processed because their lattices had already been reached. The full-group signatures give a second reason why the unlabelled lattices differ from the others. The ambiguous rows cannot simply be ignored: for 297 of the 451 ambiguous order-3 rows some candidate lies in another identification class \calcref{C25}.

\subsubsection{The lattices with group $C_2\times C_2$}\label{p1:sec:6.4}

\begin{proposition}\label{p1:Proposition:6.4}
A lattice $L \in S$ lies in the set (b) if and only if it has a trivial involution entry and is not in (a). Then $\operatorname{Aut} L = \{ \pm 1, \pm \sigma \}$, and $L$ has exactly one entry.
\end{proposition}

\begin{proof}
If $L$ is in (b), it has an involution $\sigma \neq \pm 1$, and since $L$ is not in (a) its entry is trivial. Conversely a trivial involution entry gives an involution $\neq \pm 1$. By Lemma~\ref{p1:Lemma:6.2}(iii), $|\operatorname{Aut} L| = 4k$ with $k$ odd; since $L$ is not in (a), $\operatorname{Aut} L$ has no element of odd prime order, so $k = 1$ by Cauchy's theorem, and Lemma~\ref{p1:Lemma:6.2}(i) applies.
\end{proof}

\subsubsection{The lattices with a cyclic or generalized quaternion group}\label{p1:sec:6.5}
A finite 2-group with exactly one involution is cyclic or generalized quaternion $Q_{2^{n}} = \langle x,y:x^{2^{n - 1}} = 1,y^{2} = x^{2^{n - 2}},yxy^{- 1} = x^{- 1}\rangle$, $n \geq 3$. Indeed, such a group has no noncyclic abelian subgroup, since a noncyclic abelian 2-group contains $C_{2} \times C_{2}$ and hence three involutions; and a $p$-group without noncyclic abelian subgroups is cyclic or, for $p = 2$, generalized quaternion of order $2^{n}$, $n \geq 3$ \cite[Thm 5.4.10 (ii)]{Gor80}. For such $L$ every element $g \neq \pm 1$ has 2-power order $2^{a}$ with $g^{2^{a - 1}} = - 1$, so all entries of $L$ are Hermitian entries.

\begin{proposition}\label{p1:Proposition:6.5}
Let $L \in S$ have a Hermitian entry of order 4, $g^{2} = - 1$, which is not an entry of a lattice of (a).

\begin{enumerate}[label=(\roman*)]
\item If $g \nsim - g$, then $L$ is in (c), $\operatorname{Aut} L$ is cyclic, and $|\operatorname{Aut} L| = |U|$. This entry is the only Hermitian entry of order 4 of $L$.
\item If $g \sim - g$, then $L$ is in (c), $\operatorname{Aut} L \cong Q_{2^{n}}$, and $L$ has exactly three Hermitian entries of order 4, all with $g \sim - g$, with $|U| = 4,4,2^{n - 1}$.

\end{enumerate}
\end{proposition}

\begin{proof}
$L$ is not in (a) by assumption, and not in (b) since $C_{2} \times C_{2}$ has no element with $g^{2} = - 1$. So $L$ is in the set (c) of \S\ref{p1:sec:6.1}, and $G = \operatorname{Aut} L$ is cyclic or generalized quaternion. If $G = C_{2^{n}}$, its elements of order 4 are $\pm g$; $G$ is abelian, so $g \nsim - g$ and $\operatorname{U}  = G$. If $G = Q_{2^{n}}$, its elements of order 4 are $\pm x^{2^{n - 3}}$, conjugate under $y$, with centralizer $\langle x\rangle$ of order $2^{n - 1}$, and the elements $yx^{i}$, which form two conjugacy classes ($i$ even, $i$ odd), each closed under $yx^{i} \mapsto - yx^{i} = yx^{i + 2^{n - 2}}$, with centralizer $\langle yx^{i}\rangle$ of order 4. In particular every element of order 4 of $Q_{2^{n}}$ is conjugate to its negative, so $g \nsim - g$ forces $G$ to be cyclic. In both cases the claims follow.
\end{proof}

\subsubsection{Subtraction of the set (a) and the sets (b), (c)}\label{p1:sec:6.6}

\begin{lemma}[subtraction]\label{p1:Lemma:6.6}
Let $\mathcal{T}$ be the set formed from the extremal classes $\lbrack\varphi\rbrack$ of the lists of \S\ref{p1:sec:4.1} with $|\operatorname{Stab}(\varphi)| = 4$ and $\lbrack\varphi\rbrack \neq \left\lbrack \varphi^{- 1} \right\rbrack$, taking the class $\lbrack\varphi\rbrack$ if $F \nsim K$ (where $\lbrack\varphi\rbrack \neq \left\lbrack \varphi^{- 1} \right\rbrack$ holds automatically, the inverse lying in the list with the components interchanged) and the pair $\{ \lbrack\varphi\rbrack,\left\lbrack \varphi^{- 1} \right\rbrack \}$ if $F \cong K$; by Proposition~\ref{p1:Proposition:4.1}(iii) and \S\ref{p1:sec:4.1.2} these are exactly the trivial involution entries, and let $\mathcal{G}$ be the list of Proposition~\ref{p1:Proposition:4.6}. Assume:

\begin{enumerate}[label=(H\arabic*)]
\item the lists of \S\ref{p1:sec:4.1}–\S\ref{p1:sec:4.2} and $\mathcal{G}$ are complete, the classes of $\mathcal{G}$ are pairwise distinct up to isometry and complex conjugation, and for each class $X \in \mathcal{G}$ the order $|U(X)|$ and the value $f(X)$ are correct;
\item $L_{1},\ldots,L_{t}$ are pairwise non-isometric lattices of (a) and every lattice of (a) is isometric to one of them (\S\ref{p1:sec:6.3}, Lemma~\ref{p1:Lemma:6.3}(i) and (ii));
\item for each $i$, the trivial involution entry of $L_{i}$, if any, is identified with its element of $\mathcal{T}$, and every Hermitian entry of order 4 of $L_{i}$ is identified with its class in $\mathcal{G}$; here the entries are those of the full group $\operatorname{Aut} L_{i}$.

\end{enumerate}
Let $\mathcal{T}_{\text{gen }} \subset \mathcal{T}$ and $\mathcal{G}_{\text{gen }} \subset \mathcal{G}$ be the sets so identified. Then:

\begin{enumerate}[label=(\roman*)]
\item $L \mapsto$ (its unique entry) is a bijection from the set of lattices with $\Aut L\cong C_2\times C_2$ onto $\mathcal{T} \smallsetminus \mathcal{T}_{\text{gen}}$, and $|\operatorname{Aut} L| = 4$ for these lattices;
\item $L \mapsto$ (its Hermitian entry of order 4) is a bijection from the lattices with a cyclic $2$-group of order at least $4$ onto $\{ X \in \mathcal{G} \smallsetminus \mathcal{G}_{\text{gen }}:f(X) = 2 \}$, and $|\operatorname{Aut} L| = |U(X)|$;
\item the relation ``same underlying lattice'' partitions $\{ X \in \mathcal{G} \smallsetminus \mathcal{G}_{\text{gen }}:f(X) = 1 \}$ into sets of three; these sets correspond bijectively to the lattices with a generalized quaternion group, and for a set with largest $|U| = 2^{n - 1}$ the group is $Q_{2^{n}}$.

\end{enumerate}
In particular $S$ is the disjoint union of $\{ L_{1},\ldots,L_{t} \}$ and the lattices described in (i)–(iii).
\end{lemma}

\emph{Strategy of the proof.} The lists of \S\ref{p1:sec:4} contain every trivial involution entry and every Hermitian entry of order 4, of every lattice. The entries that belong to lattices of (a) are known from the records of \S\ref{p1:sec:6.3}. The remaining entries belong to lattices not in (a), and the finite-group results say how many entries each of these lattices has: one for $C_{2} \times C_{2}$ (Proposition~\ref{p1:Proposition:6.4}) and for a cyclic group, three for a quaternion group (Proposition~\ref{p1:Proposition:6.5}). So counting the remaining entries counts these lattices.

\begin{proof}
\emph{(i).} Let $\tau \in \mathcal{T}$ with underlying lattice $L$. If $L$ is in (a), then $L \cong L_{i}$ for some $i$ by (H2), and $\tau$ is a trivial involution entry of $L_{i}$. By Lemma~\ref{p1:Lemma:6.2}(iii), $L_{i}$ has at most one, so $\tau \in \mathcal{T}_{\text{gen}}$ by (H3). Conversely, an element of $\mathcal{T}_{\text{gen}}$ has underlying lattice $L_{i}$. Hence $\mathcal{T} \smallsetminus \mathcal{T}_{\text{gen}}$ consists of the trivial involution entries of lattices not in (a), and these lattices have $\Aut L\cong C_2\times C_2$ by Proposition~\ref{p1:Proposition:6.4}. Every $L$ with $\Aut L\cong C_2\times C_2$ has a trivial involution entry by Proposition~\ref{p1:Proposition:6.4}, and it occurs in $\mathcal{T}$ by the completeness in (H1). Distinct elements of $\mathcal{T}$ are distinct entries by Proposition~\ref{p1:Proposition:4.1}(ii) and \S\ref{p1:sec:4.1.2}. Since $L$ has exactly one entry by Proposition~\ref{p1:Proposition:6.4}, two distinct elements of $\mathcal{T} \smallsetminus \mathcal{T}_{\text{gen}}$ have non-isometric lattices.

\emph{(ii) and (iii).} Let $X \in \mathcal{G}$ be the class of $(L, \pm g)$. As in (i), $X \in \mathcal{G}_{\text{gen}}$ if and only if $L$ is in (a); here the identification in (H3) gives $X$ itself because the classes of $\mathcal{G}$ are distinct by (H1). If not, then $L$ is in (c) by Proposition~\ref{p1:Proposition:6.5}. By \S\ref{p1:sec:2.4}, $f(X) = 1$ exactly when $g$ is conjugate to $- g$ in $\operatorname{Aut} L$. Every $L$ with a cyclic or generalized quaternion $2$-group occurs: $\operatorname{Aut} L$ is a 2-group of order greater than 2 (as $L \in S$) whose only involution is $- 1$, so it contains $g$ with $g^{2} = - 1$, whose class lies in $\mathcal{G}$ by (H1). If $f(X) = 2$, Proposition~\ref{p1:Proposition:6.5}(i) shows that $X$ is the only Hermitian entry of order 4 of $L$ and that $|\operatorname{Aut} L| = |U(X)|$; this gives (ii). If $f(X) = 1$, Proposition~\ref{p1:Proposition:6.5}(ii) shows that $L$ has exactly three such entries, all with $f = 1$, and that their unitary groups have orders $4,4,2^{n - 1}$ with $\operatorname{Aut} L \cong Q_{2^{n}}$. Distinct lattices have disjoint sets of entries, which gives (iii). The last statement follows from the definitions of the three parts and Proposition~\ref{p1:Proposition:3.1}.
\end{proof}

The hypotheses (H2) and (H3) are where the computations of \S\ref{p1:sec:6.3} enter. For Hermitian entries, (H3) is met through the invariance of the keys (Lemma~\ref{p1:Lemma:7.2}) and the common key function of \S\ref{p1:sec:7.2}; for an involution entry with $F \cong K$, through the identifier of one of $\lbrack\varphi\rbrack$, $\left\lbrack \varphi^{- 1} \right\rbrack$ and the recomputed table of $8716$ inverse identifiers \calcref{C28,C24}. Hypothesis (H3) requires the entries of the \emph{full} group: an entry missing from the computed list of some $L_{i}$ would leave its class in $\mathcal{T} \smallsetminus \mathcal{T}_{\text{gen}}$ or $\mathcal{G} \smallsetminus \mathcal{G}_{\text{gen}}$, and $L_{i}$ would be counted twice; a wrong identification would remove the class of a different lattice. By Lemma~\ref{p1:Lemma:6.2}(iii), only representatives with $|\operatorname{Aut} L_{i}| \equiv 4\:( \operatorname{mod}8 )$ can have a trivial involution entry. No odd entry and no identifier of an odd entry is used here. In the saved full-group records, every involution type is exact in the sense of \S\ref{p1:sec:6.3} \calcref{C25}, so every trivial involution entry has an exact pair identifier; no record has two trivial involution entries, and no record with a trivial involution entry has a group order not congruent to 4 modulo 8; every Hermitian entry of order 4 has a key, and all $11\,545$ distinct keys of these $16\,163$ entries belong to the list of Proposition~\ref{p1:Proposition:4.6}, with the same $|U|$ and $f$ \calcref{C29}. The four involution entries of type $(8,24)$ whose identifiers were completed from the canonical key of type $(8,24)$ (\S\S\ref{p1:sec:6.3}, \ref{p1:sec:7.2}) belong to lattices with $|\operatorname{Aut} L| > 10^{7}$; they are non-trivial and do not enter $\mathcal{T}_{\text{gen}}$ in any case. These record checks confirm the bookkeeping of (H3); that each record lists all conjugacy classes of the full group is the software assumption of Table~\ref{p1:tab:10} on bliss and GAP.

\textbf{Counting the two parts.} A lattice of (a) can also have a trivial involution entry; then $|\operatorname{Aut} L| = 4k$ with $k > 1$ odd by Lemma~\ref{p1:Lemma:6.2}(iii), so it has an odd entry, and the computation of \S\ref{p1:sec:6.3} lists that trivial entry among its entries. We say that the double cosets so listed are \emph{met by (a)}. Hence, by Lemma~\ref{p1:Lemma:6.6}(i), the set of lattices with $\Aut L\cong C_2\times C_2$ is in bijection with the double cosets not met by (a) with $|\operatorname{Stab}(\varphi)| = 4$ and $\lbrack\varphi\rbrack \neq \left\lbrack \varphi^{- 1} \right\rbrack$, except that for $F \cong K$ the two classes $\lbrack\varphi\rbrack$, $\left\lbrack \varphi^{- 1} \right\rbrack$ of one entry give one lattice. Counting them gives $67\,284$ \calcref{C26,C28}; for the pair with $s = 16$, $\delta = 1$, for instance, $33\,006$ classes not met by (a) give $16\,503$ lattices.

The Hermitian entries of order 4 of all lattices in $\mathcal{L}$ are the $76\,742$ classes of Proposition~\ref{p1:Proposition:4.6}. Removing those that are entries of lattices of (a) leaves $65\,197$ classes, which Lemma~\ref{p1:Lemma:6.6}(ii)–(iii) describes. By Proposition~\ref{p1:Proposition:6.5}(i), the $62\,650$ classes with $g \nsim - g$ are the lattices with a cyclic $2$-group of order at least $4$, with $|\operatorname{Aut} L| = |U| = 4,8,16$ for $62\,468$, $175$, $7$ of them. The values of $|U| = |C(g)|$ are those of the enumeration of Proposition~\ref{p1:Proposition:4.6}, where for the $62\,468$ classes with $|U| = 4$ the canonical form is discrete, which forces $\operatorname{U}  = \langle g\rangle$, and for the $182$ classes with $|U| \geq 8$ they come from a backtrack search and were all confirmed with bliss. The remaining $2547$ classes, with $g \sim - g$, fall into $849$ triples with equal isometry invariants, and each triple was shown to be a single lattice by two explicit isometries checked in integers \calcref{C27,C28}. By Proposition~\ref{p1:Proposition:6.5}(ii), the patterns of $|U|$ in the triples, $(4,4,4)$, $(4,4,8)$, $(4,4,16)$, $(4,4,32)$, occurring $793$, $48$, $6$, $2$ times, give the quaternion groups of orders $8$, $16$, $32$, $64$. The saved triples form an exact partition of these 2547 Gaussian classes. Different triples cannot represent the same integer lattice, since Proposition~\ref{p1:Proposition:6.5} gives exactly three Gaussian entries for each quaternion lattice and Proposition~\ref{p1:Proposition:4.6} makes the entries distinct. This proves Table~\ref{p1:tab:8}.

{\small
\begin{longtable}{lrrrl}
\caption{The lattices with a cyclic or generalized quaternion $2$-group (Theorem~\ref{thm:nontrivial}).}\label{p1:tab:8}\\
\toprule
\textrm{$\operatorname{Aut} L$} & \textrm{lattices} & \textrm{$1 - 2/|\operatorname{Aut} L|$} & \textrm{total} & \textrm{entries of order 4} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{$\operatorname{Aut} L$} & \textrm{lattices} & \textrm{$1 - 2/|\operatorname{Aut} L|$} & \textrm{total} & \textrm{entries of order 4} \\
\midrule
\endhead
$C_{4}$ & $62\,468$ & $1/2$ & $31\,234$ & 1 \\
$C_{8}$ & $175$ & $3/4$ & $525/4$ & 1 \\
$C_{16}$ & $7$ & $7/8$ & $49/8$ & 1 \\
$Q_{8}$ & $793$ & $3/4$ & $2379/4$ & 3 \\
$Q_{16}$ & $48$ & $7/8$ & $42$ & 3 \\
$Q_{32}$ & $6$ & $15/16$ & $45/8$ & 3 \\
$Q_{64}$ & $2$ & $31/32$ & $31/16$ & 3 \\
\textbf{total} & \textbf{$63\,499$} &  & \textbf{$512251/16$} &  \\
\bottomrule
\end{longtable}
}

\begin{example}[one lattice of each kind]

\begin{itemize}
\item \lbl{32.4.12.8.101} has $\Aut L\cong C_2\times C_2$. Its only entry is an involution entry for the pair of components $\sqrt{2}( D_{8}^{2} )^{+}$, $\sqrt{2}( D_{8}^{2} )^{+}$ ($s = 16$, $\delta = 1$, the last row of Table~\ref{p1:tab:6}). The entry consists of two classes $\lbrack\varphi\rbrack \neq \left\lbrack \varphi^{- 1} \right\rbrack$ of that list, both with $|\operatorname{Stab}(\varphi)| = 4$, and neither is met by (a). By Lemma~\ref{p1:Lemma:6.6}(i) the two classes give one lattice, with $\operatorname{Aut} L = \{ \pm 1, \pm \sigma \}$; they are the pairs $(L,\sigma)$ and $(L, - \sigma)$. The lattice contributes $1 - 2/4 = 1/2$ to \eqref{p1:eq:5.1}.
\item \lbl{32.4.14.5.291} has $\operatorname{Aut} L \cong C_{4}$. Its only entry is one Gaussian class of Proposition~\ref{p1:Proposition:4.6}, with $f = 2$ and $|U| = 4$. By Lemma~\ref{p1:Lemma:6.6}(ii), $\operatorname{Aut} L = \langle g\rangle$.
\item \lbl{32.8.12.22.7} has $\operatorname{Aut} L \cong Q_{8}$. It has three Gaussian classes, each with $f = 1$ and $|U| = 4$: the pattern $(4,4,4)$ of \S\ref{p1:sec:6.6}. By Lemma~\ref{p1:Lemma:6.6}(iii) they are one lattice with group $Q_{8}$, and the three classes are its three subgroups of order 4.

\end{itemize}
\end{example}

\subsubsection{The total from the classified lattices}\label{p1:sec:6.7}

The three parts proved complete in \S\S\ref{p1:sec:6.3}--\ref{p1:sec:6.5} are disjoint and exhaust $S$. Consequently the correction in \eqref{p1:eq:5.1} is obtained by adding $1 - 2/|\operatorname{Aut} L|$ over their representatives. Each lattice with $\Aut L\cong C_2\times C_2$ contributes $1/2$ (its group has order 4); the cyclic and quaternionic contributions use Table~\ref{p1:tab:8}, and the general part uses the full-group orders of \S\ref{p1:sec:6.3}.

The aggregation \calcref{C13} computes this correction directly from the classified rows, with no expected total as its pass condition; Appendix~\ref{app:count} uses it. The thirteen-term sum of \cite{Aux} (check~\ref{K-aux}) shares the component lists, so agreement with it is a consistency check, not an independent proof of completeness. Because it uses no full automorphism group of dimension 32, it checks rows 10 and 11 of Table~\ref{p1:tab:7} by a different arithmetic route (\S\ref{p1:sec:5.2}); it does not test the shared component and gluing lists.

For the general-part calculation, every classified general-part row is linked to an original successful full-group record with the same group order \calcref{C13}. That the entries which were not processed, because their lattices had already been reached from other entries, are entries of these lattices is Lemma~\ref{p1:Lemma:6.3}(ii), for all types, including those without identifiers. These provenance checks do not establish that the original lists of pairs are exhaustive. The completeness arguments of \S\ref{p1:sec:4} and Lemma~\ref{p1:Lemma:6.3} remain necessary.

\subsubsection{The distribution of $|\operatorname{Aut} L|$}\label{p1:sec:6.8}
Table~\ref{p1:tab:9} gives the distribution of $|\operatorname{Aut} L|$ over $\mathcal{L}$. For the $12\,546$ lattices of (a) it lists the orders computed with bliss (\S\ref{p1:sec:6.3}, Table~\ref{p1:tab:10}); the $67\,284$ lattices with $\Aut L\cong C_2\times C_2$ have $|\operatorname{Aut} L| = 4$, those with a cyclic or generalized quaternion $2$-group are in Table~\ref{p1:tab:8}, and the remaining $10\,900\,939$ lattices have $\operatorname{Aut} L = \{ \pm 1 \}$ (Corollary~\ref{cor:trivial}). The column of numbers sums to $|S| = 143329$ without the first row and to $N$ with it, and the orders satisfy \eqref{p1:eq:5.1} as an equality of fractions \calcref{C31,C30}. In (a), $104$ distinct orders occur. The most frequent are $8$ ($7055$ lattices), $6$ ($2308$) and $16$ ($1233$); the largest is $|\operatorname{Aut} \text{ BW}_{32}|$.

The group of each lattice of (a) was also identified \calcref{C30}. The generators are checked in integers to be automorphisms, and the conjugacy classes, with their sizes summing to $|\operatorname{Aut} L|$, were computed with GAP. For $|\operatorname{Aut} L| \leq 10^{7}$, that is, for all but ten lattices of (a), the group was identified as follows. For $12\,447$ lattices it was identified by its number in the Small Groups Library of GAP, with $365$ distinct groups; the most frequent are $C_{4} \times C_{2}$ ($3737$ lattices), $C_{2}^{3}$ ($2495$), $C_{6}$ ($2308$) and $D_{8}$ ($823$). For $80$ lattices it was described by the structure description of GAP (a description, not a proof of isomorphism), and for the remaining nine only by the orders of a chief series. Each of the $12\,536$ groups was also given by a presentation. Its relations were checked on the generators, and the order of the finitely presented group was computed and equals $|\operatorname{Aut} L|$. For nine groups of order above $10^{5}$ the identification run did not count this order; it was counted afterwards, by coset enumeration along a chain of point stabilizers in a permutation representation of small degree, with Reidemeister–Schreier presentations of the stabilizers \calcref{C30}. None of these identifications is used in Theorems~\ref{thm:classification} and~\ref{thm:nontrivial}.

{\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{longtable}{rrrrrrrr}
\caption{The number of $L \in \mathcal{L}$ with a given $|\operatorname{Aut} L|$, read down the columns. Only the orders $4,8,16,32,64$ receive lattices with $\Aut L\cong C_2\times C_2$ or with a cyclic or generalized quaternion $2$-group (Table~\ref{p1:tab:8}); all others except 2 (the lattices outside $S$) are orders of lattices of (a) \calcref{C30}.}\label{p1:tab:9}\\
\toprule
$|\Aut L|$ & \textrm{lattices} & $|\Aut L|$ & \textrm{lattices} & $|\Aut L|$ & \textrm{lattices} & $|\Aut L|$ & \textrm{lattices} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
$|\Aut L|$ & \textrm{lattices} & $|\Aut L|$ & \textrm{lattices} & $|\Aut L|$ & \textrm{lattices} & $|\Aut L|$ & \textrm{lattices} \\
\midrule
\endhead
$2$ & $10\,900\,939$ & $240$ & $3$ & $3072$ & $5$ & $62\,208$ & $1$ \\
$4$ & $129\,752$ & $256$ & $27$ & $4032$ & $1$ & $65\,536$ & $1$ \\
$6$ & $2308$ & $288$ & $19$ & $4096$ & $1$ & $196\,608$ & $2$ \\
$8$ & $8023$ & $320$ & $2$ & $4608$ & $2$ & $207\,360$ & $1$ \\
$10$ & $6$ & $324$ & $1$ & $4896$ & $1$ & $245\,760$ & $1$ \\
$12$ & $674$ & $384$ & $21$ & $5184$ & $1$ & $262\,144$ & $1$ \\
$16$ & $1288$ & $432$ & $2$ & $5760$ & $2$ & $294\,912$ & $1$ \\
$18$ & $4$ & $480$ & $5$ & $6144$ & $2$ & $322\,560$ & $1$ \\
$20$ & $13$ & $512$ & $12$ & $7680$ & $2$ & $368\,640$ & $1$ \\
$24$ & $272$ & $576$ & $3$ & $8192$ & $1$ & $393\,216$ & $1$ \\
$32$ & $290$ & $672$ & $1$ & $9216$ & $3$ & $589\,824$ & $1$ \\
$36$ & $17$ & $768$ & $10$ & $10\,240$ & $1$ & $839\,808$ & $1$ \\
$40$ & $23$ & $800$ & $1$ & $10\,368$ & $1$ & $1\,179\,648$ & $1$ \\
$48$ & $163$ & $864$ & $1$ & $11\,520$ & $1$ & $1\,548\,288$ & $1$ \\
$54$ & $2$ & $896$ & $1$ & $12\,288$ & $1$ & $2\,073\,600$ & $1$ \\
$64$ & $112$ & $960$ & $2$ & $15\,360$ & $1$ & $26\,542\,080$ & $1$ \\
$72$ & $17$ & $1024$ & $7$ & $16\,128$ & $1$ & $44\,040\,192$ & $1$ \\
$80$ & $5$ & $1152$ & $5$ & $16\,384$ & $1$ & $53\,084\,160$ & $1$ \\
$96$ & $39$ & $1440$ & $2$ & $17\,280$ & $1$ & $74\,317\,824$ & $1$ \\
$108$ & $2$ & $1536$ & $6$ & $18\,432$ & $1$ & $975\,175\,680$ & $1$ \\
$120$ & $8$ & $1728$ & $2$ & $19\,584$ & $1$ & $1\,244\,160\,000$ & $1$ \\
$128$ & $61$ & $1920$ & $1$ & $20\,736$ & $1$ & $1\,509\,949\,440$ & $1$ \\
$144$ & $11$ & $2016$ & $1$ & $23\,328$ & $1$ & $16\,911\,433\,728$ & $1$ \\
$160$ & $3$ & $2048$ & $5$ & $24\,000$ & $1$ & $91\,321\,742\,131\,200$ & $1$ \\
$192$ & $23$ & $2304$ & $2$ & $27\,648$ & $2$ & $48\,126\,558\,103\,142\,400$ & $1$ \\
$216$ & $4$ & $2592$ & $1$ & $51\,840$ & $1$ &  &  \\
$224$ & $1$ & $2880$ & $1$ & $58\,752$ & $1$ &  &  \\
\bottomrule
\end{longtable}
}

\section{Component lists}\label{p1:sec:B}\label{p1:appB}

\S\ref{p1:sec:B.1} lists the quadruples excluded in Proposition~\ref{p1:Proposition:3.3}. \S\ref{p1:sec:B.2} proves that the components of the involution types of ranks 8 to 20 are reached by chains of index-2 overlattices, which makes their enumeration complete. \S\ref{p1:sec:B.3} reduces the type $(8,24)$ to three Niemeier lattices and proves the list of $14\,482$ lattices complete. \S\ref{p1:sec:B.4} treats the components of the types of odd prime order.

\subsection{Excluded types of odd prime order}\label{p1:sec:B.1}

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.732\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.188\linewidth}}
\caption{The 74 quadruples $p - (z,f) - s$ excluded in the proof of Proposition~\ref{p1:Proposition:3.3}, with the reason. The density exclusions are grouped by $p$ \calcref{C2}.}\label{p1:tab:B1}\\
\toprule
\textrm{type} & \textrm{reason} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{type} & \textrm{reason} \\
\midrule
\endhead
$3 - (2,28) - 0$ & no genus \\
$3 - (6,20) - 0$ & no genus \\
$3 - (7,18) - 5$ & no rootless $U$ \\
$3 - (7,18) - 7$ & no rootless $U$ \\
$3 - (8,16) - 6$ & linear programming \\
$3 - (9,14) - 5$ & linear programming \\
$3 - (10,12) - 0$ & no genus \\
$3 - (11,10) - 7$ & linear programming \\
$3 - (11,10) - 9$ & linear programming \\
$3 - (12,8) - 6$ & linear programming \\
$3 - (14,4) - 0$ & no genus \\
$3 - (14,4) - 4$ & no genus \\
$7 - (2,20) - 0$ & no genus \\
$7 - (3,14) - 3$ & linear programming \\
$11 - (2,12) - 0$ & no genus \\
$p = 3$: $(1,30) - 1$, $(2,28) - 2$, $(3,26) - 1$, $(3,26) - 3$, $(4,24) - 0$, $(4,24) - 2$, $(4,24) - 4$, $(5,22) - 1$, $(5,22) - 3$, $(5,22) - 5$, $(6,20) - 2$, $(6,20) - 4$, $(7,18) - 1$, $(7,18) - 3$, $(8,16) - 0$, $(8,16) - 2$, $(8,16) - 4$, $(9,14) - 1$, $(9,14) - 3$, $(10,12) - 2$, $(10,12) - 4$, $(11,10) - 1$, $(11,10) - 3$, $(11,10) - 5$, $(12,8) - 0$, $(12,8) - 2$, $(12,8) - 4$, $(13,6) - 1$, $(13,6) - 3$, $(14,4) - 2$, $(15,2) - 1$ & density \\
$p = 5$: $(1,28) - 1$, $(2,24) - 0$, $(2,24) - 2$, $(3,20) - 1$, $(3,20) - 3$, $(4,16) - 0$, $(4,16) - 2$, $(5,12) - 1$, $(5,12) - 3$, $(6,8) - 0$, $(6,8) - 2$, $(7,4) - 1$ & density \\
$p = 7$: $(1,26) - 1$, $(2,20) - 2$, $(3,14) - 1$, $(4,8) - 0$, $(4,8) - 2$, $(5,2) - 1$ & density \\
$p = 11$: $(1,22) - 1$, $(2,12) - 2$, $(3,2) - 1$ & density \\
$p = 13$: $(1,20) - 1$, $(2,8) - 0$, $(2,8) - 2$ & density \\
$p = 17$: $(1,16) - 1$ & density \\
$p = 19$: $(1,14) - 1$ & density \\
$p = 23$: $(1,10) - 1$ & density \\
$p = 29$: $(1,4) - 1$ & density \\
\bottomrule
\end{longtable}
}

\subsubsection{Exact exclusion of the six remaining types}\label{p1:sec:B.1.1}

The six types excluded by linear programming in Table~\ref{p1:tab:B1} can be checked by finite rational certificates. Here we specify the lattice-to-linear-system step and the bases used in that calculation \calcref{C3}.

\textbf{One coset.} Let $X$ have minimum at least 4. Distinct vectors $v_{1},\ldots,v_{r}$ of norm $\alpha$, $0 < \alpha < 2$, in the same coset of $X^{\#}/X$ satisfy $( v_{i},v_{j} ) \leq \alpha - 2$. Hence

\[
0 \leq \left\| {\sum_{i}v_{i}} \right\|^{2} \leq r\alpha + r(r - 1)(\alpha - 2) = r( 2 - r(2 - \alpha) ).
\]

There are therefore at most $m(\alpha) = \left\lfloor {2/(2 - \alpha)} \right\rfloor = 1 + \left\lfloor {\alpha/(2 - \alpha)} \right\rfloor$ such vectors. For $\alpha < 1$ the bound is 1. Vectors are counted with both signs.

\textbf{Gluing inequality.} Write $N(j)$ for the number of discriminant classes of $F$ of value $2j/p$ modulo $2{\mathbb{Z}}$, and $c_{F}(j),c_{Z}(j)$ for the coefficients of $q^{j}$ in the theta series of $\sqrt{p}F^{\#}$ and $\sqrt{p}Z^{\#}$. For $1 \leq j < p$,

\begin{equation}\label{p1:eq:B.LP1}
c_{F}(j)/m(2j/p) + c_{Z}(p - j)/m(2 - 2j/p) \leq N(j).
\end{equation}

Indeed the classes containing the first kind of vector and the inverse images of the classes containing the second kind are disjoint: otherwise their gluing would give a root. The coset bound applied to each set proves the inequality.

\textbf{The spaces and Fricke action.} For an even $p$-elementary lattice $X$ of rank $n = 2k$ and determinant $p^{s}$, put $\theta_{X}(\tau) = \sum_{x}e^{\pi i\tau(x,x)}$. The lattice $\sqrt{p}X^{\#}$ is even: $p(x,x)$ is integral and $p^{2}(x,x)$ is even. The theta series lies in $M_{k}( \Gamma_{0}(p),\chi )$ with $\chi(a) = ( ( - 1)^{k}p^{s}/a )$ \cite[Thm 2.1]{BV01}. Our Fricke convention is

\[
( f|W_{p} )(\tau) = p^{k/2}(p\tau)^{- k}f( - 1/(p\tau) ).
\]

Poisson summation gives $\theta_{X}|W_{p} = i^{- k}p^{(k - s)/2}\theta_{\sqrt{p}X^{\#}}$. The matrix in \cite[Prop. 3.1]{BV01} is the negative of this convention, accounting for its phase $i^{k}$. Thus a basis element coming from determinant $p^{s_{i}}$ has normalized dual component $p^{( s - s_{i} )/2}\theta_{\sqrt{p}X_{i}^{\#}}$. The exponent is integral since $s_{i} \equiv s$ modulo 2.

The following bases have the stated dimension. Their 64-coefficient matrices have full rank over $\mathbb{Q}$. Since every listed theta belongs to the specified space and the rank equals its dimension, they span that space; no converse inference from a truncated identity is used. Dimensions are computed with SageMath; the theta coefficients use PARI enumeration and the specified code. These are explicit computation assumptions.

{\small
\begin{longtable}{llll>{\raggedright\arraybackslash\hspace{0pt}}p{0.460\linewidth}}
\toprule
\textrm{$p$} & \textrm{rank} & \textrm{$s$} & \textrm{dimension} & \textrm{basis of component theta series; determinant exponent} \\
\midrule
\endhead
3 & 8 & 6 & 2 & $A_{2} \perp \sqrt{3}E_{6}^{\#}$ ($s_{i} = 6$); $A_{2} \perp E_{6}$ ($s_{i} = 2$) \\
3 & 10 & 7 & 2 & $( A_{2} )^{2} \perp \sqrt{3}E_{6}^{\#}$ ($s_{i} = 7$); $( A_{2} )^{2} \perp E_{6}$ ($s_{i} = 3$) \\
3 & 10 & 9 & 2 & $( A_{2} )^{2} \perp \sqrt{3}E_{6}^{\#}$ ($s_{i} = 7$); $( A_{2} )^{2} \perp E_{6}$ ($s_{i} = 3$) \\
3 & 14 & 5 & 3 & $A_{2} \perp ( \sqrt{3}E_{6}^{\#} )^{2}$ ($s_{i} = 11$); $A_{2} \perp E_{6} \perp \sqrt{3}E_{6}^{\#}$ ($s_{i} = 7$); $A_{2} \perp ( E_{6} )^{2}$ ($s_{i} = 3$) \\
3 & 16 & 6 & 3 & $( A_{2} )^{2} \perp ( \sqrt{3}E_{6}^{\#} )^{2}$ ($s_{i} = 12$); $( A_{2} )^{2} \perp E_{6} \perp \sqrt{3}E_{6}^{\#}$ ($s_{i} = 8$); $( A_{2} )^{2} \perp ( E_{6} )^{2}$ ($s_{i} = 4$) \\
3 & 18 & 5 & 4 & $( \sqrt{3}E_{6}^{\#} )^{3}$ ($s_{i} = 15$); $E_{6} \perp ( \sqrt{3}E_{6}^{\#} )^{2}$ ($s_{i} = 11$); $( E_{6} )^{2} \perp \sqrt{3}E_{6}^{\#}$ ($s_{i} = 7$); $( E_{6} )^{3}$ ($s_{i} = 3$) \\
3 & 22 & 7 & 4 & $( A_{2} )^{2} \perp ( \sqrt{3}E_{6}^{\#} )^{3}$ ($s_{i} = 17$); $( A_{2} )^{2} \perp E_{6} \perp ( \sqrt{3}E_{6}^{\#} )^{2}$ ($s_{i} = 13$); $( A_{2} )^{2} \perp ( E_{6} )^{2} \perp \sqrt{3}E_{6}^{\#}$ ($s_{i} = 9$); $( A_{2} )^{2} \perp ( E_{6} )^{3}$ ($s_{i} = 5$) \\
3 & 22 & 9 & 4 & $( A_{2} )^{2} \perp ( \sqrt{3}E_{6}^{\#} )^{3}$ ($s_{i} = 17$); $( A_{2} )^{2} \perp E_{6} \perp ( \sqrt{3}E_{6}^{\#} )^{2}$ ($s_{i} = 13$); $( A_{2} )^{2} \perp ( E_{6} )^{2} \perp \sqrt{3}E_{6}^{\#}$ ($s_{i} = 9$); $( A_{2} )^{2} \perp ( E_{6} )^{3}$ ($s_{i} = 5$) \\
3 & 24 & 6 & 5 & $( \sqrt{3}E_{6}^{\#} )^{4}$ ($s_{i} = 20$); $E_{6} \perp ( \sqrt{3}E_{6}^{\#} )^{3}$ ($s_{i} = 16$); $( E_{6} )^{2} \perp ( \sqrt{3}E_{6}^{\#} )^{2}$ ($s_{i} = 12$); $( E_{6} )^{3} \perp \sqrt{3}E_{6}^{\#}$ ($s_{i} = 8$); $( E_{6} )^{4}$ ($s_{i} = 4$) \\
7 & 14 & 3 & 5 & $( Q_{7} )^{7}$ ($s_{i} = 7$); $\sqrt{7}A_{6}^{\#} \perp ( Q_{7} )^{4}$ ($s_{i} = 9$); $( \sqrt{7}A_{6}^{\#} )^{2} \perp Q_{7}$ ($s_{i} = 11$); $A_{6} \perp ( Q_{7} )^{4}$ ($s_{i} = 5$); $A_{6} \perp \sqrt{7}A_{6}^{\#} \perp Q_{7}$ ($s_{i} = 7$) \\
7 & 18 & 3 & 7 & $( Q_{7} )^{9}$ ($s_{i} = 9$); $\sqrt{7}A_{6}^{\#} \perp ( Q_{7} )^{6}$ ($s_{i} = 11$); $( \sqrt{7}A_{6}^{\#} )^{2} \perp ( Q_{7} )^{3}$ ($s_{i} = 13$); $( \sqrt{7}A_{6}^{\#} )^{3}$ ($s_{i} = 15$); $A_{6} \perp ( Q_{7} )^{6}$ ($s_{i} = 7$); $A_{6} \perp \sqrt{7}A_{6}^{\#} \perp ( Q_{7} )^{3}$ ($s_{i} = 9$); $A_{6} \perp ( \sqrt{7}A_{6}^{\#} )^{2}$ ($s_{i} = 11$) \\
\bottomrule
\end{longtable}
}

Here $\sqrt{3}E_{6}^{\#}$ has Gram $3{G( E_{6} )}^{- 1}$, $\sqrt{7}A_{6}^{\#}$ has Gram $7{G( A_{6} )}^{- 1}$, and $Q_{7}$ has Gram $\begin{pmatrix}
2 & 1 \\
1 & 4
\end{pmatrix}$. Powers denote orthogonal sums of identical factors. Positive definiteness, evenness, determinants, evenness of the $p$-scaled duals, and equality of the characters are checked in integers and rationals. The machine names of the two scaled duals and of $Q_{7}$ are \texttt{rt3E6d}, \texttt{rt7A6d}, and \texttt{Q7}, respectively.

\textbf{The discriminant sign.} At the odd prime $p$, write $F_{p} = U_{0} \perp pU_{1}$, $\operatorname{rank} U_{1} = s$, and $\varepsilon = ( \det U_{1}/p )$. The other odd places have excess zero and the even unimodular 2-adic part has oddity zero. The oddity formula \cite[Ch. 15, §7.7, (30), (35)]{SPLAG} gives

\[
d + s(p - 1) + 4\lbrack\varepsilon = - 1\rbrack \equiv 0\:( \operatorname{mod}8 ),\quad\varepsilon = ( - 1)^{( d + s(p - 1) )/4}.
\]

On $F^{\#}/F$ define $Q(a) = j$ when $q(a) = 2j/p$ modulo $2{\mathbb{Z}}$. Its matrix is $2^{- 1}U_{1}^{- 1}$ over ${\mathbb{F}}_{p}$, so its determinant character is $(2/p)^{s}\varepsilon$. For $p = 3,7$ this equals $( - 1)^{(d - 2s)/4}$. Counting values in a diagonal form with this determinant gives $N(j)$; only the zero vector is removed from $N(0)$.

\textbf{Finite system and certificates.} The variables are the rational coefficients in the displayed bases for $F$ and $Z$. Their theta and normalized dual series have constant term 1; the original series have zero $q^{1}$ coefficient and non-negative coefficients. The dual series are non-negative, and Lemma~\ref{p1:Lemma:4.2} makes the dual $Z$ coefficients at $q^{1},\ldots,q^{p - 2}$ zero. Add \eqref{p1:eq:B.LP1}. The implementation initially imposes these conditions through degree 39. Each certificate below uses only the indicated equations and inequalities, of degree at most 6.

Each equation is represented by its two inequalities; “reverse” denotes the negative of that equation. \texttt{F:0:j} and \texttt{F:1:j} mean the equations for the coefficients of $q^{j}$ of the original and of the normalized dual series of $F$, respectively, and \texttt{F:dual:j>=0} the non-negativity of the coefficient of $q^{j}$ of the normalized dual series; similarly for $Z$. \texttt{gluing:j} means \eqref{p1:eq:B.LP1}. Multiplying the indicated rows by the non-negative rational multipliers gives zero for every variable and right side $- 1$.

{\small
\begin{longtable}{lll}
\toprule
\textrm{type $p - z - f - s$} & \textrm{multiplier} & \textrm{row} \\
\midrule
\endhead
3-8-16-6 & 1/2 & F:0:0=1 \\
3-8-16-6 & 1/12 & F:0:1=0 \\
3-8-16-6 & 3/2 & F:1:0=1 (reverse) \\
3-8-16-6 & 1/4 & F:dual:1>=0 \\
3-9-14-5 & 1/24 & F:0:1=0 \\
3-9-14-5 & 14/9 & F:1:0=1 (reverse) \\
3-9-14-5 & 1/8 & F:dual:1>=0 \\
3-9-14-5 & 1/162 & Z:dual:1>=0 \\
3-9-14-5 & 1/162 & gluing:2 \\
3-11-10-7 & 1/4 & F:0:0=1 (reverse) \\
3-11-10-7 & 1/12 & F:0:1=0 \\
3-11-10-7 & 3/4 & F:1:0=1 (reverse) \\
3-11-10-9 & 1/2 & F:0:0=1 (reverse) \\
3-11-10-9 & 1/6 & F:0:1=0 \\
3-11-10-9 & 1/2 & F:1:0=1 (reverse) \\
3-12-8-6 & 1/6 & F:0:1=0 \\
3-12-8-6 & 40/27 & F:1:0=1 (reverse) \\
3-12-8-6 & 1/486 & Z:dual:1>=0 \\
3-12-8-6 & 1/486 & gluing:2 \\
7-3-14-3 & 541/464 & F:0:0=1 (reverse) \\
7-3-14-3 & 1/58 & F:0:1=0 \\
7-3-14-3 & 315/464 & F:1:0=1 (reverse) \\
7-3-14-3 & 13/58 & F:dual:1>=0 \\
7-3-14-3 & 2/29 & F:dual:2>=0 \\
7-3-14-3 & 7/464 & Z:dual:1>=0 \\
7-3-14-3 & 7/464 & gluing:6 \\
\bottomrule
\end{longtable}
}

Thus a necessary system for each of the six types implies $0 \leq - 1$, excluding that type. The rational verification needs no linear-programming solver. The full matrices, coefficients, basis Grams and code hashes are fixed with the certificates \calcref{C3}. This finite contradiction does not independently revalidate the software computations of the theta coefficients or space dimensions.

\subsection{Components of involutions}\label{p1:sec:B.2}

Let $\mathcal{M}(d)$ be the set of isometry classes of even 2-elementary lattices $M$ of rank $d$ with $\min M \geq 4$.

\begin{lemma}\label{p1:Lemma:B.1}
Let $M \in \mathcal{M}(d)$ with $M^{\#}/M \cong {\mathbb{F}}_{2}^{s}$. There are a unimodular lattice $U$ of rank $d$ without vectors of norm 1 and a chain $\sqrt{2}U = Y_{0} \subset Y_{1} \subset \ldots \subset Y_{m} = M$, $m = (d - s)/2$, with $\left\lbrack Y_{j + 1}:Y_{j} \right\rbrack = 2$, such that every $Y_{j}$ lies in $\mathcal{M}(d)$ and $Y_{j + 1} = Y_{j} + {\mathbb{Z}}v_{j}$ for some $v_{j} \in Y_{j}^{\#}$ with $( v_{j},v_{j} ) \in 2{\mathbb{Z}}$.
\end{lemma}

\begin{proof}
The proof of Proposition~\ref{p1:Proposition:3.2} gives $T = \sqrt{2}U \subset M$ with $U$ unimodular and $\min U \geq 2$, and $M/T$ is elementary abelian of order $2^{m}$, since $2M \subset 2M^{\#} \subset T$. Take any chain of subgroups of $M/T$ with successive quotients of order 2, and let $Y_{j}$ be their preimages. Each $Y_{j}$ is a sublattice of $M$, so it is even with minimum at least 4. Since $Y_{j} \supset T$, $Y_{j}^{\#} \subset T^{\#} = U/\sqrt{2}$ and $2Y_{j}^{\#} \subset \sqrt{2}U = T \subset Y_{j}$, so $Y_{j}$ is 2-elementary. Finally $Y_{j + 1} \subset M \subset M^{\#} \subset Y_{j}^{\#}$, so $Y_{j + 1} = Y_{j} + {\mathbb{Z}}v_{j}$ with $v_{j} \in Y_{j}^{\#}$, and $( v_{j},v_{j} ) \in 2{\mathbb{Z}}$ because $M$ is even.
\end{proof}

So $\mathcal{M}(d)$, or its part with $s \geq s_{0}$, is obtained as follows: start from the lattices $\sqrt{2}U$, where $U$ runs over the unimodular lattices of rank $d$ without vectors of norm 1 \cite[Table 16.7]{SPLAG}, and at each step replace every $Y$ by the lattices $Y + {\mathbb{Z}}v$, where $v + Y$ runs over representatives of the $\operatorname{Aut} Y$-orbits of elements of order 2 of $Y^{\#}/Y$ with $(v,v) \in 2{\mathbb{Z}}$, keeping those with minimum at least 4 and merging isometric ones. Since $s$ drops by 2 at each step, the part with $s \geq s_{0}$ is reached by chains staying in $s \geq s_{0}$. The generators of $\operatorname{Aut} Y$ used for the orbits are checked to be automorphisms in integers, and merging uses explicit isometries checked in integers; two lattices are kept apart only if \texttt{qfisom} finds no isometry between them; in rank 20 this answer was also confirmed by different isometry invariants (\S\ref{p1:sec:7.2}). Hence no class is lost, and the list has no repetition \calcref{C5,C7}.

{\small
\begin{longtable}{llr>{\raggedright\arraybackslash\hspace{0pt}}p{0.32\linewidth}l}
\caption{The components of involution types. ``Classes'' is the number of classes in $\mathcal{M}(d)$ with the given $(s,\delta)$ \calcref{C5,C6,C7}.}\label{p1:tab:B2}\\
\toprule
\textrm{rank $d$} & \textrm{$(s,\delta)$} & \textrm{classes} & \textrm{$|\operatorname{Aut} M|$} & \textrm{used in type} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{rank $d$} & \textrm{$(s,\delta)$} & \textrm{classes} & \textrm{$|\operatorname{Aut} M|$} & \textrm{used in type} \\
\midrule
\endhead
8 & $(8,0)$ & 1 & $696\,729\,600$ ($\sqrt{2}E_{8}$) & $(8,24)$ \\
12 & $(12,1)$ & 1 & $980\,995\,276\,800$ ($\sqrt{2}D_{12}^{+}$) & $(12,20)$ \\
14 & $(14,1)$ & 1 & $16\,855\,282\,483\,200$ ($\sqrt{2}( E_{7}^{2} )^{+}$) & $(14,18)$ \\
15 & $(15,1)$ & 1 & $41\,845\,579\,776\,000$ ($\sqrt{2}A_{15}^{+}$) & $(15,17)$ \\
16 & all & 10 & Table~\ref{p1:tab:6} & $(16,16)$ \\
17 & $(15,1)$ & 1 & $8\,957\,952\,000$ & $(15,17)$ \\
18 & $(14,1)$ & 5 & $7\,077\,888$, $11\,197\,440$, $477\,757\,440$, $566\,231\,040$, $2\,717\,908\,992$ & $(14,18)$ \\
20 & $(12,1)$ & 66 & from $64$ to $79\,272\,345\,600$ & $(12,20)$ \\
24 & $(8,0)$, $\min M^{\#} \geq 2$ & $14\,482$ & from $2$ to $253\,671\,505\,920$ & $(8,24)$ \\
\bottomrule
\end{longtable}
}

For ranks 8, 12, 14, 15 and 16 the enumeration was run for all $s$; it shows that $\sqrt{2}E_{8}$, $\sqrt{2}D_{12}^{+}$, $\sqrt{2}( E_{7}^{2} )^{+}$ and $\sqrt{2}A_{15}^{+}$ are the only lattices in $\mathcal{M}(d)$ for $d = 8,12,14,15$, and gives the ten classes of rank 16. Since $F$ and $K$ have the same $(s,\delta)$, this determines which $(s,\delta)$ are needed in ranks 17, 18, 20 and 24; in ranks 17, 18 and 20 the enumeration was stopped at $s_{0} = 15,14,12$ respectively. In rank 20 it gives $297$ classes with $s \geq 12$, of which 66 have $s = 12$, $\delta = 1$. Rank 24 is treated in \S\ref{p1:sec:B.3}.

Two checks, not used in the proofs, compare these lists with computations that do not use chains. In rank 16, a classification of all seventeen genera of even 2-elementary lattices by Kneser 3-neighbours, completed when $\sum 1/|\operatorname{Aut}|$ reached the mass of the genus, contains exactly the ten classes of minimum at least 4 \calcref{C7}. For the 57 genera of rank at most 18 and for $(20,12,1)$, $\sum 1/|\operatorname{Aut} M|$ over the list equals, as a fraction, the rootless mass of the genus computed by King's inclusion–exclusion over root systems \cite{Kin03} with the local densities at 2 for 2-elementary lattices \calcref{C5}. For $(20,12,1)$ this second computation found the same 66 classes, matched one-to-one with the chain enumeration by explicit isometries.

\subsection{The type $(8,24)$}\label{p1:sec:B.3}

Let $\sigma$ be an involution of type $(8,24)$ of an even unimodular lattice $L$ of dimension 32, with $F = L^{\sigma} \cong \sqrt{2}E_{8}$ (\S\ref{p1:sec:B.2}) and $K = L^{- \sigma}$. Then $K$ is even, of rank 24, 2-elementary with $s = 8$ and $\delta = 0$, so $(y,y) \in {\mathbb{Z}}$ for $y \in K^{\#}$.

\begin{proposition}\label{p1:Proposition:B.2}
$L$ is extremal if and only if $\min K \geq 4$ and $\min K^{\#} \geq 2$.
\end{proposition}

\begin{proof}
If $L$ is extremal, $\min K \geq 4$. By the criterion of \S\ref{p1:sec:4.1.3}, $L$ has a root if and only if some class $a \in F^{\#}/F$ and its image $\varphi(a)$ both contain a vector of norm 1. Since $F^{\#} = E_{8}/\sqrt{2}$, a class of $F^{\#}/F = E_{8}/2E_{8}$ contains a vector of norm 1 if and only if it is the class of a root of $E_{8}$, that is, if and only if $q_{F}(a) \equiv 1$. A vector $y \in K^{\#}$ of norm 1 lies in a class $b$ with $q_{K}(b) \equiv 1$, so $\varphi^{- 1}(b)$ has $q_{F} \equiv - 1 \equiv 1$ and contains a vector of norm 1. Hence $L$ has a root if and only if $\min K < 4$ or $K^{\#}$ has a vector of norm 1; and $K^{\#}$ has no non-zero vector of norm less than 1 (\S\ref{p1:sec:4.1.3}).
\end{proof}

Let $\mathcal{K}$ be the set of isometry classes of such $K$. Let $T' \subset K^{\#}/K \cong {\mathbb{F}}_{2}^{8}$ be a maximal totally singular subspace for $q_{K}$; it has dimension 4, and $P = K + T'$ is an even unimodular lattice of rank 24, a Niemeier lattice. There are $270$ such $T'$, and each of the $135$ non-zero singular elements lies in $270 \cdot 15/135 = 30$ of them, since $O( q_{K} )$ is transitive on these elements.

\begin{theorem}\label{p1:Theorem:B.3}
For every $K \in \mathcal{K}$, $K^{\#}$ has exactly $720$ vectors of norm 2, the $270$ Niemeier lattices $K + T'$ have on average exactly $80$ roots, and hence at least one of them is the Leech lattice, $A_{1}^{24}$ or $A_{2}^{12}$.
\end{theorem}

\emph{Strategy of the proof.} The lattices $K$ of rank 24 cannot be listed by a direct search, so we look at the 270 Niemeier lattices $K + T'$ that contain them. The vectors of norm 4 of $L$ form a spherical 7-design, and this fixes the number of vectors of norm 2 of $K^{\#}$. That number fixes the average number of roots of the Niemeier lattices $K + T'$. A Niemeier lattice with at most this many roots is the Leech lattice, $A_{1}^{24}$ or $A_{2}^{12}$, so every $K$ lies in one of these three lattices, where the search is finite.

\begin{proof}
By Proposition~\ref{p1:Proposition:B.2}, $L$ is extremal. Let $X$ be the set of its vectors of norm 4; there are $146\,880$ of them, the coefficient of $q^{2}$ in the theta series of an extremal lattice of dimension 32, which is the unique modular form of weight 16 for $\operatorname{SL}_{2}({\mathbb{Z}})$ of the form $1 + O( q^{2} )$. By \cite[Cor. 4.1]{BV01}, $X$ is a spherical 7-design. For $x \in X$ write $x = x_{+} + x_{-}$ with $x_{+} \in F^{\#}$, $x_{-} \in K^{\#}$. For a 7-design on the sphere of radius 2 in ${\mathbb{R}}^{32}$ and the 8-dimensional space $F \otimes {\mathbb{R}}$, the averages of the polynomials $|x_{+}|^{2j}$, $j \leq 3$, are those of the uniform measure:

\[
\sum_{x \in X}( x_{+},x_{+} )^{j} = |X| \cdot 4^{j}\prod_{i = 0}^{j - 1}\frac{8 + 2i}{32 + 2i}.
\]

Since $( x_{+},x_{+} ) \in \{ 0,1,2,3,4 \}$ and the 240 vectors with $( x_{+},x_{+} ) = 4$ are those of $F$, the four equations $j = 0,\ldots,3$ determine the numbers $N_{a}$ of $x$ with $( x_{+},x_{+} ) = a$: $N_{0} = 12240$, $N_{1} = 122880$, $N_{2} = 11520$, $N_{3} = 0$. A vector $y \in K^{\#}$ of norm 2 is not in $K$ and lies in a class $b$ with $q_{K}(b) = 0$, so $\varphi^{- 1}(b)$ is a class of $E_{8}/2E_{8}$ of vectors of norm 4, which contains exactly 16 vectors of norm 2 of $F^{\#}$ (in $E_{8}$, two vectors of norm 4 that are congruent modulo $2E_{8}$ are equal up to sign or orthogonal, since their difference lies in $2E_{8}$ and so has norm 0 or at least 8; hence a class contains at most 16 of them. The same comparison of norms shows that two congruent roots are equal up to sign and that no vector of norm 4 is congruent to 0 or to a root. The zero class and the $120$ classes $\pm r$ of roots leave $135$ of the $256$ classes, and $2160 = 135 \cdot 16$ forces exactly 16 vectors of norm 4 in each); each gives a vector $x_{+} + y \in X$. So $N_{2} = 16n$, where $n$ is the number of vectors of norm 2 in $K^{\#}$, and $n = 720$.

The roots of $P = K + T'$ are the vectors of norm 2 of $K^{\#}$ lying in the classes of $T'$, since $K$ has none. Each of the 720 vectors lies in a non-zero singular class and is counted in 30 of the $T'$, so the average number of roots is $720 \cdot 30/270 = 80$. The number of roots of a Niemeier lattice is $24h$, where $h$ is the Coxeter number of its root system, and the only values at most 80 are $0$, $48$ and $72$, attained only by the Leech lattice, $A_{1}^{24}$ and $A_{2}^{12}$ \cite[Table 16.1]{SPLAG}.
\end{proof}

Conversely, for a Niemeier lattice $P$ and a 4-dimensional subspace $W \subset P/2P$, totally singular for $x \mapsto (x,x)/2\operatorname{mod}2$, with preimage $\widetilde{W} \subset P$, put $K_{W} = \{ x \in P:( x,\widetilde{W} ) \subset 2{\mathbb{Z}} \}$. Then $K_{W}^{\#} = P + \widetilde{W}/2$, so $K_{W}$ is even, 2-elementary with $s = 8$ and $\delta = 0$, and every $K \in \mathcal{K}$ is $K_{W}$ for $P = K + T'$ and $W = 2K^{\#}/2P$. Moreover $\min K_{W} \geq 4$ if and only if no root of $P$ is orthogonal modulo 2 to $\widetilde{W}$, and $\min K_{W}^{\#} \geq 2$ if and only if every non-zero class of $W$ has minimum at least 8 in $P$. We call such $W$ \emph{good}.

\textbf{Enumeration.} For $P$ the Leech lattice and $A_{1}^{24}$, all $\operatorname{Aut} P$-orbits of good $W$ were enumerated, subspace by subspace of dimension $1,\ldots,4$, with an orbit-canonical choice at each step; there are $1244$ and $376\,306$ orbits, and they give $1216$ and $13\,231$ classes of $K$ with a $T'$ of $0$ or $48$ roots \calcref{C6}. By Theorem~\ref{p1:Theorem:B.3} every other $K \in \mathcal{K}$ has a $T'$ with $K + T' \cong A_{2}^{12}$. For $P = A_{2}^{12}$ we use the identity

\begin{equation}\label{p1:eq:B.1}
\sum_{\lbrack W\rbrack}\frac{1}{|\operatorname{Stab}_{\operatorname{Aut} P}(W)|} = \sum_{K \in \mathcal{K}}\frac{a(K,P)}{|\operatorname{Aut} K|},
\end{equation}

where the left side runs over the $\operatorname{Aut} P$-orbits of good $W$ and $a(K,P)$ is the number of $T'$ with $K + T' \cong P$. It holds because $(P,W) \mapsto ( K_{W},P/K_{W} )$ is a bijection between the isometry classes of the two kinds of pairs which preserves automorphism groups, and both sides are the orbit sums of this set of pairs. Call a 3-dimensional subspace $W_{3} \subset P/2P$ good if it is totally singular and every non-zero class of $W_{3}$ has minimum at least 8 in $P$; the condition on roots is not imposed, since it does not pass to subspaces. The left side was computed from the $106\,624$ orbits of good $W_{3}$, enumerated as for the Leech lattice: for each, $g( W_{3} )$ is the number of non-zero singular $x \in W_{3}^{\perp}/W_{3}$ such that every class of $x + W_{3}$ has minimum at least 8 and every root of $P$ orthogonal modulo 2 to ${\widetilde{W}}_{3}$ has odd inner product with $x$, that is, the number of good $W \supset W_{3}$. Since every hyperplane of a good $W$ is a good $W_{3}$, counting the pairs $W_{3} \subset W$ gives $\sum_{\lbrack W\rbrack}1/|\operatorname{Stab}(W)| = \frac{1}{15}\sum_{\left\lbrack W_{3} \right\rbrack}g( W_{3} )/|\operatorname{Stab}( W_{3} )| = 57341069029/69120$. The right side over the $14\,447$ lattices already found, with $a( K,A_{2}^{12} )$ counted over all 270 subspaces $T'$, falls short by $429583/768$. Every lattice not yet found has $a( K,A_{2}^{12} ) \geq 1$, so it contributes a positive term to the difference. A search adapted to $A_{2}^{12}$ (a good $W$ maps onto each of the twelve summands $A_{2}/2A_{2}$ of $A_{2}^{12}/2A_{2}^{12}$, so it is described by twelve lines in $W$) found 35 further lattices, and their terms fill the difference exactly. Hence no lattice is missing, and $\mathcal{K}$ has $14\,482$ elements. How the 35 lattices were found plays no role in this argument. Identity \eqref{p1:eq:B.1} holds exactly also for the Leech lattice and $A_{1}^{24}$, where both sides were computed independently \calcref{C6}.

{\small
\begin{longtable}{lrrl}
\caption{The $14\,482$ lattices $K$ of type $(8,24)$, by the smallest number of roots of a Niemeier lattice $K + T'$ \calcref{C6}.}\label{p1:tab:B3}\\
\toprule
\textrm{$P$} & \textrm{good $W$ (orbits)} & \textrm{classes $K$} & \textrm{completeness} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{$P$} & \textrm{good $W$ (orbits)} & \textrm{classes $K$} & \textrm{completeness} \\
\midrule
\endhead
Leech & $1244$ & $1216$ & all orbits \\
$A_{1}^{24}$ & $376\,306$ & $13\,231$ & all orbits \\
$A_{2}^{12}$ & — & $35$ & identity \eqref{p1:eq:B.1} \\
total &  & $14\,482$ &  \\
\bottomrule
\end{longtable}
}

The classes of $K$ are separated by the canonical form (\S\ref{p1:sec:7.2}) of the graph on the 720 vectors of norm 2 of $K^{\#}$, with inner products as colours. For $14\,462$ of the lattices these vectors generate $K^{\#}$, so $\operatorname{Aut} K$ is the automorphism group of the graph and the canonical form is a complete invariant. For the remaining 20, let $J' \subset J = \sqrt{2}K^{\#}$ be the sublattice spanned by the 720 vectors (of norm 4 in $J$); the automorphism group $A$ of the graph acts on $J^{'\#}/J'$, $\operatorname{Aut} K$ is the stabilizer in $A$ of the subgroup $J/J'$, so $|\operatorname{Aut} K| = |A|/|A \cdot ( J/J' )|$, and the orbit, written in the canonical coordinates, completes the invariant (16 lattices); for 4 lattices the orbit was too large and $\operatorname{Aut} K$ was computed with \texttt{qfauto}; each of these four has an order $|\operatorname{Aut} K|$ that no other of the $14\,482$ lattices has, which separates them from each other and from the rest \calcref{C6}.

\subsection{Components of elements of odd prime order}\label{p1:sec:B.4}

Let $h$ have type $p - (z,f) - s$ with $p$ odd. We need all $F$ of minimum at least 4 in the genus of even $p$-elementary lattices of rank $f$ and determinant $p^{s}$, and all $Z$ of minimum at least 4 in the genus of Hermitian $\mathcal{O}$-lattices of rank $z$ with $Z^{\#}/Z \cong {\mathbb{F}}_{p}^{s}$ (Proposition~\ref{p1:Proposition:D.1}). Table~\ref{p1:tab:B4} gives the result.

\textbf{The lattices $F$.} Except in two genera, the whole genus was classified by Kneser $q$-neighbours for a prime $q \neq p$, which stay in the genus; classes were identified by explicit isometries checked in integers and separated by invariants, and the classification is complete when $\sum 1/|\operatorname{Aut} F|$ over the classes found equals the mass of the genus given by the Smith–Minkowski–Siegel mass formula \cite[Ch. 16]{SPLAG} \calcref{C2}. The lattices of minimum at least 4 were then selected. For the genera $(20,6)$ ($p = 3$) and $(16,4)$ ($p = 5$) only rootless lattices were searched for, and the list is complete when its total weight equals the rootless mass of the genus (Appendix~\ref{p1:sec:D}).

\textbf{The lattices $Z$.} If $s = z$, $Z$ is unimodular for $\widetilde{H}$ (Lemma~\ref{p1:Lemma:4.4}), and the list of rootless $Z$ is complete when its total weight equals the rootless Hermitian mass of rank $z$, obtained from the mass of the genus and \eqref{p1:eq:4.2} (Appendix~\ref{p1:sec:D}). If $s < z$, let $\ell$ be a line of the symplectic space $Z/Z^{\ast}$ of Lemma~\ref{p1:Lemma:4.4} and $Z_{+} \subset Z$ the preimage of its orthogonal $\ell^{\perp}$. Then $\left\lbrack Z:Z_{+} \right\rbrack = p$, $Z_{+}/Z_{+}^{\ast} \cong \ell^{\perp}/\ell$, so $Z_{+}$ lies in the genus $(z,s + 2)$, and $Z = Z_{+} + \mathcal{O}y$ for an isotropic element $y + Z_{+}$ of the discriminant group of $Z_{+}$; if $Z$ has minimum at least 4, so has $Z_{+}$. Each $Z$ contains exactly $n = ( p^{z - s} - 1 )/(p - 1)$ such $Z_{+}$. Let $g( Z_{+} )$ be the number of isotropic lines of the discriminant group of $Z_{+}$ that give a lattice of minimum at least 4. Counting pairs $Z_{+} \subset Z$ in two ways gives

\begin{equation}\label{p1:eq:B.2}
\sum_{Z}\frac{n}{|U(Z)|} = \sum_{Z_{+}}\frac{g( Z_{+} )}{|U( Z_{+} )|},
\end{equation}

the sums over the lattices of minimum at least 4 in the two genera. Given the complete list for $(z,s + 2)$, the right side is computed from it, and the list for $(z,s)$ is complete when its left side reaches this value. For $3 - (13,6) - 5$ and for $p = 5,7$ the lists were completed instead against the rootless mass of the genus $(z,s)$ (Appendix~\ref{p1:sec:D}). For $p = 5$, \eqref{p1:eq:B.2} was also checked at every step of the chains that lead to the genera of Table~\ref{p1:tab:B4}, from $(6,6)$ to $(6,4)$ and from $(7,7)$ through $(7,5)$ to $(7,3)$ (for $p = 7$ the genus $(4,4)$ is itself the start of a chain, and the list for $5 - (8,0) - 0$ was found directly, \S\ref{p1:sec:4.2}). For $z = 13$ ($p = 3$) it was checked only from $s = 13$ to $s = 11$ \calcref{C9,C2}. As a check not used in the proofs, for $p = 3$ each list of a genus $(z,s)$ with $s < z$ obtained by \eqref{p1:eq:B.2} also has $\sum 1/|U(Z)|$ equal to the rootless Hermitian mass of the genus computed by the method of Appendix~\ref{p1:sec:D.4} \calcref{C16}.

{\small
\begin{longtable}{l>{\raggedright\arraybackslash\hspace{0pt}}p{0.155\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.27\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.115\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.115\linewidth}}
\caption{Components of the 19 types of odd prime order: the genus $(f,s)$ of $F$ and the number of its classes of minimum at least 4 (in brackets, the number of classes of the whole genus when it was classified); the genus $(z,s)$ of $Z$ and the number of its classes of minimum at least 4. ``Mass'' means the mass of the genus, ``rootless'' the rootless mass of Appendix~\ref{p1:sec:D}, ``\eqref{p1:eq:B.2}'' the identity above, starting from the rootless unimodular lattices \calcref{C8,C9,C2}.}\label{p1:tab:B4}\\
\toprule
\textrm{type} & \textrm{$F$} & \textrm{$Z$} & \textrm{$F$ complete by} & \textrm{$Z$ complete by} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{type} & \textrm{$F$} & \textrm{$Z$} & \textrm{$F$ complete by} & \textrm{$Z$ complete by} \\
\midrule
\endhead
$3 - (10,12) - 6$ & $(12,6)$: 1 [10], $K_{12}$ & $(10,6)$: 1 & mass & \eqref{p1:eq:B.2} \\
$3 - (9,14) - 7$ & $(14,7)$: 1 [29] & $(9,7)$: 1 & mass & \eqref{p1:eq:B.2} \\
$3 - (10,12) - 8$ & $(12,8)$: 1 [6] & $(10,8)$: 1 & mass & \eqref{p1:eq:B.2} \\
$3 - (8,16) - 8$ & $(16,8)$: 6 [163] & $(8,8)$: 1 & mass & rootless \\
$3 - (12,8) - 8$ & $(8,8)$: 1, $\sqrt{3}E_{8}$ & $(12,8)$: 51 & $s = f$ & \eqref{p1:eq:B.2} \\
$3 - (9,14) - 9$ & $(14,9)$: 2 [21] & $(9,9)$: 1 & mass & rootless \\
$3 - (10,12) - 10$ & $(12,10)$: 1 [3] & $(10,10)$: 2 & mass & rootless \\
$3 - (13,6) - 5$ & $(6,5)$: 1 [1], $\sqrt{3}E_{6}^{\#}$ & $(13,5)$: 105 & mass & rootless \\
$3 - (6,20) - 6$ & $(20,6)$: 24 & $(6,6)$: 1, $K_{12}$ & rootless & rootless \\
$3 - (16,0) - 0$ & — & $(16,0)$: 11 & — & \cite{Hen13}; rootless \\
$5 - (4,16) - 4$ & $(16,4)$: 1 & $(4,4)$: 1 & rootless & rootless \\
$5 - (5,12) - 5$ & $(12,5)$: 1 [41] & $(5,5)$: 1 & mass & rootless \\
$5 - (6,8) - 4$ & $(8,4)$: 1 [5] & $(6,4)$: 5 & mass & rootless; \eqref{p1:eq:B.2} \\
$5 - (6,8) - 6$ & $(8,6)$: 1 [2] & $(6,6)$: 4 & mass & rootless \\
$5 - (7,4) - 3$ & $(4,3)$: 1 [1], $\sqrt{5}A_{4}^{\#}$ & $(7,3)$: 23 & mass & rootless; \eqref{p1:eq:B.2} \\
$5 - (8,0) - 0$ & — & $(8,0)$: 9 & — & rootless \\
$7 - (4,8) - 4$ & $(8,4)$: 1 [8] & $(4,4)$: 3 & mass & rootless \\
$17 - (2,0) - 0$ & — & $(2,0)$: 6 Hermitian classes; 4 trace lattices & — & \cite{Jur15}; rootless \\
$31 - (1,2) - 1$ & $(2,1)$: 1 & $(1,1)$: 8 & direct & class number \\
\bottomrule
\end{longtable}
}

For $s = f$ the lattice $F$ is $\sqrt{p}M$ with $M$ even unimodular, so $F = \sqrt{3}E_{8}$ for $3 - (12,8) - 8$.

\section{The rootless mass over ${\mathbb{Z}}\lbrack i\rbrack$}\label{p1:sec:C}\label{p1:appC}

This appendix proves Theorem~\ref{p1:Theorem:4.5}. \S\ref{p1:sec:C.1} sets up the problem and states the strategy (King's inclusion–exclusion over root systems). \S\ref{p1:sec:C.2} classifies the root lattices over ${\mathbb{Z}}\lbrack i\rbrack$ and \S\ref{p1:sec:C.3} their root sublattices, which gives the coefficients of the inclusion–exclusion. \S\ref{p1:sec:C.4} proves a Siegel-type formula for the average number of embeddings of a lattice $T$, and \S\ref{p1:sec:C.5} computes its local factors, the essential new point being the ramified prime 2. \S\ref{p1:sec:C.6} explains how the 2-adic sums were computed and \S\ref{p1:sec:C.7} lists the checks. It can be read without the rest of the paper except \S\ref{p1:sec:2.4}.

\subsection{Setting and strategy}\label{p1:sec:C.1}

Let $\mathcal{O} = {\mathbb{Z}}\lbrack i\rbrack$, $\varpi = 1 + i$, and $\chi = \chi_{- 4}$ the character of ${\mathbb{Q}}(i)$. A \emph{theta lattice} of rank $r$ is a free $\mathcal{O}$-module $L$ of rank $r$ with a positive definite Hermitian form $h$ (linear in the first variable) such that $h(L,L) \subset \mathcal{O}$, $h(x,x) \in 2{\mathbb{Z}}$ for all $x$, and $L = \{ x \in L \otimes {\mathbb{Q}}:h(x,L) \subset \mathcal{O} \}$ \cite{HKN12}. With $(x,y) = \text{ Re }h(x,y)$, theta lattices of rank $r$ are exactly the even unimodular lattices of rank $2r$ with an automorphism $g$ ($x \mapsto ix$) satisfying $g^{2} = - 1$; this is the normalization $H' = dH$, $d = 2$, of the proof of Lemma~\ref{p1:Lemma:2.2}. A \emph{root} is a vector with $h(x,x) = 2$. The mass $\mu_{r} = \sum_{L}1/|U(L)|$ over isometry classes is known \cite[Thm 2]{HKN12}; in the notation of \eqref{p1:eq:C.6} below, $\mu_{r} = S'_{r}$ for $r \equiv 0\:( \operatorname{mod}4 )$, the case of \cite[Thm 2]{HKN12} and the only one we use. We want the rootless mass $\mu_{r}^{\varnothing}$; then $M_{2} = \mu_{16}^{\varnothing}$.

In the equivalent Möbius form of \cite[Prop. 1]{Kin03}, for a lattice $T$ generated by roots let $r(T,L)$ be the number of embeddings $T \rightarrow L$ (isometric $\mathcal{O}$-linear maps) and

\begin{equation}\label{p1:eq:C.1}
A_{r}(T) = \sum_{L}\frac{r(T,L)}{|U(L)|}.
\end{equation}

\S\ref{p1:sec:C.4}–\S\ref{p1:sec:C.5} compute $A_{r}(T)$ from local data without knowing the classes $L$, and \S\ref{p1:sec:C.3} expresses $\mu_{r}^{\varnothing}$ as a finite linear combination of the $A_{r}(T)$.

\subsection{Root lattices over ${\mathbb{Z}}\lbrack i\rbrack$}\label{p1:sec:C.2}

The roots of a theta lattice form a root system in the trace form, preserved by $g$. Since $g^{2} = - 1$ preserves every irreducible component, $g$ acts on the set of components as an involution.

\begin{proposition}\label{p1:Proposition:C.1}
The irreducible root lattices over $\mathcal{O}$ are the following, where $C\lbrack i\rbrack = C \otimes_{\mathbb{Z}}\mathcal{O}$ and $G_{m} = \{ z \in \mathcal{O}^{m}:\sum z_{k} \in \varpi\mathcal{O} \}$ with the standard form.

\begin{center}

{\small
\begin{longtable}{l>{\raggedright\arraybackslash\hspace{0pt}}p{0.241\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.165\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.296\linewidth}}
\toprule
\textrm{name} & \textrm{root system over $\mathbb{Z}$} & \textrm{rank over $\mathcal{O}$} & \textrm{$|U|$} \\
\midrule
\endhead
$A_{n}\lbrack i\rbrack$, $n \geq 1$ & $A_{n}^{2}$ & $n$ & $4$ for $n = 1$, else $4(n + 1)!$ \\
$D_{n}\lbrack i\rbrack$, $n \geq 4$ & $D_{n}^{2}$ & $n$ & $2304$ for $n = 4$, else $2^{n + 1}n!$ \\
$E_{n}\lbrack i\rbrack$, $n = 6,7,8$ & $E_{n}^{2}$ & $n$ & $2|\operatorname{Aut} E_{n}|$ \\
$G_{m}$, $m \geq 2$ & $D_{2m}$ & $m$ & $96$ for $m = 2$, else $4^{m}m!$ \\
$E_{8}^{g}$ & $E_{8}$ & 4 & $46\,080$ \\
\bottomrule
\end{longtable}
}

\end{center}
\end{proposition}

\begin{proof}
If $g$ interchanges two components $C$ and $Cg$, identifying them by $g$ gives $C\lbrack i\rbrack$. If $g$ preserves a component $C$, then $g \in \operatorname{Aut} C$ with $g^{2} = - 1$. For $A_{n}$ ($n \geq 2$) and $E_{6}$, $\operatorname{Aut} C = W \times \{ \pm 1 \}$ with $- 1 \notin W$, so $g^{2} = w^{2} = - 1$ is impossible; $A_{1}$, $E_{7}$ and $D_{n}$ with $n$ odd have odd rank. For $D_{2m}$, $m \geq 3$, $\operatorname{Aut} C$ is the group of signed permutations, and $g^{2} = - 1$ forces a fixed-point-free involutive permutation with each transposition carrying sign product $- 1$; these form one conjugacy class, giving $G_{m}$. For $D_{4}$ the 12 elements with $g^{2} = - 1$ in $W( F_{4} )$ form one class ($|W( F_{4} )|/96 = 12$), giving $G_{2}$. For $E_{8}$, the elements of $W( E_{8} )$ with characteristic polynomial $\Phi_{4}^{4}$ form one conjugacy class, of size $15\,120$ and with centralizer of order $46\,080$ \calcref{C11,C20}; this gives $E_{8}^{g}$. The orders $|U|$ in the table are centralizers of $g$. If $g$ interchanges $C$ and $Cg$, the centralizer of $g$ in $\operatorname{Aut}(C \perp Cg) = \operatorname{Aut} C \wr C_{2}$ consists of the elements acting by the same $a \in \operatorname{Aut} C$ on both components, together with their products with $g$; hence $|U( C\lbrack i\rbrack )| = 2|\operatorname{Aut} C|$, which gives the first three rows ($|\operatorname{Aut} A_{1}| = 2$, $|\operatorname{Aut} A_{n}| = 2(n + 1)!$ for $n \geq 2$, $|\operatorname{Aut} D_{4}| = 1152$, $|\operatorname{Aut} D_{n}| = 2^{n}n!$ for $n \geq 5$). For $G_{m}$, $m \geq 3$, the centralizer of $g$ in the group of signed permutations is $({\mathbb{Z}}/4)^{m} \rtimes S_{m}$, of order $4^{m}m!$; the values for $G_{2}$ and $E_{8}^{g}$ are the centralizer orders above.
\end{proof}

Different ways of letting $g$ act on the same root system over $\mathbb{Z}$ are different types over $\mathcal{O}$; for instance $E_{8}^{3}$ gives the types $( E_{8}^{g} )^{3}$ and $E_{8}\lbrack i\rbrack \perp E_{8}^{g}$. The numbers of multisets of irreducible root lattices over $\mathcal{O}$ of total rank exactly $0,4,8,12,16$ are $1,12,113,802,4663$; over all total ranks at most 16 there are $12\,934$.

\subsection{Inclusion–exclusion}\label{p1:sec:C.3}

\begin{proposition}\label{p1:Proposition:C.2}
For an irreducible root lattice $Y$ define $c(Y) = - \sum_{Q \subsetneq Y}c(Q)$, the sum over the sublattices $Q$ of $Y$ generated by roots (as $\mathcal{O}$-modules), with $c(0) = 1$, and extend $c$ multiplicatively to orthogonal sums. Then

\begin{equation}\label{p1:eq:C.2}
\mu_{r}^{\varnothing} = \sum_{T}c(T)\frac{A_{r}(T)}{|U(T)|},
\end{equation}

the sum over isomorphism classes of root lattices $T$ over $\mathcal{O}$ of rank at most $r$.
\end{proposition}

\begin{proof}
Let $R$ be the root lattice of $L$. Every sublattice $Q \subset L$ generated by roots lies in $R$. A root of an orthogonal sum of even positive definite lattices has exactly one non-zero component, since every non-zero component has norm at least 2. Hence $Q$ is the orthogonal sum of the sublattices $Q_{k}$ generated by its roots in the irreducible components $Y_{k}$ of $R$, and $Q \cap Y_{k} = Q_{k}$. Hence $\sum_{Q \subset R}c(Q) = \prod_{k}\sum_{Q_{k} \subset Y_{k}}c( Q_{k} )$, which is 1 if $R = 0$ and 0 otherwise by the definition of $c$. The number of sublattices of $L$ isomorphic to $T$ and generated by roots is $r(T,L)/|U(T)|$. Weight by $1/|U(L)|$ and sum over $L$.
\end{proof}

To compute $c$ we need all root sublattices of each irreducible $Y$. For $0 \leq \kappa \leq 2$ let $\mathcal{O}_{\kappa} = {\mathbb{Z}}\left\lbrack \zeta_{2^{\kappa}} \right\rbrack$ ($\mathcal{O}_{0} = \mathcal{O}_{1} = {\mathbb{Z}}$), $\mu_{2^{i}}$ the group of $2^{i}$-th roots of unity, and $\varpi_{i} = 1 - \zeta_{2^{i}}$ for $i \geq 2$, $\varpi_{1} = 2$, $\varpi_{0} = 0$. For $\kappa \geq 1$ put $G_{k}^{(\kappa)} = \{ z \in \mathcal{O}_{\kappa}^{k}:\sum z_{p} \in \varpi_{\kappa}\mathcal{O}_{\kappa} \}$; with the standard form, $G_{k}^{(\kappa)}$ is $D_{2^{\kappa - 1}k}$, $G_{k}^{(1)} = D_{k}$ and $G_{k}^{(2)} = G_{k}$; put $G_{k}^{(0)} = \{ z \in {\mathbb{Z}}^{k}:\sum z_{p} = 0 \} = A_{k - 1}$. Up to roots of unity, the roots of $G_{k}^{(\kappa)}$ are the \emph{edges} $e_{p} - \varepsilon e_{q}$ ($p \neq q$, $\varepsilon \in \mu_{2^{\kappa}}$) and the \emph{half-edges} $(1 - \eta)e_{p}$ ($\eta \in \mu_{2^{\kappa}}$, $\eta \neq \pm 1$); for $\kappa = 0$ only the edges with $\varepsilon = 1$.

\begin{proposition}\label{p1:Proposition:C.3}
Let $0 \leq \kappa \leq 2$ and let $Q$ be an $\mathcal{O}_{\kappa}$-submodule of $G_{k}^{(\kappa)}$ generated by roots. There are a partition of the $k$ coordinates into blocks $V$ and, for each block, roots of unity $u_{p}$ ($p \in V$) and $0 \leq i \leq \kappa$, such that $Q$ is the orthogonal sum of

\[
Q_{V} = \{ \sum_{p \in V}z_{p}u_{p}e_{p}:z_{p} \in \mathcal{O}_{\kappa},\sum_{p}z_{p} \in \varpi_{i}\mathcal{O}_{\kappa} \},
\]

where for $|V| = 1$ either $Q_{V} = 0$ or $i \geq 2$. The pair $(V,i)$ is determined by $Q$, and for fixed $(V,i)$ there are $( 2^{\kappa - i} )^{|V| - 1}$ such $Q_{V}$. The type of $Q_{V}$ is the base change to $\mathcal{O}_{\kappa}$ of $A_{|V| - 1}$ for $i = 0$ and of $D_{|V|}$ for $i = 1$ (for $\kappa = 2$ these are $A_{|V| - 1}\lbrack i\rbrack$ and $D_{|V|}\lbrack i\rbrack$), and $G_{|V|}^{(i)} \otimes \mathcal{O}_{\kappa}$ for $i \geq 2$.
\end{proposition}

\begin{proof}
Let $V$ be a connected component of the graph on the coordinates whose edges are the edges of $Q$. Choose a spanning tree and rescale the basis vectors by roots of unity ($e_{q} \mapsto u_{q}e_{q}$, an isometry of $G_{k}^{(\kappa)}$) so that the tree edges become $e_{p} - e_{q}$; then $e_{p} - e_{q} \in Q$ for $p,q \in V$. Let $\Gamma = \{ \eta \in \mu_{2^{\kappa}}:(1 - \eta)e_{p} \in Q \}$. Since $(1 - \eta)e_{q} = (1 - \eta)e_{p} - (1 - \eta)( e_{p} - e_{q} )$, $\Gamma$ does not depend on $p \in V$, and $1 - \eta\eta' = (1 - \eta) + \eta(1 - \eta')$ shows that it is a subgroup, $\Gamma = \mu_{2^{i}}$. An edge $e_{p} - \varepsilon e_{q} = ( e_{p} - e_{q} ) + (1 - \varepsilon)e_{q}$ lies in $Q$ only if $\varepsilon \in \Gamma$. So $Q_{V}$ is generated by the $e_{p} - e_{q}$ and by $( 1 - \eta_{i} )e_{p}$ for a generator $\eta_{i}$ of $\Gamma$; since $( 1 - \eta_{i} )\mathcal{O}_{\kappa} = \varpi_{i}\mathcal{O}_{\kappa}$, $Q_{V}$ has the stated form (for $i = 1$, $2e_{p}$ is not a root but lies in the span of $e_{p} \pm e_{q}$). Conversely, for $\eta$ of order $2^{j}$ with $j \geq 1$ the valuation of $1 - \eta$ at the prime of $\mathcal{O}_{\kappa}$ above 2 is $2^{\kappa - j}$, so $1 - \eta \in \varpi_{i}\mathcal{O}_{\kappa}$ if and only if $\eta \in \mu_{2^{i}}$; hence the roots of $Q_{V}$ are those with $\eta,\varepsilon \in \mu_{2^{i}}$, $i$ is determined by $Q_{V}$, and no new roots arise. The count is the number of classes of the ratios $u_{q}/u_{p}$ along the tree modulo $\mu_{2^{i}}$.
\end{proof}

For $1 \leq \kappa \leq 2$, if $C$ is a lattice over $\mathcal{O}_{b}$, $0 \leq b \leq \kappa$, the roots of $C \otimes_{\mathcal{O}_{b}}\mathcal{O}_{\kappa}$ split into $2^{\kappa - \max(b,1)}$ orthogonal copies of the roots of $C$, permuted cyclically by $g$; so the root sublattices of $C \otimes \mathcal{O}_{\kappa}$ correspond bijectively to those of $C$. In particular those of $A_{k}\lbrack i\rbrack$ and $D_{k}\lbrack i\rbrack$ correspond to the root sublattices of $A_{k}$ and $D_{k}$ over $\mathbb{Z}$, which are given by Proposition~\ref{p1:Proposition:C.3} with $\kappa = 0,1$. For $\kappa = 2$: a root sublattice of $G_{m}$ is given by a partition of the coordinates and, on each block $V$, one of $A_{|V| - 1}\lbrack i\rbrack$ ($4^{|V| - 1}$ ways), $D_{|V|}\lbrack i\rbrack$ ($2^{|V| - 1}$ ways) or $G_{|V|}$ (one way), singletons being unused or $G_{1} = A_{1}\lbrack i\rbrack$. If $w(n)$ denotes the total coefficient of a block of $n$ coordinates (for instance $w(n) = 2^{n - 1}c( A_{n - 1} ) + c( D_{n} )$ for $\kappa = 1$), Proposition~\ref{p1:Proposition:C.3} says that the sum of $\prod_{V \in \mathcal{P}}w( |V| )$ over the set partitions $\mathcal{P}$ of $k$ coordinates is the sum of $c(Q)$ over all root sublattices $Q$ of $G_{k}^{(\kappa)}$, which is $0$ for $k \geq 2$ (and for every $k$ in the $G$ family) and $1$ for $k = 1$ otherwise; so $\exp\sum_{n}w(n)x^{n}/n! = 1 + x$ for the $A,D$ families and $= 1$ for the $G$ family, that is $w(n) = ( - 1)^{n - 1}(n - 1)!$ or $0$. Solving for the last term of $w(n)$ gives

\begin{gather*}
c( A_{n} ) = ( - 1)^{n}n!,\quad c( D_{n} ) = ( - 1)^{n}(n - 1)!( 2^{n - 1} - 1 ),\\ c( G_{m} ) = ( - 1)^{m}2^{m - 1}(m - 1)!.
\end{gather*}

The $D$ formula includes $D_{2} = A_{1}^{2}$, $D_{3} = A_{3}$; the $G$ formula includes $G_{1} = A_{1}\lbrack i\rbrack$. Base change gives $c( C\lbrack i\rbrack ) = c_{\mathbb{Z}}(C)$. For $E_{n}\lbrack i\rbrack$ and $E_{8}^{g}$ the root sublattices were counted from explicit roots ($c( E_{8}\lbrack i\rbrack ) = - 28183680$, $c( E_{8}^{g} ) = - 5184$). For ADE systems a symmetric root subset closed under root sums is exactly the set of roots in its integer span, so it represents a root-generated submodule after imposing $g$-stability. The closed formulas agree with explicit enumeration of these subsets for small $(\kappa,k)$ \calcref{C11}.

\textbf{The exceptional coefficients.} For $E_{6}\lbrack i\rbrack,E_{7}\lbrack i\rbrack,E_{8}\lbrack i\rbrack$, enumerate all ADE root types of rank at most that of the real root system. Count the ordered root tuples with each type's positive definite simple-root Gram and divide by the full automorphism-group order of the source root lattice. This counts each root sublattice once. At each recursive step the program uses reflections in roots orthogonal to the already selected tuple, splits the candidates into their orbits, and multiplies one continuation count by the orbit size. These reflections fix the selected tuple pointwise, so they give bijections between all continuations in an orbit; the subgroup need not be the full stabilizer.

For $E_{8}^{g}$, take the 240 explicit real roots and the rotation $g$ of successive coordinate pairs. Test both real and imaginary parts of the Hermitian Gram. The Hermitian reflection in a root $x$ is the product of the real reflections in the orthogonal roots $x,gx$; it preserves the root set, commutes with $g$, and fixes the preceding Hermitian-orthogonal tuple. Enumerating the possible Gaussian root types of rank at most 4 gives the same orbit-counting argument. Omitting the ambient exceptional lattice itself and taking the negative coefficient sum gives $c( E_{6}\lbrack i\rbrack ) = 7680$, $c( E_{7}\lbrack i\rbrack ) = - 233280$, $c( E_{8}\lbrack i\rbrack ) = - 28183680$, and $c( E_{8}^{g} ) = - 5184$ \calcref{C11,C19}.

\subsection{A Siegel-type formula}\label{p1:sec:C.4}

Let $\Lambda_{n}$ be the lattice of even Hermitian $n \times n$ matrices over $\mathcal{O}$ (diagonal in $2{\mathbb{Z}}$). For a theta lattice with Gram matrix $S$ over $\mathcal{O}_{p} = \mathcal{O} \otimes {\mathbb{Z}}_{p}$ and $T \in \Lambda_{n}$ positive definite, the local density is

\[
\alpha_{p}(T) = \lim\limits_{a \rightarrow \infty}p^{- a( 2rn - n^{2} )}\#\{ X \in M_{r \times n}( \mathcal{O}/p^{a} ):X^{\ast}SX \equiv T\:( \operatorname{mod}p^{a}\Lambda_{n} ) \}.
\]

All theta lattices of rank $r$ lie in one genus (by Lemma~\ref{p1:Lemma:C.9}(iii) at $p = 2$ and the classical theory at odd $p$), so $\alpha_{p}(T)$ does not depend on $L$.

\begin{theorem}\label{p1:Theorem:C.4}
For $n < r$,

\begin{equation}\label{p1:eq:C.3}
A_{r}(T) = \mu_{r} \cdot 2^{n}\frac{\pi^{n(2r - n + 1)/2}}{\prod_{j = 0}^{n - 1}\Gamma(r - j)}{\det(T)}^{r - n}\prod_{p}\alpha_{p}(T),
\end{equation}

and the product converges absolutely.
\end{theorem}

\emph{Strategy of the proof.} This is Siegel's formula in the form ``an average number of representations is a product of local densities'', proved by unfolding an adelic integral. By Witt's theorem the unitary group acts transitively on the solutions of $X^{\ast}SX = T$, so the sum over embeddings becomes an integral over the solutions, which factors into local volumes. The Tamagawa numbers of the unitary group and of the stabilizer are both 2 and cancel.

\begin{proof}
Let $V = L \otimes {\mathbb{Q}}$, $G = \operatorname{U}(V)$ and $\Omega = \{ X \in V^{n}:X^{\ast}SX = T \}$. $\Omega({\mathbb{Q}})$ is non-empty: with $\delta = \det S\det T > 0$, the form $T \perp \langle\delta,1,\ldots,1\rangle$ has the same dimension as $V$, is positive definite, and has determinant $\det S( \det T )^{2}$, which lies in the class of $\det S$ modulo norms since $\det T \in {\mathbb{Q}}^{\times}$; so it is isometric to $V$, because a Hermitian space over a number field is determined by its dimension, its indices at the real places and its determinant modulo norms \cite[Thm 2.2(i)]{Shi08} (Landherr). By Witt's theorem $G$ acts transitively on $\Omega$, over $\mathbb{Q}$ and over every completion, with stabilizer $H = \operatorname{U}(W)$, $W = T^{\perp}$, of rank $r - n \geq 1$. Let $K_{f} \subset G( {\mathbb{A}}_{f} )$ be the stabilizer of $L \otimes \hat{\mathbb{Z}}$ and $\varphi$ the characteristic function of $( L \otimes \hat{\mathbb{Z}} )^{n}$. Unfolding,

\[
\int_{G({\mathbb{Q}})\backslash G({\mathbb{A}})}\sum_{x \in \Omega({\mathbb{Q}})}\varphi(g^{- 1}x)dg = \text{ vol}( H({\mathbb{Q}})\backslash H({\mathbb{A}}) )\int_{\Omega({\mathbb{A}})}\varphi d\mu,
\]

which converges since $G({\mathbb{R}})$ is compact. The left side is $\text{vol}( K_{f}G({\mathbb{R}}) )\allowbreak A_{r}(T)$, and for $T = \varnothing$ it gives $\text{vol}( K_{f}G({\mathbb{R}}) )\mu_{r} = \text{ vol}( G({\mathbb{Q}})\backslash G({\mathbb{A}}) )$. With Tamagawa measures $\omega_{G} = \omega_{\Omega} \land \omega_{H}$, the convergence factors $L_{p}(1,\chi)$ of $G$ and $H$ cancel, and $\tau(H) = \tau(G)$ \cite[n°53–54]{Wei65} ($\tau(U(m)) = 2$ for all $m \geq 1$, including the norm-one torus $m = 1$). The local volumes of $\omega_{\Omega} = dX/dT$, normalized so that $\mathcal{O}_{p}^{rn}$ and $\Lambda_{n} \otimes {\mathbb{Z}}_{p}$ have volume 1, are the $\alpha_{p}(T)$, and at infinity $\alpha_{\infty}(T) = 2^{n}c{\det(T)}^{r - n}$ with $c$ from Lemma~\ref{p1:Lemma:C.5}: the covolume of $\mathcal{O}^{rn}$ in ${\mathbb{C}}^{rn}$ is 1 since $\det S = 1$, and that of $\Lambda_{n}$ is $2^{n}$.
\end{proof}

\begin{lemma}\label{p1:Lemma:C.5}
Let $dX$ be Lebesgue measure on $M_{r \times n}({\mathbb{C}}) = {\mathbb{R}}^{2rn}$ and $dT$ Lebesgue measure on Hermitian matrices in the coordinates $t_{kk}$, $\text{Re }t_{kl}$, $\operatorname{Im} t_{kl}$ ($k < l$). Under $X \mapsto T = X^{\ast}X$ ($n \leq r$), $dX$ pushes forward to $c{\det(T)}^{r - n}dT$ on positive definite $T$, with $c = \pi^{rn - n(n - 1)/2}/\prod_{j = 0}^{n - 1}\Gamma(r - j)$.
\end{lemma}

\begin{proof}
For $g \in \operatorname{GL}_{n}({\mathbb{C}})$, $X \mapsto Xg$ multiplies $dX$ by $|\det g|^{2r}$ and $T \mapsto g^{\ast}Tg$ multiplies $dT$ by $|\det g|^{2n}$; since $\operatorname{GL}_{n}({\mathbb{C}})$ acts transitively on positive definite matrices, the density has the form $c{\det(T)}^{r - n}$. To find $c$, compare $\pi^{rn} = \int e^{- \operatorname{tr} X^{\ast}X}dX = c\int_{T > 0}e^{- \operatorname{tr} T}{\det(T)}^{r - n}dT$. Write $T = B^{\ast}B$ with $B$ upper triangular with positive diagonal; then $dT = 2^{n}\prod_{k}b_{kk}^{2(n - k) + 1}dB$ and $\det T = \prod_{k}b_{kk}^{2}$, and the integral is $\pi^{n(n - 1)/2}\prod_{k = 1}^{n}\Gamma(r - k + 1)$.
\end{proof}

For $n = r$ we do not use \eqref{p1:eq:C.3}. In that case $r(T,L)/|U(L)|$ summed over $L$ counts the even unimodular overlattices $T' \supset T$ in $T \otimes {\mathbb{Q}}$, because an embedding of a lattice of full rank is determined by its image and the only automorphism of $T'$ fixing $T$ pointwise is the identity. Overlattices correspond to submodules $C \subset T^{\ast}/T$ with $C^{\perp} = C$ that are isotropic for $q(x) = h(x,x)\operatorname{mod}2$, and $T^{\ast}/T$ is the direct sum of its $p$-parts; hence

\begin{equation}\label{p1:eq:C.4}
A_{r}(T) = \prod_{p}\#\{ C \subset D_{p}(T):C\text{ isotropic},C^{\perp} = C \}\quad(n = r),
\end{equation}

with $D_{p}(T) = T^{\ast}/T \otimes {\mathbb{Z}}_{p}$.

\subsection{Local densities}\label{p1:sec:C.5}

An embedding $X$ is \emph{primitive} at $p$ if $X$ has rank $n$ modulo every prime of $\mathcal{O}$ above $p$.

\begin{lemma}\label{p1:Lemma:C.6}
If $X$ is primitive, the differential of $X \mapsto X^{\ast}SX$ maps onto $\Lambda_{n} \otimes {\mathbb{Z}}_{p}$. Consequently the primitive part $\alpha_{p,\text{ prim}}(T)$ of $\alpha_{p}(T)$ is determined by solutions modulo $p$ for odd $p$ and modulo 2 for $p = 2$.
\end{lemma}

\begin{proof}
The differential is $A \mapsto X^{\ast}SA + ( X^{\ast}SA )^{\ast}$. $X^{\ast}S$ maps $\mathcal{O}_{p}^{r}$ onto $\mathcal{O}_{p}^{n}$, and $Y \mapsto Y + Y^{\ast}$ maps $M_{n}( \mathcal{O}_{p} )$ onto $\Lambda_{n} \otimes {\mathbb{Z}}_{p}$, because $\operatorname{Tr}_{\mathcal{O}/{\mathbb{Z}}}( \mathcal{O} ) = 2{\mathbb{Z}}$ covers the even diagonal. Replacing $X$ by $X + 2A$ changes $X^{\ast}SX$ by $2dF_{X}(A) + 4A^{\ast}SA$, and $4A^{\ast}SA \in 4\Lambda_{n}$ since $L$ is even; so each solution modulo $2\Lambda_{n}$ lifts to exactly $2^{2rn - n^{2}}$ solutions at every higher level. The odd case is the usual Hensel argument.
\end{proof}

On $\overline{V} = L/\varpi L \cong {\mathbb{F}}_{2}^{r}$ the form $\omega(x,y) = h(x,y)\operatorname{mod}\varpi$ is non-degenerate and alternating (proof of Lemma~\ref{p1:Lemma:2.2}). For $T$ let $2a$ be the rank of $\omega$ on $T/\varpi T$ and $d = n - 2a$ the dimension of its radical; $d$ is the number of generators of the $\mathcal{O}$-module $D_{2}(T)$.

\begin{proposition}\label{p1:Proposition:C.7}
$\alpha_{2,\text{ prim}}(T) = \prod_{k = 0}^{(n + d)/2 - 1}( 1 - 4^{k}2^{- r} )$. For odd $p$, with $d$ the number of generators of $D_{p}(T)$, $\alpha_{p,\text{ prim}}(T) = \prod_{j = r - n - d + 1}^{r}( 1 - {\chi(p)}^{j}p^{- j} )$.
\end{proposition}

\begin{proof}
Write the columns of $X$ modulo 2 as $x_{j} = {\hat{w}}_{j} + \varpi u_{j}$ with $w_{j} \in \overline{V}$ independent (primitivity) and $u_{j} \in \overline{V}$. Since $\overline{\varpi} \equiv \varpi$ modulo 2,

\begin{gather*}
h( x_{j},x_{k} ) \equiv h( {\hat{w}}_{j},{\hat{w}}_{k} ) + \varpi( \omega(w_{j},u_{k}) + \omega(u_{j},w_{k}) ),\\ h( x_{j},x_{j} )/2 \equiv h( {\hat{w}}_{j},{\hat{w}}_{j} )/2 + \omega(w_{j},u_{j})\quad( \operatorname{mod}2 ).
\end{gather*}

For fixed $w$ these are linear conditions on $u$: the map $u \mapsto B = ( \omega(w_{k},u_{j}) )_{k,j} \in M_{n}( {\mathbb{F}}_{2} )$ is onto, and the conditions prescribe $B_{jj}$ and $B_{jk} + B_{kj}$, which are $n(n + 1)/2$ independent linear forms. So there are $2^{rn - n(n + 1)/2}$ choices of $u$ for each admissible $w$. The off-diagonal conditions split into a part not divisible by $\varpi$, which imposes $\omega(w_{j},w_{k}) \equiv T_{jk}$ on $w$, and a part divisible by $\varpi$, which is linear in $u$; the diagonal conditions impose nothing on $w$, since $\omega$ is alternating. The admissible $w$ are the isometric injections of $(T/\varpi T,\omega)$ into $( \overline{V},\omega )$, whose number is $\prod_{k = 0}^{a - 1}( 2^{r - 2k} - 1 )2^{r - 2k - 1} \cdot \prod_{j = 0}^{d - 1}( 2^{r - 2a - j} - 2^{j} )$. Multiplying and dividing by $2^{2rn - n^{2}}$ gives the formula. For odd $p$ the same count over $\mathcal{O}/p$ (a Hermitian space over ${\mathbb{F}}_{p^{2}}$ if $p \equiv 3\:( \operatorname{mod}4 )$, a pair of dual spaces over ${\mathbb{F}}_{p}$ if $p \equiv 1$) gives the second formula.
\end{proof}

\begin{theorem}\label{p1:Theorem:C.8}
Let $t = r - n$. For each isotropic $\mathcal{O}$-submodule $C \subset D_{p}(T)$ let $T_{C} \supset T$ be the corresponding even overlattice and $d(C)$ the number of generators of $C^{\perp}/C$. Then

\begin{equation}\label{p1:eq:C.5}
\alpha_{p}(T) = \sum_{C}|C|^{- t}\alpha_{p,\text{ prim}}( T_{C} ),
\end{equation}

and, with $S_{t} = 2^{1 - t}\prod_{j = 1}^{t}|L( 1 - j,\chi^{j} )|$ ($\chi^{j} = \chi$ for odd $j$, the trivial character for even $j$, so that $L( 1 - j,\chi^{j} ) = \zeta(1 - j)$), $S'_{t} = 2^{- t\left\lbrack t\text{ odd} \right\rbrack}S_{t}$ and $S'_{0} = 1$,

\begin{equation}\label{p1:eq:C.6}
\begin{aligned}A_{r}(T) &= S'_{t}{\det(T)}^{t}\prod_{p}f_{p}(T,t),\\ f_{p}(T,t) &= \sum_{C}|C|^{- t}\prod_{j \in J_{p}( t,d(C) )}( 1 - {\chi(p)}^{j}p^{- j} ),\end{aligned}
\end{equation}

where $J_{p}(t,d) = \{ t - d + 1,\ldots,t \}$ for odd $p$, $J_{2}(t,d) = \{ j\text{ even }:t - d + 2 \leq j \leq t \}$, and ${\chi(2)}^{j}$ is read as 1.
\end{theorem}

\emph{Strategy of the proof.} An embedding of $T$ need not be primitive: the closure of its image is an overlattice $T_{C} \supset T$, given by an isotropic submodule $C$. \eqref{p1:eq:C.5} splits the local density according to this overlattice, and Proposition~\ref{p1:Proposition:C.7} gives each primitive density in closed form. For \eqref{p1:eq:C.6}, the factors that do not depend on $T$ are divided out and, with the functional equations of the $L$-functions, combined into the constant $S'_{t}$.

\begin{proof}
\eqref{p1:eq:C.5}: the closure of the image of $X$ is some $T_{C}$; the embeddings with closure $T_{C}$ are the primitive embeddings of $T_{C}$ composed with the inclusion, and the change of basis multiplies the volume on the $X$ side by $|C|^{- r}$ and on the $\Lambda_{n}$ side by $|C|^{- n}$.

\eqref{p1:eq:C.6} for $n < r$: if $p \nmid \det T$ then $D_{p}(T) = 0$ and $\alpha_{p}(T) = \prod_{j = t + 1}^{r}( 1 - {\chi(p)}^{j}p^{- j} )$ by Proposition~\ref{p1:Proposition:C.7} (for $p = 2$, the factors with $j = r - 2k$ even). Dividing $\alpha_{p}(T)$ by this product gives $f_{p}(T,t)$ for every $p$, again by Proposition~\ref{p1:Proposition:C.7}. The product of the divisors over all $p$ is $\prod_{j = t + 1}^{r}{L( j,\chi^{j} )}^{- 1}$. By the functional equations, $|L( 1 - j,\chi^{j} )| = 2(j - 1)! \cdot 2^{(2j - 1)\left\lbrack j\text{ odd} \right\rbrack}(2\pi)^{- j}L( j,\chi^{j} )$. Inserting this and $\mu_{r} = S'_{r}$ into \eqref{p1:eq:C.3}, the factors $\pi$ and $(j - 1)!$ cancel against those of \eqref{p1:eq:C.3}, and the remaining power of 2 is $2^{E}$ with $E = \sum_{j = t + 1}^{r}( 1 - j + (2j - 1)\left\lbrack j\text{ odd} \right\rbrack ) - r\left\lbrack r\text{ odd} \right\rbrack + t\left\lbrack t\text{ odd} \right\rbrack$; the summand is $j$ for odd $j$ and $1 - j$ for even $j$, so consecutive pairs (odd $j$, $j + 1$) cancel, and the parity terms cancel the unpaired end terms. Hence $E = 0$ and \eqref{p1:eq:C.6} holds.

\eqref{p1:eq:C.6} for $n = r$: $t = 0$, $S'_{0} = 1$, and in $f_{p}(T,0)$ the product is 0 unless $d(C) = 0$ (it contains the factor $j = 0$, and $d(C)$ is even at $p = 2$: for $n = r$ the rank $n$ is even, so $d = n - 2a$ is even), so $f_{p}(T,0)$ counts the $C$ with $C^{\perp} = C$, which is \eqref{p1:eq:C.4}.
\end{proof}

The formula expresses the averaged embedding number through the complement rank $t = r - n$ and local gluing data. It need not be the ordinary mass of a single complement genus.

\subsection{Computing the 2-adic sums}\label{p1:sec:C.6}

For odd $p$, $D_{p}(T)$ is small and the isotropic submodules are counted in closed form. At $p = 2$, $D_{2}(T)$ can be large ($D_{2}( A_{1}\lbrack i\rbrack^{12} )$ has about $2.2 \times 10^{14}$ isotropic submodules), but only the distribution of $( |C|,d(C) )$ is needed. We compute it by adding the irreducible components of $T$ one at a time. The state is the isometry type of the discriminant module of an overlattice of the part already added, recorded by its Jordan decomposition:

\begin{lemma}\label{p1:Lemma:C.9}
Let $L$ be an even lattice over $\mathcal{O}_{2} = {\mathbb{Z}}_{2}\lbrack i\rbrack$.

\begin{enumerate}[label=(\roman*)]
\item $L$ is an orthogonal sum of Jordan components of rank 1 and 2.
\item A component $\langle 2^{e}u\rangle$ of rank 1 is determined by $u\operatorname{mod}4$.
\item A plane of scale $\varpi^{2e}$ is $2^{e}H$, $H$ the hyperbolic plane; in particular an even unimodular lattice is $H^{r/2}$.
\item A plane of scale $\varpi^{2e + 1}$ is one of the two planes $P(e,t)$, $t = 0,1$, with Gram matrix $\begin{pmatrix}
2^{e + 1}t & \varpi^{2e + 1} \\
{\overline{\varpi}}^{2e + 1} & 2^{e + 1}t
\end{pmatrix}$. $P(e,0)$ has a primitive isotropic vector and $P(e,1)$ has none, so they are not isometric.
\item $\langle 2^{e}\rangle^{2} \cong \langle 3 \cdot 2^{e}\rangle^{2}$ and ${P(e,1)}^{2} \cong {P(e,0)}^{2}$.

\end{enumerate}
\end{lemma}

\begin{proof}
We use that the norms of units are $N( \mathcal{O}_{2}^{\times} ) = 1 + 4{\mathbb{Z}}_{2}$: the inclusion holds modulo 4 since $u^{2} + v^{2} \equiv 1$ for $u + vi$ a unit, and $5 = N(1 + 2i)$ generates $1 + 4{\mathbb{Z}}_{2}$ topologically while the norm group is closed. Let $s$ be the $\varpi$-adic scale of $L$.

(i) If a diagonal entry attains the scale, it splits off a component of rank 1; otherwise only off-diagonal entries attain it, and a plane spanned by two basis vectors splits off.

(ii) $\langle 2^{e}u\rangle \cong \langle 2^{e}u'\rangle$ if and only if $u'/u$ is a norm of a unit, that is $u' \equiv u$ modulo 4.

(iii) Let the plane be $2^{e}\begin{pmatrix}
2a & \varepsilon \\
\overline{\varepsilon} & 2b
\end{pmatrix}$ with $\varepsilon$ a unit; rescaling the basis we may take $\varepsilon = 1$. For $x = e_{1} + \lambda e_{2}$, $\lambda = u + vi$, half the norm divided by $2^{e}$ is $a + b( u^{2} + v^{2} ) + u$, whose derivative in $u$ is odd, so Hensel's lemma applies; a root modulo 2 always exists ($(0,0)$ if $a$ is even, $(1,1)$ if $a$ and $b$ are odd, $(1,0)$ if $b$ is even). So there is a primitive isotropic $x$ with $h( x,e_{2} )$ a unit, and $e_{2}$ can be moved by a multiple of $x$ to an isotropic vector, since $\operatorname{Tr}( \mathcal{O} ) = 2{\mathbb{Z}}$. Hence the plane is $2^{e}H$.

(iv) Let the plane be $\begin{pmatrix}
2^{e + 1}a & \varpi^{s}\varepsilon \\
\overline{\varpi^{s}\varepsilon} & 2^{e + 1}b
\end{pmatrix}$ with $s = 2e + 1$. For $x = e_{1} + \lambda e_{2}$ the norm is $2^{e + 1}( a + b( u^{2} + v^{2} ) + cu + dv )$ with $c,d$ odd. If $a$ is even, Hensel's lemma at $(0,0)$ gives an isotropic $x$ and, as in (iii), the plane is $P(e,0)$ (the plane with an isotropic primitive vector); if $b$ is even, exchange $e_{1}$ and $e_{2}$. If $a$ and $b$ are odd, Hensel's lemma from the root $(0,0)$ of $a - 1$ modulo 2 gives $x$ of norm $2^{e + 1}$; rescale $e_{2}$ so that $h( x,e_{2} ) = \varpi^{s}$. With $\rho = 2^{e + 1}\varpi^{- s}$ and $y = \eta e_{2} + \mu x$, $\eta = 1 - \mu\overline{\rho}$, we keep $h(x,y) = \varpi^{s}$, and the norm of $y$ divided by $2^{e + 1}$ is a polynomial in $\mu$ that is odd at $\mu = 0$ with a derivative having odd coefficients; Hensel's lemma gives $y$ of norm $2^{e + 1}$. This plane is $P(e,1)$.

(v) In $\langle 2^{e}\rangle^{2}$ the vector $(1,\varpi)$ has norm $3 \cdot 2^{e}$, equal to the scale, so it splits off and its complement is determined by the determinant. In ${P(e,1)}^{2}$ with basis $e_{1},f_{1},e_{2},f_{2}$, the vectors $e_{1} + e_{2}$ and $f_{1}$ span a plane with an isotropic primitive vector, hence $P(e,0)$; with $\rho$ as above, $z = - \rho e_{1} + f_{1} + \rho e_{2} - f_{2}$ is a primitive vector of its orthogonal complement of norm $2 \cdot 2^{e + 1}$, so the complement is also $P(e,0)$. For $P(e,1)$, $h(x,x)/2^{e + 1} \equiv 1\:( \operatorname{mod}2 )$ for every primitive $x$, by the computation above with $a$, $b$ odd.
\end{proof}

\textbf{Closed sums at odd primes.} Put $R_{p} = {\mathbb{Z}}_{p}\lbrack i\rbrack$ and $t = r - n$. At odd primes the root inputs of Gaussian rank at most 16 have

\[
D_{p}(T) \cong ( R_{p}/p )^{a} \perp ( R_{p}/p^{2} )^{b},
\]

where $b = 0,1$, or $(p,a,b) = (3,0,2)$. Only $A_{8}\lbrack i\rbrack$ contributes a $p^{2}$ factor. For a residual module requiring $d$ generators, abbreviate

\[
\ell_{p}(d) = \prod_{j = t - d + 1}^{t}( 1 - {\chi(p)}^{j}p^{- j} ).
\]

Every submodule contributes $|C|^{- t}\ell_{p}( d(C) )$ to \eqref{p1:eq:C.6}; $d > t$ gives the zero factor at $j = 0$.

If $p \equiv 1\:( \operatorname{mod}4 )$, then $b = 0$ and the discriminant splits into two mutually dual $a$-dimensional spaces over ${\mathbb{F}}_{p}$. An isotropic submodule is a pair $( C_{+},C_{-} )$ with $C_{-} \subset C_{+}^{\perp}$. For dimensions $k_{1},k_{2}$ its multiplicity is

\[
\binom{a}{k_{1}}_{p}\binom{a - k_{1}}{k_{2}}_{p},
\]

where $\binom{n}{k}_{p}$ counts $k$-subspaces over ${\mathbb{F}}_{p}$. It has $|C| = p^{k_{1} + k_{2}}$ and $d(C) = a - k_{1} - k_{2}$.

If $p \equiv 3\:( \operatorname{mod}4 )$, the residue field is ${\mathbb{F}}_{p^{2}}$. A non-degenerate Hermitian $a$-space has

\[
N(a,k) = ( \prod_{j = 0}^{k - 1}( p^{a - 2j}{- ( - 1)}^{a - 2j} )( p^{a - 2j - 1}{- ( - 1)}^{a - 2j - 1} ) )/( \prod_{j = 1}^{k}( p^{2j} - 1 ) )
\]

totally isotropic $k$-subspaces. This is zero when $2k > a$ and one when $k = 0$. At step $j$, each chosen nonzero isotropic vector of the orthogonal quotient has $p^{2j}$ lifts. These factors cancel the same powers of $p$ in the number of ordered bases of a $k$-space over ${\mathbb{F}}_{p^{2}}$, leaving the displayed denominator. For $b = 0$ these subspaces have $|C| = p^{2k}$ and $d(C) = a - 2k$.

For $b = 1$, apply the graph transition to the elementary summand and the cyclic summand $B = R_{p}/p^{2}$. After choosing $C_{0}$ of dimension $k$ in the elementary summand, its quotient $A_{0}$ has dimension $a' = a - 2k$. The projection $Z$ to $B$ is $0$, $pB$ or $B$. The last case is impossible: the image of a generator in $A_{0}$ has norm denominator at most $p$, which cannot cancel the unit denominator $p^{2}$ on $B$. The remaining choices are

{\small
\begin{longtable}{llll}
\toprule
\textrm{projection and map} & \textrm{multiplicity} & \textrm{$\log_{p}|C|$} & \textrm{$d(C)$} \\
\midrule
\endhead
$Z = 0$ & 1 & $2k$ & $a' + 1$ \\
$Z = pB$, zero map & 1 & $2k + 2$ & $a'$ \\
$Z = pB$, nonzero isotropic image & $N(a',1)( p^{2} - 1 )$ & $2k + 2$ & $a' - 1$ \\
\bottomrule
\end{longtable}
}

The final quotient in the last row replaces one hyperbolic plane of $A_{0}$ and $B$ by a cyclic $p^{2}$ factor; the other $a' - 2$ elementary factors remain. Multiplying each row by $N(a,k)$ and its local weight gives the three terms used in the code.

For $(p,a,b) = (3,0,2)$, $D_{3}( A_{8}\lbrack i\rbrack^{2} ) = ( R_{3}/9 )^{2}$ with the form $\operatorname{diag}(8/9,8/9)$; since 8 is a unit at 3, the implementation uses $\operatorname{diag}(1/9,1/9)$, which has the same isotropic submodules and the same orthogonals $C^{\perp}$, hence the same $|C|$ and $d(C)$, which are all that \eqref{p1:eq:C.6} uses. It works with the actual finite set $( R_{3}/9 )^{2}$. Starting with zero, it adds $x,ix$ for isotropic $x \in C^{\perp}$ and takes their additive span, discarding duplicate subsets. Every isotropic submodule is reached by adjoining its generators in this way. The subgroup of $C^{\perp}/C$ killed by 3 has size $9^{d(C)}$, which determines the required generator number. This finite enumeration, the closed odd-prime sums and the 2-adic transition below are the local operations of \calcref{C11}.

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.115\linewidth}l>{\raggedright\arraybackslash\hspace{0pt}}p{0.175\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.38\linewidth}}
\caption{The 2-adic Jordan blocks of the finite transition. $u \in \{ 1,3 \}$ modulo 4; the discriminant module is that of the block, with its generator(s).}\label{p1:tab:C1}\\
\toprule
\textrm{block} & \textrm{Gram matrix} & \textrm{discriminant module} & \textrm{occurs in the root lattices} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{block} & \textrm{Gram matrix} & \textrm{discriminant module} & \textrm{occurs in the root lattices} \\
\midrule
\endhead
$\langle 2^{e}u\rangle$, $e \geq 1$ & $( 2^{e}u )$ & $\mathcal{O}/2^{e}$, generator $e_{1}/2^{e}$, $q = u/2^{e}$ & $A_{n}\lbrack i\rbrack$ ($n + 1 = 2^{e}m$, $m$ odd, $u \equiv mn$), $D_{n}\lbrack i\rbrack$ ($n$ odd: $e = 2$, $u \equiv n$; $n \equiv 2$ mod 4: two blocks with $e = 1$, $u \equiv n/2$), $E_{7}\lbrack i\rbrack$ ($e = 1$, $u = 3$), $G_{m}$ ($m$ odd, $e = 1$, $u \equiv m$) \\
$2^{e}H$, $e \geq 1$ & $2^{e}\begin{pmatrix}
0 & 1 \\
1 & 0
\end{pmatrix}$ & $( \mathcal{O}/2^{e} )^{2}$ & $D_{n}\lbrack i\rbrack$, $n \equiv 0$ mod 4 ($e = 1$) \\
$P(e,t)$, $e \geq 0$, $t = 0,1$ & $\begin{pmatrix}
2^{e + 1}t & \varpi^{2e + 1} \\
{\overline{\varpi}}^{2e + 1} & 2^{e + 1}t
\end{pmatrix}$ & $( \mathcal{O}/\varpi^{2e + 1} )^{2}$ & $G_{m}$, $m$ even ($e = 0$; $t = 1$ iff $m \equiv 2$ mod 4) \\
\bottomrule
\end{longtable}
}

The state of the programme is a pair $(\ell,E)$: $\ell = \log_{2}|C|$, and $E$ is the multiset of non-unimodular Jordan blocks of the current overlattice, normalized by Lemma~\ref{p1:Lemma:C.9}(v) (${P(e,1)}^{2} \rightarrow {P(e,0)}^{2}$, $\langle 3 \cdot 2^{e}\rangle^{2} \rightarrow \langle 2^{e}\rangle^{2}$); unimodular blocks are dropped. The blocks $P(0,t)$ are processed first, in closed form (below), then the planes $2^{e}H$, then the blocks of rank 1. A transition adds $c = \log_{2}|Z|$ to $\ell$ and replaces $E$ by the normalized Jordan decomposition of $\Gamma_{\varphi}^{\perp}/\Gamma_{\varphi}$; at the end the weights are aggregated by $( \ell,d(E) )$, $d(E)$ the sum of the ranks of the blocks of $E$. $E_{6}\lbrack i\rbrack$, $E_{8}\lbrack i\rbrack$ and $E_{8}^{g}$ contribute no block at 2.
For $G_{m}$ the discriminant group of $D_{2m}$ is $\{ 0,v,s,c \}$ with $q(v) = 1$, $q(s) = q(c) = m/2$; $g$ has $m$ sign changes, so for even $m$ it lies in $W( D_{2m} )$, fixes $s$ and $c$, and the discriminant module is $( \mathcal{O}/\varpi )^{2}$ with $t = 0$ or $1$ according as $m \equiv 0$ or $2$ modulo 4, while for odd $m$ it exchanges $s$ and $c$ and the module is $\mathcal{O}/2$.

\textbf{The finite transition.} Write $\mathcal{O}_{2} = {\mathbb{Z}}_{2}\lbrack i\rbrack$ and $\varpi = 1 + i$. A state after adding blocks $B_{1},\ldots,B_{a}$ is $(\ell,E)$, with integer weight $W_{a}(\ell,E)$ equal to the number of isotropic submodules $C$ of their direct sum for which $|C| = 2^{\ell}$ and $C^{\perp}/C \cong E$. The initial state is $W_{0}(0,0) = 1$.

\begin{lemma}[graph transition]\label{p1:Lemma:C.10}
Let $A,B$ be finite discriminant modules. Isotropic submodules $C \subset A \perp B$ are in bijection with triples consisting of an isotropic $C_{0} \subset A$, a submodule $Z \subset B$, and an $\mathcal{O}_{2}$-linear map $\varphi:Z \rightarrow E = C_{0}^{\perp}/C_{0}$ whose graph $\Gamma_{\varphi} \subset E \perp B$ is isotropic. The map need not be injective. Then $|C| = |C_{0}| \cdot |Z|$ and $C^{\perp}/C \cong \Gamma_{\varphi}^{\perp}/\Gamma_{\varphi}$.
\end{lemma}

\begin{proof}
Take $C_{0} = C \cap A$ and project $C$ onto $B$. Orthogonality to $C_{0}$ puts $C$ inside $C_{0}^{\perp} \perp B$. Modulo $C_{0}$ the projection onto its image $Z$ is injective, so it is the graph of a unique linear map. Conversely, the inverse image of any such isotropic graph is the unique corresponding $C$. The order and residual-form identities follow from the same quotient.
\end{proof}

For each actual submodule $Z$ of the new block, fix one generating set and count each allowed map once. There is no division by $|\operatorname{Aut} Z|$. Put $c = \log_{2}|Z|$ and $E' = \Gamma_{\varphi}^{\perp}/\Gamma_{\varphi}$; this pair adds $W_{a}(\ell,E)$ to $W_{a + 1}(\ell + c,E')$. Isometric representatives of $E$ have bijective sets of these transitions. It is enough that each normalization preserves isometry; a complete canonical classification of state keys is not required.

\textbf{Conditions on maps.} A rank-1 block has $B \cong \mathcal{O}_{2}/\varpi^{s}$, and all its submodules are $\varpi^{j}B$, $0 \leq j \leq s$. With fixed generator $z = \varpi^{j - s}$, its image $y$ must satisfy $\varpi^{s - j}y = 0$ and $q_{E}(y) + q_{B}(z) = 0$. A rank-2 block has $B \cong ( \mathcal{O}_{2}/\varpi^{s} )^{2}$. Its submodules are at most two-generated; enumerate cyclic submodules, then their pairwise sums, retaining each resulting subset once. For fixed generators $z_{1},z_{2}$ the candidate images $y_{1},y_{2}$ must satisfy every relation

\[
a_{1}z_{1} + a_{2}z_{2} = 0\quad \Rightarrow \quad a_{1}y_{1} + a_{2}y_{2} = 0,
\]

as well as $\text{ann}( z_{i} )y_{i} = 0$, $q_{E}( y_{i} ) + q_{B}( z_{i} ) = 0$ in ${\mathbb{Q}}_{2}/2{\mathbb{Z}}_{2}$, and $h_{E}( y_{1},y_{2} ) + h_{B}( z_{1},z_{2} ) = 0$ in ${\mathbb{Q}}_{2}(i)/\mathcal{O}_{2}$. These conditions are necessary and sufficient for an isotropic graph. Relations with coefficients in $\mathcal{O}_{2}/\varpi^{s}$ then suffice, since $\varpi^{s}y_{i} = 0$. Individual orders or norms alone do not replace the relations or the mixed Hermitian condition.

\textbf{Orbit compression.} In each Jordan block use a subgroup of its actual isometry group. For a single image use its orbits on elements; for two images use its diagonal orbits on ordered pairs, preserving their relative position. If a block occurs $m$ times, an orbit pattern with $k_{j}$ copies of an orbit of size $v_{j}$ represents

\[
m!/( \prod_{j}k_{j}! )\prod_{j}v_{j}^{k_{j}},\quad\sum_{j}k_{j} = m
\]

candidate images. Permuting equal blocks and applying their isometries takes any two candidates of this pattern to each other, preserving relations, isotropy and the residual form. Thus one representative has this multiplicity. A subgroup in place of the whole block isometry group refines the orbits and increases work; it does not omit candidates. The implementation retains joint ordered-pair orbits, not just the two marginal element orbits.

\textbf{New states and endpoints.} Add the graph generators to the local lattice and compute its Jordan decomposition. In a one-generator step, replace the basis vector in the coordinate of least $\varpi$-adic valuation by the new vector. Every old basis vector is still integral over this new local basis; its index is the annihilator exponent of the added class. Repeating this gives the index $2^{c}$ and the residual form. Every transition has $|E'| = |E| \cdot |B|/2^{2c}$.
The $P(0,t)$ blocks are processed first. Their discriminant forms are the binary planes $q(x,y) = xy$ for $t = 0$ and $q(x,y) = x + y + xy$ for $t = 1$. For $m$ such planes with sign $\varepsilon = ( - 1)^{\sum t}$, the number of totally singular $k$-subspaces is

\[
( \prod_{j = 0}^{k - 1}( 2^{m - j} - \varepsilon )( 2^{m - j - 1} + \varepsilon ) )/( \prod_{j = 1}^{k}( 2^{j} - 1 ) ).
\]

It is zero for $k > m$ and for $\varepsilon = - 1$, $k = m$, and one for $k = 0$. The residual space has dimension $2(m - k)$ and sign $\varepsilon$. Count ordered bases: given $V_{j} = \langle v_{1},\ldots,v_{j}\rangle$ totally singular, $v_{j + 1}$ is a lift of a non-zero singular vector of $V_{j}^{\perp}/V_{j}$, a non-degenerate space of dimension $2(m - j)$ and sign $\varepsilon$ with $( 2^{m - j} - \varepsilon )( 2^{m - j - 1} + \varepsilon )$ such vectors, each with $2^{j}$ lifts, all singular; dividing by $|\operatorname{GL}_{k}( {\mathbb{F}}_{2} )| = 2^{k(k - 1)/2}\prod_{j = 1}^{k}( 2^{j} - 1 )$ cancels the factors $2^{j}$. These are the closed initial weights before the $H$ and rank-1 blocks are added.
Finally aggregate by $( \ell,d(E) )$, where $d(E)$ is the sum of the ranks of the remaining non-unimodular blocks, and substitute the counts into \eqref{p1:eq:C.6}. In the present even ambient rank, $t$ and $d(E)$ have the same parity. If $d(E) > t$, the product contains its zero factor at $j = 0$; for $t = 0$ only $d(E) = 0$ survives. This includes the full-rank, Lagrangian endpoint. The finite computation and its local basis operations are part of \calcref{C11}; the small checks support their implementation and do not replace this transition argument.

The full root-type index and all terms of \eqref{p1:eq:C.2} are also recorded in \calcref{C19}. This reconstruction regenerates the exceptional root coefficients, checks the index against coefficient extraction from $\prod_{Y}( 1 - x^{\operatorname{rank} Y} )^{- 1}$, and sums in exact arithmetic. It reuses fixed local DP statistics for 1498 block multisets; those transition counts are not independently recomputed by this aggregation.

\subsection{Checks and the value}\label{p1:sec:C.7}

For ranks $r = 4,8,12$ the rootless masses are known independently, and \eqref{p1:eq:C.2} reproduces them exactly (Table~\ref{p1:tab:C2}). At rank 12 the only rootless theta lattice is the Leech lattice with its unique class of automorphisms $g$ with $g^{2} = - 1$ in $\operatorname{Co}_{0}$, whose centralizer has order $2\,012\,774\,400$ (computed from the character table of $2.\operatorname{Co}_{1}$ in GAP); this value is obtained independently of \eqref{p1:eq:C.2}. At rank 8 three root systems have non-zero mass, and $1/m(R)$ equals the order of the unitary group of the corresponding lattice for all three; at rank 12 the 25 root systems with non-zero mass map to exactly the 19 Niemeier root systems that admit a structure over ${\mathbb{Z}}\lbrack i\rbrack$ \cite[Remark 4(d)]{HKN12}.

{\small
\begin{longtable}{rr>{\raggedright\arraybackslash\hspace{0pt}}p{0.25\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.385\linewidth}}
\caption{Rootless masses of theta lattices computed by \eqref{p1:eq:C.2} \calcref{C11}, with the independent values.}\label{p1:tab:C2}\\
\toprule
\textrm{$r$} & \textrm{root types} & \textrm{$\mu_{r}^{\varnothing}$ from \eqref{p1:eq:C.2}} & \textrm{independent value} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{$r$} & \textrm{root types} & \textrm{$\mu_{r}^{\varnothing}$ from \eqref{p1:eq:C.2}} & \textrm{independent value} \\
\midrule
\endhead
4 & 22 & 0 & 0 (the only theta lattice is $E_{8}$ \cite[Cor. 1]{HKN12}) \\
8 & 254 & 0 & 0 (no rootless even unimodular lattice of rank 16) \\
12 & 2035 & $1/2012774400$ & $1/|C_{\operatorname{Co}_{0}}(g)|$ (Leech lattice) \\
16 & $12\,934$ & $\tfrac{4128748922231417}{120324096000}$ & Proposition~\ref{p1:Proposition:4.6} \\
\bottomrule
\end{longtable}
}

At rank 16 the value is $\mu_{16}^{\varnothing} \approx 34313.567$, with denominator $2^{21} \cdot 3^{3} \cdot 5^{3} \cdot 17$. Of the $12\,934$ root types $R$, the mass $m(R)$ of the theta lattices whose root system is exactly $R$, obtained from the values $A_{16}(T)$ by solving $A_{16}(T) = \sum_{R}m(R)r(T,R)$, is non-zero for $1154$ types, exactly 0 for the other $11\,780$, and never negative; an error in a single value $A_{r}(T)$ would make some mass that is truly 0 non-zero, except for 240 of the $12\,933$ non-empty types $T$. These are consistency checks; the value rests on the proofs above and is confirmed by Proposition~\ref{p1:Proposition:4.6}.

\section{Rootless masses for elements of odd prime order}\label{p1:sec:D}\label{p1:appD}

This appendix proves the values of the rootless masses used in \S\ref{p1:sec:4.2} and Appendix~\ref{p1:sec:B.4}. \S\ref{p1:sec:D.1} shows that the Hermitian lattices $Z$ of a given type form one genus and recalls its mass. \S\ref{p1:sec:D.2} derives the rootless masses of unimodular Hermitian lattices from \eqref{p1:eq:4.2}. \S\ref{p1:sec:D.3} computes the rootless masses of the genera $(z,s)$ over ${\mathbb{Z}}\left\lbrack \zeta_{p} \right\rbrack$, $p = 5,7,17$, by inclusion–exclusion over the root lattices $A_{p - 1}$ and $E_{8}$, with the method of Appendix~\ref{p1:sec:C}. \S\ref{p1:sec:D.4} treats the $\mathbb{Z}$-lattices of the genera $(20,6)$ for $p = 3$ and $(16,4)$ for $p = 5$, and the Eisenstein lattices of the genus $(13,5)$.

Throughout, $p$ is an odd prime, ${\mathbb{K}} = {\mathbb{Q}}(\zeta_{p})$, ${\mathbb{K}}^{+}$ its real subfield, $\mathcal{O} = {\mathbb{Z}}\left\lbrack \zeta_{p} \right\rbrack$, $\mathcal{O}^{+} = \mathcal{O} \cap {\mathbb{K}}^{+}$, $\varpi = 1 - \zeta_{p}$ and $\nu = \varpi\overline{\varpi}$. An \emph{$\mathcal{O}$-lattice of type $(z,s)$} is a torsion-free $\mathcal{O}$-module $Z$ of rank $z$ with a positive definite Hermitian form whose trace form $(x,y) = \operatorname{Tr}_{{\mathbb{K}}/{\mathbb{Q}}}H(x,y)$ is integral, with $Z^{\#}/Z \cong {\mathbb{F}}_{p}^{s}$ and $\zeta_{p}$ acting trivially on $Z^{\#}/Z$; we use the rescaled form $\widetilde{H} = \nu^{(p - 3)/2}H$ of Lemma~\ref{p1:Lemma:4.4}, written $h$ in this appendix, so that $Z^{\ast} = \varpi Z^{\#}$ and $Z^{\ast} \subset Z \subset \varpi^{- 1}Z^{\ast}$.

\subsection{The genus and its mass}\label{p1:sec:D.1}

\begin{proposition}\label{p1:Proposition:D.1}
The $\mathcal{O}$-lattices of type $(z,s)$ form at most one genus, and their trace forms are even. Here $0 \leq s \leq z$, since $Z^{\ast} = \varpi Z^{\#} \subset Z$ gives $\left\lbrack Z^{\#}:Z \right\rbrack \leq \left\lbrack Z^{\#}:\varpi Z^{\#} \right\rbrack = p^{z}$. The genus exists if and only if $z \equiv s\:( \operatorname{mod}2 )$, and $s > 0$ or $( - 1/p)^{z/2} = 1$. For $s = z$ the quadratic space $U/\varpi U$ with the form $h\operatorname{mod}\varpi$ has square discriminant, so for even $z$ it is hyperbolic if and only if $( - 1/p)^{z/2} = 1$.
\end{proposition}

\begin{proof}
\emph{Evenness.} ${\mathbb{K}}/{\mathbb{K}}^{+}$ has different $\varpi\mathcal{O}$, so ${\mathbb{K}}^{+}/{\mathbb{Q}}$ has different $\varpi^{p - 3}\mathcal{O} \cap \mathcal{O}^{+}$. For $x \in Z$, $h(x,x) \in {\mathbb{K}}^{+} \cap \varpi^{- 1}\mathcal{O} = \mathcal{O}^{+}$ (elements of ${\mathbb{K}}^{+}$ have even $\varpi$-adic valuation), so $H(x,x) = \nu^{- (p - 3)/2}h(x,x)$ lies in the inverse different of ${\mathbb{K}}^{+}/{\mathbb{Q}}$, and $(x,x) = 2\operatorname{Tr}_{{\mathbb{K}}^{+}/{\mathbb{Q}}}H(x,x) \in 2{\mathbb{Z}}$.

\emph{Places other than $\varpi$.} There $Z_{v} = Z_{v}^{\ast}$. If $v$ splits in ${\mathbb{K}}/{\mathbb{K}}^{+}$, a unimodular Hermitian lattice has a basis in which $h$ is the identity. If $v$ is inert with residue extension ${\mathbb{F}}_{q^{2}}/{\mathbb{F}}_{q}$, $h(x,x)$ is not identically 0 modulo $v$ (otherwise $h(x,y) + \overline{h(x,y)} \equiv 0$ for all $x,y$, and replacing $y$ by $cy$ gives $h \equiv 0$), so some $h(x,x)$ is a unit, $\langle h(x,x)\rangle$ splits off, and since the extension is unramified every unit of $\mathcal{O}_{v}^{+}$ is a norm. Hence $Z_{v} \cong \langle 1,\ldots,1\rangle$.

\emph{The place $\varpi$.} Let $\Lambda = Z_{\varpi}$. The form $a(x,y) = \varpi h(x,y)\operatorname{mod}\varpi$ on $\Lambda/\Lambda^{\ast}$ is non-degenerate and alternating (Lemma~\ref{p1:Lemma:4.4}), so $z - s = 2m$. Take $x,y$ with $h(x,y) = \varpi^{- 1}$; then $\mathcal{O}x + \mathcal{O}y$ has Gram matrix $\varpi^{- 1}$ times a unimodular matrix and is an orthogonal summand. Replacing $x$ by $x + r\varpi y$ with $r \in \mathcal{O}_{\varpi}^{+}$ chosen by Hensel's lemma (the derivative of the norm in $r$ is $- 2$ modulo $\varpi$), we get $h(x,x) = 0$, and similarly $h(y,y) = 0$. So $\Lambda = R \perp P^{m}$ with $P$ the plane with Gram matrix $\begin{pmatrix}
0 & \varpi^{- 1} \\
{\overline{\varpi}}^{- 1} & 0
\end{pmatrix}$ and $R$ unimodular of rank $s$. The form $h\operatorname{mod}\varpi$ on $R/\varpi R$ is a non-degenerate symmetric form over ${\mathbb{F}}_{p}$; it can be diagonalized, $\langle u\rangle$ depends only on the square class of $u\operatorname{mod}\varpi$ (units $\equiv 1\operatorname{mod}\varpi$ are norms), and $\langle u,v\rangle \cong \langle 1,uv\rangle$. So $R \cong \langle 1,\ldots,1,d\rangle$, and $\Lambda$ is determined by $z$, $s$ and $\chi_{\varpi}(d)$, where $\chi_{\varpi}$ is the norm residue symbol of ${\mathbb{K}}_{\varpi}/{\mathbb{K}}_{\varpi}^{+}$ on units, $\chi_{\varpi}(u) = ( u\operatorname{mod}\varpi/p )$.

\emph{Product formula.} Let $\delta = \det h \in {\mathbb{K}}^{+}$. At the real places $\delta > 0$ is a norm, and at the finite places $v \neq \varpi$, $\chi_{v}(\delta) = 1$ by the above. By the product formula $\chi_{\varpi}(\delta) = 1$. Since $\det P = - \nu^{- 1}$ and $\nu$ is a norm, $\chi_{\varpi}( \det P ) = \chi_{\varpi}( - 1) = ( - 1/p)$, hence $\chi_{\varpi}(d) = ( - 1/p)^{m}$. If $s > 0$ this determines $\Lambda$; if $s = 0$ it requires $( - 1/p)^{z/2} = 1$. So all completions are determined by $(z,s)$, and two such lattices lie in one genus. (Their spaces are isometric: they are locally isometric everywhere, so their determinants agree modulo local norms at every place, hence modulo global norms by the Hasse norm theorem for the cyclic extension ${\mathbb{K}}/{\mathbb{K}}^{+}$, and \cite[Thm 2.2(i)]{Shi08} applies.) Conversely, if the conditions hold, the local norm classes of the determinants satisfy the product formula, so by global class field theory (the norm residue symbols of an element of ${\mathbb{K}}^{+}$ can be prescribed at all places, equal to 1 at almost all, subject only to the product formula) there is $\delta \in {\mathbb{K}}^{+}$, totally positive, with these local classes; \cite[Thm 2.2(ii)]{Shi08} gives a positive definite Hermitian space with determinant class $\delta$, and a lattice with the prescribed completions exists in it. For $s = z$, $m = 0$ and $\chi_{\varpi}(d) = 1$, so the discriminant of $U/\varpi U$ is a square.
\end{proof}

The standard mass of \cite[§3.3.2]{Jur15} is

\begin{equation}\label{p1:eq:D.1}
\text{std}_{z} = 2^{1 - zr}\prod_{j = 1}^{z}|L( 1 - j,\chi^{j} )| \cdot \begin{cases}
1 & ( z\text{ even} ) \\
2^{- 1} & ( z\text{ odd} )
\end{cases},\quad r = \frac{p - 1}{2},
\end{equation}

where $\chi$ is the quadratic character of ${\mathbb{K}}/{\mathbb{K}}^{+}$, $\chi^{j}$ is the trivial character for even $j$, and $L( 1 - j,\chi^{j} )$ is the $L$-function of ${\mathbb{K}}^{+}$. By \cite[Satz 3.3.15]{Jur15} it is the mass of the genus $G_{z}^{\mathbb{K}}$ of \cite[§3.3.1]{Jur15}, whose local shape at the ramified place is hyperbolic for even $z$ and hyperbolic plus one rank-1 summand for odd $z$; in our notation this is the genus of type $( z,z\operatorname{mod}2 )$, whenever that genus exists.

For other $s$ we count pairs. Let $U$ be of type $(z,z)$ and $Z$ of type $(z,s)$, $z - s = 2m$. Then $U \subset Z$ with $Z^{\ast} \subset U$ if and only if $W = \varpi Z/\varpi U$ is an $m$-dimensional totally isotropic subspace of the quadratic space $U/\varpi U$: indeed $h( \varpi^{- 1}u,\varpi^{- 1}u' ) = h(u,u')/\nu$ lies in $\varpi^{- 1}\mathcal{O}$ if and only if $h(u,u') \equiv 0\operatorname{mod}\varpi$, and then $Z^{\ast} = \{ x \in U:h(x,u) \in \varpi\mathcal{O}\text{ for all }u \in W \}$ has index $p^{m}$ in $U$, so $\left\lbrack Z:Z^{\ast} \right\rbrack = p^{2m}$ and $Z$ has type $(z,s)$. Conversely every $Z$ contains $\prod_{i = 1}^{m}( p^{i} + 1 )$ such $U$, one for each Lagrangian subspace of $Z/Z^{\ast}$ (Lemma~\ref{p1:Lemma:4.4}). By Proposition~\ref{p1:Proposition:D.1} all these $Z$ lie in one genus, so with $I(z,m)$ the number of $m$-dimensional totally isotropic subspaces of $U/\varpi U$, which depends only on $z$, $m$ and the type of $U/\varpi U$ given by Proposition~\ref{p1:Proposition:D.1},

\begin{equation}\label{p1:eq:D.2}
\operatorname{mass}(z,s) \cdot \prod_{i = 1}^{m}( p^{i} + 1 ) = \operatorname{mass}(z,z) \cdot I(z,m).
\end{equation}

For a non-degenerate quadratic space of dimension $n$ over ${\mathbb{F}}_{p}$, $I(n,m) = \prod_{i = 0}^{m - 1}( p^{2(k - i)} - 1 )/( p^{i + 1} - 1 )$ if $n = 2k + 1$, and $I(n,m) = \prod_{i = 0}^{m - 1}( p^{k - i} - \varepsilon )( p^{k - i - 1} + \varepsilon )/( p^{i + 1} - 1 )$ if $n = 2k$ and the space has type $\varepsilon = \pm 1$. Taking $s = z\operatorname{mod}2$ in \eqref{p1:eq:D.2} gives $\operatorname{mass}(z,z)$ from \eqref{p1:eq:D.1} whenever the genus $( z,z\operatorname{mod}2 )$ exists, that is, unless $z \equiv 2\:( \operatorname{mod}4 )$ and $p \equiv 3\:( \operatorname{mod}4 )$; and then \eqref{p1:eq:D.2} gives every $\operatorname{mass}(z,s)$. For $p = 5,17,31$ this covers all genera we need. For $p = 7$ the only genus we need is $(4,4)$ (Table~\ref{p1:tab:D1}), and \eqref{p1:eq:D.1}–\eqref{p1:eq:D.2} give $\operatorname{mass}(z,s)$ for $z = 1,3,4$. But the triangular system \eqref{p1:eq:D.3} for $z = 3,4$ needs $\operatorname{mass}^{\varnothing}(2)$, which \eqref{p1:eq:D.3} for $z = 2$ takes from $\operatorname{mass}(2,2)$, and \eqref{p1:eq:D.5} for $(4,4)$ uses $\operatorname{mass}(2,2)$ for the complement of $A_{6}^{2}$; the genus $(2,0)$ is empty. We determine the genus $(2,2)$ directly. Its trace lattices are even, of rank 12 and determinant $7^{2}$. A rootless one would have minimum at least 4 and so centre density at least $7^{- 1} \approx 0.143$, more than the bound $0.06279$ of \cite[Table 3]{CE03} in dimension 12. So every $U$ of type $(2,2)$ has a root, and by \eqref{p1:eq:4.2} $U = A_{6}^{k} \perp U'$ with $k \geq 1$ and $U'$ rootless of type $(2 - k,2 - k)$. If $k = 1$, the trace lattice of $U'$ is even, of rank 6 and determinant 7, with minimum at least 4, so its centre density is at least $7^{- 1/2} \approx 0.378$, more than the bound $0.08084$ of \cite[Table 3]{CE03} in dimension 6. Hence $k = 2$, the genus $(2,2)$ consists of $A_{6}^{2}$ alone, and by \eqref{p1:eq:4.2} $\operatorname{mass}(2,2) = 1/( (2 \cdot 7)^{2} \cdot 2! ) = 1/392$. The computation \calcref{C2,C9} takes $\operatorname{mass}(z,z)$ for even $z$ from the closed form $2^{- zr}\prod_{j = 1}^{z}|L( 1 - j,\chi^{j} )| \cdot ( p^{z/2} + ( \frac{- 1}{p} )^{z/2} )$; for $p \geq 5$ it agrees with \eqref{p1:eq:D.1}–\eqref{p1:eq:D.2} in every case we use in which the genus $(z,0)$ exists, and for $p = 7$, $z = 2$ it gives $1/392$, the value just proved. For $p = 3$ and $z \equiv 2\:( \operatorname{mod}4 )$ we use instead Theorem~\ref{p1:Theorem:D.5} of \S\ref{p1:sec:D.4}, which computes the masses of all genera over the Eisenstein integers from the masses of maximal lattices \cite{GHY01}; for $z = 6$ and $z = 10$ it gives $\operatorname{mass}(z,z) = 13/235146240$ and $8899/31345665638400$. As an independent check, these values agree with the mass formula for unimodular Hermitian lattices over ${\mathbb{Z}}\left\lbrack \zeta_{3} \right\rbrack$ of \cite[Thm 5.6]{HK89} (also quoted in \cite[§3.7.1]{Jur15}), and \cite[Table 4.8]{Jur15}, reproducing Feit's classification, has exactly one rootless class for $z = 6$, the Coxeter–Todd lattice, and exactly two for $z = 10$, as \eqref{p1:eq:D.3} predicts (the misprints in the mass column of that table, at $N = 2$ and $N = 11$, do not concern $z = 6,10$).

\subsection{Rootless unimodular lattices}\label{p1:sec:D.2}

By \eqref{p1:eq:4.2} every $U$ of type $(z,z)$ is uniquely $A_{p - 1}^{k} \perp U'$ with $U'$ rootless of type $(z - k,z - k)$, and conversely every such sum is of type $(z,z)$ and so lies in the genus. Since $|U(U)| = (2p)^{k}k!|U(U')|$, summing over the genus gives

\begin{equation}\label{p1:eq:D.3}
\operatorname{mass}(z,z) = \sum_{k = 0}^{z}\frac{\operatorname{mass}^{\varnothing}(z - k)}{(2p)^{k}k!},
\end{equation}

where $\operatorname{mass}^{\varnothing}(n)$ is the sum of $1/|U(U')|$ over the rootless $U'$ of type $(n,n)$ ($\operatorname{mass}^{\varnothing}(0) = 1$). This triangular system gives $\operatorname{mass}^{\varnothing}(z)$ from the masses of \S\ref{p1:sec:D.1} \calcref{C2}. In particular $\operatorname{mass}^{\varnothing}(z) = 0$ for the ranks used in reason~(iii) of Proposition~\ref{p1:Proposition:3.3}, and for $p = 31$, $z = 1$, $\operatorname{mass}(1,1) = 9/62$ and $\operatorname{mass}^{\varnothing}(1) = 9/62 - 1/62 = 4/31$.

\subsection{Rootless masses for $p = 5,7,17$}\label{p1:sec:D.3}

Let $Z$ be an $\mathcal{O}$-lattice of type $(z,s)$ with $z(p - 1) \leq 32$, and $p \geq 5$. The roots of $Z$ (vectors of trace norm 2) span a root lattice on which $\zeta_{p}$ acts without fixed vectors.

\begin{lemma}\label{p1:Lemma:D.2}
The irreducible components of this root lattice are $A_{p - 1}$ (of rank 1 over $\mathcal{O}$) and, for $p = 5$ only, $E_{8}$ (of rank 2).
\end{lemma}

\begin{proof}
If $\zeta_{p}$ permuted $p$ components cyclically, the sum of the orbit of a root would be a non-zero fixed vector. So each component $C$ is preserved, and $\zeta_{p}|_{C}$ is an automorphism of order $p$ without fixed vector; its characteristic polynomial is a power of $\Phi_{p}$, so $p - 1$ divides the rank $n$ of $C$. For $C = A_{n}$, $\operatorname{Aut} C = S_{n + 1} \times \{ \pm 1 \}$, an element of order $p$ is a permutation, and its fixed space in $A_{n}$ has dimension one less than its number of cycles, so it is a single $p$-cycle and $n = p - 1$. For $C = D_{n}$ an element of order $p$ is a signed permutation ($|\operatorname{Aut} D_{4}| = 2^{7}3^{2}$ has no element of order $p \geq 5$) which, after conjugation, has all signs $+$ on its $p$-cycles, and it fixes the sum of the coordinates of a cycle. For $E_{6}$, $p - 1~|~6$ gives $p = 7$, but $7$ does not divide $|\operatorname{Aut} E_{6}|$; $p - 1~|~7$ is impossible for $E_{7}$; for $E_{8}$, $p - 1~|~8$ gives $p = 5$, and such elements exist (characteristic polynomial $\Phi_{5}^{2}$).
\end{proof}

On $A = A_{p - 1}$ every root generates $A$ as an $\mathcal{O}$-module, so its root sublattices are $0$ and $A$, and $c(A) = - 1$ in the notation of Proposition~\ref{p1:Proposition:C.2}; $|U(A)| = 2p$. In $E_{8}$ with an element of order 5 of characteristic polynomial $\Phi_{5}^{2}$, the $\mathcal{O}$-submodules generated by roots are $0$, twelve copies of $A_{4}$, six copies of $A_{4}^{2}$ (the orthogonal complement of $A_{4}$ in $E_{8}$ is again $A_{4}$), and $E_{8}$, so $c( E_{8} ) = - (1 - 12 + 6) = 5$, and $|U( E_{8} )| = 600$. The proof of Proposition~\ref{p1:Proposition:C.2} applies verbatim over $\mathcal{O}$ and gives

\begin{equation}\label{p1:eq:D.4}
\operatorname{mass}^{\varnothing}(z,s) = \sum_{a,b}( - 1)^{a}5^{b}\frac{A( A^{a}E_{8}^{b} )}{(2p)^{a}a! \cdot 600^{b}b!},
\end{equation}

where $A(T) = \sum_{Z}r(T,Z)/|U(Z)|$ over the genus $(z,s)$, $r(T,Z)$ is the number of $\mathcal{O}$-linear isometric embeddings $T \rightarrow Z$, and $b = 0$ unless $p = 5$.

\textbf{Computing $A(T)$.} An embedding $\iota:T \rightarrow Z$ extends to $T \otimes {\mathbb{Q}}$, and $\iota^{- 1}(Z)$ is an overlattice $T_{C}$ of $T$ given by an isotropic subspace $C$ of $D(T) = {\mathbb{F}}_{p}^{a}$ \cite[Prop. 1.4.1]{Nik79} (all subspaces are $\mathcal{O}$-stable, since $\mathcal{O}$ acts on $D(T)$ through $\mathcal{O}/\varpi = {\mathbb{F}}_{p}$). So $A(T) = \sum_{C}A_{\text{prim }}( T_{C} )$ with $A_{\text{prim}}$ counting primitive embeddings. For a primitive $T' \subset Z$ of rank $n$ and $D(T') = {\mathbb{F}}_{p}^{s'}$, the complement $Y = T'^{\perp}$ is an $\mathcal{O}$-lattice of type $(z - n,s - s' + 2k)$ (by the argument given in \S\ref{p1:sec:D.4.4} for $p = 3$, which applies to every odd $p$) and $Z$ is the gluing of $T' \perp Y$ along an anti-isometry $\gamma$ from a $k$-dimensional subspace $\mathcal{H} \subset D(T')$ onto a subspace of $D(Y)$ \cite[§1.5, Prop. 1.5.1]{Nik79}; conversely every such gluing is of type $(z,s)$, hence in the genus (Proposition~\ref{p1:Proposition:D.1}). Counting the data $( \mathcal{H},\gamma,Y )$ with weights $1/|U(Y)|$ as in Proposition~\ref{p1:Proposition:4.1},

\begin{multline}\label{p1:eq:D.5}
A_{\text{prim }}(T') = \sum_{\mathcal{H}}\frac{\text{emb}( \mathcal{H},D(T') ) \cdot \text{ emb}( \mathcal{H}^{-},D( Y_{\mathcal{H}} ) )}{|O( \mathcal{H} )|}\\ \cdot \operatorname{mass}( z - n,s - s' + 2\dim\mathcal{H} ),
\end{multline}

where $\mathcal{H}$ runs over the isometry types of (possibly degenerate) quadratic spaces over ${\mathbb{F}}_{p}$, $\text{emb}( \mathcal{H},D )$ is the number of isometric embeddings of $\mathcal{H}$ into $D$, computed by Witt's theorem, $\mathcal{H}^{-}$ is $\mathcal{H}$ with the form negated, and $D( Y_{\mathcal{H}} )$ is the discriminant form of the genus of $Y$, determined by Proposition~\ref{p1:Proposition:D.1}. With the masses of \S\ref{p1:sec:D.1} this gives every $\operatorname{mass}^{\varnothing}(z,s)$ in exact arithmetic \calcref{C9}.

{\small
\begin{longtable}{lrrl}
\caption{Rootless masses of the genera $(z,s)$ over ${\mathbb{Z}}\left\lbrack \zeta_{p} \right\rbrack$ used in \S\ref{p1:sec:4.2} and Appendix~\ref{p1:sec:B.4} \calcref{C9,C2}.}\label{p1:tab:D1}\\
\toprule
\textrm{$p$, $(z,s)$} & \textrm{$\operatorname{mass}^{\varnothing}(z,s)$} & \textrm{approx.} & \textrm{used for} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{$p$, $(z,s)$} & \textrm{$\operatorname{mass}^{\varnothing}(z,s)$} & \textrm{approx.} & \textrm{used for} \\
\midrule
\endhead
5, $(4,4)$ & $1/72000$ & $1.39 \times 10^{- 5}$ & $5 - (4,16) - 4$ \\
5, $(5,5)$ & $1/150000$ & $6.67 \times 10^{- 6}$ & $5 - (5,12) - 5$ \\
5, $(6,6)$ & $191/7200000$ & $2.65 \times 10^{- 5}$ & $5 - (6,8) - 6$ \\
5, $(6,4)$ & $4567/1440000$ & $3.17 \times 10^{- 3}$ & $5 - (6,8) - 4$ \\
5, $(7,7)$ & $10358729/11340000000$ & $9.13 \times 10^{- 4}$ & $5 - (7,4) - 3$ (first step) \\
5, $(7,5)$ & $16927/28800$ & $0.588$ & $5 - (7,4) - 3$ (second step) \\
5, $(7,3)$ & $799867/1440000$ & $0.5555$ & $5 - (7,4) - 3$ \\
5, $(8,0)$ & $168947/138240000$ & $1.22 \times 10^{- 3}$ & $5 - (8,0) - 0$ \\
7, $(4,4)$ & $439/395136$ & $1.11 \times 10^{- 3}$ & $7 - (4,8) - 4$ \\
17, $(2,0)$ & $1/12$ & $0.0833$ & $17 - (2,0) - 0$ \\
31, $(1,1)$ & $4/31$ & $0.129$ & $31 - (1,2) - 1$ \\
\bottomrule
\end{longtable}
}

\textbf{Checks.} For $p = 5$, $(2,0)$ and $(4,0)$, \eqref{p1:eq:D.4} gives that $E_{8}$ and $E_{8}^{2}$ are the only lattices, with masses $1/600$ and $1/720000 = 1/( 600^{2} \cdot 2 )$. For $s = z$, \eqref{p1:eq:D.4} agrees with \eqref{p1:eq:D.3}. Three values are compared with the Leech lattice $\Lambda$: an element $g \in \operatorname{Co}_{0}$ with $g^{p} = 1$ and no fixed vector makes $\Lambda$ a rootless lattice of type $( 24/(p - 1),0 )$, and the genus contains no other rootless lattice since $\Lambda$ is the only rootless even unimodular lattice of rank 24; so the rootless mass is $\#\{ \text{such }g\text{ up to conjugacy, weighted} \} = \sum 1/|C_{\operatorname{Co}_{0}}(g)|$, read from the character table of $2.\operatorname{Co}_{1}$ in GAP. The values $1/6048000$ ($p = 5$, $(6,0)$), $1/35280$ ($p = 7$, $(4,0)$) and $1/312$ ($p = 13$, $(2,0)$) agree with \eqref{p1:eq:D.4} \calcref{C9}. Finally, for $17 - (2,0) - 0$ the value $1/12$ is the sum of $1/|U(Z)|$ over the six Hermitian classes whose trace lattices are the four lattices of \cite[Satz 3.6.9]{Jur15} (\S\ref{p1:sec:4.2}).

\subsection{The case $p = 3$ and the genera of $F$}\label{p1:sec:D.4}

For $p = 3$ the root lattices over $\mathcal{O} = {\mathbb{Z}}\lbrack\omega\rbrack$ include $D_{4}$, whose discriminant group has a 2-part, so the orthogonal complements of root sublattices of $Z$ leave the genera of \S\ref{p1:sec:D.1} and acquire a 2-adic level. \S\ref{p1:sec:D.4.1} describes these genera $(N,s,b)$ and \S\ref{p1:sec:D.4.2} proves a closed formula for their masses (Theorem~\ref{p1:Theorem:D.5}), anchored at the maximal lattices of \cite{GHY01}; in particular it gives the masses of the genera $(z,z)$ for $z = 6,10$, where the genus $(z,0)$ is empty. \S\ref{p1:sec:D.4.3} lists the root lattices over ${\mathbb{Z}}\lbrack\omega\rbrack$ and \S\ref{p1:sec:D.4.4} computes the rootless masses as in \S\ref{p1:sec:D.3}; \S\ref{p1:sec:D.4.5} gives the value for $(13,5)$ and the checks. \S\ref{p1:sec:D.4.6} treats the $\mathbb{Z}$-lattices $F$ of the genera $(20,6)$ for $p = 3$ and $(16,4)$ for $p = 5$ by the same inclusion–exclusion over root lattices, with the masses of the complements given by Siegel's mass formula; the new point there is a local formula (Theorem~\ref{p1:Theorem:D.10}) that expresses the local factor of a complement at a prime where $F$ is unimodular by counting on $F/pF$.

Throughout \S\ref{p1:sec:D.4.1}–\S\ref{p1:sec:D.4.5}, $p = 3$, $\mathcal{O} = {\mathbb{Z}}\lbrack\omega\rbrack$ with $\omega = \zeta_{3}$, $\varpi = 1 - \omega$ and $\chi = \chi_{- 3}$; for $p = 3$ the form $\widetilde{H}$ of Lemma~\ref{p1:Lemma:4.4} is $H$, written $h$ below, and $Z^{\#} = \{ x:h(x,Z) \subset \varpi^{- 1}\mathcal{O} \}$. The prime 2 is inert in ${\mathbb{Q}}(\omega)$ and $\mathcal{O}/2 = {\mathbb{F}}_{4}$. A \emph{root} is a vector of trace norm 2, that is, with $h(x,x) = 1$.

\subsubsection{Genera with a 2-adic level}\label{p1:sec:D.4.1}

An \emph{$\mathcal{O}$-lattice of type $(N,s,b)$} is a free $\mathcal{O}$-module $\Lambda$ of rank $N$ with a positive definite Hermitian form $h$ such that $h(\Lambda,\Lambda) \subset \varpi^{- 1}\mathcal{O}$, and, with $\Lambda^{\#} = \{ y:h(y,\Lambda) \subset \varpi^{- 1}\mathcal{O} \}$:

\begin{itemize}
\item at 3: $\varpi\Lambda_{3}^{\#} \subset \Lambda_{3}$ and $\Lambda_{3}^{\#}/\Lambda_{3} \cong {\mathbb{F}}_{3}^{s}$;
\item at 2: $2\Lambda_{2}^{\#} \subset \Lambda_{2}$ and $\Lambda_{2}^{\#}/\Lambda_{2} \cong {\mathbb{F}}_{4}^{b}$;
\item $\Lambda_{v}^{\#} = \Lambda_{v}$ at all other finite places.

\end{itemize}
Type $(N,s,0)$ is type $(N,s)$ of \S\ref{p1:sec:D.1}. As there, the trace form is even. On $D_{2}(\Lambda) = \Lambda_{2}^{\#}/\Lambda_{2}$ the form $\beta_{2}(x,y) = 2h(x,y)\operatorname{mod}2\mathcal{O}_{2}$ is a non-degenerate Hermitian form over ${\mathbb{F}}_{4}$ ($\beta_{2}( x,\Lambda_{2}^{\#} ) = 0$ means $h( x,\Lambda_{2}^{\#} ) \subset \mathcal{O}_{2}$, that is $x \in \Lambda_{2}$); on $D_{3}(\Lambda) = \Lambda_{3}^{\#}/\Lambda_{3}$ the form $\beta_{3}(x,y) = 3h(x,y)\operatorname{mod}\varpi$ is a non-degenerate symmetric form over ${\mathbb{F}}_{3}$. Since the trace form is $(x,y) = 2\text{ Re }h(x,y)$, the discriminant form of the trace lattice is $q(x) = 2h(x,x)\operatorname{mod}2{\mathbb{Z}}$, and $\beta_{3}(x,x) = (3/2)q(x)\operatorname{mod}3$ is the value $Q(x)$ of the convention of \S\ref{p1:sec:B.1.1} (Table~\ref{p1:tab:3}).

\begin{lemma}\label{p1:Lemma:D.3}
Let $\Lambda$ be a lattice over $\mathcal{O}_{2} = {\mathbb{Z}}_{2}\lbrack\omega\rbrack$ with a Hermitian form, $2\Lambda^{\#} \subset \Lambda \subset \Lambda^{\#}$ and $\Lambda^{\#}/\Lambda \cong {\mathbb{F}}_{4}^{b}$. Then $\Lambda \cong \langle 1\rangle^{N - b} \perp \langle 2\rangle^{b}$.
\end{lemma}

\begin{proof}
On $W_{2} = \Lambda/2\Lambda^{\#}$ the form $h\operatorname{mod}2$ is a non-degenerate Hermitian form over ${\mathbb{F}}_{4}$. If $W_{2} \neq 0$, some $h(x,x)$ is a unit: otherwise $h(x,y) + h(y,x) \equiv 0$ for all $x,y$, and replacing $y$ by $\omega y$ gives $h \equiv 0$. Since ${\mathbb{Q}}_{2}(\omega)/{\mathbb{Q}}_{2}$ is unramified, every unit of ${\mathbb{Z}}_{2}$ is a norm of a unit, so $\langle 1\rangle$ splits off. When $W_{2} = 0$, $\Lambda = 2\Lambda^{\#}$ and $h/2$ is unimodular on $\Lambda$; the same argument gives $\langle 2\rangle^{b}$.
\end{proof}

\begin{proposition}\label{p1:Proposition:D.4}
The $\mathcal{O}$-lattices of type $(N,s,b)$ form at most one genus. The genus exists if and only if $0 \leq s \leq N$, $N \equiv s\:( \operatorname{mod}2 )$, $0 \leq b \leq N$, and $s > 0$ or $( - 1)^{N/2 + b} = 1$. Write $m = (N - s)/2$. The form $\beta_{3}$ on $D_{3}(\Lambda)$ has determinant $( - 1)^{m + b}$ modulo squares; for even $s$ its type (hyperbolic $+ 1$, anisotropic part of dimension 2 $- 1$) is $\tau = ( - 1)^{N/2 + b}$.
\end{proposition}

\begin{proof}
At 3, the proof of Proposition~\ref{p1:Proposition:D.1} gives $\Lambda_{3} \cong R \perp P^{m}$ with $R \cong \langle 1,\ldots,1,d\rangle$ unimodular of rank $s$, determined by $N$, $s$ and $\chi_{\varpi}(d)$; the form $h\operatorname{mod}\varpi$ on $R/\varpi R$ is isometric to $\beta_{3}$ (send $x \in R$ to $x/\varpi \in R^{\#}$; then $3h(x/\varpi,y/\varpi) = h(x,y)$). At 2, Lemma~\ref{p1:Lemma:D.3} determines $\Lambda_{2}$ by $b$. At the other places $\Lambda_{v}$ is unimodular, hence unique (proof of Proposition~\ref{p1:Proposition:D.1}). For the product formula, let $\delta = \det h$. At 2, $\delta \in 2^{b}{\mathbb{Z}}_{2}^{\times}$, and since ${\mathbb{Q}}_{2}(\omega)$ is unramified the norms are the elements of even valuation, so $\chi_{2}(\delta) = ( - 1)^{b}$. The other places $v \neq 3$ contribute 1, and at 3, $\chi_{\varpi}(\delta) = \chi_{\varpi}(d) \cdot ( - 1/3)^{m}$ as in the proof of Proposition~\ref{p1:Proposition:D.1}. Hence $\chi_{\varpi}(d) = ( - 1)^{m + b}$, which is the determinant of $\beta_{3}$ modulo squares; for $s = 2l$, $\tau = ( - 1)^{l}\det\beta_{3} = ( - 1)^{l + m + b} = ( - 1)^{N/2 + b}$. For $s = 0$ this is the condition $( - 1)^{N/2 + b} = 1$. Uniqueness of the genus and existence follow as in Proposition~\ref{p1:Proposition:D.1}, with \cite[Thm 2.2]{Shi08}.
\end{proof}

\subsubsection{The masses of the genera $(N,s,b)$}\label{p1:sec:D.4.2}

For $m \geq 0$ let $u_{m} = \prod_{i = 1}^{m}( 2^{i} - ( - 1)^{i} )$ and $g_{m} = \prod_{i = 1}^{m}( 9^{i} - 1 )$. Put

\begin{gather*}
\lambda_{2}(N,b) = \frac{u_{N}}{u_{N - b}u_{b}},\quad\lambda_{3}(N,s) = \frac{2g_{\left\lfloor {N/2} \right\rfloor}}{g_{m}o_{s}},\\ o_{0} = 1,\quad o_{2l + 1} = 2g_{l},\quad o_{2l} = 2( 3^{l} - \tau )g_{l - 1}\quad(l \geq 1),
\end{gather*}

with $m = (N - s)/2$ and $\tau$ as in Proposition~\ref{p1:Proposition:D.4}. Here $|U_{b}( {\mathbb{F}}_{4} )| = 2^{b(b - 1)/2}u_{b}$, and $o_{s}$ is the order of the orthogonal group of $( D_{3},\beta_{3} )$ divided by its power of 3.

\begin{theorem}\label{p1:Theorem:D.5}
Let $N \geq 1$. If the genus of type $(N,s,b)$ exists, its mass is

\begin{equation}\label{p1:eq:D.6}
\operatorname{mass}(N,s,b) = 2^{- N}\prod_{j = 1}^{N}|L( 1 - j,\chi^{j} )| \cdot \lambda_{3}(N,s) \cdot \lambda_{2}(N,b).
\end{equation}

\end{theorem}

At rank zero we instead set $\operatorname{mass}(0,0,0) = 1$, the mass of the zero lattice, and give non-existing types mass zero. The empty-product expression \eqref{p1:eq:D.6} is not applied at rank zero. These conventions also apply to the zero-rank complements in \eqref{p1:eq:D.9}.

For $b = 0$ and $s = N\operatorname{mod}2$ this is \eqref{p1:eq:D.1}: $\lambda_{3} = 2$ for $s = 0$ and $\lambda_{3} = 1$ for $s = 1$. Theorem~\ref{p1:Theorem:D.5} covers every existing type $(N,s,b)$ of positive rank, including the genera $(z,z)$ with $z \equiv 2\:( \operatorname{mod}4 )$, where it is anchored at the maximal lattices with $s = 2$, $\tau = - 1$; for instance $\operatorname{mass}(6,6,0) = 13/235146240$ and $\operatorname{mass}(10,10,0) = 8899/31345665638400$. Being the true masses, the values \eqref{p1:eq:D.6} with $b = 0$ satisfy \eqref{p1:eq:D.2}.

The proof has two steps. The genera with $b \leq 1$ and $s \leq 2$ that contain maximal lattices are given by \cite{GHY01}; the others are reached from them by counting pairs of lattices of index 3 (Lemma~\ref{p1:Lemma:D.6}) and of index 4 (Lemma~\ref{p1:Lemma:D.7}).

\textbf{The maximal lattices.} \cite{GHY01} computes the mass of a genus of lattices that are maximal among lattices with $h(x,x) \in {\mathbb{Z}}$ (for $k = {\mathbb{Q}}$, $d = 1$, absolute rank $N$):

\begin{equation}\label{p1:eq:D.7}
\text{Mass}(\Lambda) = 2^{- N}|L(M)| \cdot \tau(G) \cdot \prod_{v \in S}\lambda_{v},\quad L(M) = \prod_{j = 1}^{N}L( 1 - j,\chi^{j} ),\quad\tau(G) = 2,
\end{equation}

\cite[(2.12), Prop. 2.13, (4.2), (4.3), Prop. 4.4, 4.5]{GHY01}, with $\lambda_{v} = q^{- N( {\overline{H}}^{0} )}|{\overline{H}}^{0}( {\mathbb{F}}_{q} )|/q^{- N( \overline{G} )}|\overline{G}({\mathbb{F}}_{q})|$ and $S$ the set of places where the reduction $\overline{G}$ of the stabilizer differs from that of the quasi-split model. The mass is positive while $L(M) < 0$ for $N \equiv 2\:( \operatorname{mod}4 )$, so the product of $L$-values is read in absolute value. The local factors needed are \cite[Tables 1, 2]{GHY01}:

{\small
\begin{longtable}{llll}
\caption{The maximal lattices and their local factors in \cite{GHY01}. The last column is the factor $\lambda_{3}(N,s)$, $\lambda_{2}(N,b)$ of \eqref{p1:eq:D.6}.}\label{p1:tab:D2}\\
\toprule
\textrm{local type} & \textrm{$\overline{G}$} & \textrm{$\lambda_{v}$ of \cite{GHY01}} & \textrm{factor in \eqref{p1:eq:D.6}} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{local type} & \textrm{$\overline{G}$} & \textrm{$\lambda_{v}$ of \cite{GHY01}} & \textrm{factor in \eqref{p1:eq:D.6}} \\
\midrule
\endhead
$p = 2$, $b = 0$ & $U_{N}$ & $1$ ($2 \notin S$) & $\lambda_{2}(N,0) = 1$ \\
$p = 2$, $b = 1$, $N$ odd & $U_{N - 1} \times \operatorname{U}_{1}$ & $( 2^{N} + 1 )/3$ & $\lambda_{2}(N,1)$ \\
$p = 2$, $b = 1$, $N$ even & $U_{N - 1} \times \operatorname{U}_{1}$ & $( 2^{N} - 1 )/3$ & $\lambda_{2}(N,1)$ \\
$p = 3$, $N$ odd, $s = 1$ & ${\mathbb{Z}}/2 \times \operatorname{Sp}_{N - 1}$ & $1/2$ & $\lambda_{3} = 2 \cdot 1/2 = 1$ \\
$p = 3$, $N$ even, $s = 0$, $\tau = + 1$ & $\operatorname{Sp}_{N}$ & $1$ ($3 \notin S$) & $\lambda_{3} = 2$ \\
$p = 3$, $N$ even, $s = 2$, $\tau = - 1$ & $\operatorname{Sp}_{N - 2} \times O_{2}^{-}$ & $( 3^{N} - 1 )/8$ & $\lambda_{3} = ( 3^{N} - 1 )/4$ \\
\bottomrule
\end{longtable}
}

The factor 2 in $\lambda_{3}$ is $\tau(G)$. To identify these lattices with our types it suffices, by Lemma~\ref{p1:Lemma:D.3} and Proposition~\ref{p1:Proposition:D.4}, to compare the numerical invariants. The lattice $\Delta = A_{E}e \oplus \mathfrak{D}^{- 1}f$ of \cite[(3.2)]{GHY01} is the plane $P$ at 3 (after replacing $f$ by $- f$) and is unimodular at 2. The lattice $A_{D}$ at 3 with $\alpha = - 1$ is $\mathcal{O} \oplus \mathcal{O}z$ with the form $\langle 1,1\rangle$: the unit parts of $N( x_{1} )$ and $N( x_{2} )$ are $1\operatorname{mod}3$, so their sum does not cancel the denominator; $R/\varpi R$ is anisotropic, so $s = 2$, $\tau = - 1$. At 2 with $\alpha = 2$ it is $\mathcal{O}_{2} \oplus \mathcal{O}_{2}z$ with the form $\langle 1, - 2\rangle \cong \langle 1,2\rangle$, so $b = 1$. Conversely the lattices with $b \geq 2$ ($\langle 2,2\rangle$ lies in a unimodular lattice), $s \geq 3$, or $s = 2$, $\tau = + 1$ (an isotropic vector of $D_{3}$ gives an overlattice) are not maximal; \cite{GHY01} treats only these extremal vertices (p. 102). In each row of Table~\ref{p1:tab:D2} the last column equals the corresponding factor of \eqref{p1:eq:D.6}, so \eqref{p1:eq:D.6} holds for the genera $( N,s_{0},b_{0} )$ with $b_{0} \in \{ 0,1 \}$ and $s_{0} = 1$ ($N$ odd), $s_{0} = 0$ ($N$ even, $\tau = + 1$), $s_{0} = 2$ ($N$ even, $\tau = - 1$).

For a non-degenerate quadratic space over ${\mathbb{F}}_{3}$ of dimension $n$ (and type $\tau$ if $n = 2l$) let $I_{O}(n)$ be its number of isotropic lines, $( 3^{n - 1} - 1 )/2$ for odd $n$ and $( 3^{l} - \tau )( 3^{l - 1} + \tau )/2$ for $n = 2l$; for a non-degenerate Hermitian space over ${\mathbb{F}}_{4}$ of dimension $n$ let $I_{\operatorname{U} }(n) = ( 2^{n} - ( - 1)^{n} )( 2^{n - 1} - ( - 1)^{n - 1} )/3$ be its number of isotropic lines.

\begin{lemma}\label{p1:Lemma:D.6}
If $N - s \geq 2$, then $\operatorname{mass}(N,s + 2,b) \cdot I_{O}(s + 2) = \operatorname{mass}(N,s,b) \cdot ( 3^{N - s} - 1 )/2$, where $I_{O}(s + 2)$ is taken for the form of type $(N,s + 2,b)$.
\end{lemma}

\begin{proof}
Count the pairs $\Lambda' \subset \Lambda$ of $\mathcal{O}$-lattices of index 3 with $\Lambda$ of type $(N,s,b)$ and $\Lambda'$ of type $(N,s + 2,b)$, weighted by $1/|U(\Lambda)|$ and $1/|U(\Lambda')|$; by the orbit–stabilizer relation both weighted counts are equal. Only the completions at 3 change.

\emph{Sublattices.} A sublattice of index 3 is the kernel of a non-zero linear form $f$ on $\Lambda/\varpi\Lambda$. If $\Lambda'$ satisfies $\varpi\Lambda'^{\#} \subset \Lambda'$, then $\varpi\Lambda^{\#} \subset \varpi\Lambda'^{\#} \subset \Lambda'$, so $f$ vanishes on $\varpi\Lambda^{\#}/\varpi\Lambda$ and is a form on $W = \Lambda/\varpi\Lambda^{\#}$. Conversely, for such $f$, non-degeneracy of $a$ on $W$ (Lemma~\ref{p1:Lemma:4.4}) gives $f = a( \cdot ,v)$ with $v \in \Lambda \smallsetminus \varpi\Lambda^{\#}$, and $\Lambda' = \{ x \in \Lambda:h(x,v) \in \mathcal{O} \}$. Then $v/\varpi \in \Lambda'^{\#} \smallsetminus \Lambda^{\#}$, comparing indices $\Lambda'^{\#} = \Lambda^{\#} + {\mathbb{Z}}_{3}v/\varpi$, and $\varpi\Lambda'^{\#} = \varpi\Lambda^{\#} + {\mathbb{Z}}_{3}v \subset \Lambda'$ because $h(v,v) \in {\mathbb{Z}}_{3}$; so $D_{3}(\Lambda') \cong {\mathbb{F}}_{3}^{s + 2}$. The forms $f$ correspond to the hyperplanes of $W$, of which there are $( 3^{N - s} - 1 )/2$.

\emph{Overlattices.} If $\Lambda' \subset \Lambda$, then $\Lambda \subset \Lambda^{\#} \subset \Lambda'^{\#}$ and $I = \Lambda/\Lambda'$ is a line in $D' = D_{3}(\Lambda')$. For $x \in \Lambda'^{\#}$, $\Lambda' + {\mathbb{Z}}_{3}x$ is an $\mathcal{O}$-module since $(\omega - 1)x \in \varpi\Lambda'^{\#} \subset \Lambda'$, and it is integral if and only if $h(x,x) \in {\mathbb{Z}}_{3}$, that is $\beta_{3}(x,x) = 0$. Then $\varpi\Lambda^{\#} \subset \Lambda$ holds automatically, and $D_{3}(\Lambda) = I^{\perp}/I$ has dimension $s$. So the overlattices correspond to the isotropic lines of $D'$.

\emph{Types.} $D' \cong D_{3}(\Lambda) \perp$ (hyperbolic plane), so for even $s$ the type $\tau$ is unchanged; $b$ is unchanged. By Proposition~\ref{p1:Proposition:D.4} the lattices obtained lie in the genera $(N,s,b)$ and $(N,s + 2,b)$.
\end{proof}

\begin{lemma}\label{p1:Lemma:D.7}
If $N - b \geq 2$, then $\operatorname{mass}(N,s,b + 2) \cdot I_{\operatorname{U} }(b + 2) = \operatorname{mass}(N,s,b) \cdot I_{\operatorname{U} }(N - b)$.
\end{lemma}

\begin{proof}
Count pairs of index 4 at 2 as in Lemma~\ref{p1:Lemma:D.6}. A sublattice $\Lambda'$ of index 4 is the kernel of a form $f = h( \cdot ,v)\operatorname{mod}2$ on $W_{2} = \Lambda/2\Lambda^{\#}$ ($v \in \Lambda \smallsetminus 2\Lambda^{\#}$); the condition $2\Lambda'^{\#} = 2\Lambda^{\#} + \mathcal{O}_{2}v \subset \Lambda'$ holds if and only if $h(v,v) \in 2{\mathbb{Z}}_{2}$, that is the line of $v$ is isotropic in $W_{2}$, which has dimension $N - b$: there are $I_{\operatorname{U} }(N - b)$ of them. The overlattices of $\Lambda'$ of index 4 with $2\Lambda^{\#} \subset \Lambda$ correspond to the isotropic lines of $D_{2}(\Lambda')$, of dimension $b + 2$. By Lemma~\ref{p1:Lemma:D.3} and Proposition~\ref{p1:Proposition:D.4} the lattices lie in the stated genera; $s$ and $\tau$ are unchanged since the Hermitian space is the same.
\end{proof}

\begin{proof}
(of Theorem~\ref{p1:Theorem:D.5}) The right side of \eqref{p1:eq:D.6} satisfies the relations of Lemmas~\ref{p1:Lemma:D.6} and \ref{p1:Lemma:D.7}: $\lambda_{3}(N,s + 2)/\lambda_{3}(N,s) = ( g_{m}o_{s} )/( g_{m - 1}o_{s + 2} )$, where $g_{m}/g_{m - 1} = 9^{m} - 1 = 3^{N - s} - 1$ and $o_{s + 2}/o_{s}$ equals $9^{l + 1} - 1$ for $s = 2l + 1$, $( 3^{l + 1} - \tau )( 3^{l} + \tau )$ for $s = 2l \geq 2$ and $4$ for $s = 0$ ($\tau = + 1$), in each case $2I_{O}(s + 2)$; and $\lambda_{2}(N,b + 2)/\lambda_{2}(N,b) = u_{N - b}u_{b}/( u_{N - b - 2}u_{b + 2} ) = I_{\operatorname{U} }(N - b)/I_{\operatorname{U} }(b + 2)$. It agrees with the maximal lattices (Table~\ref{p1:tab:D2}). Every existing genus is reached from one of these: from $( N,s_{0},b_{0} )$ with $b_{0} = b\operatorname{mod}2$, Lemma~\ref{p1:Lemma:D.6} reaches every $s \leq N$ with $N - s$ even (each step needs $N - s \geq 2$, and the case $s = 2$, $\tau = + 1$ is one step from $s = 0$ with $I_{O}(2) = 2$; the case $s = 0$, $\tau = - 1$ is empty, consistent with $I_{O}(2) = 0$ for $\tau = - 1$), and Lemma~\ref{p1:Lemma:D.7} then reaches every $b \leq N$ with $b \equiv b_{0}$ (each step needs $N - b \geq 2$). In every step the genus on the far side is non-empty, since $I_{O}(n) > 0$ for $n \geq 3$ and $I_{\operatorname{U} }(n) > 0$ for $n \geq 2$. The genus $( N,s_{0},b_{0} )$ itself is non-empty: take maximal lattices at every place in $V = \langle 1\rangle^{N - 1} \perp \langle c\rangle$ with $c = 1$ for $b_{0} = 0$ and $c = 2$ for $b_{0} = 1$.
\end{proof}

\subsubsection{Root lattices over ${\mathbb{Z}}\lbrack\omega\rbrack$}\label{p1:sec:D.4.3}

\begin{lemma}\label{p1:Lemma:D.8}
The irreducible components of the root lattice of an $\mathcal{O}$-lattice are $A_{2}$, $D_{4}$, $E_{6}$, $E_{8}$, each with a unique $\mathcal{O}$-structure, with the data of Table~\ref{p1:tab:D3}.
\end{lemma}

\begin{proof}
For a root $r$, $(r,\omega r) = \operatorname{Tr} \overline{\omega} = - 1$, so $r$ and $\omega r$ lie in the same component and $\omega$ preserves each component $Y$, acting without fixed vectors ($1 + \omega + \omega^{2} = 0$). For $A_{n}$, $n \geq 2$, $\operatorname{Aut} Y = W \times \{ \pm 1 \}$ and an element of order 3 is a permutation in $S_{n + 1}$ whose fixed space has dimension one less than the number of cycles; so it is one 3-cycle and $n = 2$. $A_{1}$, $E_{7}$ and $D_{n}$ with $n$ odd have odd rank. For $D_{n}$, $n \geq 5$, $\operatorname{Aut} Y = W( B_{n} )$, and an element of order 3 is a signed permutation whose cycles have sign product $+ 1$, so it fixes a vector on each cycle. The four remaining lattices carry $\mathcal{O}$-structures (explicitly inside $E_{8} = \{ x \in \mathcal{O}^{4}:x\operatorname{mod}\varpi \in \text{ tetracode} \}$ with $h(x,y) = \frac{1}{3}\sum x_{i}\overline{y_{i}}$). Each such structure is an $\mathcal{O}$-lattice of the type in Table~\ref{p1:tab:D3}, and by Theorem~\ref{p1:Theorem:D.5} the masses of these genera are $1/6$, $1/72$, $1/1296$, $1/155520$, equal to $1/|U(Y)|$ for the given structures, whose unitary groups have orders $6$, $72$, $1296$, $155\,520$. For $A_{2}$ the unitary group is the centralizer of a rotation of order 3 in the dihedral group of order 12; for $D_{4}$ and $E_{6}$ the orders were checked by enumeration of $\operatorname{Aut} Y = W(F_{4})$ and $W(E_{6}) \times \{ \pm 1\}$, in each of which the fixed-point-free elements of order 3 form one conjugacy class; for $E_{8}$, the 240 roots are the vertices of the Witting polytope \cite[pp.~132--135]{Cox74}, whose symmetry group is the reflection group $G_{32} \cong C_{3} \times \operatorname{Sp}_{4}(3)$ of order $155\,520$ \cite{ST54}; the unitary group of $E_{8}$ preserves the roots, so it lies in $G_{32}$, and conversely $G_{32}$ is generated by reflections of order 3 in roots, which preserve the lattice spanned by the roots, so the two groups are equal; so each genus consists of one class and the structure is unique.
\end{proof}

{\small
\begin{longtable}{lrrlr>{\raggedright\arraybackslash\hspace{0pt}}p{0.336\linewidth}}
\caption{Irreducible root lattices over ${\mathbb{Z}}\lbrack\omega\rbrack$ and their root sublattices (as $\mathcal{O}$-modules), counted from explicit roots \calcref{C16}.}\label{p1:tab:D3}\\
\toprule
\textrm{$Y$} & \textrm{rank} & \textrm{$|U(Y)|$} & \textrm{type $(N,s,b)$} & \textrm{$c(Y)$} & \textrm{root sublattices} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{$Y$} & \textrm{rank} & \textrm{$|U(Y)|$} & \textrm{type $(N,s,b)$} & \textrm{$c(Y)$} & \textrm{root sublattices} \\
\midrule
\endhead
$A_{2}$ & 1 & 6 & $(1,1,0)$ & $- 1$ & $\varnothing$: 1, $A_{2}$: 1 \\
$D_{4}$ & 2 & 72 & $(2,0,1)$ & $3$ & $\varnothing$: 1, $A_{2}$: 4, $D_{4}$: 1 \\
$E_{6}$ & 3 & 1296 & $(3,1,0)$ & $- 24$ & $\varnothing$: 1, $A_{2}$: 12, $A_{2}^{2}$: 12, $D_{4}$: 9, $A_{2}^{3}$: 4, $E_{6}$: 1 \\
$E_{8}$ & 4 & $155\,520$ & $(4,0,0)$ & $324$ & $\varnothing$: 1, $A_{2}$: 40, $A_{2}^{2}$: 240, $D_{4}$: 90, $A_{2}^{3}$: 160, $D_{4}A_{2}$: 360, $E_{6}$: 40, $A_{2}^{4}$: 40, $E_{6}A_{2}$: 40, $D_{4}^{2}$: 45, $E_{8}$: 1 \\
\bottomrule
\end{longtable}
}

The discriminant modules are $D_{3}( A_{2} ) \cong {\mathbb{F}}_{3}$ with $\beta_{3} = \langle 1\rangle$, $D_{3}( E_{6} ) \cong {\mathbb{F}}_{3}$ with $\beta_{3} = \langle - 1\rangle$, and $D_{2}( D_{4} ) \cong {\mathbb{F}}_{4}$; so for $T = A_{2}^{a}D_{4}^{b}E_{6}^{c}E_{8}^{d}$, $D_{3}(T)$ has dimension $a + c$ and determinant $( - 1)^{c}$, and $D_{2}(T) \cong {\mathbb{F}}_{4}^{b}$. The proof of Proposition~\ref{p1:Proposition:C.2} applies verbatim over $\mathcal{O}$ and gives

\begin{equation}\label{p1:eq:D.8}
\operatorname{mass}^{\varnothing}(z,s) = \sum_{a,b,c,d}\frac{( - 1)^{a}3^{b}( - 24)^{c}324^{d}}{6^{a}a! \cdot 72^{b}b! \cdot 1296^{c}c! \cdot 155520^{d}d!}A( A_{2}^{a}D_{4}^{b}E_{6}^{c}E_{8}^{d} ),
\end{equation}

the sum over $a + 2b + 3c + 4d \leq z$ (194 terms for $z = 13$), with $A(T) = \sum_{Z}r(T,Z)/|U(Z)|$ over the genus $(z,s)$.

\subsubsection{The terms $A(T)$}\label{p1:sec:D.4.4}

As in \S\ref{p1:sec:D.3}, $A(T) = \sum_{C}A_{\text{prim }}( T_{C} )$, now with $C = C_{2} \oplus C_{3}$, $C_{3}$ a totally singular subspace of $( D_{3}(T),\beta_{3} )$ and $C_{2}$ a totally isotropic subspace of $( D_{2}(T),\beta_{2} )$; both are automatically $\mathcal{O}$-stable, and every such $C$ gives an integral overlattice. For a primitive $T' \subset Z$ of rank $n$ with $D_{3}(T') \cong {\mathbb{F}}_{3}^{s'}$ and $D_{2}(T') \cong {\mathbb{F}}_{4}^{b'}$ let $Y = T'^{\perp}$. Then:

\begin{itemize}
\item $D_{3}(Y)$ is killed by $\varpi$: for $y \in Y^{\#}$ choose $w = y + v \in Z^{\#}$ with $v \in T'^{\#}$; then $\varpi w \in Z$ and $\varpi v \in T' \subset Z$, so $\varpi y \in Z \cap {\mathbb{Q}}Y = Y$;
\item at 2, $Z_{2}$ is unimodular, so $Z$ is glued along an anti-isometry of all of $D_{2}(T')$ onto all of $D_{2}(Y)$, and $Y$ has type $( z - n,s - s' + 2\dim\mathcal{H},b' )$ for the subspace $\mathcal{H} \subset D_{3}(T')$ glued at 3;
\item conversely every such gluing is an $\mathcal{O}$-lattice of type $(z,s,0)$ (subspaces of ${\mathbb{F}}_{3}$- and ${\mathbb{F}}_{4}$-spaces are $\mathcal{O}$-stable since $\omega \equiv 1\operatorname{mod}\varpi$ and $\mathcal{O}/2 = {\mathbb{F}}_{4}$), hence lies in the genus.

\end{itemize}
The anti-isometries $D_{2}(T') \rightarrow D_{2}(Y)$ form a torsor under $U( D_{2}(T') ) \cong \operatorname{U}_{b'}( {\mathbb{F}}_{4} )$. Counting as in \eqref{p1:eq:D.5},

\begin{multline}\label{p1:eq:D.9}
A_{\text{prim }}(T') = |U_{b'}( {\mathbb{F}}_{4} )|\sum_{\mathcal{H}}\frac{\text{emb}( \mathcal{H},D_{3}(T') ) \cdot \text{ emb}( \mathcal{H}^{-},D_{3}( Y_{\mathcal{H}} ) )}{|O( \mathcal{H} )|}\\ \cdot \operatorname{mass}( z - n,s - s' + 2\dim\mathcal{H},b' ),
\end{multline}

with the masses of Theorem~\ref{p1:Theorem:D.5} and $D_{3}( Y_{\mathcal{H}} )$ the form of that genus (Proposition~\ref{p1:Proposition:D.4}). The numbers of totally singular subspaces of $D_{3}(T)$ and of totally isotropic subspaces of $D_{2}(T)$ and the embedding numbers in \eqref{p1:eq:D.9} are given by Witt's theorem and the orders of the finite orthogonal and unitary groups; all terms are exact rationals \calcref{C16}.

\subsubsection{The genus $(13,5)$ and checks}\label{p1:sec:D.4.5}

\begin{theorem}\label{p1:Theorem:D.9}
$\operatorname{mass}^{\varnothing}(13,5) = 27547211/6635520 \approx 4.1515$.
\end{theorem}

The mass of the genus $(13,5)$ is $\operatorname{mass}(13,5,0) \approx 6.9221$, so the rootless part is $0.59974$ of it. Of the 194 root types, 51 have non-zero mass (the masses of the classes with a given root system are obtained from the $A(T)$ by the triangular inversion of \eqref{p1:eq:D.8} over all root systems), and none is negative \calcref{C16}. The 105 classes of type $(13,5)$ listed in Appendix~\ref{p1:sec:B.4} are pairwise non-isometric and the sum of $1/|U(Z)|$ over them equals Theorem~\ref{p1:Theorem:D.9} \calcref{C16}; as for Proposition~\ref{p1:Proposition:4.6}, this shows that the list is complete. For type $3 - (13,6) - 5$, this component mass also determines the gluing-pair mass: $F = \sqrt{3}E_{6}^{\#}$ and $\operatorname{Aut} F$ maps onto $O( q_{F} )$.

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.460\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.460\linewidth}}
\caption{Checks of \eqref{p1:eq:D.6}–\eqref{p1:eq:D.9}, in exact arithmetic \calcref{C16}. They are consistency checks; the values rest on the proofs above.}\label{p1:tab:D4}\\
\toprule
\textrm{check} & \textrm{result} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{check} & \textrm{result} \\
\midrule
\endhead
\eqref{p1:eq:D.6} with $b = 0$ against \eqref{p1:eq:D.1}–\eqref{p1:eq:D.2}, $N \leq 20$ & equal \\
$\operatorname{mass}^{\varnothing}(z,z)$ by \eqref{p1:eq:D.8} against \eqref{p1:eq:D.3}, $z \leq 16$ & equal ($1/39191040$ for $z = 6$, $109/451480780800$ for $z = 10$) \\
$A(T)$ against direct counts inside $A_{2}$, $A_{2}^{2}$, $A_{2}^{3}$, $E_{6}$, $E_{6}A_{2}$, $E_{8}$ & 44 values equal \\
$(9,5)$, $(9,7)$, $(10,6)$, $(10,8)$, $(11,9)$, $(12,8)$, $(12,10)$, $(13,13)$: sum over the complete lists of Appendix~\ref{p1:sec:B.4} & equal (e.g. $65919403483/2612138803200$ for $(12,8)$, 51 classes) \\
$(12,0)$: the 5 root systems with non-zero mass & $\varnothing$: $1/|6.\text{Suz}|$; $E_{8}^{3}$, $E_{6}^{4}$, $D_{4}^{6}$, $A_{2}^{12}$: $1/|U|$ of the lattices $E_{8}^{3}$, $E_{6}^{4}$, $D_{4}^{6}$, $A_{2}^{12}$ \\
$(16,0)$: rootless mass $373348469/360972288000$ & equal to the sum over the eleven lattices of \cite[Table 4]{Hen13} \\
masses of the classes with a given root system, all $(z,s)$ with $z \leq 16$ & none negative \\
\bottomrule
\end{longtable}
}

For $(12,0)$ the only rootless lattice is the Leech lattice with an automorphism $g$ of order 3 without fixed vectors; in $2.\operatorname{Co}_{1}$ these form the single class $3a$ (character value $- 12$ on the 24-dimensional representation), with centralizer of order $2690072985600 = 6|\text{Suz}|$ (character table library of GAP), and \eqref{p1:eq:D.8} gives exactly $1/2690072985600$. A random walk on 2-neighbours of the genus $(13,5)$, which does not use \eqref{p1:eq:D.8}, gives the rootless fraction $0.5975 \pm 0.0047$ against $0.59974$; this is a statistical check only.

\subsubsection{The $p$-elementary $\mathbb{Z}$-lattices $F$}\label{p1:sec:D.4.6}

Let $p_{0} \in \{ 3,5 \}$, and let $F$ be an even $\mathbb{Z}$-lattice of rank $d$ with $F^{\#}/F \cong {\mathbb{F}}_{p_{0}}^{s}$; these lattices form one genus \cite[Cor. 1.9.4]{Nik79}. We need the rootless mass $\mu_{F}^{\varnothing}(d,s) = \sum_{\min F \geq 4}1/|\operatorname{Aut} F|$ for $( p_{0};d,s ) = (3;20,6)$ and $(5;16,4)$.

\textbf{Inclusion–exclusion.} With the coefficients $c$ of King's inclusion–\allowbreak exclusion over the root lattices of type $ADE$ \cite[Prop. 1]{Kin03} (Proposition~\ref{p1:Proposition:C.2} over $\mathbb{Z}$),

\begin{equation}\label{p1:eq:D.10}
\mu_{F}^{\varnothing}(d,s) = \sum_{T}c(T)\frac{A(T)}{|\operatorname{Aut} T|},\quad A(T) = \sum_{F}\frac{r(T,F)}{|\operatorname{Aut} F|},
\end{equation}

the sum over the $10\,632$ root lattices $T$ of rank at most 20 (for $d = 20$). As before $A(T) = \sum_{C}A_{\text{prim }}( T_{C} )$ over the isotropic subgroups $C$ of the discriminant form of $T$, and for a primitive $T' \subset F$ with complement $Y$ of rank $N = d - \operatorname{rank} T'$, $F$ is glued from $T' \perp Y$ \cite[§1.5, Prop. 1.5.1]{Nik79}. At a prime $p \neq p_{0}$, $F_{p}$ is unimodular, so the gluing at $p$ is an anti-isometry of all of $D_{p}(T')$ onto all of $D_{p}(Y)$, and $Y_{p}$ is determined by $T'_{p}$ \cite[Cor. 1.9.3]{Nik79}; at $p_{0}$ the gluing is along a subgroup $\mathcal{H} \subset D_{p_{0}}(T')$ as in \eqref{p1:eq:D.5}. By Siegel's mass formula in the form \cite[(2), (3)]{CS88}, the mass of the genus of $Y$ is $c_{\infty}(N)\prod_{p}2m_{p}(Y)$ with $c_{\infty}(N) = 2\pi^{- N(N + 1)/4}\prod_{j = 1}^{N}\Gamma(j/2)$ and $m_{p}$ depending only on $Y_{p}$. Since both the gluing data and the local factors are local, the sum over $C$ and over the genera of $Y$ factors over the primes; each choice of local data comes from one global genus, since the rational complement exists globally by the Hasse–Minkowski theorem and Witt cancellation:

\begin{equation}\label{p1:eq:D.11}
A(T) = c_{\infty}(N)\prod_{p}\Psi_{p}(T),\quad\Psi_{p}(T) = \sum_{C_{p}}\sum_{( \mathcal{H},\gamma )\text{ at }p}2m_{p}( Y_{C_{p},\mathcal{H}} ),
\end{equation}

where for $p \notin S = \{ 2,p_{0} \} \cup \{ p~|~\det T \}$ the only term is $C_{p} = 0$ with $Y_{p}$ unimodular, and the product of these factors with $c_{\infty}(N)$ is the standard mass of \cite[(6)–(8)]{CS88} (written there with $\zeta_{D}$; we use the primitive $L( s,\chi_{D_{0}} )$ and remove the factors at $S$, which gives the same value). For $N = 1$ the leading 2 of \cite[(2)]{CS88} is replaced by 1 \cite[§6]{CS88}, and $N = 0$ is counted directly by overlattices.

At $p = p_{0}$, $\Psi_{p}$ is computed from \cite[(3), (5), Table 2]{CS88}, since $Y_{p}$ is a Jordan sum of components of scales $1$, $p$ and (when $T$ has a component $A_{8}$ or $A_{17}$) $p^{2}$. At $p \neq p_{0}$ we avoid the Jordan decomposition of $Y_{p}$, which at $p = 2$ involves the type I and bound components of \cite[Table 1]{CS88}, by the following local formula.

\begin{theorem}\label{p1:Theorem:D.10}
Let $L_{p}$ be a unimodular ${\mathbb{Z}}_{p}$-lattice of rank $d$ (even if $p = 2$), $T' \subset L_{p}$ a primitive sublattice of rank $n$ with orthogonal complement $Y$ of rank $N \geq 1$, and $v = v_{p}( \det T' )$. With $m_{p}$ as in \cite[§12]{CS88},

\begin{equation}\label{p1:eq:D.12}
2m_{p}(Y) \cdot |O( D_{p}(T') )| = p^{v(N - 1)/2} \cdot 2m_{p}( L_{p} ) \cdot \alpha_{\text{prim }}( T',L_{p} ),
\end{equation}

where, with $Q(x) = (x,x)/2$,

\begin{multline*}
\alpha_{\text{prim }}( T',L_{p} ) = \varepsilon_{p} \cdot p^{- ( dn - n(n + 1)/2 )}\\ \cdot \#\{ \text{isometric injections }(T'/pT',Q) \rightarrow ( L_{p}/pL_{p},Q ) \},
\end{multline*}

with $\varepsilon_{p} = 1$ for odd $p$ and $\varepsilon_{p} = 2^{n}$ for $p = 2$.
\end{theorem}

\emph{Strategy of the proof.} Both sides of \eqref{p1:eq:D.12} are local volumes. The primitive embeddings of $T'$ into $L_{p}$ form finitely many orbits of $O( L_{p} )$, one for each anti-isometry $D_{p}(T') \rightarrow D_{p}(Y)$ modulo the image of $O(Y)$. Computing the volume of the set of primitive embeddings in two ways, by these orbits and by counting solutions modulo $p$ and lifting them, gives \eqref{p1:eq:D.12}.

\begin{proof}
\emph{Measures.} For a symmetric matrix $S$ of size $k$ let $\omega_{S} = dX/dS$ be the measure on $O(S)$ given by the fibres of $X \mapsto X^{t}SX$, with $dS$ normalized by $\text{vol}( \operatorname{Sym}_{k}( {\mathbb{Z}}_{p} ) ) = 1$. By the definition of the density, $\text{vol}_{\omega_{S}}O(\Lambda) = \alpha_{p}(\Lambda)$, and \cite[§12]{CS88} defines $m_{p}(\Lambda) = p^{v_{p}( \det\Lambda )(k + 1)/2}/\alpha_{p}(\Lambda)$. If $S' = C^{t}SC$ then $dS' = |\det C|^{k + 1}dS$, so $\omega^{0} = |\det S|^{(k + 1)/2}\omega_{S}$ is independent of the basis and $m_{p}(\Lambda) = 1/\text{ vol}_{\omega^{0}}O(\Lambda)$.

\emph{Decomposition.} Let $X = \{ A:A^{t}SA = S_{T'} \}$ with $\omega_{X} = dA/dS_{T'}$ and $G_{Y} = O( Y \otimes {\mathbb{Q}}_{p} )$. In a basis adapted to $S_{0} = S_{T'} \perp S_{Y}$ write $g = (A,B)$; near $A = (I,0)^{t}$, with $B = ( B_{1},B_{2} )^{t}$, $A^{t}S_{0}B = S_{T'}B_{1}$, so $d(A^{t}S_{0}B) = |\det S_{T'}|^{N}dB_{1}$ and $\omega_{S_{0}} = \omega_{X,S_{0}} \land |\det S_{T'}|^{- N}\omega_{S_{Y}}$. Returning to a basis of $L_{p}$, $S_{0} = C^{t}SC$ with $|\det C| = |\det S_{T'}| = |\det S_{Y}|$ (as $L_{p}$ is unimodular and $T'$ primitive), $\omega_{S} = |\det C|^{d + 1}\omega_{S_{0}}$ and $\omega_{X,S} = |\det C|^{n}\omega_{X,S_{0}}$. Collecting the factors, $\omega_{O(L)}^{0} = |\det S_{T'}|^{(1 - N)/2}\omega_{X} \land \omega_{G_{Y}}^{0}$.

\emph{Orbits.} Let $X_{\text{prim }} \subset X$ be the primitive embeddings. The complement of each is isometric to $Y$, since it has the same rank, determinant class and discriminant form, which determine a $p$-adic (even, if $p = 2$) lattice \cite[Cor. 1.9.3]{Nik79}. The $O( L_{p} )$-orbits on $X_{\text{prim}}$ correspond to the classes of anti-isometries $D_{p}(T') \rightarrow D_{p}(Y)$ modulo the image of $O(Y)$, and the stabilizer of an embedding is the kernel of $O(Y) \rightarrow O( D_{p}(Y) )$. Hence

\begin{multline*}
\text{vol}_{\omega_{X}}( X_{\text{prim}} ) = |\det S_{T'}|^{(N - 1)/2}|O( D_{p}(T') )|\frac{\text{vol}^{0}O( L_{p} )}{\text{vol}^{0}O(Y)}\\ = p^{- v(N - 1)/2}|O( D_{p}(T') )|\frac{m_{p}(Y)}{m_{p}( L_{p} )}.
\end{multline*}

The left side is the primitive density.

\emph{Lifting.} For odd $p$, $B \mapsto A^{t}SB + B^{t}SA$ maps onto all symmetric matrices when $A$ is primitive and $S$ unimodular, and Hensel's lemma gives the count modulo $p$. For $p = 2$ the image is the set $\operatorname{Sym}^{e}$ of even symmetric matrices, whose volume for $dS$ is $2^{- n}$; measuring with $\text{vol}( \operatorname{Sym}^{e} ) = 1$ instead multiplies by $2^{n}$. In that normalization the solutions are counted modulo $2^{r}$ (diagonal modulo $2^{r + 1}$); for $r = 1$ they are exactly the injections preserving $Q$, and since $B \mapsto A^{t}SB + B^{t}SA$ maps onto $\operatorname{Sym}^{e}$, each lifts by the same factor $2^{dn - n(n + 1)/2}$ at every level.
\end{proof}

For a unimodular ${\mathbb{Z}}_{p}$-lattice $L_{p}$ of rank $d$ (even if $p = 2$) put $\varepsilon = ( ( - 1)^{d/2}\det L_{p}/p )$ (Kronecker symbol) when $d$ is even; for $p = 2$, $\varepsilon = 1$ exactly when $L_{2}$ is an orthogonal sum of hyperbolic planes. Put

\[
\hat{s}(p,d,\varepsilon) = \prod_{i = 1}^{\left\lceil {d/2} \right\rceil - 1}( 1 - p^{- 2i} )^{- 1} \cdot \begin{cases}
( 1 - \varepsilon p^{- d/2} )^{- 1} & ( d\text{ even} ) \\
1 & ( d\text{ odd} )
\end{cases},
\]

so that $\hat{s}(p,d,\varepsilon) = 2p^{\dim\text{ GO}_{d}}/|\text{GO}_{d}^{\varepsilon}( {\mathbb{F}}_{p} )|$ for odd $p$, with $\dim\text{ GO}_{d} = d(d - 1)/2$; this is twice the standard $p$-mass of \cite[(6)–(8)]{CS88}. Formally, for $n = d$ (so $T' = L_{p}$, outside the hypothesis $N \geq 1$) the formula gives $2m_{p}( L_{p} ) = \hat{s}(p,d,\varepsilon)$ for odd $p$ and $\hat{s}(2,d,\varepsilon)/2^{d}$ for $p = 2$; and for $N = 1$, $2m_{p}( \langle a\rangle ) = 1$ ($p$ odd) or $1/2$ ($p = 2$), in agreement with \cite[§6]{CS88}. The numbers of isometric injections are given by Witt's theorem in terms of the radical of $T'/pT'$ and the type of its non-degenerate part; for $p = 2$ the invariants are the dimension of the radical, whether $Q$ vanishes on it, and if so the Arf invariant of the non-degenerate part.

\textbf{The sums over $C$ at $p = 2$.} As in \S\ref{p1:sec:C.6}, the distribution of the isotropic subgroups $C_{2} \subset D_{2}(T)$ by the invariants entering \eqref{p1:eq:D.12} is computed by adding the irreducible components of $T$ one at a time. Write $D_{2}(T) = E \perp C_{\text{cyc}}$, where $E$ is 2-elementary and $C_{\text{cyc}}$ is a sum of cyclic blocks ${\mathbb{Z}}/2^{e}$, $e = 2,3,4$, each with $q = u/2^{e}$ ($u$ odd, modulo $2^{e + 1}$). The 2-elementary part is recorded by $(\rho,\delta,\operatorname{Br})$: $\rho = \dim_{{\mathbb{F}}_{2}}E$, $\delta$ as in \S\ref{p1:sec:2.3}, and $\operatorname{Br} \in {\mathbb{Z}}/8{\mathbb{Z}}$ its Brown invariant, additive under orthogonal sums, with $\operatorname{Br} = 1,7,0,4$ for $\langle 1/2\rangle$, $\langle 3/2\rangle$, the hyperbolic plane $q(x,y) = xy$ and the anisotropic plane $q(x,y) = x^{2} + xy + y^{2}$. For $\delta = 0$, $\operatorname{Br} \in \{ 0,4 \}$ is the type ($+ 1$ or $- 1$) of the quadratic space; for $\delta = 1$, $E \cong \langle 1/2\rangle^{a} \perp \langle 3/2\rangle^{b}$ with $a + b = \rho$ and $a - b \equiv \operatorname{Br}$ (mod 8). The isotropic subgroups of $E$ are counted in closed form ($\delta = 0$: totally singular subspaces of a quadratic space; $\delta = 1$: split by the subspace $D_{0}$ where $q$ is integral and the characteristic vector $c$); the cyclic blocks are then added one at a time by a dynamic programme on the graph of a map from a subgroup of the new block, counting images by orbits of the block automorphisms. The state of the programme is the pair $( (\rho,\delta,\operatorname{Br}),C_{\text{cyc}} )$ of the residual form $C^{\perp}/C$, with integer weights indexed by $\log_{2}|C|$. At the end only three invariants of $T' = T_{C}$ enter \eqref{p1:eq:D.12} at $p = 2$: the number $\rho'$ of generators of $D_{2}(T')$ (the dimension of the radical of $(T'/2T',Q)$), $\delta' = \delta$ (whether $Q$ vanishes on that radical), and, if $\delta' = 0$, the type $\eta = ( (w/2) )s_{E}\prod\varepsilon(b)$ of the non-degenerate part, where $w$ is the odd part of $\det T$, $s_{E} = \pm 1$ the type of $E$, $\varepsilon(b) = ( (u/2) )$ for a cyclic block and $\pm 1$ for a hyperbolic or anisotropic plane, and $( ( \cdot /2) )$ is the Kronecker symbol. The programme agrees with brute-force enumeration for 42 small discriminant forms and for the 515 forms with $|D_{2}| \leq 2^{9}$ that occur \calcref{C17}.

\textbf{The 2-adic finite transition.} The sum over primitive closures uses the same graph decomposition as in \S\ref{p1:sec:C.6}, now for finite quadratic modules over ${\mathbb{Z}}_{2}$. For an added cyclic factor, enumerate its actual subgroups and every possible image of a fixed generator in the preceding quotient. Require the annihilator relation and cancellation of the quadratic values. Reducing the isotropic graph gives the next quotient; replacing a coordinate of least valuation gives an overlattice basis. Orbits of actual isometries may be used with their sizes because they preserve all these conditions and the residual form. Equal repeated factors have the corresponding multinomial multiplicity.

The elementary part requires a separate orbit justification. For $\delta = 0$, use Witt's theorem on the non-degenerate quadratic space over ${\mathbb{F}}_{2}$. For $\delta = 1$, diagonalize as

\[
E = \langle 1/2\rangle^{a} \perp \langle 3/2\rangle^{b}.
\]

To absorb a binary integer-valued plane with basis $u,v$, $b(u,v) = 1/2$, take an orthogonal vector $c$ of norm $1/2$. The three vectors $c + u,c + v,c + u + v$ are an orthogonal basis. Their norms are $1/2,1/2,3/2$ for the hyperbolic plane, and $3/2,3/2,3/2$ for the other plane. The case $q(c) = 3/2$ reverses the signs. On four coordinates of the same sign, the matrix $I + J$ over ${\mathbb{F}}_{2}$ reverses all four signs, where every entry of $J$ is 1. Thus dimension and the Brown invariant $a - b$ modulo 8 determine the needed diagonal representative.

Put $B = 2b$. In diagonal coordinates it is the standard dot product. The following are actual isometries: permutations of coordinates with equal coefficient; $x \mapsto x + B(x,w)w$ for $q(w) = 1$; and, on two positive and two negative coordinates, $(I + J)P$, where $P$ interchanges the positive and negative pairs. For the last transformation, the norm numerators of the four coordinates sum to 8, and each column is the complement of a basis vector of the opposite sign. Its columns therefore have the original norms and are pairwise $B$-orthogonal.

Modulo equal-coefficient permutations, a vector is represented by its two support sizes $(i,j)$. A transvection with support $(r,s)$ and overlap $(u,v)$ acts, when $u + v$ is odd, by

\[
(i,j) \mapsto (i + r - 2u,j + s - 2v),\quad r + 3s \equiv 2\:( \operatorname{mod}4 ).
\]

All feasible overlaps are included. For the four-coordinate isometry the targets are $(i - u + v,j - v + u)$ for even overlap and $(i - u + 2 - v,j - v + 2 - u)$ for odd overlap. The finite graph on these support pairs is connected for each fixed norm after separating zero and the characteristic vector $(a,b)$, for every $1 \leq a + b \leq 20$ and every $a,b$ \calcref{C18}. Each support pair represents $\binom{a}{i}\binom{b}{j}$ vectors. Consequently each such class is a single orbit, and those sizes justify the compression used by the finite transition. The zero-dimensional case is immediate. The bound 20 covers the present root inputs and their residual generator numbers; no assertion for arbitrary dimension is needed.

\textbf{The 3-adic outer sum.} With a single order-9 factor $A = \langle v\rangle \perp W$, $q(v) = 2a/9$ with $3 \nmid a$, every isotropic subgroup is killed by 3: an element of order 9 has a unit norm numerator modulo 3, which the elementary part cannot cancel. Put $K = \langle 3v\rangle$. If an isotropic subgroup contains $K$, it is $K$ plus an isotropic subspace $U$ of $W$, and its reduction removes the order-9 factor. If it avoids $K$, it is the graph of a map $U \rightarrow K$, with $3^{\dim U}$ choices, and the reduction retains an order-9 factor together with the Witt reduction of $W$. With more than one order-9 factor the code enumerates actual finite subgroups and their orthogonal quotients. This outer sum over primitive closures is distinct from the primitive-gluing count below.

\textbf{The sums at $p = 3$ with ${\mathbb{Z}}/9$: the reduction.} Let $A = D_{3}(T')$, $B = D_{3}(Y)$, and let $C \subset A \perp B$ be the isotropic graph of a primitive gluing. Primitivity says $C \cap A = C \cap B = 0$, and the ambient discriminant is 3-elementary precisely when $3C^{\perp} \subset C$. More generally use an odd prime $p$ below.

The projection $C^{\perp} \rightarrow A$ is onto: the character on the gluing subgroup in $B$ prescribed by any $a \in A$ extends to $B$, and non-degeneracy represents it by pairing with an element of $B$. The same holds for the other projection. The elementary condition then forces $pA$ and $pB$ into the gluing subgroups and identifies them. This argument does not assume an exponent bound on $B$: if $A$ has exponent at most $p^{2}$, the resulting isomorphism $pA \cong pB$ proves that $B$ has exponent at most $p^{2}$ as well.

On $pA$ define a separate quadratic form ${\widetilde{Q}}_{A}(px) = ( p^{2}/2 )q_{A}(x)$ modulo $p$. It is well defined since changing $x$ by an element of $A\lbrack p\rbrack$ changes this value by a multiple of $p$. It is non-degenerate on the $p^{2}$ constituents. This is not the restriction of $q_{A}$, and the original $q_{A}$ need not descend to $A/pA$. Define ${\widetilde{Q}}_{B}$ in the same way.

The restriction $\varphi_{0}:pA \rightarrow pB$ of the gluing is an anti-isometry for these new forms. To see this, choose $(a,b) \in C^{\perp}$ for each $a$; then $pb = \varphi_{0}(pa)$, and orthogonality to $( px,\varphi_{0}(px) ) \in C$, multiplied by $p$, gives the anti-isometry identity on the polar forms. Since $p$ is odd this also determines the quadratic forms. Put $I = \text{graph}( \varphi_{0} )$. The correct reduction is $E = I^{\perp}/I$. It is $p$-elementary: orthogonality to $I$ and non-degeneracy force $pb = \varphi_{0}(pa)$ for every $(a,b) \in I^{\perp}$.

Further gluings correspond to isotropic subspaces $J = C/I$ of $E$. Primitivity is preserved by requiring $J$ to meet each of the images of $A\lbrack p\rbrack$ and $B\lbrack p\rbrack$ trivially. These images inject into $E$ but may intersect each other.

\textbf{Two constituents.} In rank 20 with ambient discriminant $3^{6}$, two surviving order-9 constituents require $A_{8}^{2}$ in the original root lattice. If $A = ({\mathbb{Z}}/9)^{2} \perp {\mathbb{F}}_{3}^{w}$, its rank $n$ is at least $16 + 2w$: extra 3-elementary constituents cost at least two root dimensions each, and saturation preserving the two order-9 constituents cannot increase $w$. Put $N = 20 - n$ and $B = ({\mathbb{Z}}/9)^{2} \perp {\mathbb{F}}_{3}^{b}$. If $h = \dim J$, orders give

\[
6 = (4 + w) + (4 + b) - 2(2 + h),\quad b = 2 - w + 2h.
\]

The minimal number $2 + b$ of generators of $B$ is at most $N \leq 4 - 2w$. Therefore $w + 2h \leq 0$, forcing $w = h = 0$, $b = 2$, $N = 4$. No nonzero $J$ is possible. For $A_{8}$, $q(x) = 8/9$, so ${\widetilde{Q}}_{A}(3x) = 1$ modulo 3. The two constituents give the anisotropic binary form $x_{1}^{2} + x_{2}^{2}$ over ${\mathbb{F}}_{3}$. Its orthogonal group has order $2(3 + 1) = 8$, giving the eight anti-isometry graphs when the opposite form exists. Thus the extra branches excluded by the implementation cannot occur in this application.

\textbf{One constituent.} Write $A = \langle v\rangle \perp W$, $B = \langle y\rangle \perp V$ with $q(v) = 2a/9$ and $q(y) = - 2a/9$, and put $w = \dim W$, $b = \dim V$. Let $\text{Anti}(W,V;h)$ count anti-isometry graphs from $h$-dimensional subspaces of $W$ into $V$, including degenerate subspaces.

If $C$ has no element of order 9, the graph on $3A$ has two choices. For either one, $E$ is a hyperbolic plane $\langle e,f\rangle$ plus $W \perp V$, with $e = \left\lbrack (3v,0) \right\rbrack$, $f = \left\lbrack (v, \pm y) \right\rbrack$. The subspace $J$ has no $f$ component and is the graph of a linear map from an anti-isometry graph in $W \perp V$ to $\langle e\rangle$. For $h = \dim(C/I)$ there are $3^{h}$ such maps. This branch has multiplicity $2 \cdot 3^{h}\text{ Anti}(W,V;h)$ and $|C| = 3^{1 + h}$, whence $b = s - 2 - w + 2h$.

If $C$ has an order-9 element, let $G$ count all pairs $(v',y')$ of such elements with $q(v') + q(y') = 0$. Their cyclic graphs $C_{1}$ have six generators each, giving $G/6$ choices. The non-degenerate cyclic factors split off; their complements are isometric to $W,V$. Now put $h = \dim(C/C_{1})$, which is one less than $\dim(C/I)$. The remaining gluing contributes $\text{Anti}(W,V;h)$. Each final $C \cong {\mathbb{Z}}/9 \times ({\mathbb{Z}}/3)^{h}$ contains $3^{h}$ cyclic subgroups $C_{1}$ of order 9, so the multiplicity is $(G/6)\text{Anti}(W,V;h)/3^{h}$. Here $|C| = 3^{2 + h}$ and $b = s - w + 2h$.

In the elementary-form convention $3q$, let $\delta_{W},\delta_{V}$ be the determinant characters and $\varphi$ that of the ambient discriminant. Witt reduction gives $\delta_{V} = \varphi\delta_{W} \cdot ( - 1)^{h + 1}$ in the first branch and $\delta_{V} = \varphi\delta_{W} \cdot ( - 1)^{h}$ in the second. These are the two local branches and multiplicities used in \calcref{C17}. The coefficients arise from finite graph choices and the two stated overcounts, not from a form on $A/3A$. The outer sum over primitive closures and the local mass factors remain the separate operations specified above.

\begin{theorem}\label{p1:Theorem:D.11}
$\mu_{F}^{\varnothing}(20,6) = 3275143/7464960 \approx 0.43874$ for $p_{0} = 3$, and $\mu_{F}^{\varnothing}(16,4) = 1/288000$ for $p_{0} = 5$.
\end{theorem}

In the first case 811 of the $10\,632$ root types have non-zero mass and none is negative; in the second 329 \calcref{C17}. The 24 classes $F$ of the genus $(20,6)$ listed in Appendix~\ref{p1:sec:B.4} are pairwise non-isometric, rootless, and the sum of $1/|\operatorname{Aut} F|$ over them equals Theorem~\ref{p1:Theorem:D.11}; so the list is complete. For $(16,4)$, $p_{0} = 5$, the value is attained by a single lattice with $|\operatorname{Aut} F| = 288000$ (the fixed lattice of an element of frame shape $5^{4}1^{12}$, that is of type $5 - (4,16) - 4$, of $\Lambda'_{32}$, Table~\ref{p1:tab:A1}), which is therefore the only rootless lattice of the genus.

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.507\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.413\linewidth}}
\caption{Checks of \eqref{p1:eq:D.10}–\eqref{p1:eq:D.12} \calcref{C17}. They are consistency checks; the values rest on the proofs above.}\label{p1:tab:D5}\\
\toprule
\textrm{check} & \textrm{result} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{check} & \textrm{result} \\
\midrule
\endhead
$2m_{p}$ against \cite[Table 2]{CS88} ($p = 3,5,7$, $n \leq 5$) and the standard mass against \cite[Tables 3, 6]{CS88} & equal \\
\eqref{p1:eq:D.12} against Sage's implementation of the local factors of \cite{CS88}, for the 40 parabolic sublattices of $E_{8}^{3}$ (including type I and bound components at 2) & equal \\
$p_{0} = 3$: masses by root system against the complete lists of the genera $(12,6)$, $(12,8)$, $(12,10)$, $(14,7)$, $(14,9)$, $(16,8)$, all classes with roots included & equal for every root system (e.g. $\mu_{F}^{\varnothing}(16,8) = 59/1036800$, 79 root systems) \\
$p_{0} = 3$: $(8,0)$ and $(16,0)$ & $\mu_{F}^{\varnothing} = 0$ ($E_{8}$; $E_{8}^{2}$, $D_{16}^{+}$) \\
$p_{0} = 5$: masses by root system against the complete lists of the genera of rank below 24, as for $p_{0} = 3$; in rank 24, the rootless mass against a value computed directly & equal \\
\bottomrule
\end{longtable}
}

\begin{remark}[vectors of norm $2/3$ in $F^{\#}$]
For the type $3 - (6,20) - 6$ the extremal gluings need $F^{\#}$ free of vectors of norm $2/3$ (Lemma~\ref{p1:Lemma:4.3}). For a rootless $F$ and $v \in F^{\#}$ of norm $2/3$, $r = 3v \in F$ is primitive of norm 6 with $(r,F) = 3{\mathbb{Z}}$, and $(F, \pm v) \leftrightarrow Y = r^{\perp}$ is a bijection onto the rootless lattices of the genus $\mathcal{K}_{19}$ of even lattices of rank 19 and determinant $2 \cdot 3^{5}$ with discriminant form $\langle 1/2\rangle \perp q'$, where $q'$ is the restriction of $q_{F}$ to the orthogonal complement of a vector of norm $2/3$ in $D(F) \cong {\mathbb{F}}_{3}^{6}$ (well defined by Witt's theorem). Indeed $\lbrack F:{\mathbb{Z}}r \perp Y\rbrack = 2$, glued along $r/2$ with $q = 3/2$, and at 3 the summand ${\mathbb{Z}}_{3}r$ splits off; the genus is determined by the discriminant form \cite[Cor. 1.9.4]{Nik79}. Moreover $|\operatorname{Aut}(F, \pm v)| = 2|\operatorname{Aut} Y|$, the factor 2 being the reflection in $r$, which lies in $\operatorname{Aut} F$ since $(r,F) = 3{\mathbb{Z}}$ and $(r,r) = 6$; the same method gives $\mu^{\varnothing}( \mathcal{K}_{19} ) = 1/648$ \calcref{C17}, so the lattices $F$ with such vectors carry total weight $\sum n(F)/|\operatorname{Aut} F| = 1/1296$, where $n(F)$ is the number of pairs $\pm v$ of vectors of norm $2/3$ in $F^{\#}$. In the list exactly two classes have such vectors, each with one pair $\pm v$ and $|\operatorname{Aut} F| = 2592$, which accounts for $1/1296$. This is a check; the list is complete by Theorem~\ref{p1:Theorem:D.11}.
\end{remark}

\section{The second proof of the count}\label{app:count}

The count $N=11\,044\,268$ follows from the classification of $S$ alone, without the list of the TALs, by the mass formula (Section~\ref{sec:correctness}). This appendix gives that proof: \S\ref{p1:sec:5.1} reduces the count to the classification of $S$, and \S\ref{p1:sec:5.2} lists the statements on which it rests, with their proofs, assumptions and computations (Table~\ref{p1:tab:7}).

\begin{remark}\label{rem:count-reading}
Three points of the argument are easy to misread.
\begin{enumerate}[label=(\roman*)]
\item \eqref{p1:eq:5.1} is not an independent check of Theorem~\ref{thm:nontrivial}. It is an exact identity, true for any finite set of lattices whose automorphism groups contain $\pm 1$. It turns the classification of $S$ into the number $N$, and it is only as reliable as the list of $S$ and the orders $|\operatorname{Aut} L|$ it reads (Section~\ref{sec:claims}).
\item A ``trivial'' entry is not a trivial element. An involution entry is trivial when $C(\sigma) = \{ \pm 1, \pm \sigma \}$ and $\sigma \nsim - \sigma$; a Hermitian entry of order 4 is trivial when $N_{G}( \langle g\rangle ) = \langle g\rangle$ (\S\ref{p1:sec:6.1}, Lemma~\ref{p1:Lemma:6.1}). Such an entry still comes from an automorphism other than $\pm 1$, and its lattice still belongs to $S$.
\item An identifier names the class of an entry in one of the lists of \S\ref{p1:sec:4}, and some rows of the records have none (\S\ref{p1:sec:6.3}). A key is an isometry invariant used to separate and sort (\S\ref{p1:sec:7.2}). Equal keys prove isomorphism only in the situation of Lemma~\ref{p1:Lemma:7.2}.
\end{enumerate}
\end{remark}

\subsection{Reduction to the classification of $S$}\label{p1:sec:5.1}\label{p1:sec:5}\label{p1:s5}

For every $L \in \mathcal{L}$, since $\operatorname{Aut} L$ contains $\pm 1$,

\begin{equation}\label{p1:eq:5.1}
N = 2m + \sum_{L \in S}( 1 - 2/|\operatorname{Aut} L| ).
\end{equation}

Indeed, for each class split $1$ as $2/|\operatorname{Aut} L| + ( 1 - 2/|\operatorname{Aut} L| )$ and sum. The second summand vanishes exactly for the classes outside $S$.

Theorem~\ref{thm:nontrivial}, proved in \S\ref{p1:sec:6} from the complete lists of pairs $(L,g)$ of a lattice and an automorphism, supplies a non-redundant list of $S$ and the orders $|\operatorname{Aut} L|$. Substitution in \eqref{p1:eq:5.1}, in exact rational arithmetic, gives $N = 11044268$. The computation reads only King's mass and the saved classified-lattice table \calcref{C13}. This proves the count $N$ of Theorem~\ref{thm:classification}, conditional on precisely the classification and mass inputs described above, without the list of the TALs. The proof of Theorem~\ref{thm:nontrivial} does not use this numerical value.

\begin{example}[the method in rank 24]
In rank 24 the bound of Section~\ref{sec:intro} is again $\min L \leq 4$, and the only extremal lattice is the Leech lattice $\Lambda$, with $\operatorname{Aut} \Lambda = \operatorname{Co}_{0}$ \cite[Table 16.1]{SPLAG}. The note \cite{Aux} runs the tools of \S\ref{p1:sec:4} and of Appendices~\ref{p1:sec:C} and \ref{p1:sec:D} in rank 24 and compares every value with the conjugacy classes of $\operatorname{Co}_{0}$ \cite[§5.6, Table 7c]{Aux}. King's rootless mass of rank 24 is $1/|\operatorname{Co}_{0}|$, with $|\operatorname{Co}_{0}| = 8315553613086720000$. For involutions of type $(16,8)$ the list of \S\ref{p1:sec:4.1} has one double coset; it is extremal, and it is $\Lambda$, with $|\operatorname{Stab}(\varphi)| = |C(\sigma)| = 178362777600$. For type $(12,12)$ the list has six double cosets, and only one is extremal: $\Lambda$ again, with $\sigma \sim - \sigma$. Since $\Lambda$ is the only extremal lattice, $S = \{ \Lambda \}$ in rank 24, and \eqref{p1:eq:5.1} gives

\[
2/|\operatorname{Co}_{0}| + ( 1 - 2/|\operatorname{Co}_{0}| ) = 1.
\]

In rank 24 the mass term is negligible, and the count comes from $S$. In dimension 32 it is the other way round: $2m \approx 10968923.3$ is 99.3\% of $N$, and the $143\,329$ lattices of $S$ add only about $75344.7$. The comparison in rank 24 checks the programs; it does not check the values of dimension 32.
\end{example}

\subsection{The statements on which the count rests}\label{p1:sec:5.2}

This proof is assembled from the statements of Table~\ref{p1:tab:7}. Each row states its output, the equivalence relation and weight under which a list is complete, how it is proved, which software assumptions of Table~\ref{p1:tab:10} it uses, and the computations of Table~\ref{p1:tab:11} that support it. Long proofs and finite calculations are in the other appendices.

Figure~\ref{p1:fig:2} draws the same dependencies as a diagram.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.800pt,y=-0.800pt,every node/.style={font=\tiny,align=center,inner sep=2pt}]
\node[draw,fill=black!4,minimum height=30.4pt,text width=76.8pt,anchor=north west] (det) at (0.0,0.0) {\textbf{detection} \\ Proposition~\ref{p1:Proposition:3.1} \\ row 9};
\node[draw,fill=black!4,minimum height=30.4pt,text width=76.8pt,anchor=north west] (types) at (113.0,0.0) {\textbf{possible types} \\ Propositions~\ref{p1:Proposition:3.2}, \ref{p1:Proposition:3.3} \\ row 2};
\node[draw,fill=black!4,minimum height=30.4pt,text width=76.8pt,anchor=north west] (keys) at (339.0,58.0) {\textbf{keys} \\ \S\ref{p1:sec:7.2}, Lemmas~\ref{p1:Lemma:7.1}, \ref{p1:Lemma:7.2} \\ row 8};
\node[draw,fill=black!4,minimum height=30.4pt,text width=76.8pt,anchor=north west] (inv) at (0.0,58.0) {\textbf{involution components} \\ App.~\ref{p1:sec:B.2}--\ref{p1:sec:B.3}, \eqref{p1:eq:B.1} \\ row 3};
\node[draw,fill=black!4,minimum height=30.4pt,text width=76.8pt,anchor=north west] (odd) at (113.0,58.0) {\textbf{odd-order components} \\ App.~\ref{p1:sec:B.4}, \ref{p1:sec:D}, \eqref{p1:eq:B.2} \\ row 4};
\node[draw,fill=black!4,minimum height=30.4pt,text width=76.8pt,anchor=north west] (mass2) at (226.0,58.0) {\textbf{Gaussian mass} $M_{2}$ \\ Theorem~\ref{p1:Theorem:4.5}, App.~\ref{p1:sec:C} \\ row 6};
\node[draw,fill=black!4,minimum height=30.4pt,text width=76.8pt,anchor=north west] (glue) at (56.0,116.0) {\textbf{gluing classes} \\ Proposition~\ref{p1:Proposition:4.1}, \eqref{p1:eq:4.1} \\ row 5};
\node[draw,fill=black!4,minimum height=30.4pt,text width=76.8pt,anchor=north west] (glist) at (226.0,116.0) {\textbf{Gaussian list} \\ Proposition~\ref{p1:Proposition:4.6} \\ row 7};
\node[draw,fill=black!4,minimum height=30.4pt,text width=76.8pt,anchor=north west] (groups) at (339.0,116.0) {\textbf{finite groups} \\ Lemmas~\ref{p1:Lemma:6.1}, \ref{p1:Lemma:6.2}, \\ Props.~\ref{p1:Proposition:6.4}, \ref{p1:Proposition:6.5}; row 9};
\node[draw,fill=black!4,minimum height=30.4pt,text width=76.8pt,anchor=north west] (gen) at (56.0,174.0) {\textbf{lattices with an element of} \\ \textbf{odd prime order or a} \\ \textbf{non-trivial involution} \\ \S\ref{p1:sec:6.3}, Lemma~\ref{p1:Lemma:6.3} \\ row 10};
\node[draw,fill=black!4,minimum height=30.4pt,text width=76.8pt,anchor=north west] (sub) at (282.0,174.0) {\textbf{subtraction} \\ Lemma~\ref{p1:Lemma:6.6}: sets (b), (c) \\ row 11};
\node[draw,very thick,minimum height=30.4pt,text width=76.8pt,anchor=north west] (theoremb) at (170.0,232.0) {\textbf{Theorem~\ref{thm:nontrivial}} \\ the classification of $S$};
\node[draw,fill=black!4,minimum height=30.4pt,text width=76.8pt,anchor=north west] (king) at (339.0,232.0) {\textbf{King's mass} $m$ \\ \S\ref{p1:sec:2.2}, \eqref{p1:eq:2.1} \\ row 1};
\node[draw,fill=black!4,minimum height=30.4pt,text width=108.8pt,anchor=north west] (agg) at (226.0,290.0) {\textbf{identity \eqref{p1:eq:5.1}} \\ $N = 2m + \sum_{L \in S}( 1 - 2/|\operatorname{Aut} L| )$ \\ row 12};
\node[draw,very thick,minimum height=30.4pt,text width=76.8pt,anchor=north west] (theorema) at (246.0,348.0) {\textbf{the number $N$} \\ in Theorem~\ref{thm:classification}, \\ and Corollary~\ref{cor:trivial}};
\draw[-{Stealth[length=4pt]},black!70] (100.0,19.0) -- (113.0,19.0);
\draw[-{Stealth[length=4pt]},black!70] (143.0,38.0) -- (60.0,58.0);
\draw[-{Stealth[length=4pt]},black!70] (163.0,38.0) -- (163.0,58.0);
\draw[-{Stealth[length=4pt]},black!70] (70.0,96.0) -- (86.0,116.0);
\draw[-{Stealth[length=4pt]},black!70] (143.0,96.0) -- (126.0,116.0);
\draw[-{Stealth[length=4pt]},black!70] (276.0,96.0) -- (276.0,116.0);
\draw[-{Stealth[length=4pt]},black!70] (354.0,96.0) -- (326.0,129.3);
\draw[-{Stealth[length=4pt]},black!70] (106.0,154.0) -- (106.0,174.0);
\draw[-{Stealth[length=4pt]},black!70] (156.0,146.4) -- (297.0,174.0);
\draw[-{Stealth[length=4pt]},black!70] (296.0,154.0) -- (322.0,174.0);
\draw[-{Stealth[length=4pt]},black!70] (379.0,154.0) -- (362.0,174.0);
\draw[-{Stealth[length=4pt]},black!70] (156.0,193.0) -- (282.0,193.0);
\draw[-{Stealth[length=4pt]},black!70] (126.0,212.0) -- (200.0,232.0);
\draw[-{Stealth[length=4pt]},black!70] (312.0,212.0) -- (240.0,232.0);
\draw[-{Stealth[length=4pt]},black!70] (240.0,270.0) -- (268.0,290.0);
\draw[-{Stealth[length=4pt]},black!70] (389.0,270.0) -- (338.0,290.0);
\draw[-{Stealth[length=4pt]},black!70] (296.0,328.0) -- (296.0,348.0);
\end{tikzpicture}
\caption{The dependencies of the proof of Theorem~\ref{thm:nontrivial} and of this proof of the number $N$ in Theorem~\ref{thm:classification} and of Corollary~\ref{cor:trivial}, drawn from Table~\ref{p1:tab:7} (``row $k$'' is its row). An arrow means ``is used by''. The computations behind each box are listed in Table~\ref{p1:tab:7}. Proposition~\ref{p1:Proposition:3.1} also gives the three parts of $S$ (\S\ref{p1:sec:6.1}), and the keys of \S\ref{p1:sec:7.2} also separate the lattices with an element of odd prime order or a non-trivial involution; these two uses are not drawn. Theorem~\ref{thm:nontrivial} does not use King's mass or the value of $N$. That the list $X$ represents every class, the other part of Theorem~\ref{thm:classification}, is not proved here but by \ref{F1}--\ref{F4} (Figure~\ref{fig:dependencies}).}\label{p1:fig:2}
\end{figure}

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.17\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.15\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.19\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.15\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.14\linewidth}}
\caption{The statements used by the proof of Theorem~\ref{thm:nontrivial} and by this proof of the number $N$ in Theorem~\ref{thm:classification} and of Corollary~\ref{cor:trivial}. Theorem~\ref{thm:nontrivial} uses rows 2–11, the number $N$ and Corollary~\ref{cor:trivial} in addition rows 1 and 12. For the list $X$ of Theorem~\ref{thm:classification} see \ref{F1}--\ref{F4}.}\label{p1:tab:7}\\
\toprule
\textrm{statement} & \textrm{classes, weights} & \textrm{argument} & \textrm{assumptions (Table~\ref{p1:tab:10})} & \textrm{compu\-tations} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{statement} & \textrm{classes, weights} & \textrm{argument} & \textrm{assumptions (Table~\ref{p1:tab:10})} & \textrm{compu\-tations} \\
\midrule
\endhead
1. King's rootless mass $m$ (\S\ref{p1:sec:2.2}) & $\mathbb{Z}$-isometry; $1/|\operatorname{Aut} L|$ & \cite[Table 1]{Kin03}; recomputation of the same inclusion–exclusion & King's table; our code & C14, C15 \\
2. Possible types (Propositions~\ref{p1:Proposition:3.2}, \ref{p1:Proposition:3.3}) & — & \cite{Nik79}, \cite{SPLAG}, \cite{CE03}, \cite{Neb13b}; six finite LP certificates; rootless Hermitian masses of Appendix~\ref{p1:sec:D} (reason~(iii)) & dimensions of spaces of modular forms; theta coefficients; our implementation of the mass formulas of Appendix~\ref{p1:sec:D} & C2, C3 \\
3. Involution components (Appendix~\ref{p1:sec:B.2}--\ref{p1:sec:B.3}) & $\mathbb{Z}$-isometry; $1/|\operatorname{Aut}|$ & (Lemma~\ref{p1:Lemma:B.1}, Proposition~\ref{p1:Proposition:B.2}, Theorem~\ref{p1:Theorem:B.3}): complete by an enumeration that reaches every lattice, except the lattices $K$ of type $(8,24)$ for $A_{2}^{12}$, which are complete by identity \eqref{p1:eq:B.1} & \texttt{qfminim}, \texttt{qfauto}, \texttt{qfisom}, bliss, GAP (the orbits of \S\ref{p1:sec:B.3}) & C5, C6, C7 \\
4. Components of odd prime order (Appendices~\ref{p1:sec:B.4}, \ref{p1:sec:D}) & $F$: $\mathbb{Z}$-isometry; $( Z,h|_{Z} )$: isometries commuting with $h$, not identified under Galois; $1/|\operatorname{Aut} F|$, $1/|U(Z)|$ & equality with genus and rootless masses; the 2-adic and 9-torsion counts of \S\ref{p1:sec:D.4}; \cite{Hen13}, \cite{Jur15} & SageMath masses; our code for Appendix~\ref{p1:sec:D}; \texttt{qfauto} & C2, C8, C9, C16, C17, C18 \\
5. Gluing classes (Proposition~\ref{p1:Proposition:4.1}, \S\S\ref{p1:sec:4.1.3}, \ref{p1:sec:4.2}) & pairs $(L,h)$ up to isometry; orientation as in \S\ref{p1:sec:4.1.2}; $1/|\operatorname{Stab}(\varphi)|$ & (Proposition~\ref{p1:Proposition:4.1}, Lemmas~\ref{p1:Lemma:4.2}--\ref{p1:Lemma:4.4}); identity \eqref{p1:eq:4.1} as an equality of fractions for each pair of components & GAP double cosets; canonical form of gluings; \texttt{qfminim} for extremality & C4, C6, C8, C9 \\
6. Gaussian rootless mass $M_{2}$ (Theorem~\ref{p1:Theorem:4.5}, Appendix~\ref{p1:sec:C}) & ${\mathbb{Z}}\lbrack i\rbrack$-linear isometry; $1/|U|$; conjugates not identified & Appendix~\ref{p1:sec:C}; exact sum over $12\,934$ root types & our code for Appendix~\ref{p1:sec:C}; GAP for the Weyl group classes & C11, C19, C20 \\
7. Gaussian list (Proposition~\ref{p1:Proposition:4.6}) & isometry and complex conjugation; $f/|U|$ & Lemma~\ref{p1:Lemma:7.1} with row 6; keys of \S\ref{p1:sec:7.2} & bliss; backtrack search; canonical forms & C12 \\
8. Keys (Lemmas~\ref{p1:Lemma:7.1}, \ref{p1:Lemma:7.2}, \S\ref{p1:sec:7.2}) & one relation per key & invariance of each key & bliss canonical labelling & — \\
9. Finite groups (Proposition~\ref{p1:Proposition:3.1}, Lemmas~\ref{p1:Lemma:6.1}, \ref{p1:Lemma:6.2}, Propositions~\ref{p1:Proposition:6.4}, \ref{p1:Proposition:6.5}) & — & \cite{Gor80} & none & C21 (check) \\
10. The lattices with an element of odd prime order or a non-trivial involution (\S\ref{p1:sec:6.3}, Lemma~\ref{p1:Lemma:6.3}) & $\mathbb{Z}$-isometry; full $|\operatorname{Aut} L|$ & shared exact identifiers and integer isometries for equality; Lemma~\ref{p1:Lemma:6.3} (exact types) and minimum-shell profiles for distinctness & bliss and GAP for full groups and classes; \texttt{qfminim}; exactness of identifiers (Table~\ref{p1:tab:10}, our code) & C1, C22, C23, C24, C25 \\
11. Subtraction (Lemma~\ref{p1:Lemma:6.6}) & entries of each lattice & from rows 3–10 & the records of \S\ref{p1:sec:6.3} list all involution and Hermitian entries of the full group & C25, C26, C27, C28, C29 \\
12. Identity \eqref{p1:eq:5.1} & — & exact finite sum & — & C13 \\
\bottomrule
\end{longtable}
}

The integer obtained in \eqref{p1:eq:5.1}, the auxiliary thirteen-term sum and the distribution of group orders do not replace any row of Table~\ref{p1:tab:7}.

The auxiliary thirteen-term computation of \cite{Aux} uses rows 1–6 but neither row 10 nor row 11: it never computes a full automorphism group of dimension 32. Its agreement with \eqref{p1:eq:5.1} is therefore a global check by a different arithmetic route of the full-group orders and the identifications of rows 10–11. It does not test the rows shared by both routes, and it cannot detect errors that cancel. It also relies on its own inputs $e(h)$ and $M_{3},M_{4},M_{5}$. It is not a premise of the proof.

\section{Computations for the lattices with nontrivial automorphisms}\label{sec:computations}

This appendix lists the computations of Section~\ref{sec:nontrivial}, Appendices~\ref{app:nontrivial}--\ref{p1:sec:D} and~\ref{app:count} (\S\ref{p1:sec:7}) and of Section~\ref{sec:groups} (\S\ref{p2:sec:9}), with the programs, the keys used to identify lattices, and everything the proofs assume. The computations of the list of Theorem~\ref{thm:classification} are in Table~\ref{tab:computations}.
\subsection{Computations and assumptions}\label{p1:sec:7}\label{p1:s7}

\S\ref{p1:sec:7.1} lists the programs. \S\ref{p1:sec:7.2} states the two lemmas through which our lists use keys (Lemmas~\ref{p1:Lemma:7.1} and \ref{p1:Lemma:7.2}) and proves that each key is an isometry invariant. \S\ref{p1:sec:7.3} lists everything the proofs assume (Table~\ref{p1:tab:10}). \S\ref{p1:sec:7.4} lists the computations with their certificates and running times (Table~\ref{p1:tab:11}). The research record \cite{Rec} keeps the programs and runs behind the lists.

\subsubsection{Programs}\label{p1:sec:7.1}
The computations for Theorem~\ref{thm:nontrivial} and for the second proof of the count used one environment: PARI/GP 2.17.3 \cite{PARI} (through cypari2 2.2.4) for \texttt{qfminim}, \texttt{qfauto} and \texttt{qfisom} (the last two implement the algorithm of Plesken and Souvignier \cite{PS97}); GAP 4.15.1 \cite{GAP} for orders of permutation groups, double cosets, conjugacy classes and centralizers; bliss 0.77 \cite{JK07,JK11}, called through its C interface, for canonical labellings and automorphism groups of graphs; SageMath 10.9 \cite{Sage} for genus symbols and masses of genera; and our own code in Python 3.12 and C. The exact linear programs of Proposition~\ref{p1:Proposition:3.3} were solved with the Parma Polyhedra Library (PPL) through SageMath; the proof uses only their finite rational certificates (\S\ref{p1:sec:B.1.1}), which are checked without it. Calls of \texttt{qfauto} and \texttt{qfisom} go through a wrapper that retries with random changes of basis and checks every returned matrix in integers. The computations of the enumeration (Section~\ref{sec:method}), the random walks, the clean-up and the final check used another environment, the packages of Debian~12 on x86-64 (Python~3.11, NumPy~1.24, cypari2 with PARI/GP~2.15, gcc~12); the fast scanners need AVX-512 (BW and VPOPCNTDQ), and they ran on AMD Zen~4 and Intel Xeon. The verification kit needs only Python~3.8 or later with its standard library and a C99 compiler.

\textbf{Full automorphism groups.} The orders $|\operatorname{Aut} L|$ of the lattices with an element of odd prime order or a non-trivial involution and of the two exceptional known lattices are computed by one algorithm \calcref{C1,C22}. Let $X$ be the set of vectors of norm 4 of $L$; the program checks that it has the $146\,880$ elements of an extremal lattice of dimension 32 (\S\ref{p1:sec:B.3}). Fix $x \in X$. The \emph{rooted local Gram graph} of $x$ has as vertices $x$ and the vectors $y \in X$ with $(x,y) = 2$, and every pair of vertices is joined by an arc coloured by their inner product (no arc is omitted); $x$ receives its own vertex colour, so that the automorphisms of the coloured graph are exactly those fixing $x$. These vectors span $L \otimes {\mathbb{Q}}$, which is checked. An automorphism of $L$ fixing $x$ permutes these vertices and preserves the colours, and it is determined by that permutation. Conversely every colour-preserving automorphism of the graph that fixes $x$ extends to a unique rational isometry, and the stabilizer ${\operatorname{Aut}(L)}_{x}$ consists of those extensions that preserve $L$. They are found exactly: with $M$ the sublattice spanned by the vertices, they are the elements stabilizing the subgroup $L/M$ of the discriminant group of $M$ (a set stabilizer in GAP; when that group is not 2-elementary, a Schreier orbit of $L$ under the rational group). Next, every line $\pm y \subset X$ is a candidate image of $\pm x$ unless an isometry invariant (the class profile modulo 2) excludes it. For each candidate not already in the orbit, an isometry of $L$ taking $x$ to $y$ exists if and only if some isomorphism of the rooted local Gram graphs of $x$ and $y$ extends to an isometry preserving $L$, and this is decided exactly: the isomorphisms from the graph of $x$ to that of $y$ form one coset $\tau G_{x}$ of the automorphism group $G_{x}$ of the graph of $x$, where $\tau$ is one of them, extended to a rational isometry taking $M_{x}$ to $M_{y}$. Then $\tau^{- 1}(L)$ is an overlattice of $M_{x}$ in $M_{x}^{\#}$, and an isometry of $L$ taking $x$ to $y$ exists if and only if some element of $G_{x}$ maps the subgroup $L/M_{x}$ of $M_{x}^{\#}/M_{x}$ to $\tau^{- 1}(L)/M_{x}$. This transporter problem is decided by GAP in the same action of $G_{x}$ on $M_{x}^{\#}/M_{x}$ that gives the stabilizer. Since every candidate is tested, the orbit of $\pm x$ is determined, not only bounded below, and $|\operatorname{Aut} L| = 2|\operatorname{Aut}(L) \cdot ( \pm x)| \cdot |{\operatorname{Aut}(L)}_{x}|$. All returned generators are checked in integers. The computation assumes the completeness of the short-vector enumeration, that bliss returns all automorphisms of the graph and canonical labellings, the correctness of GAP's stabilizer and orbit computations, and that our code implements these steps (Table~\ref{p1:tab:10}).

\subsubsection{Isomorphism keys}\label{p1:sec:7.2}
Our lists identify objects (lattices, pairs $(L,h)$, double cosets) by \emph{keys}: functions $\kappa$ computed from a representative. A key is \emph{invariant} if isometric objects have equal keys. The lists are used through the following two lemmas, which need only invariance, never the converse.

\begin{lemma}[a form of Lemma~\ref{lem:mass}]\label{p1:Lemma:7.1}
Let $\mathcal{S}$ be a finite set of isomorphism classes with weights $w(X) > 0$ and $\sum_{X \in \mathcal{S}}w(X) = \mu$, and let $\kappa$ be an invariant key. If $X_{1},\ldots,X_{n} \in \mathcal{S}$ have pairwise distinct keys and $\sum_{i}w( X_{i} ) = \mu$, then $\mathcal{S} = \{ X_{1},\ldots,X_{n} \}$.
\end{lemma}

\begin{proof}
Distinct keys imply distinct classes, so $\sum_{i}w( X_{i} ) \leq \mu$, with equality only if every class of $\mathcal{S}$ occurs.
\end{proof}

\begin{lemma}\label{p1:Lemma:7.2}
In the situation of Lemma~\ref{p1:Lemma:7.1}, two objects of $\mathcal{S}$ with equal keys are isomorphic.
\end{lemma}

\begin{proof}
Let $X \in \mathcal{S}$. By Lemma~\ref{p1:Lemma:7.1}, $X$ is isomorphic to some $X_{i}$, so $\kappa(X) = \kappa(X_{i})$, and the $\kappa(X_{i})$ are pairwise distinct. So $\kappa$ separates the classes of $\mathcal{S}$.
\end{proof}

Lemma~\ref{p1:Lemma:7.2} is what allows the subtraction of Lemma~\ref{p1:Lemma:6.6}: the Hermitian entries of order 4 of the lattices with an element of odd prime order or a non-trivial involution, wherever they come from, are classes of the set of Proposition~\ref{p1:Proposition:4.6}, so each is the unique class of that list with its key, and no explicit isometry is needed.

The keys are of the following kinds. For each we say how it is computed and why it is invariant.

\begin{enumerate}[label=(\roman*)]
\item \emph{Canonical form of the generating shell.} Let $t(L)$ be the least even $t \geq 2$ such that the vectors of norm at most $t$ generate $L$, and $X_{t} = \{ x \in L:0 < (x,x) \leq t(L) \}$ (with both signs). The graph $\Gamma(L)$ has vertex set $X_{t}$ and an arc $x \rightarrow y$ coloured by a fixed function of $(x,y)$ (and of $(x,\omega y)$ for a lattice with a structure $\omega$); arcs with $|(x,y)|$ below a threshold depending only on $|X_{t}|$ are omitted. It is turned into a vertex-coloured graph by one layer per occurring colour, bliss computes a canonical labelling, and the key is $( t(L),|X_{t}| )$ and a hash of the relabelled arc set \calcref{C5}. \emph{Invariance:} $t(L)$ and $X_{t}$ are defined by norms and generation only, so an isometry $u:L_{1} \rightarrow L_{2}$ (commuting with $\omega$) maps $X_{t}( L_{1} )$ onto $X_{t}( L_{2} )$; it preserves inner products, hence colours and omitted arcs, so it is an isomorphism of coloured graphs; the layer of a colour is its rank among the occurring colours, which are the same on both sides, so $u$ extends to an isomorphism of the layered graphs; a canonical labelling maps isomorphic graphs to the same graph, and the hash is a function of that graph. The choice of basis, the order of the vectors and the representatives of $\pm x$ only renumber vertices. A non-injective colour function or hash only makes the key coarser. With a structure $\omega$, the key is an invariant of the Hermitian lattice up to isometries commuting with $\omega$; it is used only for lists of Hermitian lattices up to such isometries (the lists of Appendix~\ref{p1:sec:B.4}), where a lattice and its complex conjugate are not identified.
\item \emph{Configuration of the vectors of norm at most 4}: the same construction with $t(L)$ replaced by 4. It is invariant by the same argument; since these vectors need not generate $L$, it is used only to show non-isometry.
\item \emph{The invariant $D$ of $(L, \pm g)$}, $g^{2} = - 1$. With $V = L/\varpi L \cong {\mathbb{F}}_{2}^{16}$, let $n(c)$ and $r(c)$ be the numbers of lines $\langle \pm x, \pm xg\rangle$ of norm 4 and of norm 2 in the class $c \in V$ ($r = 0$ for the rootless lattices of Proposition~\ref{p1:Proposition:4.6}; the same function is used for the lattices with roots met on the way), form the convolutions $n \ast n$, $n \ast n \ast n$ and $r \ast n$ over the group $V$, colour each $c$ by a fixed function of the five values at $c$, and let $D$ be a hash of the multiset of colours. \emph{Invariance:} an isometry $\varphi:L \rightarrow L'$ with $\varphi g = \pm g'\varphi$ maps lines to lines and $\varpi L$ to $\varpi L'$, so it induces a group isomorphism $V \rightarrow V'$ carrying $n,r$ to $n',r'$; convolutions commute with group isomorphisms; and $x$, $- x$, $xg$, $- xg$ lie in the same class modulo $\varpi$, so the counts do not depend on representatives. Replacing $g$ by $- g$ does not change $\varpi L$ or the lines.
\item \emph{Canonical Gram matrix of a pair $(L, \pm g)$}, $g^{2} = - 1$ (used together with $D$ for Proposition~\ref{p1:Proposition:4.6}). Select the classes of $V$ whose colour occurs once and which contain exactly one Gaussian line of norm 4, ordered by colour. Try the first $16,20,24,\ldots$ lines, up to 64, and choose the first such prefix that generates $L$ as a ${\mathbb{Z}}\lbrack i\rbrack$-module. Generation means that the vectors $x_{j},x_{j}g$ generate the integer lattice; it is checked by rank and Hermite normal form. If such a prefix exists, the pair is \emph{discrete}. Whether a pair is discrete depends only on the colours of the classes of $V$, the numbers of lines in them and generation, which an isometry or a complex conjugation preserves as for $D$; so it is an invariant, and the key of a pair, its canonical Gram matrix if it is discrete and $D$ otherwise, is an invariant as well.
 Starting with line 0, repeatedly select the least indexed unprocessed line adjacent to a processed line under the relation $H( x_{j},x_{k} ) \neq 0$. Its parent is the first adjacent line in the order in which the processed lines were reached. Rotate its representative by the unique unit for which the inner product with the parent has positive real part and non-negative imaginary part. Apply the same procedure to the conjugate Hermitian form. The key is the smaller hash of the two resulting Gram matrices.
 \emph{Connectedness:} if the non-orthogonality graph were disconnected, its components would generate a non-trivial orthogonal decomposition of $L$. Each summand would be an even unimodular integer lattice without roots. Its rank is a multiple of 8, and a non-trivial partition of 32 has a part of rank 8 or 16, where an even unimodular lattice has a root. Thus the graph is connected.
 \emph{Invariance and the group bound:} changing representatives does not change the traversal or its parents. Inductively, the quadrant condition makes all normalized representatives agree up to the same unit on the first line, so the Gram matrix is unchanged. A linear isometry preserves this construction, and an anti-linear one exchanges the two constructions. Each element of $U$ preserves every selected line. Its units on two adjacent lines coincide, and connectedness and generation give $U = \{ \pm 1, \pm i \}$. If the hashes of the two Gram matrices (of the form and of its conjugate) differ, the pair has no anti-linear automorphism, since one would exchange the two constructions. Equality of the Gram matrices themselves would establish one by mapping the generating vectors; equality of hashes alone is not used for that conclusion. For all $62\,726$ discrete classes in the final list these two hashes differ.
\item \emph{Canonical form of a gluing}: the lexicographically smallest table of $\varphi$ in its double coset ${\overline{G}}_{K}\varphi{\overline{G}}_{F}$, computed by a search along stabilizer chains of ${\overline{G}}_{K}$ and ${\overline{G}}_{F}$ \calcref{C4}. It is a function of the double coset by definition; that the program returns this minimum is a property of the program, which we assume (Table~\ref{p1:tab:10}); it was checked on samples, and the canonical forms of all representatives were recomputed from scratch with the same result.
\item \emph{Canonical form for the type $(8,24)$}: the construction of the canonical form of the generating shell, applied to the 720 vectors of norm 2 of $K^{\#}$, with a separate call of bliss and a truncated hash \calcref{C6}; it is invariant by the same argument for all $14\,482$ lattices, whether or not the 720 vectors generate $K^{\#}$.

\end{enumerate}

All keys are compared only between values produced by the same program with the same version of bliss. In particular, the keys of the Hermitian entries of order 4 of the lattices with an element of odd prime order or a non-trivial involution \calcref{C1} and the keys of the classes of Proposition~\ref{p1:Proposition:4.6} \calcref{C12} are computed by the same function: the rule is the canonical Gram key for a discrete class and the invariant $D$ otherwise. The same version of the program was used for both. For each of the $76\,742$ classes of Proposition~\ref{p1:Proposition:4.6}, rerunning the enumeration used for its key (the same function on the saved Gram matrix of the underlying lattice of dimension 32) returns exactly $73\,440$ vectors, each of norm 4 and no two equal up to sign. That lattice is rootless (by PARI \texttt{qfminim}, Table~\ref{p1:tab:10}), hence extremal, and so has $146880 = 2 \cdot 73440$ vectors of norm 4 (\S\ref{p1:sec:B.3}); every pair $\pm v$ of norm 4 is therefore represented, the enumeration is complete for these classes, and $D$ and the canonical Gram keys recomputed from it are the saved ones \calcref{C12}. For all $16\,163$ recorded Hermitian entries of order 4 of the lattices with an element of odd prime order or a non-trivial involution, the class of Proposition~\ref{p1:Proposition:4.6} with the same key has the same $|U|$ and the same value of $f$ \calcref{C29}. The lists of \S\ref{p1:sec:4}, Appendix~\ref{p1:sec:B} and Proposition~\ref{p1:Proposition:4.6} use keys only through Lemmas~\ref{p1:Lemma:7.1} and \ref{p1:Lemma:7.2}, and every identification ``equal keys, hence isometric'' made while building a list concerns objects of the set $\mathcal{S}$ to which Lemma~\ref{p1:Lemma:7.2} applies.

\subsubsection{What the proofs assume}\label{p1:sec:7.3}

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.392\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.392\linewidth}l}
\caption{What Theorem~\ref{thm:nontrivial} and the second proof of the count (Appendix~\ref{app:count}) assume; the last column names which of the two uses the row. The assumptions of Theorem~\ref{thm:classification} are those of Table~\ref{tab:dependencies}. Outputs that are checked in integers (an element is an automorphism, a matrix is an isometry, a vector has the stated norm) are not assumptions; what is assumed is that the programs do not miss anything (a group is all of $\operatorname{Aut}$, a list of vectors or of double cosets is complete, no further isometry exists) and that our own code implements the stated formulas.}\label{p1:tab:10}\\
\toprule
\textrm{assumption} & \textrm{used for} & \textrm{used by} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{assumption} & \textrm{used for} & \textrm{used by} \\
\midrule
\endhead
King's mass $m$ \cite{Kin03}, recomputed with our implementation of the same inclusion–exclusion \calcref{C14} & term $2m$ & count \\
PARI \texttt{qfminim}: the enumeration of short vectors is complete & minima, roots and norm-4 vectors of components and of glued lattices; extremality; the numbers $g( W_{3} )$ of \S\ref{p1:sec:B.3} and $g( Z_{+} )$ of \eqref{p1:eq:B.2}; the absence of roots in the $76\,742$ classes of Proposition~\ref{p1:Proposition:4.6} (on which the count of \S\ref{p1:sec:7.2} rests); the theta coefficients of the bases of the six linear programs (\S\ref{p1:sec:B.1.1}) & \ref{thm:nontrivial}, count \\
PARI \texttt{qfauto}: the group generated by the returned automorphisms is all of $\operatorname{Aut}$ & $|\operatorname{Aut}|$ and $|U|$ of components; orbit reduction in Lemma~\ref{p1:Lemma:B.1} (a group that is too small only adds work) & \ref{thm:nontrivial}, count \\
PARI \texttt{qfisom}: the answer ``not isometric'' is correct & merging in the enumeration of Lemma~\ref{p1:Lemma:B.1} for ranks at most 18 and in the classifications of genera by neighbours; for rank 20 every ``not isometric'' was confirmed by different keys (\S\ref{p1:sec:7.2}) & \ref{thm:nontrivial}, count \\
bliss: the canonical labelling is canonical, and the automorphism group returned is all of $\operatorname{Aut}$ & the canonical forms of \S\ref{p1:sec:7.2} of the generating shell, of the configuration of vectors of norm at most 4 and for the type $(8,24)$; $|\operatorname{Aut} K|$ for $14\,462$ lattices of type $(8,24)$; the automorphisms of the rooted local Gram graphs of \S\ref{p1:sec:7.1}, hence $|\operatorname{Aut} L|$ for the $12\,546$ lattices with an element of odd prime order or a non-trivial involution and the two exceptional known lattices & \ref{thm:nontrivial}, count \\
our code: the full-group algorithm of \S\ref{p1:sec:7.1} (extension of graph automorphisms, the stabilizer of $L/M$, the test of every candidate line) & $|\operatorname{Aut} L|$ for the lattices with an element of odd prime order or a non-trivial involution and the exceptional known lattices & \ref{thm:nontrivial}, count \\
GAP: orders of permutation groups, double cosets, conjugacy classes, centralizers, set stabilizers & $|O(q)|$, $|\operatorname{Stab}(\varphi)|$, double cosets, conjugacy classes and invariant group signatures; the $\operatorname{Aut} P$-orbits of good $W$ and $W_{3}$ of \S\ref{p1:sec:B.3} (complete) and their stabilizers, hence the left side of \eqref{p1:eq:B.1}; the classes with $g^{2} = - 1$ and their centralizers in $W( F_{4} )$ and $W( E_{8} )$ (Proposition~\ref{p1:Proposition:C.1}); the stabilizers of \S\ref{p1:sec:7.1} & \ref{thm:nontrivial}, count \\
our canonical form of gluings returns the minimum over the double coset & the lists of double cosets for involutions, and for odd prime order where GAP did not finish (\S\ref{p1:sec:4.2}) (the canonical form of a gluing, \S\ref{p1:sec:7.2}) & \ref{thm:nontrivial}, count \\
SageMath: the mass of a genus of $\mathbb{Z}$-lattices (Smith–Minkowski–Siegel); dimensions of spaces of modular forms & completeness of the classifications of genera of components $F$ (Appendix~\ref{p1:sec:B.4}) and the check in rank 16 (Appendix~\ref{p1:sec:B.2}); the bases of the six linear programs (\S\ref{p1:sec:B.1.1}) & \ref{thm:nontrivial}, count \\
published classifications \cite[Thm 1, Table 4, Rem. 3(a)]{Hen13}, \cite[Satz 3.6.9]{Jur15} & types $3 - (16,0) - 0$ and $17 - (2,0) - 0$; both are also confirmed by rootless masses (\S\ref{p1:sec:4.2}, Appendix~\ref{p1:sec:D}) & \ref{thm:nontrivial}, count \\
our implementations of the mass formulas of Appendices~\ref{p1:sec:C} and \ref{p1:sec:D}, in exact arithmetic & $M_{2}$; the rootless component masses of Table~\ref{p1:tab:D1} and \S\ref{p1:sec:D.4}; the vanishing rootless Hermitian masses of reason~(iii) of Proposition~\ref{p1:Proposition:3.3} & \ref{thm:nontrivial}, count \\
the weights $f/|U|$ of Proposition~\ref{p1:Proposition:4.6}: canonical forms, backtrack search, bliss & $M_{2}$ confirmed by enumeration; $|\operatorname{Aut} L|$ for the lattices with a cyclic $2$-group of order at least $4$, and the $2547$ classes of the quaternion lattices (Lemma~\ref{p1:Lemma:6.6}(iii)) & \ref{thm:nontrivial}, count \\
$|\operatorname{Aut} K|$ for 20 lattices of type $(8,24)$ whose 720 short vectors of $K^{\#}$ do not generate it: the stabilizer of $N/N'$ in the automorphism group of the graph of the 720 vectors (16, \S\ref{p1:sec:B.3}), \texttt{qfauto} (4) & the term of type $(8,24)$ & \ref{thm:nontrivial}, count \\
the short-vector enumeration for the Gaussian keys (floating-point Fincke–Pohst) is complete & the keys $D$ and canonical Gram matrices of \S\ref{p1:sec:7.2} for the entries of the lattices with an element of odd prime order or a non-trivial involution (for the classes of Proposition~\ref{p1:Proposition:4.6} the enumeration is complete by the count of \S\ref{p1:sec:7.2}) & \ref{thm:nontrivial}, count \\
the canonical key of type $(8,24)$ (\S\ref{p1:sec:7.2}) is invariant and its saved prefix is unique among the $14\,482$ lattices $K$ & completion of four identifiers of type $(8,24)$ in groups of order above $10^{7}$ (\S\ref{p1:sec:6.3}) & \ref{thm:nontrivial}, count \\
our code: exact identifiers of entries and exact types (\S\ref{p1:sec:6.3}), minimum-shell profiles, orientation and exact sums & classification, Gaussian weights and \eqref{p1:eq:5.1} & \ref{thm:nontrivial}, count \\
\bottomrule
\end{longtable}
}

\subsubsection{Computations and reproduction}\label{p1:sec:7.4}

{\small
\begin{longtable}{@{}lp{0.68\linewidth}l@{}}
\caption{Computations. A certificate named in the table is the file \texttt{certificates/}\emph{name}\texttt{.json} of \cite{Rec}; computations without a name have none.}\label{p1:tab:11}\\
\toprule
id & computation & time \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
id & computation & time \\
\midrule
\endhead
\calcref{C1} & The lattices with an element of odd prime order or a non-trivial involution (Theorem~\ref{thm:nontrivial}): the lattices reached by the entries of the lists of \S\ref{p1:sec:4}, their automorphism groups (bliss), conjugacy classes (GAP), all their entries, and the identification of equal lattices\newline{\footnotesize certificate: \texttt{general-\allowbreak{}part-\allowbreak{}identification}} & 264 h \\
\calcref{C2} & Types of elements of odd prime order: existence of genera, rootless Hermitian masses, exact linear programs on theta series (PPL), and complete genus lists used to exclude all but the 19 types of Table~\ref{p1:tab:4}\newline{\footnotesize certificate: \texttt{odd-\allowbreak{}prime-\allowbreak{}masses}} & — \\
\calcref{C3} & Six finite rational infeasibility certificates for the remaining prime-order types, with the bases of the theta series of the components fixed, every row checked exactly, and the bases and the signs of the discriminants checked\newline{\footnotesize certificate: \texttt{type-\allowbreak{}exclusion-\allowbreak{}lp}} & — \\
\calcref{C4} & Involution types $(d,32 - d)$ with $d \in \{ 12,14,15,16 \}$: the gluing classes $\lbrack\varphi\rbrack$, their stabilizers, the extremality flag, and the mass identity $\sum 1/|\operatorname{Stab}| = |O(q)|/( |\operatorname{Aut} F||\operatorname{Aut} K| )$ for every pair of components\newline{\footnotesize certificate: \texttt{involution-\allowbreak{}gluing-\allowbreak{}masses}} & — \\
\calcref{C5} & Components of type $(12,20)$: the 66 classes of rank-20 2-elementary lattices with $s = 12$, $\delta = 1$ and minimum $\geq 4$, by the mass formula and independently by chains of index-2 overlattices; isometry decisions by bliss canonical forms and norm-4 configurations\newline{\footnotesize certificate: \texttt{involution-\allowbreak{}gluing-\allowbreak{}masses}} & ≥ 37 h \\
\calcref{C6} & Involution type $(8,24)$: the 14482 rank-24 lattices $K$ with $\min K \geq 4$ and $\min K^{\#} \geq 2$, via the reduction to Niemeier lattices (Theorem~\ref{p1:Theorem:B.3}), the orbits of good subspaces for the Leech lattice and $A_{1}^{24}$, and identity \eqref{p1:eq:B.1} for $A_{2}^{12}$\newline{\footnotesize certificate: \texttt{type-\allowbreak{}8-\allowbreak{}24-\allowbreak{}masses}} & — \\
\calcref{C7} & Components of involution types of ranks 8 to 20: chains of index-2 overlattices from $\sqrt{2}U$ (Lemma~\ref{p1:Lemma:B.1}); in rank 16 also the classification of the seventeen genera of even 2-elementary lattices by Kneser 3-neighbours, completed by the mass of the genus (a check, not used in the proofs)\newline{\footnotesize certificate: \texttt{involution-\allowbreak{}gluing-\allowbreak{}masses}} & — \\
\calcref{C8} & Elements of order 3: the ten types $3 - (z,f) - s$, their components, gluing classes and the numbers $e(h)$\newline{\footnotesize certificate: \texttt{odd-\allowbreak{}prime-\allowbreak{}masses}} & — \\
\calcref{C9} & Elements of order $p = 5,7,17,31$: the nine types, their components and the numbers $e(h)$; the rootless masses \eqref{p1:eq:D.4}–\eqref{p1:eq:D.5} and their checks; the existence conditions of Proposition~\ref{p1:Proposition:D.1} compared with the oddity formula; the terms $g( Z_{+} )$ of \eqref{p1:eq:B.2} for $p = 5$, recomputed for every class with the functions of the list program\newline{\footnotesize certificate: \texttt{odd-\allowbreak{}prime-\allowbreak{}masses}} & — \\
\calcref{C10} & The classes of $K_{12}^{\#}/K_{12}$: the 756 vectors of norm $4/3$ lie three in each of the 252 classes with $q = 4/3$ (a check of the argument of \S\ref{p1:sec:4.2}) & — \\
\calcref{C11} & The rootless mass $M_{2}$ of rank-16 Hermitian ${\mathbb{Z}}\lbrack i\rbrack$-lattices whose trace form is even unimodular (exact rational arithmetic)\newline{\footnotesize certificate: \texttt{gaussian-\allowbreak{}rootless-\allowbreak{}mass}} & 64 min \\
\calcref{C12} & The 76742 classes of rootless Hermitian ${\mathbb{Z}}\lbrack i\rbrack$-lattices of rank 16; the sum of their weights equals the value of [C11] as a fraction (computed by two programs); for every class, rerunning the enumeration used for its key returns exactly 73440 vectors of norm 4, no two equal up to sign, and $D$ and the canonical keys recomputed from it equal the saved ones (the time given is that of this check alone; the time of the lists was not recorded)\newline{\footnotesize certificate: \texttt{gaussian-\allowbreak{}list-\allowbreak{}weights}} & ≥ 15.9 h \\
\calcref{C13} & Direct classification-based aggregation of the total from King's mass and the saved lattice table; the sources of the group orders of the lattices with an element of odd prime order or a non-trivial involution, and a check that no planned input was left out. No thirteen-term values, assignment counts or higher cyclotomic masses are read & — \\
\calcref{C14} & The mass $m = m_{32}(\varnothing)$ of rootless even unimodular lattices of dimension 32 by King's inclusion–exclusion over root systems, reimplemented; agrees with the value tabulated in \cite{Kin03} as a fraction\newline{\footnotesize certificate: \texttt{king-\allowbreak{}rootless-\allowbreak{}mass}} & 23 min \\
\calcref{C15} & King's exact value for the empty root system, and the value used in the paper; the primary mass normalization uses full automorphism orders\newline{\footnotesize certificate: \texttt{king-\allowbreak{}rootless-\allowbreak{}mass}} & — \\
\calcref{C16} & Rootless masses of the Eisenstein genera $(N,s,b)$ by \eqref{p1:eq:D.6}, \eqref{p1:eq:D.8}, \eqref{p1:eq:D.9} (Appendix~\ref{p1:sec:D.4}); the 105 classes of type $(13,5)$; the checks of Table~\ref{p1:tab:D4}\newline{\footnotesize certificate: \texttt{odd-\allowbreak{}prime-\allowbreak{}masses}} & — \\
\calcref{C17} & Rootless masses of the $p$-elementary $\mathbb{Z}$-genera $(20,6)$, $p = 3$, and $(16,4)$, $p = 5$, by \eqref{p1:eq:D.10}–\eqref{p1:eq:D.12}; the 24 lattices $F$; the checks of Table~\ref{p1:tab:D5}\newline{\footnotesize certificate: \texttt{odd-\allowbreak{}prime-\allowbreak{}masses}} & — \\
\calcref{C18} & Finite proof of the elementary quadratic 2-form element orbits by actual isometries on support patterns, for all 230 diagonal forms of dimensions 1 to 20\newline{\footnotesize certificate: \texttt{quadratic-\allowbreak{}2-\allowbreak{}form-\allowbreak{}orbits}} & — \\
\calcref{C19} & Full rank-16 root-type index and inclusion-exclusion sum, with regenerated exceptional coefficients and the local DP statistics of [C11] as inputs\newline{\footnotesize certificate: \texttt{gaussian-\allowbreak{}rootless-\allowbreak{}mass}} & — \\
\calcref{C20} & Closed formulas for the root-sublattice coefficients checked against all 12934 terms of [C19], and the classes with $g^{2} = - 1$ in $W( F_{4} )$, $W( E_{8} )$ and $2.\operatorname{Co}_{1}$ from the character tables of CTblLib (a method different from [C11])\newline{\footnotesize certificate: \texttt{root-\allowbreak{}coefficients}} & — \\
\calcref{C21} & Lemma~\ref{p1:Lemma:6.2} checked on all groups of order 4 to 190 with a central involution (supplementary; the lemma is proved in \S\ref{p1:sec:6.2}) & 12 min \\
\calcref{C22} & Full automorphism groups of the two exceptional known lattices, recomputed from Gram matrices alone by the short-vector local-graph and integral-stabilizer algorithm; separate from the structural conjugacy-class calculation\newline{\footnotesize certificate: \texttt{exceptional-\allowbreak{}full-\allowbreak{}groups}} & — \\
\calcref{C23} & 39 positive identifications of unlabelled records by explicit unimodular integer isometries; separate from non-isometry decisions and signature invariance\newline{\footnotesize certificate: \texttt{general-\allowbreak{}part-\allowbreak{}identification}} & — \\
\calcref{C24} & Full-group signatures of the unlabelled records compared with every successful record of the general part; the minimum-shell profiles of the 27 unlabelled lattices; the 67 integer isometries identifying the lattices with $|\operatorname{Aut} L| > 10^{7}$ (the signature report comes from the first version of the comparison program; the current version reproduces the same signatures and adds diagnostics)\newline{\footnotesize certificate: \texttt{general-\allowbreak{}part-\allowbreak{}distinctness}, \texttt{general-\allowbreak{}part-\allowbreak{}identification}, \texttt{general-\allowbreak{}part-\allowbreak{}witnesses}} & — \\
\calcref{C25} & Read-only count of exact entry identifiers by type in all successful general-part records, and the identification classes containing an identifier of an exact type (12519 of 12546), with one witness row for each class extracted by a separate program and replayed from the saved rows; conditional on full groups, complete class rows and correct lookups\newline{\footnotesize certificate: \texttt{general-\allowbreak{}part-\allowbreak{}distinctness}, \texttt{general-\allowbreak{}part-\allowbreak{}witnesses}} & — \\
\calcref{C26} & The lattices with $\Aut L\cong C_2\times C_2$ (Theorem~\ref{thm:nontrivial}): the trivial involution entries not met by the lattices with an element of odd prime order or a non-trivial involution in [C1]\newline{\footnotesize certificate: \texttt{c2xc2-\allowbreak{}part}} & 3 min \\
\calcref{C27} & The lattices with a cyclic or generalized quaternion $2$-group (Theorem~\ref{thm:nontrivial}): cyclic and generalized quaternion groups; the 849 triples of anti-linear classes, each shown to be one lattice by two explicit isometries checked in integers\newline{\footnotesize certificate: \texttt{quaternion-\allowbreak{}triples}} & ≥ 22.5 h \\
\calcref{C28} & Inverse-gluing partition for the lattices with $\Aut L\cong C_2\times C_2$, matching the entries to the lattices by their identifiers, and all 1698 integer isometries connecting the 849 quaternion triples, using the Gram matrices of the Gaussian classes\newline{\footnotesize certificate: \texttt{c2xc2-\allowbreak{}part}, \texttt{quaternion-\allowbreak{}triples}} & — \\
\calcref{C29} & Read-only consistency of the saved full-group records of the general part with the subtraction lemma: trivial involution entries and their pair identifiers, Gaussian keys in the final list with equal unitary orders and anti-linear flags, and the provenance of the common Gaussian key function; the subtraction recomputed as set differences of individual entries and keys from the saved rows\newline{\footnotesize certificate: \texttt{general-\allowbreak{}part-\allowbreak{}witnesses}, \texttt{subtraction-\allowbreak{}records}} & — \\
\calcref{C30} & Identification of $\operatorname{Aut} L$ for the $12\,536$ lattices with an element of odd prime order or a non-trivial involution with $|\operatorname{Aut} L| \leq 10^{7}$ (Small Groups Library, structure description, chief series; presentations and conjugacy classes, checked against the generators; the order of every presentation, for nine groups by coset enumeration along a chain of point stabilizers); Table~\ref{p1:tab:9} and its checks against $|S|$, \eqref{p1:eq:5.1} and Corollary~\ref{cor:trivial} (supplementary) & about 112 h \\
\calcref{C31} & Identity \eqref{p1:eq:5.1} from the classified lattices and its split by part (two implementations) & 1 s \\
\calcref{C32} & The previously known extremal lattices of dimension 32 with $|\operatorname{Aut} L| > 2$ found before the comparison with the catalogue, and their location in the lists of \S\ref{p1:sec:4} (supplementary) & 1.35 h \\
\calcref{C33} & The extremal lattices of dimension 32 of the catalogue \cite{NS} and the lattice of \cite{BB92} for $m = 51$: an isometry onto a lattice of Table~\ref{p1:tab:A1} found with bliss, with $T^{\mathsf{T}}GT = G'$ and $\det T = \pm 1$ checked in integers (supplementary) & — \\
\calcref{C34} & The numbers $e(\sigma)$ for involution entries (lifting to $C(\sigma)$ and counting elements assigned to $\sigma$), and their recount inside $\operatorname{Aut} L$ for a subset of entries & 42 h \\
\calcref{C35} & Rootless masses $M_{a}$ over ${\mathbb{Z}}\left\lbrack \zeta_{2^{a}} \right\rbrack$ for $a = 3,4,5$ (auxiliary \cite{Aux}); for $a = 4$ the list of 514 classes and its agreement with the formula; for $a = 5$ the direct count of the types of rank 2; the class of $g^{4} = - 1$ in $2.\operatorname{Co}_{1}$ & 84 min \\
\calcref{C36} & The thirteen terms of the auxiliary count \cite{Aux} read from the output files, and their sum (two implementations; auxiliary) & 4 s \\
\calcref{C37} & Checks of the tools on known cases (auxiliary checks): masses, King's table, the unimodular lattices of rank at most 24, existence of genera, random gluings, the type $(8,24)$, published classifications, automorphism groups & 14 min \\
\calcref{C38} & The tools in rank 24 against the conjugacy classes of $\operatorname{Co}_{0}$ (auxiliary checks), including the programs for $e$ of [C34], [C8] and [C9] on the three involution types and nine types of odd prime order, and the range of the implementation of \eqref{p1:eq:C.2} in odd rank & — \\
\bottomrule
\end{longtable}
}

The certificates read by the checks, and the program \texttt{verify.py} that checks them, are archived with the research record \cite{Rec}; Table~\ref{p1:tab:11} names the certificate of each computation that has one. The certificate \texttt{exponent-9-reduction} belongs to a finite check in the proof of \S\ref{p1:sec:D.4.6} and to no row of the table. The program needs only Python and the archived files. It checks the six rational certificates of \S\ref{p1:sec:B.1.1}; identity \eqref{p1:eq:5.1} from King's mass and the classified lattices, with the totals of Theorems~\ref{thm:classification} and~\ref{thm:nontrivial} and Table~\ref{p1:tab:8}; every term of \eqref{p1:eq:C.2} from its coefficient, unitary group order and embedding average, with every embedding average $A_{16}(T)$ recomputed from the saved local statistics of \S\ref{p1:sec:C.6}, and the coefficients of $A_{n}$, $D_{n}$ and $G_{m}$ from the closed formulas of \S\ref{p1:sec:C.3} (the four exceptional coefficients are inputs); in integers, the generators of the two largest groups and the 106 isometries of \S\ref{p1:sec:6.3}; the counts of \S\ref{p1:sec:6} against the classified lattices, and from the saved rows of the full-group records the classes of Lemma~\ref{p1:Lemma:6.3}(i) with a witness row for each, the identity of Lemma~\ref{p1:Lemma:6.3}(ii) for every list with the distinctness of the rows that carry identifiers, and the subtraction of Lemma~\ref{p1:Lemma:6.6} as differences of sets of entries; the completeness identities from their terms, that is \eqref{p1:eq:4.1} for the pairs of components of \S\ref{p1:sec:4.1} and \S\ref{p1:sec:4.2}, with $|O( q_{F} )|$ from the closed formulas of Lemma~\ref{p1:Lemma:2.1} (term by term for the 83 pairs of involution components and for 258 pairs of odd prime order, from the numbers of decompositions for the four pairs of $5 - (6,8) - 6$ and from the recorded masses for the two pairs of $3 - (6,20) - 6$ without extremal gluings, \S\ref{p1:sec:4.2}), the mass identities of Table~\ref{p1:tab:B4}, the steps of \eqref{p1:eq:B.2} used for Table~\ref{p1:tab:B4} and their chains back to lists $(z,z)$ that reach the rootless mass, identity \eqref{p1:eq:B.1} (for $A_{2}^{12}$ from the terms of its $106\,624$ orbits of good $W_{3}$) and the sum of Proposition~\ref{p1:Proposition:4.6} with the number of weights obtained by each method; and the finite checks of the 9-torsion reduction and of the orbits of elementary quadratic 2-forms (\S\ref{p1:sec:D.4.6}). It does not recompute the terms of these identities (automorphism groups and stabilizers, numbers of decompositions, masses of genera), the rows of the full-group records, or isometry decisions; these rest on the statements of Table~\ref{p1:tab:7} and the assumptions of Table~\ref{p1:tab:10}.

The programs that produced the lists, their runs and our verification notes are kept unchanged in the research record \cite{Rec}, described by its own index. They are a record of the work, not a library. Files taken from other sources (King's table \cite{Kin03}, the pages of \cite{NS}) are not included.

The CPU times of Table~\ref{p1:tab:11}, the computations for Theorem~\ref{thm:nontrivial} and the second proof of the count, add up to at least 498 hours. The 23 computations whose time was not recorded (C2, C3, C4, C6, C7, C8, C9, C10, C13, C15, C16, C17, C18, C19, C20, C22, C23, C24, C25, C28, C29, C33, C38) are not included.

\subsection{Computations}\label{p2:sec:9}\label{p2:s9}

We list the computations behind Section~\ref{sec:groups} with their code; the computations C$n$ are those of Table~\ref{p1:tab:11}.

{\small
\begin{longtable}{@{}lp{0.68\linewidth}l@{}}
\caption{Computations.}\label{p2:tab:11}\\
\toprule
id & computation & time \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
id & computation & time \\
\midrule
\endhead
\calcref{A1} & The lattices of \S\ref{p1:sec:6.1}(a) whose order is outside the range of \texttt{IdGroup} (\texttt{list} mode): their invariants (order, entries of \S\ref{p1:sec:6.1}, number of conjugacy classes) and pairwise distinction\newline{\footnotesize \texttt{research record: A1/}} & — \\
\calcref{A2} & The profile of each lattice: $F^{\ast}(G)$, chief series with the action on each factor and splitting, conjugacy classes with centralizers, frame shapes and fixed lattices, orbits on the 146880 minimal vectors\newline{\footnotesize \texttt{research record: A2/}} & about 1 h \\
\calcref{A3} & Presentations of verified order by Lemmas~\ref{p2:Lemma:2.1}--\ref{p2:Lemma:2.4} (\texttt{pc\_presentation\_check}, \texttt{radical\_presentation\_check}, \texttt{chain\_presentation\_check}); all relations and the generation of $G$ checked with integer matrices; orders of quotients and simple sections by coset enumeration on presentations rebuilt from the stored relators (\texttt{fpsize1}, \texttt{fpsizes}, \texttt{fpsimp}); the right-hand sides of the relations and the words for the generators recomputed from the stored matrices for the data of \cite{D}, which the checking program evaluates in integers\newline{\footnotesize \texttt{research record: A3/}} & — \\
\calcref{A4} & The sections $\Omega_{8}^{+}(2)$ and $\Omega_{10}^{+}(2)$ by the chain of sub-presentations (Lemma~\ref{p2:Lemma:2.4}): export of the presentation on a small-degree permutation representation, the chain of indices, and the assembly of the presentation of $G$ (\texttt{export}, \texttt{count}, \texttt{chain}); conjugacy classes of the two largest groups on the permutation representations on minimal vectors (\texttt{classes})\newline{\footnotesize \texttt{research record: A4/}} & about 15 min \\
\calcref{A5} & For an involution $\sigma$ of smallest class (and for chosen elements of order 3): the fixed and anti-fixed lattices, their automorphism groups (bliss), and the images of $C(\sigma)$ (\texttt{glue}, \texttt{glues}); the structure of $\operatorname{Aut} F$ for the rank-16 component of \S\ref{p2:sec:5} (\texttt{autF})\newline{\footnotesize \texttt{research record: A5/}} & — \\
\calcref{A6} & Group names confirmed by explicit isomorphisms (\texttt{names} mode; bijective homomorphisms returned by \texttt{IsomorphismGroups} and checked)\newline{\footnotesize \texttt{research record: A6/}} & — \\
\calcref{A7} & The two lattices with an element of type $3 - (9,14) - 7$ are 3-neighbours: reflections of the discriminant group and the stabilizer orders that identify the double cosets\newline{\footnotesize \texttt{research record: A7/}} & — \\
\calcref{A8} & The invariant quadratic form on $Z( O_{3}(G) )$ for $|\operatorname{Aut} L| = 839808$ and the type of each of its 26 non-zero elements (\texttt{zform} mode)\newline{\footnotesize \texttt{research record: A8/}} & — \\
\calcref{A9} & The lattice with layer $\operatorname{SL}(2,9) \circ \operatorname{SL}(2,9)$: decomposition of the character (\texttt{tensor}), the commutant and the two rank-16 sublattices (\texttt{split16}), and their identification in the genus $\text{II}_{16}( 3^{+ 8} )$\newline{\footnotesize \texttt{research record: A9/}} & — \\
\calcref{A10} & Fixed-point-free elements of order 5 (Proposition~\ref{p2:Proposition:7.2}): for the $74$ NTALs with $|\Aut L|\le2\,000$ and $5\mid|\Aut L|$ the whole group generated from the stored generators as integer matrices, its order checked against $|\Aut L|$, and no element of order $5$ with trace $-8$ found (\texttt{tools/check\_fpf5.py}); for the other NTALs the frame shapes of the conjugacy classes of the profiles. The matrices $\sqrt{5}$ and $\varphi$ of Lemma~\ref{p2:Lemma:7.1} checked in integers, the action of the generators on $\sqrt{5}$, and the icosian part of one lattice (\texttt{parts})\newline{\footnotesize \texttt{research record: A10/}} & — \\
\calcref{A11} & Proposition~\ref{p2:Theorem:8.2}(ii), (iii): for the decompositions named in (ii), and for every conjugacy class of involutions $\sigma\neq\pm1$ and of elements of order $3$ with non-zero fixed vectors of the seven lattices of (iii), the minimal norms of the non-zero discriminant classes of the two components with a representative of norm at most $2$, from the short vectors of the dual lattices (\texttt{parts}, \texttt{allclasses}); and the comparison with the 83 pairs of components of involution type \calcref{C4} (second implementation)\newline{\footnotesize \texttt{research record: A11/}} & — \\
\calcref{A12} & The 79 pages of dimension 32 of \cite{NS}: evenness, determinant and roots; for the extremal pages $|\operatorname{Aut} L|$ (bliss) and isometries to the lattices of the list of the same order, with $T^{\top}GT = G'$ and $|\det T| = 1$ checked in integers\newline{\footnotesize \texttt{research record: A12/}} & 65 min \\
\calcref{A13} & Tables~\ref{p2:tab:2}--\ref{p2:tab:4} of \S\ref{p2:sec:3}: the numbers of lattices of $S$ by $|\operatorname{Aut} L|$, subset of Theorem~\ref{thm:nontrivial} and \texttt{IdGroup}, counted from the identification lists of \calcref{C30} (no expected value is written in the script), with the class of each \texttt{IdGroup} (solvable, 2-group, centre, $O_{3}$, \texttt{StructureDescription}) from the Small Groups Library; checked order by order against Table~\ref{p1:tab:9}\newline{\footnotesize \texttt{research record: A13/}} & 40 s \\
\calcref{A14} & The orders of the presentations of the identification run for the nine lattices with an element of odd prime order or a non-trivial involution with $|\operatorname{Aut} L| > 10^{5}$ whose order had not been counted there: generators checked to preserve the Gram matrix and to generate a group of order $|\operatorname{Aut} L|$ on the minimal vectors, relators checked, then a chain of point stabilizers in a permutation representation of small degree (coset enumeration and Reidemeister–Schreier)\newline{\footnotesize \texttt{research record: A14/}} & about 25 min \\
\calcref{A15} & The commutant $\operatorname{End}_{H}( {\mathbb{Q}}^{32} )$ for $H = \operatorname{Aut} L$, its derived group and the centralizer of the element of order 4 of $F(G)$, for the lattice of \cite[§21]{Neb98q}; the element $\sqrt{- 5}$ of the commutant checked in integers\newline{\footnotesize \texttt{research record: A15/}} & 2 min \\
\calcref{A16} & The maximal subgroups of $\operatorname{Sp}(6,2)$ and their indices from the GAP character table library (\texttt{Maxes}), compared with \cite[$S_{6}(2)$]{ATLAS}\newline{\footnotesize \texttt{research record: A16/}} & — \\
\bottomrule
\end{longtable}
}

The programs and their versions are those of \S\ref{p1:sec:7.1}: GAP 4.15.1 \cite{GAP}, bliss 0.77 \cite{JK07}, PARI/GP 2.17.3 \cite{PARI} and SageMath 10.9 \cite{Sage}, with our own code in Python 3.12. For each lattice whose group was studied by these programs, the data of \cite{D} give its label, Gram matrix, generators of $\operatorname{Aut} L$, presentation (generators as integer matrices, relations, relative orders) and profile (\S\ref{p2:sec:2.2}). A program in standard Python checks in integers that the generators are automorphisms, that the relations of each presentation hold, that the generators of $\operatorname{Aut} L$ of \cite{D} are products of the stored words, and that the bound given by the lemma among Lemmas~\ref{p2:Lemma:2.1}--\ref{p2:Lemma:2.4} used for the lattice equals $|\operatorname{Aut} L|$; the orders obtained by coset enumeration are inputs (\S\ref{p2:sec:2.5}). The programs and runs of Table~\ref{p2:tab:11} are in the research record \cite{Rec}.

\section{Methods for the automorphism groups}\label{app:group-methods}\label{p2:sec:2}\label{p2:s2}

Section~\ref{sec:groups} reads the isomorphism type of most groups from the Small Groups Library \cite{BEO02}, which identifies the groups of order at most $2\,000$ other than $512$, $1\,024$ and $1\,536$. For the NTALs whose group has another order we computed instead a \emph{profile} of the group (\S\ref{p2:sec:2.2}). \S\ref{p2:sec:2.3} gives four lemmas that bound the order of a finitely presented group without a coset enumeration in the whole group; with them the presentations in the profiles are proved to be presentations of $\Aut L$, and not only consistent with it (Theorem~\ref{p2:Theorem:4.1}). \S\ref{p2:sec:2.4} describes the conjugacy classes, frame shapes and fixed lattices, and \S\ref{p2:sec:2.5} lists what is assumed. The profiles are in the computation record \cite{CR}, in the file \texttt{code/cloud/largest-groups.jsonl}; Appendix~\ref{app:notable} uses them.

\subsection{The profile}\label{p2:sec:2.2}

\begin{definition}[profile]
The \emph{profile} of a lattice $L$ with $G = \operatorname{Aut} L$ consists of four items. Each is a field of the row of $L$ in the file \texttt{code/cloud/largest-groups.jsonl} of the computation record \cite{CR}, which also gives the label, the Gram matrix and generators of $G$.

\begin{enumerate}[label=(\roman*)]
\item \emph{Construction} (\texttt{construction}), when $G$ has an involution $\sigma\neq\pm1$: for such a $\sigma$ in a smallest conjugacy class, the size of the class, the order of $C(\sigma)$, whether $\sigma$ is conjugate to $-\sigma$, the fixed lattice $F$ and the complement $K$ with their Gram matrices, $\operatorname{Aut} F$ and $\operatorname{Aut} K$, whether $F\cong K$, and the images of $C(\sigma)$ in $\operatorname{Aut} F$ and $\operatorname{Aut} K$, which explain the size of $G$ when they can.
\item \emph{Structure} (\texttt{structure}): the orders of the generalized Fitting subgroup $F^{\ast}(G)$, of $G/F^{\ast}(G)$, of the centre and of the derived subgroup, the abelian invariants of $G$, and a chief series of $G$ with, for each factor, the order of the image of $G$ acting on it, absolute irreducibility, and whether it splits.
\item \emph{Presentation} (\texttt{presentation}): generators and relators of a presentation whose order is proved, with the lemma of \S\ref{p2:sec:2.3} that proves it.
\item \emph{Action on $L$} (\texttt{action\_on\_L}): for each conjugacy class the order of its elements, its size, the order of the centralizer, the frame shape, the trace, and the rank, determinant, discriminant group and minimum of the fixed lattice (\S\ref{p2:sec:2.4}); and the orbits of $G$ on the $146\,880$ minimal vectors.

\end{enumerate}
\end{definition}

\begin{remarkbox}
\textbf{Group-theoretic terms.} For a reader coming from lattice theory; these are standard.

\begin{itemize}
\item $O_{p}(G)$ is the largest normal $p$-subgroup of $G$, and the \emph{Fitting subgroup} $F(G)$ is the product of the $O_{p}(G)$ over all primes $p$.
\item A \emph{component} of $G$ is a subnormal quasisimple subgroup (perfect, and simple modulo its centre). The \emph{layer} $E(G)$ is the product of the components.
\item The \emph{generalized Fitting subgroup} is $F^{\ast}(G) = F(G)E(G)$. Its centralizer in $G$ lies in it, so much of the structure of $G$ is seen in $F^{\ast}(G)$ and in the action of $G$ on it.
\item $A \circ B$ is a central product, and $\Phi(P)$ the Frattini subgroup of a $p$-group $P$.
\item A \emph{chief series} is a chain $1 = N_{0} < N_{1} < \ldots < N_{k} = G$ of normal subgroups of $G$ that cannot be refined by normal subgroups of $G$. Its \emph{chief factors} $N_{i + 1}/N_{i}$ are minimal normal subgroups of $G/N_{i}$, hence direct products of isomorphic simple groups, and they are determined by $G$ up to order.

\end{itemize}
\end{remarkbox}

\subsection{Presentations of proved order}\label{p2:sec:2.3}

A presentation $\langle \Sigma~|~\mathcal{R}\rangle$ defines the group $\widehat{G} = F(\Sigma)/\langle\langle\mathcal{R}\rangle\rangle$. If a matrix group $G$ is generated by elements satisfying the relators, then $\widehat{G} \rightarrow G$ is onto. To prove that the presentation is a presentation of $G$ we must show $|\widehat{G}| \leq |G|$; in general this is done by coset enumeration, which did not fit in 4 GB for some groups of order above $10^{5}$. The lemmas below give upper bounds for $|\widehat{G}|$ from presentations of a fixed shape.

\begin{lemma}[polycyclic presentations]\label{p2:Lemma:2.1}
Let $\widehat{G}$ be generated by $x_{1},\ldots,x_{m}$ subject to $x_{i}^{r_{i}} = w_{ii}$ and $x_{i}^{- 1}x_{j}x_{i} = w_{ij}$ ($i < j$), where $r_{i} \geq 1$ and $w_{ii},w_{ij}$ are words in $x_{i + 1},\ldots,x_{m}$. Then $|\widehat{G}| \leq r_{1}r_{2}\cdots r_{m}$.
\end{lemma}

\begin{proof}
Put $\widehat{G}_{i} = \langle x_{i},\ldots,x_{m}\rangle$ and $\widehat{G}_{m + 1} = 1$; we show $|\widehat{G}_{i}| \leq r_{i}\cdots r_{m}$ by descending induction. By induction $\widehat{G}_{i + 1}$ is finite, and the conjugation relations give $x_{i}^{- 1}\widehat{G}_{i + 1}x_{i} \subseteq \widehat{G}_{i + 1}$; both sides have the same finite order, so equality holds and $x_{i}$ normalizes $\widehat{G}_{i + 1}$. Hence $\widehat{G}_{i + 1} \trianglelefteq \widehat{G}_{i}$, and $\widehat{G}_{i}/\widehat{G}_{i + 1}$ is cyclic, generated by the image of $x_{i}$, of order at most $r_{i}$ by the power relation.
\end{proof}

\begin{corollary}\label{p2:Corollary:2.2}
If elements $s_{1},\ldots,s_{m}$ of a matrix group $G$ satisfy the relations of Lemma~\ref{p2:Lemma:2.1}, generate $G$, and $r_{1}\cdots r_{m} = |G|$, then $x_{i} \mapsto s_{i}$ is an isomorphism $\widehat{G} \cong G$.
\end{corollary}

\begin{lemma}[presentations along a chief series]\label{p2:Lemma:2.3}
Let the generators of $\widehat{G}$ be divided into stages $1,\ldots,s$, each of one of two kinds.

\begin{itemize}
\item A \emph{cyclic stage} $t$ has one generator $x_{t}$ and a positive integer $r_{t}$, with the relation $x_{t}^{r_{t}} =$ (a word in the stages after $t$).
\item A \emph{block stage} $t$ has $k_{t}$ groups of generators $Y_{t,1},\ldots,Y_{t,k_{t}}$. For each group $j$ there is a presentation $\langle Y_{t,j}~|~\mathcal{R}_{t,j}\rangle$ of a group of known order $|T_{t}|$ (the presentations may differ between groups). The relations are: each relator of $\mathcal{R}_{t,j}$ equals a word in the stages after $t$, and for generators $a$, $b$ in different groups, $a^{- 1}b^{- 1}ab$ equals a word in the stages after $t$.

\end{itemize}
Suppose moreover that for every stage $t$, every generator $x$ of stage $t$ and every generator $y$ of a later stage, $x^{- 1}yx$ equals a word in the stages after $t$. Then $|\widehat{G}| \leq \prod_{t}m_{t}$, where $m_{t} = r_{t}$ for a cyclic stage and $m_{t} = |T_{t}|^{k_{t}}$ for a block stage.
\end{lemma}

\begin{proof}
Let $\widehat{G}_{t}$ be the subgroup generated by the stages from $t$ on, and $\widehat{G}_{s + 1} = 1$. We show $|\widehat{G}_{t}| \leq m_{t}\cdots m_{s}$ by descending induction. By induction $\widehat{G}_{t + 1}$ is finite. By the last relation, $x^{- 1}\widehat{G}_{t + 1}x \subseteq \widehat{G}_{t + 1}$ for every generator $x$ of stage $t$, with equality since both sides are finite of the same order. So $\widehat{G}_{t + 1}$ is normal in $\widehat{G}_{t}$, and $\widehat{G}_{t}/\widehat{G}_{t + 1}$ is generated by the images of the generators of stage $t$. For a cyclic stage it is cyclic of order at most $r_{t}$. For a block stage, the images of group $j$ generate a quotient $H_{j}$ of $\langle Y_{t,j}~|~\mathcal{R}_{t,j}\rangle$, so $|H_{j}| \leq |T_{t}|$. The $H_{j}$ commute pairwise, and a group generated by pairwise commuting subgroups is their product set $H_{1}H_{2}\cdots H_{k_{t}}$, of order at most $|T_{t}|^{k_{t}}$.
\end{proof}

\begin{lemma}[chain of sub-presentations]\label{p2:Lemma:2.4}
Let $\widehat{G} = \langle \Sigma~|~\mathcal{R}\rangle$, let $\Sigma_{0} \subseteq \Sigma$, and let $\mathcal{R}_{0} \subseteq \mathcal{R}$ be the relators that are words in $\Sigma_{0}$ alone. Then the subgroup of $\widehat{G}$ generated by $\Sigma_{0}$ is a quotient of $\langle \Sigma_{0}~|~\mathcal{R}_{0}\rangle$, and

\[
|\widehat{G}| \leq \left\lbrack \widehat{G}:\langle \Sigma_{0}\rangle \right\rbrack \cdot |\langle \Sigma_{0}~|~\mathcal{R}_{0}\rangle|.
\]

\end{lemma}

\begin{proof}
Sending each letter of $\Sigma_{0}$ to the element of $\widehat{G}$ of the same name maps every relator of $\mathcal{R}_{0} \subseteq \mathcal{R}$ to $1$, so it defines a homomorphism $\langle \Sigma_{0}~|~\mathcal{R}_{0}\rangle \rightarrow \widehat{G}$ with image $\langle \Sigma_{0}\rangle_{\widehat{G}}$. Hence $|\langle \Sigma_{0}\rangle_{\widehat{G}}| \leq |\langle \Sigma_{0}~|~\mathcal{R}_{0}\rangle|$, and $|\widehat{G}| = \left\lbrack \widehat{G}:\langle \Sigma_{0}\rangle_{\widehat{G}} \right\rbrack \cdot |\langle \Sigma_{0}\rangle_{\widehat{G}}|$.
\end{proof}

Iterating Lemma~\ref{p2:Lemma:2.4} along $\Sigma \supset \Sigma_{0} \supset \Sigma_{1} \supset \cdots$ bounds $|\widehat{G}|$ by the product of the indices, each counted by coset enumeration in the group of the previous stage, and the order of the last stage. If the bound equals $|T|$, the relators hold in $T$ and the images of $\Sigma$ generate $T$, then $\widehat{G} \rightarrow T$ is onto and $|\widehat{G}| = |T|$. No Reidemeister–Schreier rewriting is needed. Every finitely presented group in these arguments is rebuilt from the free group and the stored relators, so no order attached by the software to the image of an isomorphism onto a finitely presented group is ever used.

Lemma~\ref{p2:Lemma:2.1} is the case of cyclic stages only. The radical-plus-quotient case of Lemma~\ref{p2:Lemma:2.3} has one block stage with $k = 1$ for $Q = G/\operatorname{Rad} G$, where $\operatorname{Rad} G$ is the solvable radical, followed by cyclic stages for $\operatorname{Rad} G$; its order $|Q|$ is counted by coset enumeration in $Q$, which is much smaller than $G$. A chief factor $p^{d}$ gives $d$ cyclic stages with $r = p$. A non-abelian chief factor $T^{k}$ gives one block stage with $k$ groups, one for each component (minimal normal subgroup of the factor). Its $|T|$ is counted from the stored relators of a presentation of $T$: by coset enumeration, or by Lemma~\ref{p2:Lemma:2.4} for $\Omega_{8}^{+}(2)$ and $\Omega_{10}^{+}(2)$.

In each case the generators are taken along a chief series (GAP's \texttt{ModuloPcgs} for the abelian factors), and the words on the right of the relations are found by sifting through the stages. All relations are then checked with integer matrices, so an error in the exponents returned by GAP would be detected. The generators of $G$ returned by bliss are written as words in the new generators, and these words are also checked with integer matrices. If the product $\prod m_{t}$ equals $|G|$, then $|G| \leq |\widehat{G}| \leq \prod m_{t} = |G|$ gives $\widehat{G} \cong G$ as in Corollary~\ref{p2:Corollary:2.2}. Here $|G|$ is the order of $\operatorname{Aut} L$ computed as in \S\ref{sec:groups-how}, which agrees with the order of the permutation group on the minimal vectors. In Lemma~\ref{p2:Lemma:2.4} the subset $\Sigma_{i + 1} \subset \Sigma_{i}$ is chosen by dropping up to four generators so that the image in $T$ becomes a proper subgroup with as many relators of $\mathcal{R}$ in the remaining letters as possible. A candidate is rejected if its enumerated index differs from the index of its image in $T$. The choice of $\Sigma_{i + 1}$ does not affect the correctness of the bound.

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.28\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.24\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.12\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.22\linewidth}}
\caption{The chains of sub-presentations for the two largest simple sections \calcref{A4}.}\label{p2:tab:1}\\
\toprule
\textrm{lattice} & \textrm{section $T$} & \textrm{generators, relators} & \textrm{chain of indices} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{lattice} & \textrm{section $T$} & \textrm{generators, relators} & \textrm{chain of indices} \\
\midrule
\endhead
\lbl{32.91321742131200.32.135.1} & $\Omega_{8}^{+}(2)$, $|T| = 174\,182\,400$ & 15, 88 & $120 \cdot 63 \cdot 23\,040$ \\
\lbl{32.48126558103142400.32.2295.1} ($\text{BW}_{32}$) & $\Omega_{10}^{+}(2)$, $|T| = 23\,499\,295\,948\,800$ & 21, 250 & $496 \cdot 255 \cdot 126 \cdot 60 \cdot 24\,576$ \\
\bottomrule
\end{longtable}
}

\subsubsection{The presentations of the profiles}\label{p2:sec:4.2}

\begin{theorem}\label{p2:Theorem:4.1}
Let $L$ be an NTAL whose group has no identifier in the Small Groups Library. Then $\operatorname{Aut} L$ has a presentation whose order is proved by Lemmas~\ref{p2:Lemma:2.1}--\ref{p2:Lemma:2.4} and equals $|\operatorname{Aut} L|$: by Lemma~\ref{p2:Lemma:2.1} if the group is solvable; by Lemma~\ref{p2:Lemma:2.3} with block stages for \lbl{32.1244160000.14.10800.1}, \lbl{32.91321742131200.32.135.1} and \lbl{32.48126558103142400.32.2295.1}, the simple sections of the last two by Lemma~\ref{p2:Lemma:2.4}; and by the radical-plus-quotient case of Lemma~\ref{p2:Lemma:2.3} for the other non-solvable groups, for \lbl{32.322560.12.336.1} with the quotient bounded by Lemma~\ref{p2:Lemma:2.4} \calcref{A3,A4}.
\end{theorem}

In the radical-plus-quotient case the order of the presentation of $Q = G/R$ is counted by coset enumeration in $Q$, which is much smaller than $G$. One quotient did not fit: for \lbl{32.322560.12.336.1} we have $|Q| = 80\,640$, and the enumeration on the trivial subgroup exceeded $3 \cdot 10^{7}$ cosets. Here one generator $y$ of the presentation $Q_{\text{fp}}$ satisfies the relator $y^{4}$. Lemma~\ref{p2:Lemma:2.4} with $\Sigma_{0} = \{ y \}$ and $\mathcal{R}_{0} = \{ y^{4} \}$ gives $|Q_{\text{fp}}| \leq \left\lbrack Q_{\text{fp }}:\langle y\rangle \right\rbrack \cdot 4$. The index, counted by coset enumeration on $\langle y\rangle$, is $20\,160$, so $|Q_{\text{fp}}| \leq 80\,640 = |Q|$ \calcref{A3}.

The stored presentations are not the only presentations of these groups that occur in our computations. The group identification run of \S\ref{p2:sec:3} also produced, for each of the $12\,536$ lattices with an element of odd prime order or a non-trivial involution with $|\operatorname{Aut} L| \leq 10^{7}$, generators and relators that hold in $\operatorname{Aut} L$. For nine of them, with $|\operatorname{Aut} L|$ between $196\,608$ and $393\,216$, the order of that presentation was not counted in the run. We counted it separately for all nine. Coset enumeration over the stabilizer of a point in a permutation representation of small degree gives the index, Reidemeister–Schreier rewriting gives a presentation of the stabilizer, and the last group of the chain is enumerated on the trivial subgroup. The product equals $|\operatorname{Aut} L|$ in all nine cases \calcref{A14}.

\subsection{Conjugacy classes and fixed lattices}\label{p2:sec:2.4}

The conjugacy classes of $G$ are computed with GAP on the permutation representation of $G$ on the minimal vectors, restricted to a union of orbits that spans $L$, where it is faithful. For each class we record its size, the order of its elements and of their centralizer, the frame shape (the characteristic polynomial written as $\prod_{k}( x^{k} - 1 )^{\lambda_{k}}$, abbreviated $\prod k^{\lambda_{k}}$), and the fixed lattice: its rank, determinant, discriminant group and minimum. In every case the class sizes add up to $|G|$. The classes of the two largest groups, of \lbl{32.91321742131200.32.135.1} and \lbl{32.48126558103142400.32.2295.1}, were computed in the same way, on the faithful permutation representations on minimal vectors of degrees $8\,640$ and $146\,880$ (GAP's search for a smaller faithful representation returned the same degrees), without using a presentation \calcref{A4}. \S\ref{p1:sec:6.3} obtained the classes of these two groups from the structure of the group instead; the classes of involutions and of elements of odd prime order found there, with their centralizer orders, are the same as here.

\subsection{What is assumed}\label{p2:sec:2.5}

The orders $|\operatorname{Aut} L|$ are those of \calcref{C1}, computed by the full-group algorithm of \S\ref{p1:sec:7.1}, and each agrees with the order of the permutation group on the minimal vectors computed by GAP. Every automorphism, relation and isometry that we use is checked in integers. What is assumed is listed in Table~\ref{p2:tab:1a}, in the form of \S\ref{p1:sec:7.3}, Table~\ref{p1:tab:10}. The non-abelian simple sections are named with GAP's \texttt{IsomorphismTypeInfoFiniteSimpleGroup}, which identifies a finite simple group from its order and a few invariants. By the classification of finite simple groups these determine the group, so we write these names without further proof. Names of other groups written with $\cong$ are confirmed by explicit isomorphisms \calcref{A6}, those of $\operatorname{Aut} F_{16}/O_{2}$ and of the stabilizers of Theorem~\ref{p2:Theorem:5.1} by the computations of \S\ref{p2:sec:5} \calcref{A5}. Orthogonal groups are written as in the ATLAS except that the simple ones are $\Omega_{8}^{+}(2)$ and $\Omega_{10}^{+}(2)$, and $\text{GO}$ denotes a full orthogonal group. We use $U_{4}(2) \cong S_{4}(3)$ and $U_{3}(3):2 = G_{2}(2)$ \cite{ATLAS}.

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.481\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.439\linewidth}}
\caption{What the results of Section~\ref{sec:groups} and Appendices~\ref{app:group-methods} and~\ref{app:notable} assume, beyond Table~\ref{p1:tab:10}. Outputs checked in integers (automorphisms, relations, words, isometries) are not assumptions.}\label{p2:tab:1a}\\
\toprule
\textrm{assumption} & \textrm{used for} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{assumption} & \textrm{used for} \\
\midrule
\endhead
the orders $|\operatorname{Aut} L|$ of \calcref{C1} (full-group algorithm of \S\ref{p1:sec:7.1}) and the orders of permutation groups computed by GAP & every order; the bounds of the presentations (\S\ref{p2:sec:2.3}, Theorem~\ref{p2:Theorem:4.1}) \\
GAP: coset enumeration (orders of finitely presented quotients and simple sections, the indices of Lemma~\ref{p2:Lemma:2.4}) & Theorem~\ref{p2:Theorem:4.1} \calcref{A3,A4,A14} \\
GAP: conjugacy classes and centralizers & \S\ref{p2:sec:2.4}; \S\ref{p2:sec:4.5}; Proposition~\ref{p2:Proposition:7.2}; the action on $L$ in the profiles \calcref{A2,A4} \\
GAP: $F^{\ast}(G)$, a chief series, the action on each chief factor, absolute irreducibility and splitting & Tables~\ref{p2:tab:4} and \ref{p2:tab:7}; the structure in the profiles \calcref{A2} \\
GAP: \texttt{IsomorphismTypeInfo}\allowbreak\texttt{FiniteSimpleGroup} and \texttt{StructureDescription} (a description, not a proof of isomorphism); the maps of \texttt{IsomorphismGroups} are checked to be bijective homomorphisms & the names of simple sections and of groups (Tables~\ref{p2:tab:3}, \ref{p2:tab:7}, \ref{p2:tab:7a}) \calcref{A6} \\
bliss and GAP: the automorphism groups of the components and the images of $C(\sigma)$, in particular that the image contains $O_{2}( \operatorname{Aut} F )$ & \S\ref{p2:sec:4.5}, \S\ref{p2:sec:5}, Theorem~\ref{p2:Theorem:5.1} \calcref{A5} \\
PARI \texttt{qfminim}: the enumeration of the short vectors of the duals of the components is complete & Proposition~\ref{p2:Theorem:8.2}(ii), (iii) \calcref{A11} \\
our code: the commutant algebras and the invariants of the fixed lattices (rank, determinant, discriminant group, minimum) & \S\ref{p2:sec:2.4}, \S\ref{p2:sec:4.1}, \S\ref{p2:sec:4.6}, \S\ref{p2:sec:6} \calcref{A2,A7,A8} \\
\bottomrule
\end{longtable}
}

\section{Lattices of particular interest}\label{app:notable}

Each part of this appendix is about the lattices with a stated property: those of six constructions of the literature, a group explained by one involution, gluings of two copies of one lattice, an element of a given type, a fixed-point-free automorphism of order $5$, the origin of extremality, and the one TAL without frames of size $12$ or $13$. The groups are described with the profiles of Appendix~\ref{app:group-methods}.

\subsection{Lattices from the literature and their groups}\label{p2:sec:4}\label{p2:s4}

This part of the appendix describes the lattices of the literature with large groups (\S\ref{p2:sec:4.1}), the groups that one involution explains (\S\ref{p2:sec:4.5}), the names of some groups (\S\ref{p2:sec:4.4}), and one lattice glued from two copies of a lattice of rank 16 (\S\ref{p2:sec:4.6}).

\subsubsection{Lattices from the literature}\label{p2:sec:4.1}

Six of the constructions and classifications of the literature (Appendix~\ref{p1:sec:A}) produce lattices with large groups: the code lattices, the lattices of \cite{KN93}, the Eisenstein lattices of \cite{Hen13}, the Hermitian lattices over ${\mathbb{Z}}\lbrack\zeta_{17}\rbrack$ of \cite{Jur15}, the lattices of the r.i.m.f.\ groups of \cite{Neb98q} and the Hurwitz lattices of \cite{BN97}. Table~\ref{p2:tab:5} lists the $27$ lattices that they give, under the construction in which they occur; all have $|\Aut L|>2\,000$. For 19 of them there is an explicit isometry to a Gram matrix of the catalogue \cite{NS}; that a page of \cite{NS} shows the lattice of a given source, and the grade of each identification, are those of Appendix~\ref{p1:sec:A}, Table~\ref{p1:tab:A1}. The catalogue \cite{NS} has 79 pages of dimension 32; 25 of them are extremal even unimodular lattices, and each of these 25 is isometric to a lattice of Table~\ref{p2:tab:5}. We found the isometry $T$ with bliss and checked $T^{\top}GT = G'$ and $|\det T| = 1$ in integers \calcref{A12}. The 25 pages give 19 distinct lattices, since several lattices have more than one page; for instance $\text{BW}_{32}$ = \lbl{32.48126558103142400.32.2295.1} has five. For the other $8$ of them \cite{NS} has no Gram matrix. Their identity rests on the classifications cited in Table~\ref{p2:tab:5} together with the agreement of the invariants that distinguish the lattices within each classification ($|\operatorname{Aut} L|$, and the order $|U|$ of the unitary group in \cite{Hen13}), as in Appendix~\ref{p1:sec:A}; we do not claim an isometry for them.

One of the 19 is \lbl{32.322560.12.336.1}, which Table~\ref{p1:tab:A1} identifies only through the page \texttt{dim32f5} of \cite{NS} and, via that page, with the lattice $\left\lbrack 4.L_{3}(4).2^{2} \right\rbrack_{32,2}$ of \cite[§21, Thm 21.1]{Neb98q}. Here we also compare two invariants given there. The decomposition $8\,064 + 20\,160 + 2 \cdot 23\,040 + 32\,256 + 40\,320$ of its minimal vectors into orbits agrees with ours. \cite{Neb98q} gives the commutant of the group as ${\mathbb{Q}}\left\lbrack \sqrt{- 5} \right\rbrack$, and we confirmed this. The commutant $\operatorname{End}_{G}( {\mathbb{Q}}^{32} )$ has dimension 2. It is spanned by $1$ and an integral matrix $Z$ with $Z^{2} = - 5$, $(Zx,Zy) = 5(x,y)$ and $(Zx,y) = - (x,Zy)$ \calcref{A15}. So $L$ is a module of rank 16 over ${\mathbb{Z}}\left\lbrack \sqrt{- 5} \right\rbrack$, and $\operatorname{Aut} L$ acts ${\mathbb{Z}}\left\lbrack \sqrt{- 5} \right\rbrack$-linearly. The element $g$ of order 4 that generates $F(G) \cong C_{4}$ is not central, because $G$ contains elements that invert it. The commutant has dimension 4 for $C_{G}(g)$ and for the derived group $G'$, which have index 2 and 4 in $G$.

\cite[§3.3]{BCDYY25} lists $|\operatorname{Aut} L|$ for 7 of the 19 extremal lattices of dimension 32 in the Magma database. Each of these 7 orders is the order of exactly one lattice of the classification, and that lattice is in Table~\ref{p2:tab:5}. For the other 12 lattices of that database neither orders nor Gram matrices are given, so we cannot say which lattices of the classification they are.

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.312\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.312\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.272\linewidth}}
\caption{The lattices of six constructions and classifications of the literature, by the construction or classification in which they occur; a lattice occurring in several rows is listed in each. ``$T$'' means an explicit isometry to a Gram matrix of \cite{NS}, checked in integers \calcref{A12}; the link from a page of \cite{NS} to the source of the row, and its grade, are those of Table~\ref{p1:tab:A1}; ``class.'' means the classification cited in the first column together with the agreement of the invariants that distinguish its lattices.}\label{p2:tab:5}\\
\toprule
\textrm{layer} & \textrm{labels} & \textrm{isometry to \cite{NS} or classification} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{layer} & \textrm{labels} & \textrm{isometry to \cite{NS} or classification} \\
\midrule
\endhead
code lattices, neighbour defect 0 \cite{KV89} & \lbl{32.48126558103142400.32.2295.1}, \lbl{32.91321742131200.32.135.1}, \lbl{32.975175680.32.1.1}, \lbl{32.1509949440.32.1.1}, \lbl{32.16911433728.32.3.1} & $T$ (all 5) \\
the twelve lattices of \cite{KN93} (neighbour defect 8 for ten; $S_{1}$ = \lbl{32.16911433728.32.3.1} and $S_{2}$ = \lbl{32.1509949440.32.1.1} have neighbour defect 0) & \lbl{32.262144.24.2.1}, \lbl{32.16384.24.1.1}, \lbl{32.196608.24.1.1}, \lbl{32.12288.24.1.1}, \lbl{32.393216.24.3.1}, \lbl{32.294912.24.1.1}, \lbl{32.245760.24.1.1}, \lbl{32.44040192.24.28.1}, \lbl{32.26542080.24.3.1}, \lbl{32.1509949440.32.1.1}, \lbl{32.16911433728.32.3.1}, \lbl{32.589824.24.3.1} & $T$ (all 12) \\
Eisenstein, the 11 classes without roots, nos. 70–80 \cite{Hen13} & \lbl{32.48126558103142400.32.2295.1}, \lbl{32.1244160000.14.10800.1}, \lbl{32.74317824.16.810.1}, \lbl{32.26542080.24.3.1}, \lbl{32.1548288.20.84.1}, \lbl{32.58752.10.7344.1}, \lbl{32.20736.16.18.1}, \lbl{32.16128.16.42.1}, \lbl{32.11520.14.180.1}, \lbl{32.9216.14.96.1}, \lbl{32.5184.14.108.1} (nos. 70–80 in this order) & $T$ for nos. 70–73, 75; class. and $|U|$ for nos. 74, 76–80 \\
${\mathbb{Q}}(\zeta_{17})$ \cite[Satz 3.6.9]{Jur15} & \lbl{32.4896.10.8568.1}, \lbl{32.19584.10.7344.1}, \lbl{32.58752.10.7344.1}, \lbl{32.48126558103142400.32.2295.1} & $T$ for the last two; class. for the first two \\
r.i.m.f. groups \cite[§21]{Neb98q} & \lbl{32.48126558103142400.32.2295.1}, \lbl{32.1244160000.14.10800.1}, \lbl{32.322560.12.336.1}, \lbl{32.58752.10.7344.1} & $T$ (all 4) \\
Hurwitz \cite{BN97} & \lbl{32.48126558103142400.32.2295.1}, \lbl{32.1244160000.14.10800.1}, \lbl{32.74317824.16.810.1} & $T$ (all 3) \\
\bottomrule
\end{longtable}
}

\subsubsection{Groups explained by one involution}\label{p2:sec:4.5}

For an element $\sigma$ with a small conjugacy class the group is close to $C(\sigma)$. If $\sigma$ is central, then $G = C(\sigma)$. If the class has two elements, $\{\sigma, - \sigma\}$ or $\{ g,g^{- 1}\}$, then $G = C(\sigma).2$. In both cases $C(\sigma)$ maps to the automorphism groups of the fixed lattice $F = L^{\sigma}$ and of its orthogonal complement $K$, and its image consists of the pairs that preserve the gluing (Proposition~\ref{p1:Proposition:4.1}). The profiles of Appendix~\ref{app:group-methods} record, for an involution $\sigma \neq \pm 1$ in a smallest conjugacy class, the lattices $F$ and $K$, their automorphism groups and the images of $C(\sigma)$ \calcref{A5}. We describe the cases in which one of these images explains $G$, and give examples; the profiles of all lattices for which they were computed are in the computation record \cite{CR}.

\textbf{Central involutions of type $(8,24)$.} Here the component of rank 8 is $\sqrt{2}E_{8}$, and $C(\sigma) = G$. By \S\ref{p1:sec:4.1.3}, type $(8, 24)$ every $v \in \operatorname{Aut} K$, for the component $K$ of rank 24, extends to exactly two elements of $C(\sigma)$. So $G \rightarrow \operatorname{Aut} K$ is onto with kernel $\{ 1, - \sigma\}$, the two elements acting trivially on $K$ (on which $\sigma$ acts as $- 1$), and $|G| = 2|\operatorname{Aut} K|$. The group of $L$ is the group of its component of rank 24. The type $(8,24)$ therefore needs no further explanation: the group of $L$ is twice the group of its component of rank 24.

\textbf{Central involutions of type $(16,16)$ with $F \cong K$.} Here $C(\sigma)=G$ maps to $\operatorname{Aut}F$, but the image can be very small. For \lbl{32.16384.24.1.1}, $F$ is the component of Table~\ref{p1:tab:6} with $(s,\delta) = (14,0)$, discriminant group $2^{14}$ and $|\operatorname{Aut} F| = 53\,271\,016\,243\,200$, and the image of $G$ has order $4\,096$; for \lbl{32.4096.20.4.1} and \lbl{32.8192.20.4.1}, $F$ is the component with $(s,\delta) = (16,1)$, with the same $|\operatorname{Aut} F|$, and the index of the image is again more than $10^{10}$. For \lbl{32.2048.16.14.1}, $F$ is the component with $(s,\delta) = (12,1)$, with $|\operatorname{Aut} F| = 754\,974\,720$, and the image of $G$ has order $1\,024$ and index $737\,280$; for \lbl{32.262144.24.2.1} and \lbl{32.589824.24.3.1}, $F$ is the component with $(s,\delta)=(12,0)$, with $|\operatorname{Aut} F| = 195\,689\,447\,424$, and the images have orders $32\,768$ and $73\,728$ \calcref{A5}. In these lattices the group is not that of a component but that of the gluing.

\textbf{A central involution of type $(12,20)$.} For \lbl{32.5760.12.76.1} the image of $G$ in the automorphism group of the component of rank 20 (determinant $2^{12}$, $|\operatorname{Aut}| = 2\,880$) is the whole group.

\textbf{A central $g$ with $g^{2} = - 1$.} If $g\in\Aut L$ is central with $g^{2}=-1$, then $L$ is a Hermitian lattice of rank 16 over ${\mathbb{Z}}\lbrack i\rbrack$ with $i$ acting as $g$. Every automorphism commutes with $g$, so $\operatorname{Aut} L$ is the unitary group $U(L)$ of this Hermitian lattice. Examples are the groups $2^{8}.( S_{3} \times S_{3} )$ for \lbl{32.9216.16.36.1}, $2^{6}.S_{5}$ for \lbl{32.7680.20.1.1} and \lbl{32.7680.12.16.1}, and $( 2^{6} \times 3 ).D_{12}$ for \lbl{32.2304.16.24.1}, where the dots denote extensions with the given orders and quotients; for \lbl{32.19584.10.7344.1} the group has the non-abelian chief factor $L_{2}(17)$ and index $2$ over $F^{\ast}(G)$. The two groups $2^{6}.S_{5}$ are not isomorphic: $O_{2}(G)$ is elementary abelian for the first and has centre of order 4 and Frattini subgroup of order 2 for the second.

\subsubsection{Names of some groups}\label{p2:sec:4.4}

Table~\ref{p2:tab:7a} lists the names that we confirmed by an explicit isomorphism. In each case GAP's \texttt{IsomorphismGroups} returned a map onto a group given by name, and we checked that the map is a bijective homomorphism \calcref{A6}. Sixteen names were confirmed. For two groups every candidate we tried was rejected. For \lbl{32.2880.12.36.1} the group $G$ is not isomorphic to $C_{2} \times \operatorname{Aut}( A_{6} )$, $C_{2}^{2} \times S_{6}$, $C_{2}^{2} \times \operatorname{PGL}(2,9)$ or $C_{4} \times S_{6}$. For \lbl{32.5760.12.76.1} it is not isomorphic to $C_{2}^{2} \times \operatorname{Aut}( A_{6} )$, $D_{8} \times S_{6}$, $C_{2}^{3} \times S_{6}$ or $C_{2} \times C_{4} \times S_{6}$. In both, $E(G) = A_{6}$.

{\small
\begin{longtable}{lll}
\caption{Group names confirmed by explicit isomorphisms \calcref{A6}. $E$ is the layer, $R$ the solvable radical; $\operatorname{SL}(2,9) \circ \operatorname{SL}(2,9)$ is the central product with the central elements $- 1$ identified.}\label{p2:tab:7a}\\
\toprule
\textrm{lattice} & \textrm{group} & \textrm{isomorphic to} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{lattice} & \textrm{group} & \textrm{isomorphic to} \\
\midrule
\endhead
\lbl{32.23328.12.9.1}, \lbl{32.2592.12.36.1} & $G/F^{\ast}$ & $\operatorname{GL}(2,3)$ \\
\lbl{32.24000.12.25.1} & $G$ & $C_{2} \times \text{ AGL}(2,5)$ \\
\lbl{32.4896.10.8568.1} & $G$ & $\operatorname{SL}(2,17)$ \\
\lbl{32.53084160.20.432.1} & $G/F^{\ast}$ & $\text{GO}_{6}^{- (2)} \cong W( E_{6} )$ \\
\lbl{32.207360.20.27.1} & $E$; $G/R$ & $U_{4}(2)$; $\text{GO}_{6}^{- (2)}$ \\
\lbl{32.2016.12.126.1}; \lbl{32.51840.12.810.1} & $E$ & $\operatorname{SL}(2,7)$; $\operatorname{SL}(2,5)$ \\
\lbl{32.2073600.12.720.1} & $E$ & $\operatorname{SL}(2,9) \circ \operatorname{SL}(2,9)$ \\
\lbl{32.4032.15.28.1} & $E$ & $L_{2}(7)$ \\
\lbl{32.7680.20.1.1}, \lbl{32.7680.12.16.1} & $G/F^{\ast}$ & $S_{5}$ \\
\lbl{32.368640.14.240.1} & $G/F^{\ast}$ & $S_{5} \times S_{3}$ \\
\lbl{32.10368.14.216.1} & $G/F^{\ast}$ & $D_{8} \times S_{3}$ \\
\lbl{32.975175680.32.1.1} & $G/F^{\ast}$ & $L_{2}(31)$ \\
\bottomrule
\end{longtable}
}

\subsubsection{Two copies of one lattice of rank 16 in the genus $\text{II}_{16}( 3^{+ 8} )$}\label{p2:sec:4.6}

The lattice $L$ = \lbl{32.2073600.12.720.1}, with $|\operatorname{Aut} L| = 2^{10}3^{4}5^{2}$, has no small conjugacy class: no conjugacy class of an element other than $\pm 1$ has fewer than 160 elements. Its layer is $E(G) \cong \operatorname{SL}(2,9) \circ \operatorname{SL}(2,9)$, of order $259\,200$, with $E/Z(E) \cong A_{6} \times A_{6}$, since $\operatorname{SL}(2,9)/\{ \pm 1 \} \cong A_{6}$, and $G/F^{\ast}(G) \cong 2^{3}$, the group $\lbrack 8,5\rbrack$ of the Small Groups Library \calcref{A2}. The structure of $L$ is seen from $E$ \calcref{A9}.

\begin{itemize}
\item Restricted to either factor $\operatorname{SL}(2,9)$, the character of ${\mathbb{Q}}^{32} \otimes {\mathbb{C}}$ is four times the sum of the two irreducible characters of degree 4. Restricted to $E$ it is the sum of two irreducible characters of degree 16. An irreducible representation of a central product is a tensor product of irreducible representations of the factors, so ${\mathbb{Q}}^{32} = V \oplus V'$ with $V$ and $V'$ of dimension 16, each the tensor product of a 4-dimensional representation of one factor with a 4-dimensional representation of the other.
\item The commutant $\operatorname{End}_{E}( {\mathbb{Q}}^{32} )$ has dimension 2, and the eigenspaces of a non-scalar element are $V$ and $V'$. The sublattices $U = L \cap V$ and $U' = L \cap V'$ have rank 16, determinant $3^{8}$, discriminant group $3^{8}$, minimum 4 and $|\operatorname{Aut}| = 1\,036\,800$, and they are isometric: we found an isometry with bliss and checked it in integers. Both are isometric to the class with $|\operatorname{Aut}| = 1\,036\,800$, the only one with this order among the 163 classes of the genus $\text{II}_{16}( 3^{+ 8} )$ Appendix~\ref{p1:sec:B.4}, Table~\ref{p1:tab:B4} (number 158, counted from 0, among the classes of the entry of \texttt{genera\_F} with $p = 3$, $f = 16$, $s = 8$ in the certificate \texttt{odd-prime-masses.json} of \cite{P1}).
\item Hence $L$ is obtained by gluing two copies of $U$ along their discriminant groups $3^{8}$, and $U \oplus U'$ has index $3^{8}$ in $L$. The lattice $A_{2} \otimes E_{8}$ is in the same genus, with $|\operatorname{Aut}| = 4\,180\,377\,600$, but it is not $U$.

\end{itemize}

\subsection{Four gluings of one lattice of rank 16}\label{p2:sec:5}\label{p2:s5}

We show that the four ways of gluing two copies of one lattice $F_{16}$ of rank 16 to an extremal lattice of dimension 32 differ only by an orbit of $\operatorname{Sp}(6,2)$ on the 240 cosets $O(q)/\overline{G}$ (Theorem~\ref{p2:Theorem:5.1}), and that this explains their four automorphism groups at once. Two of the four are code lattices, one is a Hurwitz lattice, and the fourth we have not found in the literature.

Let $F_{16}$ be the component of rank 16 with $(s,\delta) = (10,1)$ \S\ref{p1:sec:4.1.3}, Table~\ref{p1:tab:6}; it is the only class of $\mathcal{M}(16)$ with these invariants. (The letters $F,K$ of \S\ref{p1:sec:4} denote the two components of a pair; $F_{16}$ is the name of one particular lattice.) The lattice $F_{16}$ has rank 16, discriminant group $2^{10}$ and minimum 4, and $|\operatorname{Aut} F_{16}| = 743\,178\,240 = 2^{9} \cdot 1\,451\,520$, in agreement with Table~\ref{p1:tab:6}. We determine the structure of $\operatorname{Aut} F_{16}$ \calcref{A5}. $O_{2}( \operatorname{Aut} F_{16} )$ is extraspecial of order $2^{9}$ and type $+$, and the quotient is isomorphic to $\operatorname{Sp}(6,2)$: GAP's \texttt{IsomorphismGroups} returned an isomorphism onto $\operatorname{Sp}(6,2)$, which we checked to be a bijective homomorphism. Hence $\operatorname{Aut} F_{16} = 2_{+}^{1 + 8}.\operatorname{Sp}(6,2)$. Among the pairs of components of type $(16,16)$ in \S\ref{p1:sec:4.1.3} there is exactly one with $F \cong K \cong F_{16}$. Its gluings form exactly four double cosets, all extremal; the list is complete because the masses add up to the right side of \eqref{p1:eq:4.1} \calcref{C4}.

\begin{figure}[ht]
\centering
\resizebox{\linewidth}{!}{\begin{tikzpicture}[x=1pt,y=-1pt,every node/.style={font=\tiny,align=center}]
\def\u{1.45}%
\node[anchor=north west,text width=348pt,align=left,font=\scriptsize] at (0,0) {the 240 points $O(q)/\overline{G}$, where $\overline{G}=\operatorname{Aut}F_{16}/\{\pm1\}$; the subgroup $2^{8}$ of $\overline{G}$ acts trivially, and $\operatorname{Sp}(6,2)$ has four orbits (drawn to scale)};
\fill[black!80] (0,24) rectangle (1*\u,38);
\fill[blue!35] (1*\u,24) rectangle (57*\u,38);
\fill[green!30] (57*\u,24) rectangle (120*\u,38);
\fill[orange!35] (120*\u,24) rectangle (240*\u,38);
\foreach \m/\i in {0.5/0,29/1,88.5/2,180/3} {\draw[black!60] (\m*\u,38) -- (41+88*\i,62);}
\foreach \l/\st/\lab/\prev/\c [count=\i from 0] in {
  1/{$\operatorname{Sp}(6,2)$}/{32.91321742131200.32.135.1}/{code lattice}/1\,486\,356\,480,
  56/{$U_{4}(2)$}/{32.53084160.20.432.1}/{not in the literature read}/26\,542\,080,
  63/{$2^{5}:S_{6}$}/{32.1509949440.32.1.1}/{code lattice}/23\,592\,960,
  120/{$G_{2}(2)$}/{32.74317824.16.810.1}/{Hurwitz lattice}/12\,386\,304} {
  \node[draw,black!60,text=black,anchor=north west,text width=76pt,minimum height=74pt] at (88*\i,62)
    {\textbf{orbit length} $\ell=\l$\\ point stabilizer \st\\ \expandafter\lbl\expandafter{\lab}\\ (\prev)\\ $|C(\sigma)|=2|\operatorname{Aut}F_{16}|/\ell$\\ $=\c$};
}
\end{tikzpicture}}
\caption{Theorem~\ref{p2:Theorem:5.1} in a picture. Each orbit of $\operatorname{Sp}(6,2)$ on the 240 points is one double coset of gluings of $F_{16}$ with itself, that is, one extremal lattice $L=F_{16}\oplus_{\varphi}F_{16}$ with an involution $\sigma$ such that $L^{\sigma}\cong F_{16}$. A short orbit means a large centralizer: $|C(\sigma)|=2|\operatorname{Aut}F_{16}|/\ell$, and the image of $C(\sigma)$ in $\operatorname{Sp}(6,2)$ is the stabilizer of a point of the orbit. The four values of $1/|C(\sigma)|$ add up to the right side of \eqref{p1:eq:4.1} because the orbit lengths add up to 240.}\label{p2:fig:1}
\end{figure}

\begin{theorem}\label{p2:Theorem:5.1}
Let $\overline{G} = \operatorname{Aut} F_{16}/\{ \pm 1 \} \cong 2^{8}.\operatorname{Sp}(6,2)$, acting on the discriminant form $q$ of $F_{16}$. Then $\left\lbrack O(q):\overline{G} \right\rbrack = 240$, the normal subgroup $2^{8}$ acts trivially on $O(q)/\overline{G}$ (with $\overline{G}$ acting by left multiplication), and $\operatorname{Sp}(6,2)$ has four orbits on these 240 points, of lengths $\ell = 1,56,63,120$. The four extremal lattices $L = F_{16} \oplus_{\varphi}F_{16}$ correspond to the four orbits, and for the involution $\sigma$ with $L^{\sigma} \cong F_{16}$,

\[
|C(\sigma)| = 2|\operatorname{Aut} F_{16}|/\ell.
\]

The image of $C(\sigma)$ in $\operatorname{Sp}(6,2)$ is the stabilizer of a point of the orbit: $\operatorname{Sp}(6,2)$, $U_{4}(2)$, $2^{5}:S_{6}$, $G_{2}(2)$.
\end{theorem}

\emph{Strategy of the proof.} We turn the double cosets of Proposition~\ref{p1:Proposition:4.1}(ii) for the pair $( F_{16},F_{16} )$ into the orbits of a group on 240 points, the cosets of $\overline{G}$ in $O(q)$. Up to a kernel of order 4, the centralizer $C(\sigma)$ is the stabilizer of a point, which gives $|C(\sigma)| = 2|\operatorname{Aut} F_{16}|/\ell$. The list of \S\ref{p1:sec:4.1} has four double cosets, and their centralizers give orbit lengths that add up to 240, so these are all the orbits. Finally, the normal subgroup $2^{8}$ fixes a point of each orbit, hence every point, so the action is one of $\operatorname{Sp}(6,2)$.

\begin{proof}
We use the notation of Proposition~\ref{p1:Proposition:4.1} with $h = \sigma$, $F \cong K \cong F_{16}$, and $G_{F} = \operatorname{Aut} F$, $G_{K} = \operatorname{Aut} K$. The kernel of $\operatorname{Aut} F_{16} \rightarrow O(q)$ is $\{ \pm 1\}$ \calcref{C4} (pair \texttt{16-16-s10d1} of the certificate \texttt{involution-gluing-masses.json}), so ${\overline{G}}_{F} \cong \operatorname{Aut} F_{16}/\{ \pm 1\} = \overline{G}$, of order $371\,589\,120$, and likewise for $K$. Since $|O(q)| = 89\,181\,388\,800$ \calcref{C4} (recorded for the same pair in that certificate), we get $\left\lbrack O(q):\overline{G} \right\rbrack = 240$.

\emph{Double cosets as orbits.} Fix $\varphi_{0} \in \operatorname{Iso}( q_{F}, - q_{K} )$. Then $\varphi \mapsto \psi = \varphi_{0}^{- 1}\varphi$ is a bijection $\operatorname{Iso}( q_{F}, - q_{K} ) \rightarrow O( q_{F} )$, and $\overline{v}\varphi{\overline{u}}^{- 1}$ corresponds to $( \varphi_{0}^{- 1}\overline{v}\varphi_{0} )\psi{\overline{u}}^{- 1}$. So the double cosets of Proposition~\ref{p1:Proposition:4.1}(ii) correspond to the double cosets $\mathcal{H}\backslash O(q)/\overline{G}$ with $\mathcal{H} = \varphi_{0}^{- 1}{\overline{G}}_{K}\varphi_{0}$, a subgroup of $O(q)$ of order $|\overline{G}|$. These in turn correspond to the orbits of $\mathcal{H}$ on the 240 cosets $O(q)/\overline{G}$. The stabilizer of $\psi\overline{G}$ in $\mathcal{H}$ is $\mathcal{H} \cap \psi\overline{G}\psi^{- 1}$, of order $|\mathcal{H}|/\ell$, where $\ell$ is the length of its orbit.

\emph{The stabilizer of $\varphi$.} By Proposition~\ref{p1:Proposition:4.1}(iii), $C(\sigma) \cong \operatorname{Stab}(\varphi)$. The map $\operatorname{Stab}(\varphi) \rightarrow {\overline{G}}_{F}$, $(u,v) \mapsto \overline{u}$, has kernel $\{ \pm 1\} \times \{ \pm 1\}$ of order 4. Indeed, $\overline{u} = 1$ forces $\overline{v} = 1$, and the kernels of $\operatorname{Aut} F \rightarrow {\overline{G}}_{F}$ and $\operatorname{Aut} K \rightarrow {\overline{G}}_{K}$ are $\{ \pm 1\}$. Its image is $\{\overline{u} \in \overline{G}:\varphi\overline{u}\varphi^{- 1} \in {\overline{G}}_{K}\}$. Since $\varphi\overline{u}\varphi^{- 1} = \varphi_{0}( \psi\overline{u}\psi^{- 1} )\varphi_{0}^{- 1}$, the condition is $\psi\overline{u}\psi^{- 1} \in \mathcal{H}$, so the image is $\overline{G} \cap \psi^{- 1}\mathcal{H}\psi = \psi^{- 1}( \mathcal{H} \cap \psi\overline{G}\psi^{- 1} )\psi$, the stabilizer above conjugated by $\psi$. In particular it has order $|\mathcal{H}|/\ell$. Hence

\[
|C(\sigma)| = 4|\mathcal{H}|/\ell = 4|\overline{G}|/\ell = 2|\operatorname{Aut} F_{16}|/\ell.
\]

\emph{The four orbits.} By \calcref{C4} the double cosets are exactly the four classes of Table~\ref{p2:tab:8}. Their values of $|C(\sigma)|$ give $\ell = 1,56,63,120$, with sum 240, so these are all the orbits. The orbit of length 1 is that of \lbl{32.91321742131200.32.135.1}; if $\psi_{1}$ corresponds to it, then $\mathcal{H} \subseteq \psi_{1}\overline{G}\psi_{1}^{- 1}$, and since the two groups have the same order, $\mathcal{H} = \psi_{1}\overline{G}\psi_{1}^{- 1}$. Replacing $\varphi_{0}$ by $\varphi_{0}\psi_{1}$ we may assume $\mathcal{H} = \overline{G}$, so the orbits are those of $\overline{G}$ on $O(q)/\overline{G}$, and the orbit of $\varphi$ is that of $\psi\overline{G}$. For each $\varphi$ the image of $C(\sigma)$ in $\overline{G}$ is then $\overline{G} \cap \psi^{- 1}\overline{G}\psi$, the stabilizer of the point $\psi^{- 1}\overline{G}$ (not of $\psi\overline{G}$). It has index $\ell$ in $\overline{G}$, so the orbit of $\psi^{- 1}\overline{G}$ also has length $\ell$; since the four lengths $1,56,63,120$ are distinct, it is the orbit of $\psi\overline{G}$. So the image of $C(\sigma)$ in $\overline{G}$ is the stabilizer of a point of the orbit of $\varphi$. Next, $O_{2}( \overline{G} ) = 2^{8}$ is normal in $\overline{G}$. It is the image of $O_{2}( \operatorname{Aut} F ) = 2_{+}^{1 + 8}$, which contains $- 1$, because this image is a normal 2-subgroup of order $2^{8}$ and the quotient $\operatorname{Sp}(6,2)$ is simple. It lies in the stabilizer of a point of each of the four orbits: for \lbl{32.91321742131200.32.135.1} the stabilizer is all of $\overline{G}$, and for the other three lattices the image of $C(\sigma)$ in $\operatorname{Aut} F$ contains $O_{2}( \operatorname{Aut} F )$ \calcref{A5}, so the image of $C(\sigma)$ in $\overline{G}$, a point stabilizer of the orbit by the above, contains $2^{8}$. If a normal subgroup $N$ of $\overline{G}$ fixes a point $x$, then $N = gNg^{- 1}$ fixes $gx$ for every $g \in \overline{G}$. So $2^{8}$ fixes every point of the four orbits, that is, all 240 points; it acts trivially and the action factors through $\overline{G}/2^{8} \cong \operatorname{Sp}(6,2)$. Since $2^{8}$ lies in every point stabilizer, the stabilizer of a point in $\operatorname{Sp}(6,2)$ is the image of its stabilizer in $\overline{G}$, so the image of $C(\sigma)$ in $\operatorname{Sp}(6,2)$ is the stabilizer of a point of the orbit of $\varphi$, as stated. These images were identified by explicit isomorphisms \calcref{A5} as $\operatorname{Sp}(6,2)$, $U_{4}(2)$, $2^{5}:S_{6}$ and $G_{2}(2)$, of indices $1,56,63,120$.

As a check, $\sum 1/|C(\sigma)| = \sum\ell/( 4|\overline{G}| ) = 240/1\,486\,356\,480$, which equals the right side $|O(q)|/|\operatorname{Aut} F_{16}|^{2}$ of \eqref{p1:eq:4.1}.
\end{proof}

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.27\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.2\linewidth}r>{\raggedright\arraybackslash\hspace{0pt}}p{0.17\linewidth}r}
\caption{The four gluings of two copies of $F_{16}$.}\label{p2:tab:8}\\
\toprule
\textrm{lattice} & \textrm{in the literature} & \textrm{$|C(\sigma)|$} & \textrm{image in $\operatorname{Sp}(6,2)$} & \textrm{$\ell$} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{lattice} & \textrm{in the literature} & \textrm{$|C(\sigma)|$} & \textrm{image in $\operatorname{Sp}(6,2)$} & \textrm{$\ell$} \\
\midrule
\endhead
\lbl{32.91321742131200.32.135.1} & code lattice \cite{KV89} & $1\,486\,356\,480$ & $\operatorname{Sp}(6,2)$ & 1 \\
\lbl{32.53084160.20.432.1} & --- & $26\,542\,080$ & $U_{4}(2) \cong \text{ PSp}(4,3)$ & 56 \\
\lbl{32.1509949440.32.1.1} & code lattice \cite{KV89}, \cite{KN93} & $23\,592\,960$ & $2^{5}:S_{6}$ & 63 \\
\lbl{32.74317824.16.810.1} & Hurwitz \cite{BN97} & $12\,386\,304$ & $G_{2}(2)$ & 120 \\
\bottomrule
\end{longtable}
}

\textbf{The fourth lattice.} For $L$ = \lbl{32.53084160.20.432.1} the class of $\sigma$ is $\{\sigma, - \sigma\}$, so $|G:C(\sigma)| = 2$, and the elements outside $C(\sigma)$ interchange $F$ and $K$. The group is $G = O_{2}(G).\text{ GO}_{6}^{- (2)}$. Here $F^{\ast}(G) = O_{2}(G)$ has order $2^{10}$, centre of order 4 and Frattini subgroup of order 2, and $G/O_{2}(G)$ is isomorphic to the full orthogonal group $\text{GO}_{6}^{- (2)} \cong W( E_{6} )$ of order $51\,840$ (explicit isomorphism \calcref{A6}). Its chief factors are $2,\operatorname{U}_{4}(2),2^{8},2,2$ from the top, and $G/O_{2}(G)$ acts faithfully and absolutely irreducibly on the factor $2^{8}$. The presentation is proved by the radical-plus-quotient case of Lemma~\ref{p2:Lemma:2.3}. The minimal vectors form five orbits, of lengths $1\,728$, $2\,304$, $34\,560$, $34\,560$ and $73\,728$.

\textbf{Remark.} The stabilizers $2^{5}:S_{6}$ (index 63) and $U_{3}(3):2 = G_{2}(2)$ (index 120) are maximal subgroups of $\operatorname{Sp}(6,2) = S_{6}(2)$. The stabilizer $U_{4}(2)$ is the derived group, of index 2, of the maximal subgroup $U_{4}(2):2 \cong W( E_{6} )$ of index 28 \cite[$S_{6}(2)$]{ATLAS}; we also checked the list of maximal subgroups against the GAP character table library \calcref{A16}. The 240 points are the cosets $O(q)/\overline{G}$. They should not be confused with the action of $\operatorname{Sp}(6,2)$ on the 240 cosets of $U_{3}(3)$, which is imprimitive.

\subsection{Elements of type $3 - (9,14) - 7$}\label{p2:sec:6}\label{p2:s6}

An element of order 3 of type $3 - (9,14) - 7$ (notation of \S\ref{p1:sec:3.3}) has a fixed lattice of rank 14 and determinant $3^{7}$. We show that exactly two extremal lattices have such an element, that they are 3-neighbours, and that in the larger one the type of an element of $Z( O_{3}(G) )$ is read off from an invariant quadratic form.

\begin{theorem}\label{p2:Theorem:6.1}
Exactly two extremal even unimodular lattices of dimension 32 have an automorphism of order 3 of type $3 - (9,14) - 7$: \lbl{32.23328.12.9.1}, with $F^{\ast}(\operatorname{Aut} L) = 2 \times 3_{-}^{1 + 4}$ and $\operatorname{Aut} L/F^{\ast} \cong \operatorname{GL}(2,3)$, and \lbl{32.839808.12.81.1} with $|\operatorname{Aut} L| = 2^{7}3^{8}$ and $O_{3}(G)$ special of order $3^{3 + 4}$. They are 3-neighbours.
\end{theorem}

\emph{Strategy of the proof.} The proof is identity \eqref{p1:eq:4.1} for one pair of components. Each of the two genera contains exactly one lattice of minimum at least 4, so there is one pair $(F,Z)$, and the right side of \eqref{p1:eq:4.1} is computed from $|O( q_{F} )|$, $|\operatorname{Aut} F|$ and $|U(Z)|$. Two lattices known to have such an element contribute two terms that already add up to the right side; as every term is positive, there are no other double cosets. The 3-neighbour relation is then exhibited by a reflection of the discriminant group.

\begin{proof}
Let $L$ be an extremal even unimodular lattice of dimension 32 and $h \in \operatorname{Aut} L$ of type $3 - (9,14) - 7$. As in \S\ref{p1:sec:4.1.1} put $F = L^{h}$ and $Z = F^{\perp} \cap L$, a Hermitian lattice over ${\mathbb{Z}}\lbrack\omega\rbrack$ with $\omega$ acting as $h$, and let $G_{F} = \operatorname{Aut} F$ and $G_{Z} = \operatorname{U}(Z)$, the centralizer of $h|_{Z}$ in $\operatorname{Aut} Z$. Then $F$ lies in the genus $(14,7)$ of even 3-elementary lattices of rank 14 with $F^{\#}/F \cong {\mathbb{F}}_{3}^{7}$, $Z$ lies in the genus $(9,7)$ of Hermitian lattices, and both have minimum at least 4. By Appendix~\ref{p1:sec:B.4}, Table~\ref{p1:tab:B4} each of these two genera has exactly one class of minimum at least 4. So there is exactly one pair of components $(F,Z)$, and by Proposition~\ref{p1:Proposition:4.1}(ii) the isometry classes of pairs $(L',h)$ with these components, $L'$ even unimodular of dimension 32, correspond to the double cosets ${\overline{G}}_{Z}\backslash\operatorname{Iso}( q_{F}, - q_{Z} )/{\overline{G}}_{F}$. For these components $|\operatorname{Aut} F| = 8\,491\,392 = 2^{7}3^{6}7 \cdot 13$ \calcref{A5}, and $|U(Z)| = 22\,674\,816 = 2^{7}3^{11}$, computed in \calcref{C8} and recorded in its certificate \texttt{odd-prime-masses.json} (\S\ref{p1:sec:7.4}); it is half of $|\operatorname{Aut} Z| = 45\,349\,632$ \calcref{A5}.

\emph{The right side of \eqref{p1:eq:4.1}.} Write $q_{F}(a) = 2Q(a)/3$ with $Q(a) \in {\mathbb{F}}_{3}$ Table~\ref{p1:tab:3}. Then $Q$ is a quadratic form on $F^{\#}/F \cong {\mathbb{F}}_{3}^{7}$ with polar form $3b_{F}\operatorname{mod}3$, which is non-degenerate because the discriminant bilinear form $b_{F}$ is. Hence $O( q_{F} ) = O(Q)$ is the full orthogonal group $\text{GO}_{7}(3)$. For odd $q$, the full orthogonal group of a non-degenerate quadratic form on ${\mathbb{F}}_{q}^{2m + 1}$ has order $2q^{m^{2}}\prod_{i = 1}^{m}( q^{2i} - 1 )$; the two isometry classes of such forms differ by a non-square scalar and have the same orthogonal group. With $q = 3$ and $m = 3$,

\[
|O( q_{F} )| = 2 \cdot 3^{9}( 3^{2} - 1 )( 3^{4} - 1 )( 3^{6} - 1 ) = 2 \cdot 19\,683 \cdot 8 \cdot 80 \cdot 728 = 18341406720.
\]

The set $\operatorname{Iso}( q_{F}, - q_{Z} )$ is not empty, since the lattices below exist, so $|\operatorname{Iso}( q_{F}, - q_{Z} )| = |O( q_{F} )|$ and the right side of \eqref{p1:eq:4.1} is

\[
\frac{18341406720}{8491392 \cdot 22674816} = \frac{5}{52488}.
\]

\emph{Two pairs exhaust it.} In \lbl{32.23328.12.9.1} the centre of $O_{3}(G)$ has order 3. A generator $h$ is of type $3 - (9,14) - 7$, its class is $\{ h,h^{- 1}\}$, and $|C(h)| = 11\,664$. In \lbl{32.839808.12.81.1} the 8 isotropic elements of $Z( O_{3}(G) )$ (Proposition~\ref{p2:Proposition:6.2}) are of this type. They form one conjugacy class, which contains $h^{- 1}$ with $h$, and $|C(h)| = 104\,976$ (Table~\ref{p2:tab:8a}). By Proposition~\ref{p1:Proposition:4.1}(iii) each pair $(L,h)$ contributes $1/|C(h)|$ to the left side of \eqref{p1:eq:4.1}, and the two pairs are not isometric, since the two lattices have different $|\operatorname{Aut} L|$. Since

\[
\frac{1}{11664} + \frac{1}{104976} = \frac{10}{104976} = \frac{5}{52488},
\]

these two terms already make up the right side. Every term of the left side is positive, so there are exactly two double cosets, and every pair with the components $F$ and $Z$ is isometric to one of the two pairs above. In particular both double cosets are extremal. Every extremal lattice with an automorphism of this type has these components, so it is one of the two lattices, and they are distinct.

The certificate of \calcref{C8} lists this pair term by term: $|O( q_{F} )| = 18\,341\,406\,720$, $|\operatorname{Aut} F| = 8\,491\,392$, $|U(Z)| = 22\,674\,816$, two double cosets with $|\operatorname{Stab}(\varphi)| = 11\,664$ and $104\,976$, both extremal, and the extremal mass $5/52\,488$. These agree with the values above; of them the argument uses only $|U(Z)|$.

\emph{3-neighbours.} The two lattices are $L( \varphi_{0} )$ and $L( \varphi_{1} )$ for representatives $\varphi_{0},\varphi_{1}$ of the two double cosets, glued along the discriminant groups $D_{F} \cong {\mathbb{F}}_{3}^{7}$. Let $r$ be the reflection of $D_{F}$ in a vector $v$ with $q(v) \neq 0$, so that $r$ fixes $v^{\perp}$ pointwise, and put $\varphi' = \varphi_{0} \circ r$. Then $L( \varphi_{0} )$ and $L(\varphi')$ both contain $F \oplus Z$ and the gluing over $v^{\perp}$, of order $3^{6}$, so their intersection has index 3 in each. The double coset of $\varphi'$ is determined by the order of ${\overline{G}}_{F} \cap \varphi'^{- 1}{\overline{G}}_{Z}\varphi'$, which is $1\,296$ for $\varphi_{0}$ and $11\,664$ for $\varphi_{1}$. In general the image of $C(h) \cong \operatorname{Stab}(\varphi)$ in $\operatorname{Aut} F$ is the preimage of ${\overline{G}}_{F} \cap \varphi^{- 1}{\overline{G}}_{Z}\varphi$ under $\operatorname{Aut} F \rightarrow O( q_{F} )$. Here this map is injective (the certificate of \calcref{C8} records a trivial kernel), so $1\,296$ and $11\,664$ are also the orders of the images of $C(h)$ in $\operatorname{Aut} F$ for the two lattices, $8\,491\,392/6\,552$ and $8\,491\,392/728$ (Table~\ref{p2:tab:8a}). Of the 729 reflections, 72 move $\varphi_{0}$ into the double coset of $\varphi_{1}$, for instance the reflection in $v = (2,1,0,1,0,0,0)$ with $q(v) = 2$ \calcref{A7}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.800pt,y=-0.800pt,every node/.style={font=\tiny,align=center,inner sep=2pt}]
\node[draw,minimum height=32.0pt,text width=156.8pt,anchor=north west] (f) at (0.0,0.0) {$F$: the only lattice of minimum $\geq 4$ in the genus $(14,7)$ \\ rank 14, $F^{\#}/F \cong {\mathbb{F}}_{3}^{7}$, $|\operatorname{Aut} F| = 8\,491\,392$};
\node[draw,minimum height=32.0pt,text width=156.8pt,anchor=north west] (z) at (240.0,0.0) {$Z$: the only lattice of minimum $\geq 4$ in the Hermitian genus $(9,7)$ \\ rank 9 over ${\mathbb{Z}}\lbrack\omega\rbrack$, $|U(Z)| = 22\,674\,816$};
\node[draw,minimum height=32.0pt,text width=204.8pt,anchor=north west] (id) at (90.0,62.0) {right side of \eqref{p1:eq:4.1}: $|O( q_{F} )|/( |\operatorname{Aut} F||U(Z)| ) = 5/52\,488$ \\ $= 1/11\,664 + 1/104\,976$: exactly two double cosets};
\node[draw,very thick,minimum height=32.0pt,text width=132.8pt,anchor=north west] (l0) at (0.0,124.0) {$L( \varphi_{0} )$ = \lbl{32.23328.12.9.1} \\ $|C(h)| = 11\,664$};
\node[draw,very thick,minimum height=32.0pt,text width=132.8pt,anchor=north west] (l1) at (270.0,124.0) {$L( \varphi_{0} \circ r ) \cong L( \varphi_{1} )$ \\ = \lbl{32.839808.12.81.1} \\ $|C(h)| = 104\,976$};
\node[,minimum height=32.0pt,text width=73.6pt,anchor=north west] (nb) at (172.0,124.0) {3-neighbours: \\ $\varphi_{0} \circ r$ for 72 of the \\ 729 reflections $r$ of $D_{F}$};
\node[draw,minimum height=32.0pt,text width=172.8pt,anchor=north west] (cap) at (110.0,182.0) {$L( \varphi_{0} ) \cap L( \varphi_{0} \circ r )$: index 3 in each; \\ it contains $F \oplus Z$ and the gluing over $v^{\perp}$};
\draw[-{Stealth[length=4pt]},black!70] (100.0,40.0) -- (155.0,62.0);
\draw[-{Stealth[length=4pt]},black!70] (340.0,40.0) -- (285.0,62.0);
\draw[-{Stealth[length=4pt]},black!70] (142.0,102.0) -- (85.0,124.0);
\draw[-{Stealth[length=4pt]},black!70] (298.0,102.0) -- (355.0,124.0);
\draw[-{Stealth[length=4pt]},black!70] (110.0,202.0) -- (85.0,164.0);
\draw[-{Stealth[length=4pt]},black!70] (330.0,202.0) -- (355.0,164.0);
\end{tikzpicture}
\caption{Theorem~\ref{p2:Theorem:6.1} in a picture. The two components are unique (Table~\ref{p1:tab:B4}), so the right side of \eqref{p1:eq:4.1} is one number; the two lattices already fill it. A reflection $r$ of the discriminant group $D_{F}$ in a vector $v$ with $q(v) \neq 0$ changes the gluing on the line of $v$ only, so $L( \varphi_{0} )$ and $L( \varphi_{0} \circ r )$ share a sublattice of index 3; for 72 of the 729 reflections $L( \varphi_{0} \circ r ) \cong L( \varphi_{1} )$.}\label{p2:fig:2}
\end{figure}

\begin{proposition}\label{p2:Proposition:6.2}
For $L$ = \lbl{32.839808.12.81.1} the group $G$ acts irreducibly on $\mathcal{Z} = Z( O_{3}(G) ) \cong {\mathbb{F}}_{3}^{3}$ and preserves a non-degenerate quadratic form $Q_{3}$, unique up to scalars; we normalize it so that $Q_{3}(w) = 1$ for the six elements whose fixed lattice is $\sqrt{3}E_{8}$. A non-zero $w \in \mathcal{Z}$ is of type $3 - (9,14) - 7$ if $Q_{3}(w) = 0$ (8 elements), $3 - (12,8) - 8$ with fixed lattice $\sqrt{3}E_{8}$ if $Q_{3}(w) = 1$ (6), and $3 - (6,20) - 6$ if $Q_{3}(w) = 2$ (12) \calcref{A8}.
\end{proposition}

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.332\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.268\linewidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.295\linewidth}}
\caption{The two lattices with an element $h$ of type $3 - (9,14) - 7$ \calcref{A2,A5}. Chief factors are listed from the top; $\ast$ marks a non-split factor. $F$ is the fixed lattice of $h$ (rank 14) and $Z$ the sublattice of rank 18 on which $h^{2} + h + 1 = 0$.}\label{p2:tab:8a}\\
\toprule
\textrm{} & \textrm{\lbl{32.23328.12.9.1}} & \textrm{\lbl{32.839808.12.81.1}} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{} & \textrm{\lbl{32.23328.12.9.1}} & \textrm{\lbl{32.839808.12.81.1}} \\
\midrule
\endhead
$|\operatorname{Aut} L|$ & $23\,328 = 2^{5}3^{6}$ & $839\,808 = 2^{7}3^{8}$ \\
$F^{\ast}(G)$ & $\langle - 1\rangle \times 3_{-}^{1 + 4}$, exponent 9 & $\langle - 1\rangle \times 3^{3 + 4}$, exponent 3 \\
$G/F^{\ast}$ & $\operatorname{GL}(2,3)$, order 48 & order 192, $O_{2} = 2_{+}^{1 + 4}$, quotient $S_{3}$ \\
chief factors & $2,\allowbreak 3,\allowbreak 2^{2},\allowbreak 2^{\ast},\allowbreak 2,\allowbreak 3^{2},\allowbreak 3,\allowbreak 3,\allowbreak 3^{\ast}$ & $2,\allowbreak 3,\allowbreak 2^{2},\allowbreak 2^{2},\allowbreak 2^{\ast},\allowbreak 2^{\ast},\allowbreak 3^{4},\allowbreak 3^{3 \ast}$ \\
classes & 140 & 107 \\
orbits on minimal vectors & 35, of lengths $108$ to $23\,328$ & 8: $216,864,1944,3888,$ \\ $17\,496,17496,34992,69984$ \\
$|C(h)|$ & $11\,664$ & $104\,976$ \\
index of the image of $C(h)$ in $\operatorname{Aut} F$ & $6\,552 = 2^{3}3^{2}7 \cdot 13$ & $728 = 2^{3}7 \cdot 13$ \\
index of the image of $C(h)$ in $U(Z)$ & $1\,944$ & $216$ \\
\bottomrule
\end{longtable}
}

In both lattices $F$ is the same lattice and $Z$ is the same Hermitian lattice, as the uniqueness of the pair $(F,Z)$ requires. The automorphism group of $Z$ as a $\mathbb{Z}$-lattice has order $45\,349\,632 = 2|U(Z)|$, the factor 2 coming from a semilinear element. $C(h)$ acts faithfully on $Z$, and its image lies in $U(Z)$ since it commutes with $h$. The kernel of $C(h) \rightarrow \operatorname{Aut} F$ has order 9: it is generated by $h$ and a second element of order 3 acting only on $Z$. The primes 7 and 13 of $|\operatorname{Aut} F|$ do not divide $|C(h)|$. The image of $C(h)$ in $\operatorname{Aut} F \times \operatorname{U}(Z)$ consists of the pairs that preserve the gluing Proposition~\ref{p1:Proposition:4.1}(iii).

The action of $G$ on $(\mathcal{Z},Q_{3})$ factors through $G/F^{\ast}$, since $F^{\ast}=\langle-1\rangle\times O_{3}(G)$ centralizes $\mathcal{Z}=Z(O_{3}(G))$. Its image has order $24$: $\mathcal{Z}$ is the bottom chief factor of order $27$ in Table~\ref{p2:tab:8a} (a minimal normal $3$-subgroup lies in $Z(O_{3}(G))$, and $\mathcal{Z}$ is irreducible), and the order of the image of $G$ on each chief factor is recorded with the group (\texttt{code/cloud/largest-groups.jsonl}). So the kernel of $G/F^{\ast}\to O(\mathcal{Z},Q_{3})$ has order $8$, and the image is isomorphic to $S_{4}$: the subgroups of order $24$ of $O(\mathcal{Z},Q_{3})\cong C_{2}\times S_{4}$ are isomorphic to $S_{4}$ or to $C_{2}\times A_{4}$, and the latter has a quotient of order $3$, which the image, a quotient of $G$ whose abelianization is $C_{2}$, cannot have. How the three 3-groups $3_{-}^{1 + 4}$, $3^{3 + 4}$ and $3^{4}$ that occur over $O_{3}/\Phi(O_{3}) = 3^{4}$ in \lbl{32.23328.12.9.1}, \lbl{32.839808.12.81.1} and \lbl{32.62208.14.702.1} are related we did not study; nothing else in the paper uses it.

\subsection{The golden ratio}\label{p2:sec:7}\label{p2:s7}

A fixed-point-free automorphism of order 5 makes a lattice a module over ${\mathbb{Z}}\lbrack\varphi\rbrack$. We show that exactly six extremal lattices have such an automorphism (Proposition~\ref{p2:Proposition:7.2}), say for which of them the whole group is ${\mathbb{Z}}\lbrack\varphi\rbrack$-linear, and describe the icosian part of one of them.

\begin{lemma}\label{p2:Lemma:7.1}
If $\tau \in \operatorname{Aut} L$ has order 5 and no non-zero fixed vector, then $s = \tau + \tau^{4} - \tau^{2} - \tau^{3}$ and $\Psi = - ( \tau^{2} + \tau^{3} )$ are integral, $s^{2} = 5$, $\Psi = (1 + s)/2$, $\Psi^{2} = \Psi + 1$, and $s$ is self-adjoint with $(sx,sx) = 5(x,x)$. Hence $L$ is a ${\mathbb{Z}}\lbrack\varphi\rbrack$-module of rank 16, and $H(x,y) = ( (x,y) + (x,sy)/\sqrt{5} )/2$ is a ${\mathbb{Z}}\lbrack\varphi\rbrack$-bilinear form with values in $\mathfrak{d}^{- 1}$ and trace $(x,y)$.
\end{lemma}

\begin{proof}
Since $\tau$ has no non-zero fixed vector, $\tau - 1$ is invertible on $L \otimes {\mathbb{Q}}$, and $(\tau - 1)( \tau^{4} + \tau^{3} + \tau^{2} + \tau + 1 ) = \tau^{5} - 1 = 0$ gives $\Phi_{5}(\tau) = 0$, where $\Phi_{5}(x) = x^{4} + x^{3} + x^{2} + x + 1$. As $\Phi_{5}$ is irreducible, ${\mathbb{Z}}\lbrack\tau\rbrack \cong {\mathbb{Z}}\left\lbrack \zeta_{5} \right\rbrack$. The identities $( \zeta + \zeta^{4} - \zeta^{2} - \zeta^{3} )^{2} = 5$ and $- ( \zeta^{2} + \zeta^{3} ) = ( 1 + \sqrt{5} )/2$ in ${\mathbb{Z}}\left\lbrack \zeta_{5} \right\rbrack$ therefore hold for $\tau$, and $s$ and $\Psi$ are integral matrices because $\tau$ is. Since $\tau$ preserves the form, its adjoint is $\tau^{- 1} = \tau^{4}$. So the adjoint of $s$ is $\tau^{4} + \tau - \tau^{3} - \tau^{2} = s$, and $(sx,sx) = ( x,s^{2}x ) = 5(x,x)$. Put $a = (x,y)$ and $b = (x,sy)$; then $( x,s^{2}y ) = 5a$. With $\Psi = (1 + s)/2$ this gives $H(x,\Psi y) = ( (a + b)/2 + (b + 5a)/( 2\sqrt{5} ) )/2 = \varphi( a + b/\sqrt{5} )/2 = \varphi H(x,y)$. Since $\Psi$ is self-adjoint, also $H(\Psi x,y) = \varphi H(x,y)$, so $H$ is ${\mathbb{Z}}\lbrack\varphi\rbrack$-bilinear. Its trace over $\mathbb{Q}$, the sum of $H$ and its conjugate under $\sqrt{5} \mapsto - \sqrt{5}$, is $(x,y)$. Finally $(x,sy) = 2(x,\Psi y) - (x,y)$ is an integer congruent to $(x,y)$ modulo 2, so $2H(x,y) = (x,y) + (x,sy)/\sqrt{5}$ lies in ${\mathbb{Z}} + ( 1/\sqrt{5} ){\mathbb{Z}}$ with both coefficients of the same parity, and $H(x,y) \in ( 1/\sqrt{5} ){\mathbb{Z}}\lbrack\varphi\rbrack = \mathfrak{d}^{- 1}$.
\end{proof}

{\small
\begin{longtable}{>{\raggedright\arraybackslash\hspace{0pt}}p{0.28\linewidth}rr>{\raggedright\arraybackslash\hspace{0pt}}p{0.24\linewidth}}
\caption{The six lattices with a fixed-point-free automorphism of order 5 \calcref{A10}. The third column is the size of the class of the element $\tau$ chosen for Lemma~\ref{p2:Lemma:7.1}. Some lattices have several such classes: \lbl{32.1244160000.14.10800.1} has three, of sizes $13\,824$, $1\,728$ and $96$, and \lbl{32.11520.14.180.1} has two, both of size 2.}\label{p2:tab:9}\\
\toprule
\textrm{lattice} & \textrm{$|\operatorname{Aut} L|$} & \textrm{class of $\tau$} & \textrm{action of $G$ on $\sqrt{5}$} \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
\textrm{lattice} & \textrm{$|\operatorname{Aut} L|$} & \textrm{class of $\tau$} & \textrm{action of $G$ on $\sqrt{5}$} \\
\midrule
\endhead
\lbl{32.51840.12.810.1} & $2^{7}3^{4}5$ & 24 & depends on $\tau$ \\
\lbl{32.2073600.12.720.1} & $2^{10}3^{4}5^{2}$ & 288 & depends on $\tau$ \\
\lbl{32.15360.12.480.1} & $2^{10}3 \cdot 5$ & 4 & index-2 subgroup linear, the rest $\sqrt{5} \mapsto - \sqrt{5}$ \\
\lbl{32.11520.14.180.1} & $2^{8}3^{2}5$ & 2 & all of $G$ is ${\mathbb{Z}}\lbrack\varphi\rbrack$-linear \\
\lbl{32.1244160000.14.10800.1} & $2^{13}3^{5}5^{4}$ & 13\,824 & depends on $\tau$ \\
\lbl{32.48126558103142400.32.2295.1} & $2^{31}3^{5}5^{2}7 \cdot 17 \cdot 31$ & $2\,901\,147\,648$ & depends on $\tau$ \\
\bottomrule
\end{longtable}
}

\begin{proposition}\label{p2:Proposition:7.2}
Exactly six extremal even unimodular lattices of dimension $32$ have an automorphism of order $5$ without non-zero fixed vectors, those of Table~\ref{p2:tab:9}.
\end{proposition}

\begin{proof}
Such an automorphism $\tau$ has characteristic polynomial $\Phi_{5}(x)^{8}$, so $\operatorname{tr}\tau=-8$; conversely an element of order $5$ with trace $-8$ has no eigenvalue $1$, since $m$ eigenvalues $1$ give trace $m-(32-m)/4$. A lattice with such a $\tau$ has $5\mid|\Aut L|$, so it is an NTAL. For the NTALs with $|\Aut L|\le2000$ and $5\mid|\Aut L|$ we generated the whole group from the generators of the data, as integer matrices, checked that it has $|\Aut L|$ elements, and found no element of order $5$ with trace $-8$. For the other NTALs the conjugacy classes of the profiles (\S\ref{p2:sec:2.4}) give the frame shapes, and exactly the six lattices of the table have a class of frame shape $5^{8}1^{-8}$ \calcref{A10}.
\end{proof}

The classes come from the profiles. For $\text{BW}_{32}$ = \lbl{32.48126558103142400.32.2295.1} we used the classes of \calcref{A4}: the class of frame shape $5^{8}1^{- 8}$ has no fixed vectors, $2\,901\,147\,648$ elements and centralizer of order $16\,588\,800$. For each lattice we took one $\tau$ and checked in integers that $s$ and $\Psi$ are integral, $s^{2} = 5$, $s$ is self-adjoint and $\Psi^{2} = \Psi + 1$ \calcref{A10}. The last column of Table~\ref{p2:tab:9} compares $g^{- 1}sg$ with $\pm s$ for the generators $g$ of $G$ returned by bliss.

\begin{itemize}
\item For \lbl{32.11520.14.180.1} the class of $\tau$ has 2 elements. So the number of Sylow 5-subgroups is at most 2 and congruent to 1 modulo 5, hence 1, and $O_{5}(G) = \langle\tau\rangle$ is normal. Every generator commutes with $s$, so $G$ maps $\tau$ to $\tau^{\pm 1}$ only (an element mapping $\tau$ to $\tau^{\pm 2}$ would map $s$ to $- s$). Thus all of $G$ is ${\mathbb{Z}}\lbrack\varphi\rbrack$-linear, and $\operatorname{Aut} L$ is the group of ${\mathbb{Z}}\lbrack\varphi\rbrack$-linear isometries of a ${\mathbb{Z}}\lbrack\varphi\rbrack$-lattice of rank 16.
\item For \lbl{32.15360.12.480.1} the class of $\tau$ has 4 elements, and $O_{5}(G) = \langle\tau\rangle$ is normal by the same argument. The signs $g \mapsto \pm 1$ in $g^{- 1}sg = \pm s$ define a non-trivial homomorphism $G \rightarrow \{ \pm 1\}$. Its kernel, of index 2, is ${\mathbb{Z}}\lbrack\varphi\rbrack$-linear, and the other elements act on ${\mathbb{Z}}\lbrack\varphi\rbrack$ by the Galois automorphism $\sqrt{5} \mapsto - \sqrt{5}$.
\item For the other four lattices the class of $\tau$ is large, and $s$ depends on the choice of $\tau$; the group permutes the resulting ${\mathbb{Z}}\lbrack\varphi\rbrack$-structures.

\end{itemize}

For the three lattices of Table~\ref{p2:tab:9} that occur in the literature, the ${\mathbb{Z}}\lbrack\varphi\rbrack$-structure follows at once from the existence of $\tau$. We did not find it discussed in the sources of Table~\ref{p2:tab:5}. The section is restricted to fixed-point-free elements of order 5: if $\tau$ has fixed vectors, $s$ vanishes on them and is not a square root of 5.

\textbf{The icosian part of \lbl{32.51840.12.810.1}.} Here $|\operatorname{Aut} L| = 2^{7}3^{4}5$, $F^{\ast}(G) = 2 \times 3^{1 + 2} \circ E$, and the layer is $E \cong \operatorname{SL}(2,5)$ (explicit isomorphism \calcref{A6}). The character of $E$ on ${\mathbb{Q}}^{32} \otimes {\mathbb{C}}$ is $2\chi_{2} + 2\chi'_{2} + 6\chi_{4}$, where $\chi_{2}$ and $\chi'_{2}$ are the two Galois-conjugate characters of degree 2 with values in ${\mathbb{Q}}(\sqrt{5})$ and $\chi_{4}$ is the rational character of degree 4 \calcref{A10}. So ${\mathbb{Q}}^{32} = V_{8} \oplus V_{24}$, with $V_{8}$ the sum of the isotypic components of $\chi_{2}$ and $\chi'_{2}$, and $V_{24}$ that of $\chi_{4}$. Since there are no non-zero $E$-homomorphisms between different $\mathbb{Q}$-irreducible constituents, $\operatorname{End}_{E}( {\mathbb{Q}}^{32} ) = \operatorname{End}_{E}( V_{8} ) \times \operatorname{End}_{E}( V_{24} )$. Each factor is a full matrix ring over the endomorphism division algebra of a $\mathbb{Q}$-irreducible representation, whose centre is the field of character values: ${\mathbb{Q}}(\sqrt{5})$ for $\chi_{2} + \chi'_{2}$ and $\mathbb{Q}$ for $\chi_{4}$. So the centre of $\operatorname{End}_{E}( {\mathbb{Q}}^{32} )$ is ${\mathbb{Q}}(\sqrt{5}) \times {\mathbb{Q}}$, and no element of the centre acts as $\sqrt{5}$ on all of ${\mathbb{Q}}^{32}$. We cut out $L \cap V_{8}$ with the central idempotent $e = ( \chi_{2}(1)/|E| )\sum_{g \in E}( \chi_{2} + \chi'_{2} )( g^{- 1} )g$, the sum of the central idempotents of $\chi_{2}$ and $\chi'_{2}$ (both of degree 2). Its Gram matrix $G_{8}$ satisfies: $G_{8}/3$ is integral, even, of determinant 1. Since $E_{8}$ is the only even unimodular lattice of rank 8, $L \cap V_{8} \cong \sqrt{3}E_{8}$, with minimum 6 \calcref{A10}. By determinants, $( L \cap V_{8} ) \oplus ( L \cap V_{24} )$ has index $3^{8}$ in $L$, and $L \cap V_{24}$ has determinant $3^{8}$ and minimum 4.

The group $E \cong 2.A_{5}$ is the abstract group of the 120 icosians, whose finite sums form the icosian ring $\mathcal{I}$ \cite[Ch. 8, §2.1, p. 207]{SPLAG}. With the Euclidean norm $\text{EN}( a + b\sqrt{5} ) = a + b$ applied to the quaternion norm, $\mathcal{I}$ is isometric to $E_{8}$ scaled to minimum 1 \cite[Ch. 8, (2)–(3), p. 208]{SPLAG}. With $2\text{ EN}$ it is $E_{8}$ itself, and with $6\text{ EN}$ it is $\sqrt{3}E_{8}$. So $L \cap V_{8}$ is isometric to $( \mathcal{I},6\text{ EN} )$ as a lattice. Moreover $E$ acts on it as the icosians act on $\mathcal{I}$ by left multiplication, for a suitable identification of $E$ with the group of icosians (determined up to the outer automorphism that exchanges $\chi_{2}$ and $\chi'_{2}$). Divide the form by $3$, so that $L\cap V_{8}\cong E_{8}$, and let $v$ be a root. The real representation on $V_{8}$ is the sum of two irreducible ones of dimension $4$ and quaternionic type, with characters $\chi_{2}$ and $\chi'_{2}$ up to the factor $2$, and on each of them $(w,gw)=\tfrac12|w|^{2}\chi(g)$. So $(v,gv)=\tfrac12(a\chi_{2}(g)+b\chi'_{2}(g))$ with $a+b=(v,v)=2$, where $a$ and $b$ are the squared norms of the two projections of $v$. For $g$ of order $10$, $\chi_{2}(g)$ and $\chi'_{2}(g)$ are $\varphi$ and $1-\varphi$ (in some order), and for $g^{3}$ they are exchanged, so $(v,gv)+(v,g^{3}v)=1$. Neither $gv$ nor $g^{3}v$ is $\pm v$, since $g$ has no eigenvalue $\pm1$, so both inner products lie in $\{-1,0,1\}$, and they are $0$ and $1$. This gives $\{a,b\}=\{2\varphi/\sqrt5,\,2-2\varphi/\sqrt5\}$, the same values as for $v=1$ in $(\mathcal{I},2\,\text{EN})$, where $(1,g)=\text{EN}(\chi_{2}(g))$. Hence the $120$ vectors $gv$ have the same Gram matrix as the $120$ icosians $g\cdot1$, after exchanging $\chi_{2}$ and $\chi'_{2}$ if necessary, and $gv\mapsto g\cdot1$ extends to an $E$-equivariant isometry from the span of $Ev$ onto $\mathcal{I}$. As $\mathcal{I}$ is unimodular and spanned by the icosians, the span of $Ev$ is unimodular, hence all of $L\cap V_{8}$.

\subsection{Origins of extremality}\label{p2:sec:8}\label{p2:s8}

An extremal lattice of dimension 32 is one without roots. For lattices obtained by gluing two components, we separate the case in which the absence of roots follows from the components alone (Lemma~\ref{p2:Lemma:8.1}) from the other cases, and give lattices of both kinds (Proposition~\ref{p2:Theorem:8.2}). On the 83 pairs of components of involution type of \S\ref{p1:sec:4.1} the criterion of Lemma~\ref{p2:Lemma:8.1} coincides with ``every gluing is extremal''.

For a lattice $M$ put $m_{M} = \min\{ (u,u):u \in M^{\#},u \notin M \}$, the smallest norm of a non-zero class of $M^{\#}/M$.

\begin{lemma}\label{p2:Lemma:8.1}
Let $L$ be an even unimodular lattice with primitive sublattices $F$ and $K = F^{\perp}$, $\min F \geq 4$, $\min K \geq 4$. If $m_{F} + m_{K} > 2$, then $\min L \geq 4$, and the same holds for every even unimodular lattice obtained by gluing $F$ and $K$.
\end{lemma}

\begin{proof}
A vector of $L$ is $u + w$ with $u \in F^{\#}$, $w \in K^{\#}$ in glued classes. If the class of $u$ is $0$, then $u \in F$ and $w \in K$ and $(u + w,u + w) = (u,u) + (w,w)$ is $0$ or at least 4. Otherwise $(u,u) + (w,w) \geq m_{F} + m_{K} > 2$, and the norm is even, hence at least 4.
\end{proof}

\begin{proposition}\label{p2:Theorem:8.2}
\begin{enumerate}[label=(\roman*)]
\item If $\sigma\in\Aut L$ is an involution of type $(8,24)$, then $F=L^{\sigma}\cong\sqrt2E_8$, and $m_F+m_K\ge3$ for $K=L^{-\sigma}$. Hence every gluing of $F$ and $K$ to an even unimodular lattice is extremal.
\item The components alone also give $m_{F} + m_{K} > 2$ for the involution of type $(16,16)$ that glues two copies of $F_{16}$ in \lbl{32.53084160.20.432.1}, \lbl{32.74317824.16.810.1} and \lbl{32.91321742131200.32.135.1} (\S\ref{p2:sec:5}; $3/2+3/2$), for the involution class of size $1\,054$ of $\text{BW}_{32}$ = \lbl{32.48126558103142400.32.2295.1} ($2+2$), and for an element of order $3$ with fixed lattice $\sqrt{3}E_{8}$ of \lbl{32.4608.12.288.1} and \lbl{32.58752.10.7344.1} ($2/3+2$).
\item For each of the seven lattices \lbl{32.1536.14.24.1}, \lbl{32.2880.12.36.1}, \lbl{32.3072.16.6.1}, \lbl{32.7680.12.16.1}, \lbl{32.10240.14.80.1}, \lbl{32.4896.10.8568.1} and \lbl{32.19584.10.7344.1}, every decomposition by a conjugacy class of involutions $\sigma \neq \pm 1$ or of elements of order $3$ with non-zero fixed vectors has $m_{F} + m_{K} = 2$. For the first five every such decomposition gives $1+1$; for the last two the involutions give $1+1$ and the elements of order $3$ give $2/3+4/3$. The lattice \lbl{32.4896.10.8568.1} has no involution other than $-1$, and \lbl{32.10240.14.80.1} has no element of order $3$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The component of rank 8 of an involution of type $(8,24)$ is $\sqrt2E_8$ (\S\ref{p1:sec:4.1.3}). Its dual is $E_8/\sqrt2$, whose vectors of norm $1$ are not in $\sqrt2E_8$, so $m_F=1$. Every class of $E_8/2E_8$ has a representative of norm at most $4$ in $E_8$, so every class of $F^{\#}/F$ has a representative $u$ with $(u,u)\le2$. Since $L$ is unimodular, every non-zero class of $K^{\#}/K$ is glued to a non-zero class of $F^{\#}/F$. If $w$ lies in such a class and $u$ is a representative of norm at most $2$ of the glued class, then $u+w$ is a non-zero vector of $L$, so $(u,u)+(w,w)\ge4$ and $(w,w)\ge2$. Hence $m_K\ge2$ (this is the condition $\min K^{\#}\ge2$ of Proposition~\ref{p1:Proposition:B.2}) and $m_F+m_K\ge3$, and Lemma~\ref{p2:Lemma:8.1} gives the rest. (ii) and (iii) are computations \calcref{A11}, described below.
\end{proof}

\textbf{Method.} For (ii) and (iii) we took decompositions $L \supset F \oplus K$ by an involution $\sigma \neq \pm 1$ ($F = L^{\sigma}$, $K = L^{- \sigma}$) or by an element $h$ of order 3 with non-zero fixed vectors ($F = L^{h}$, $K = \ker(h^{2} + h + 1)$). For each, we computed the minimal norm of every non-zero class of $F^{\#}/F$ and $K^{\#}/K$ that has a representative of norm at most 2, by short vectors of the dual lattices \calcref{A11}. Lemma~\ref{p2:Lemma:8.1} does not depend on the type of the discriminant groups. For an element of order 3 the norms of the classes are multiples of $2/3$, and $m_{F} + m_{K} > 2$ again forces $\min L \geq 4$. For (iii) we examined every conjugacy class of involutions other than $-1$ and every class of elements of order 3 with non-zero fixed vectors.

The proposition is restricted to decompositions by involutions and by elements of order 3. Decompositions by elements of order 5 or 17 were not tried.

\textbf{Comparison with the pairs of components.} For the 83 pairs of components of involution type in \S\ref{p1:sec:4.1.3}, all double cosets are extremal exactly for the 7 pairs with $m_{F} + m_{K} > 2$. The other 76 pairs have $m_{F} + m_{K} = 2$, and for them the extremal part of the mass is a proper fraction of the mass, $M_{\text{ext }}/M$ between $3/34 \approx 0.09$ (the pair with list identifier \texttt{12-20-c35}) and $7/8$ (\texttt{12-20-c4} and \texttt{12-20-c61}) \calcref{A11}. On these pairs the criterion of Lemma~\ref{p2:Lemma:8.1} therefore coincides with ``every gluing is extremal''. In the first five lattices of (iii), the components of every involution have discriminant classes with a representative of norm 1 (between 16 and 240 such classes for the involutions of type $(16,16)$); the other two are the lattices of \cite{Jur15}. Such a lattice is extremal because its gluing map does not join two classes of norm 1. In the pairs of components of \S\ref{p1:sec:4.1} from which these lattices come, only 6.5 and 20.1 per cent of the double cosets are extremal (22.6 and 49.4 per cent of the mass), for the pair of \S\ref{p1:sec:4.1} with $(s,\delta) = (16,0)$ and components $\sqrt{2}D_{16}^{+}$, $\sqrt{2}D_{16}^{+}$ (list identifier \texttt{16-16-s16d0c}; $74/1\,141$ of the double cosets) and the pair with $(s,\delta) = (16,1)$ and both components $\sqrt{2}( D_{8}^{2} )^{+}$ (\texttt{16-16d8}; $44\,686/222\,208$).

\subsection{A lattice without frames of size 12 or 13}\label{app:fano}
Let $L_{11}$ be the lattice with label \lbl{32.2.11.224.1}. Its fingerprint is \texttt{cf099a0bc0f1c1d1\allowbreak 26beef7ed8a879bd}. It is the only TAL with $k_{\max}=11$ (Proposition~\ref{prop:kmax}), and the only lattice outside $S$ that the enumeration of Section~\ref{sec:pipeline} did not build. Among the NTALs, which come from the classification of Section~\ref{sec:nontrivial} and not from the enumeration, $79$ have no frame of size $12$ or $13$ either. Its frame distribution has $a_{11}=224$ and $a_{10}=2\,299$; the $224$ frames of size $11$ consist of $2\,464$ lines, and no line lies in two of them.

\begin{proposition}\label{prop:fano-aut}
$\Aut L_{11}=\{\pm1\}$.
\end{proposition}

\begin{proof}
An automorphism permutes the $2\,464$ lines of the frames of size $11$. For each such line choose a vector $v$, and record how many of the other lines $\pm w$ have $|(v,w)|=j$, for $j=0,1,\dots,8$. These $2\,464$ profiles are pairwise different, so an automorphism fixes every line and maps each chosen $v$ to $\pm v$. If $(v,w)\ne0$, then $v$ and $w$ get the same sign. The graph on the lines in which $v$ and $w$ are joined when $(v,w)\neq0$ is connected, and the chosen vectors span $L_{11}\otimes\mathbb{Q}$ (their coordinate matrix has rank $32$ modulo $3$). Hence the sign is the same for all, and the automorphism is $\pm1$. The profiles, the connectivity and the rank are finite computations in integers \cite{CR}.
\end{proof}

This proof does not use Theorem~\ref{thm:nontrivial} or a program for automorphism groups, so it checks independently the weight $1/2$ that \ref{F3} gives to $L_{11}$.

\emph{A Fano plane.} Identify the discriminant group of the root lattice $A_3$ with $\Z/4$. The code $B\subset(\Z/4)^7$ generated by
\[
2\,220\,000,\quad 3\,303\,300,\quad 3\,233\,030,\quad 0133003
\]
is self-dual with $128$ words. Its last three generators, read modulo $2$, form a $3\times7$ matrix whose columns are the seven non-zero vectors of $\F_2^3$, that is, the points of the Fano plane; they generate the binary simplex code. The lattice $J$ obtained from $A_3^7$ by gluing with $B$ is odd unimodular of rank $21$, and its root system is exactly $A_3^7$.

Let $\mathcal{F}=\{\pm E_1,\dots,\pm E_{11}\}$ be a frame of size $11$ of $L_{11}$, put $u_i=E_i/2$, $M=\{x\in L_{11}:(x,E_1)\in2\Z\}$ and $U=M+\Z u_1$. As in the proof of Lemma~\ref{lem:frame-sizes}, $U$ is an even unimodular neighbour of $L_{11}$ with roots $\pm u_i$, and the orthogonal complement $H$ of the $u_i$ in $U$ is an even lattice of rank $21$ and determinant $2^{11}$ without roots. For every one of the $224$ frames, $H$ contains a sublattice isometric to $\sqrt2J$, of index $32$. Conversely, $L_{11}$ is rebuilt from one such $H$ by gluing in the $u_i$ and passing to the $2$-neighbour, and its minimum $4$ follows from the enumeration of the vectors of norm at most $2$ in $H$ and of norm at most $5$ in $2H^{\#}$, a computation in dimension $21$ \cite{CR}.

Among the frames of size $11$ of $L_{11}$, one is distinguished: it is the only one for which $2H^{\#}$ has six vectors of norm $2$. Every other gluing of its complement $C_0$ (rank $21$, determinant $2^{13}$) with $\sqrt2D_{11}$ that gives an extremal lattice has a frame of size $12$ or $13$: the $21\,608$ other orbits of such gluings were built and each was shown to have a coset with exactly $12$ or $13$ lines \cite{CR}. So $L_{11}$ is the only lattice of $\Lext$ without frames of size $12$ and $13$ that has a frame with complement $C_0$.

The Fano plane is not special to $L_{11}$. For $154$ frames of size $11$ in $77$ other lattices (the $71$ NTALs with $k_{\max}=11$ and six TALs with $k_{\max}\in\{12,13\}$; in each lattice the two frames whose cosets have the smallest numbers in the basis of the row, so that the choice can be repeated), the lattice $H$ also contains a sublattice isometric to $\sqrt2J$; in each case, among the lattices $T$ with $2H\subset T\subset H$ and $T/\sqrt2$ integral unimodular, those with the fewest vectors of norm $4$ have exactly $42$ lines of norm $4$ and root system $A_3^7$ \cite{CR}. These $154$ frames and the $224$ of $L_{11}$ are all the frames of size $11$ that were tested, out of $3\,881\,133\,709$ in the list (the sum of $a_{11}$ over all rows). The test depends only on the isometry class of $H$: for $L_{11}$ the $224$ frames give $73$ classes of $H$, and the lattices $T$ were enumerated once for each class \cite{Rec}. Whether every frame of size $11$ has this property, and if so why, is not known. A direct test of all frames would treat about $3.9\times10^{9}$ frames; grouping them by the class of $H$ would make this smaller, but we did not compute how many classes of $H$ occur, and we stopped at these $378$ frames because nothing else in the paper uses the property. What singles out $L_{11}$ among the TALs is therefore not the Fano plane but the absence of frames of size $12$ and $13$.

The lattice $L_{11}$ is also singled out without the number $224$. Order the classes of $\Lext$ by the pair $(|\Aut L|,k_{\max})$, and call a class \emph{minimal} if no other class has both entries at most as large and one strictly smaller. By the rows there are exactly two minimal classes: $L_{11}$, with $(2,11)$, and \lbl{32.216.10.2592.1}, with $(216,10)$. Indeed every TAL other than $L_{11}$ has $k_{\max}\ge12$, every NTAL has $|\Aut L|\ge4$, and the five classes with $k_{\max}=10$ (Proposition~\ref{prop:kmax}(i)) have groups of orders $216$, $1728$, $4896$, $19584$ and $58752$. In terms of neighbours (Lemma~\ref{lem:neighbours}(ii)): the even $2$-neighbours of a lattice have at most $2k_{\max}$ roots, and among the TALs, $L_{11}$ is the only one whose neighbours all have at most $22$ roots; exactly $224$ of its neighbours, counted by cosets, have $22$.

\section{Some uses of the list}\label{app:uses}

The statements of this appendix are of two kinds. Some are read off the rows of $X$: a number of neighbours from a frame distribution, or a lattice recognized by its frame distribution (\S\ref{sec:lookup}). Others need Theorem~\ref{thm:classification} itself, because they speak about every lattice of a kind. Each subsection says which. The finite computations were checked against the rows: every count below that the rows determine agrees with them.

\subsection{Extremal neighbours from the frame distribution}\label{app:uses-neighbours}

For $L\in\Lext$ and $c\in L/2L$ write $L_c=\{y\in L:(y,x)\in2\Z\}$ for any $x\in c$. Call $c$ \emph{singular} if $(x,x)\equiv0\pmod4$; this does not depend on $x\in c$. There are $(2^{16}-1)(2^{15}+1)=2\,147\,516\,415$ non-zero singular cosets.

\begin{lemma}\label{lem:neighbours}
Let $L\in\Lext$.
\begin{enumerate}[label=(\roman*)]
\item For every non-zero singular coset $c$ there is exactly one even unimodular lattice $N_c\ne L$ with $N_c\supset L_c$, namely $N_c=L_c+\Z x/2$ for any $x\in c$ with $(x,x)\equiv0\pmod8$. Every even unimodular $2$-neighbour of $L$ is $N_c$ for exactly one such $c$.
\item The roots of $N_c$ are the vectors $v/2$ with $v\in c$ of norm~$8$. So $N_c$ has no roots if and only if $k(c)=0$.
\item If $c$ contains a vector $x$ of norm~$4$, then $N_c$ is the image of $L$ under the reflection in $x$, hence isometric to $L$.
\end{enumerate}
Hence $L$ has exactly $\operatorname{nb}(L)=2^{31}+2^{15}-1-\sum_{k\ge1}a_k$ extremal even $2$-neighbours, counted by cosets, and $\operatorname{nb}(L)$ is read from the row of $L$.
\end{lemma}

\begin{proof}
(i) Every sublattice of index $2$ of the unimodular lattice $L$ is $L_c$ for exactly one non-zero $c$. The group $L_c^{\#}/L_c$ has order $4$, so $L_c$ lies in exactly three lattices of determinant $1$: $L$ and $L_c+\Z w$ for the two other classes $w$. Pick $x\in c$. Replacing $x$ by $x+2y$ with $(x,y)$ odd changes $(x,x)$ by $4(x,y)+4(y,y)\equiv4\pmod8$, so if $c$ is singular we may take $(x,x)\equiv0\pmod8$. Then $(x/2,L_c)\subset\Z$ and $(x/2,x/2)$ is even, so $L_c+\Z x/2$ is even unimodular. For $y\in L\smallsetminus L_c$ the third lattice is $L_c+\Z(x/2+y)$, and $(x/2+y,x/2+y)=(x,x)/4+(x,y)+(y,y)$ is odd. If $c$ is not singular, $(x,x)/4\notin\Z$ for all $x\in c$, and neither lattice is even. (ii) $L$ has no roots, so a root $u$ of $N_c$ lies in $x/2+L_c$, and $v=2u\in c$ has norm~$8$. Conversely, if $v=x+2y\in c$ has norm~$8$, then $8\equiv(x,x)+4(x,y)\pmod8$ gives $(x,y)$ even, so $v/2=x/2+y\in N_c$. (iii) The reflection $s$ in $x$ maps $y$ to $y-\frac{(x,y)}2x$. For $y\in L_c$, $(x,y)$ is even, so $s(y)\in L_c$; hence $s(L)\supset s(L_c)=L_c$, and $s(L)\ne L$ since $s(y)\notin L$ for $(x,y)$ odd. By (i), $s(L)=N_c$. The count follows from (ii): every coset with $k(c)\ge1$ is singular and non-zero.
\end{proof}

The number $\operatorname{nb}(L)$ is the weight of the random walks of Section~\ref{sec:no-large-frames}. It is largest for $\mathrm{BW}_{32}$, where the list gives more.

\begin{proposition}\label{prop:bw-neighbours}
$\mathrm{BW}_{32}$ (\lbl{32.48126558103142400.32.2295.1}) has $\operatorname{nb}=970\,491\,240$ extremal even $2$-neighbours. Under $\Aut\mathrm{BW}_{32}$ they form four orbits:
\begin{center}\small
\begin{tabular}{@{}lrr>{\raggedright\arraybackslash\hspace{0pt}}p{0.15\linewidth}@{}}
\toprule
neighbour & orbit & back to $\mathrm{BW}_{32}$ & \\
\midrule
\lbl{32.48126558103142400.32.2295.1} & $73\,440$ & $73\,440$ & reflections in minimal vectors\\
\lbl{32.91321742131200.32.135.1} & $63\,240$ & $120$ & \\
\lbl{32.1509949440.32.1.1} & $63\,745\,920$ & $2$ & \\
\lbl{32.53084160.20.432.1} & $906\,608\,640$ & $1$ & \S\ref{app:uses-lines}\\
\bottomrule
\end{tabular}
\end{center}
The third column is the number of cosets $c$ of the neighbour $N$ with $N_c$ isometric to $\mathrm{BW}_{32}$.
\end{proposition}

\begin{proof}
From the row of $\mathrm{BW}_{32}$, $\sum_{k\ge1}a_k=1\,177\,025\,175$, so Lemma~\ref{lem:neighbours} gives the total; $73\,440$ of the cosets contain a minimal line, and for them (iii) applies. The $2\,295$ cosets with $k(c)=32$ span a totally singular subspace $Z$ of dimension $16$ of $L/2L$. With the generators of $\Aut\mathrm{BW}_{32}$ in its row, acting on $L/2L$ through $(L/2L)/Z$ and then on the fibres, in exact arithmetic modulo~$2$, the non-zero singular cosets were split into seven sets, each an orbit of a subgroup of $\Aut\mathrm{BW}_{32}$, of sizes $2\,295$, $63\,240$, $73\,440$, $11\,383\,200$, $63\,745\,920$, $1\,165\,639\,680$ and $906\,608\,640$; they add up to $2\,147\,516\,415$. Three have $k(c)=32$, $8$ and $2$, one consists of the cosets of the minimal lines, and four have $k(c)=0$, of total size $970\,491\,240$. For one coset of each of the last four, the neighbour $N_c$ was built and its frame distribution computed; $a_{32}=135$, $(a_{32},a_{20})=(1,320)$ and $(a_{32},a_{20})=(0,432)$ occur in exactly one row of $X$ each, which identifies the neighbours (\S\ref{sec:lookup}). Since $k(c)$ and the isometry class of $N_c$ are invariant under $\Aut\mathrm{BW}_{32}$ and they differ between the seven sets, the seven sets are the orbits of the full group. Counting the pairs $(L,N)$ of $2$-neighbours with weight $1/(|\Aut L|\,|\Aut N|)$ in both directions gives $n/|\Aut\mathrm{BW}_{32}|=m/|\Aut N|$, where $n$ is the orbit size and $m$ the number in the third column; with the orders of the list this gives the third column.
\end{proof}

So a random extremal neighbour of $\mathrm{BW}_{32}$ other than a reflection is the lattice of \S\ref{app:uses-lines} with probability $906\,608\,640/970\,417\,800\approx0.934$. Nothing in the definition of $\mathrm{BW}_{32}$ singles out this lattice; the list shows that most of the neighbours go there.

\subsection{Frames of size 20}\label{app:uses-twenty}

By Lemma~\ref{lem:frame-sizes} a frame has size at most $18$, or $20$, $24$ or $32$. The frames of size $32$ are coordinate frames: the lattices with $k_{\max}=32$ are the code lattices of Section~\ref{sec:kmax}. Frames of size $20$ are the next case, and they are again described by binary codes.

\begin{proposition}\label{prop:twenty}
Exactly $70$ classes of $\Lext$ have a frame of size $20$. Their values of $k_{\max}$ are $20$, $24$ and $32$ for $62$, $6$ and $2$ of them. They have $1\,637$ frames of size $20$ in all, which fall into $81$ orbits under the automorphism groups. For every frame of size $20$ the complement of the frame is isometric to $\sqrt2D_{12}$, and its stabilizer in $\Aut L$ has order divisible by $32$; in particular no TAL has a frame of size $20$.
\end{proposition}

\begin{proof}
The first three numbers are read from the rows ($a_{20}>0$). For each of the $70$ lattices, the $a_{20}$ cosets with $k(c)=20$ were listed, and for each the number of norm-$8$ vectors in $c+2L$ was recomputed by enumerating the vectors of norm at most $8$ in the lattice $2L+\Z x$ ($x\in c$): it is $40$, with no vector of norm $4$, in all $1\,637$ cases. The orbits of the group generated by the generators of $\Aut L$ in the row on these cosets are $81$; each generator maps the set of cosets to itself.

For the complement, let $\pm v_1,\dots,\pm v_{20}$ be the frame, $u_i=v_i/2$, and $U$ the even $2$-neighbour with roots exactly $\pm u_i$ (Lemma~\ref{lem:neighbours}(ii)). As in the proof of Lemma~\ref{lem:frame-sizes}, a maximal totally isotropic subspace of $U/2U$ containing the $u_i$ gives an integral unimodular lattice $\Z^{20}\perp J$, with $J$ of rank $12$ and without vectors of norm~$1$; so $J\cong D_{12}^{+}$ \cite[Table~16.7]{SPLAG}. The orthogonal complement $H$ of the $u_i$ in $U$ contains $\sqrt2J$. Every class of $J/2J$ has a representative of norm at most $6$: in the integral part, reduce modulo $2J$ to at most six odd coordinates and fix the sum modulo $4$ by signs (use $0$ or $2e_1$ if there is no odd coordinate); in the half-integral part, take all coordinates $\pm\frac12$ and, if needed, one of them $\pm\frac32$. Hence a proper integral overlattice of $\sqrt2J$ has a non-zero vector of norm at most $3$, which $H$, being rootless and even, does not have. So $H=\sqrt2D_{12}^+$, and $L\cap\langle u_i\rangle^{\perp}$, the kernel in $H$ of the character that cuts $L\cap U$ out of $U$, is $\sqrt2D_{12}$. For the stabilizer, the gluing code $C=\{c\in\F_2^{20}:\sum c_iu_i/2\in U\}$ has $|C|^2=2^{20}/\det H$, so $\dim C=4$. For $c\in C$ the product of the reflections of $U$ in the roots $u_i$ with $c_i=1$ adds $(\sum c_iu_i,\cdot)\equiv0\pmod 2$ to the character $\chi$ with kernel $L\cap U$; so it fixes $\chi$, hence preserves $L\cap U$ and the other even unimodular lattice $L$ containing it, and fixes the frame. These $16$ automorphisms and $-1$ generate a group of order $32$ in the stabilizer of the frame in $\Aut L$.
\end{proof}

\emph{A construction from binary codes.} Let $B$ be a doubly even self-dual binary code of length $32$, $S$ the support of a word of weight $12$ that meets no word of weight $4$ of $B$, $T$ its complement, $D=\{w\in\F_2^T:(w,0)\in B\}$, and $\ell=a\cdot{-}$ a linear form on $D$ with $\ell(1_T)=1$, $\ell(b)=1$ for every word $b$ of weight $4$, and $\ell$ different from every coordinate evaluation. Put $N=(B+2\Z^{32})/\sqrt2$ and $h=(2a,1_S)/\sqrt2\in N$ (adjust one coordinate in $S$ by $2\sqrt2$ so that $(h,h)\equiv0\pmod8$), and let $U$ be the even $2$-neighbour of $N$ defined by $h$. The coordinate roots of $N$ on $S$ and those of the words of weight $4$ do not lie in $U$, and a root of $U$ outside $N$ has the form $(2\varepsilon e_i,\pm1_S)/(2\sqrt2)$, which lies in $U$ only if $\ell$ is the evaluation at $i$. So the roots of $U$ are exactly the twenty coordinate roots on $T$. Let $y\in U$ be a vector with $(y,r)$ odd for every root $r$, with $(y,y)\equiv0\pmod8$, and $L=\{u\in U:(u,y)\in2\Z\}+\Z y/2$. The kernel contains no root, and on the new coset every vector has all twenty coordinates on $T$ in $\frac1{2\sqrt2}(1+2\Z)$, hence norm at least $20/8>2$. So $L$ is extremal, and the twenty vectors $2\sqrt2e_i$, $i\in T$, form a frame of size $20$ of $L$ (all characters with $(y,r)$ odd for every root are conjugate under the reflections in the roots). For each of the $81$ orbits of Proposition~\ref{prop:twenty}, an explicit triple $(B,S,\ell)$ and an integral isometry from the lattice so built to the Gram matrix of the row were found and checked.

For $B$ the Reed--Muller code $\mathrm{RM}(2,5)$ on $\F_2^5$, the support $S$ of the quadric $x_1x_2+x_3x_4=1$ and $\ell(w)=w(0)+w(e_1)+w(e_3)$, the result is the lattice \lbl{32.53084160.20.432.1}.

\subsection{The lattice of the 27 lines}\label{app:uses-lines}

The lattice $L_{27}$ with label \lbl{32.53084160.20.432.1} has, by its row,
\[
a_{12}=432,\quad a_{16}=270,\quad a_{17}=1\,152,\quad a_{20}=432,
\]
and $a_{13}=a_{14}=a_{15}=a_{18}=a_{19}=0$. The quotient of $\Aut L_{27}$ that acts on these frames is the Weyl group $W(E_6)$, of order $51\,840$: the $432$ frames of size $20$ fall into $27$ sets of $16$, indexed by the lines on a smooth cubic surface, and the $1\,152$ frames of size $17$ into $36$ sets of $32$, indexed by its double sixes. We give a construction of $L_{27}$ from the $27$ lines, and say where these numbers come from.

\emph{The configuration.} Let $M$ be the $27\times27$ binary matrix with $M_{ij}=1$ when the lines $i\ne j$ are skew. Its row space $P$ over $\F_2$ has dimension $6$; the pairing of rows $i,j$ given by $M_{ij}$ is well defined and non-degenerate, and requiring every row to be singular defines a quadratic form of minus type on $P$ whose non-zero singular vectors are exactly the $27$ rows. The $36$ non-singular vectors correspond to the double sixes. These are checks on the $64$ vectors of $P$.

\emph{The construction.} Let $B$ be the Barnes--Wall lattice of rank $16$, scaled to minimum $4$ and determinant $256$; in coordinates indexed by $\F_2^4$ it is $(2D_{16}+\mathrm{RM}(1,4))/\sqrt2$. Its dual has integral norms and minimum $2$, so $2B^{\#}\subset B$, and $V=B/2B^{\#}$ carries the quadratic form $q(\bar x)=(x,x)/2\bmod2$, of plus type and dimension $8$. Write $V=P\perp A$ with $A=\langle a,b\rangle$ an anisotropic plane. Put
\[
U=\{(x,z)\in B^{\#}\oplus B^{\#}:x-z\in B\},
\]
an even unimodular lattice of rank $32$ with minimum $4$, choose $y=(\tilde a,\tilde b)\in B\oplus B$ lifting $(a,b)$ with $(y,y)\equiv0\pmod8$, and let $L'=\{u\in U:(u,y)\in2\Z\}+\Z y/2$. Each component of a vector of $y+2U$ represents a non-singular class of $V$, so has norm at least $6$; the new coset therefore has minimum at least $12/4=3$, and by evenness $L'$ has no roots. An integral matrix $T$ with $|\det T|=1$ and $T^{t}GT=G_{L'}$, for the Gram matrix $G$ of the row of $L_{27}$, was found and checked, so $L'\cong L_{27}$. The construction uses no input from the list, and the isometry class does not depend on the choices of the plane and of the lifts (the stabilizer of the configuration in $\Aut B$ is transitive on the ordered pairs of non-singular vectors with polar product $1$, and the lifts can be changed independently modulo $2B$).

\emph{The frames.} The classes of $(x,z)\in B^2$ with $\bar z=s\bar x$, where $s$ is the isometry of $V$ that fixes $P$ and interchanges $a$ and $b$, form a totally singular subspace of dimension $16$ of $L'/2L'$, and $(x,z)\mapsto\mathrm{pr}_P\bar x$ is well defined on it. Every frame of size at least $12$ lies in this subspace, and
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
image in $P$ & images & size of frame & frames per image\\
\midrule
$0$ & $1$ & $16$ & $270$\\
a line & $27$ & $12$ & $16$\\
a line & $27$ & $20$ & $16$\\
a double six & $36$ & $17$ & $32$\\
\bottomrule
\end{tabular}
\end{center}
which agrees with the row. The sizes come from character sums of quadratic forms on $\F_2^4$. For a non-zero singular $v\in V$ the norm-$4$ lines of $B$ in the class $v$ are sixteen orthogonal lines that form an affine $4$-space modulo $2B$. Over a line $p$, the norm-$8$ vectors of the residue pair $(p,p)$ are sums of one line from each component, grouped by the difference $d\in\F_2^4$ of their affine coordinates; for fixed $d$ the passage from $2U$ to $2L'$ splits the $32$ lines by the value of $f_a(t)+f_b(t+d)$, where $f_h(t)=(\tilde h,x_t)/2\bmod 2$ is a quadratic function of the affine coordinate $t$ whose polar form has Pfaffian $q(h)$. Since $q(a+b)=1$ the sum is non-degenerate, its character sum has absolute value $4$, and the two level sets have $6$ and $10$ points; with both relative signs this gives frames of size $12$ and $20$. Over a double six the relative signs separate, giving sixteen lines in each class, and the residue pair obtained by adding $y$ contributes exactly one more line, because its two singular points have polar product $1$ and so complementary directions: $16+1=17$. The statements about $f_h$ are checked on all $135$ frames of $B$ and the $128$ relevant $h$, and the zero fibre (two blocks of $135$ frames of size $16$) on the $135$ classes of $B^{\#}/B$.

$L_{27}$ is also the lattice of the construction of \S\ref{app:uses-twenty} for $\mathrm{RM}(2,5)$, and the last row of Proposition~\ref{prop:bw-neighbours}: all $432$ frames of size $20$ determine the same coset $c$ (the coset $x+p$ of the construction, the sum of a frame of size $20$ and the coset of the twelve axes on $S$), fixed by $\Aut L_{27}$, and $N_c\cong\mathrm{BW}_{32}$. That a classical configuration, a code construction and the largest orbit of neighbours of $\mathrm{BW}_{32}$ give the same lattice was not expected; it was found by looking the three lattices up in the list.

\subsection{Quaternary codes from the lattices with trivial group}\label{app:uses-codes}

A \emph{$4$-frame} of $L$ is a set of $32$ pairwise orthogonal lines of norm~$4$ (the term of coding theory; it is not a frame in the sense of \S\ref{sec:frames}). For a $4$-frame $\{\pm f_1,\dots,\pm f_{32}\}$ the code $C_F=\{((x,f_i)\bmod4)_i:x\in L\}\subset(\Z/4)^{32}$ satisfies $L=\frac12\{z\in\Z^{32}:z\bmod4\in C_F\}$ in the coordinates $f_i/2$ (Construction $A_4$ \cite{BSBM97}). Since $L$ is even unimodular, $C_F$ is self-dual and every Euclidean weight is divisible by $8$; since the minimum of $L$ is $4$ and $L$ has minimal vectors outside the frame, the minimum Euclidean weight is $16$. So $C_F$ is an extremal Type II $\Z/4$-code of length $32$, and every such code arises in this way. A monomial equivalence $C_F\to C_{F'}$ is an isometry of the lattices carrying $F$ to $F'$.

\begin{proposition}\label{prop:z4-codes}
Assume Theorem~\ref{thm:classification}. Every one of the $10\,900\,939$ TALs is the lattice of at least $10\,395=11!!$ pairwise monomially inequivalent extremal Type II $\Z/4$-codes of length $32$, and the monomial automorphism group of each of these codes is $\{\pm1\}$. Hence there are at least $10\,900\,939\cdot10\,395=113\,315\,260\,905$ such codes up to monomial equivalence.
\end{proposition}

The proof uses the frames twice: a frame of size $12$ splits into $10\,395$ different sets of $12$ orthogonal minimal lines, and the complement is completed once and for all. The triviality of $\Aut L$, which makes TALs hard to construct, is what makes the codes inequivalent.

\begin{proof}
\emph{Inequivalence.} If $\Aut L=\{\pm1\}$, an isometry $L\to L$ fixes every line, so distinct $4$-frames of $L$ give inequivalent codes, the monomial automorphism group of each is $\{\pm1\}$, and codes of non-isometric lattices are inequivalent. It remains to find $10\,395$ distinct $4$-frames in each TAL.

\emph{Matchings.} Let $\pm v_1,\dots,\pm v_{12}$ be twelve lines of one frame. For a perfect matching of $\{1,\dots,12\}$, the vectors $(v_i\pm v_j)/2$ over its six pairs are twelve pairwise orthogonal minimal vectors (Lemma~\ref{lem:same-coset}), orthogonal to every vector orthogonal to the $v_i$; their supports on the $v_i$ recover the matching. So if the orthogonal complement of $v_1,\dots,v_{12}$ in $L$ contains twenty pairwise orthogonal minimal vectors, the $11!!=10\,395$ matchings give $10\,395$ distinct $4$-frames.

\emph{Which lattices have such frames.} Every TAL other than the lattice $L_{11}$ of Appendix~\ref{app:fano} has a coset with $k(c)=12$ or $k(c)=13$. Every lattice that the enumeration built has one (Lemma~\ref{lem:frame-extends} and \S\ref{sec:pipeline}); the TALs it did not build are $L_{11}$ and one lattice found by the clean-up, which has $a_{13}=2$; and on the rows, $a_{12}+a_{13}>0$ for each of the $10\,900\,938$ TALs other than $L_{11}$.

\emph{The case $k(c)=12$.} Let $U$ be the even $2$-neighbour with roots exactly $\pm r_i=\pm v_i/2$ (Lemma~\ref{lem:neighbours}), $\chi$ the character of $U$ with kernel $M=L\cap U$, so $\chi(r_i)=1$, and $H$ the orthogonal complement of the $r_i$ in $U$. The root lattice $\bigoplus\Z r_i$ is primitive in $U$: otherwise a non-empty sum of the $r_i$ lies in $2U$, and the product of the corresponding reflections preserves $\chi$, hence $L$, and is a non-trivial automorphism of $L$. So $H$ is an even rootless lattice of rank $20$ whose discriminant form is the opposite of that of $A_1^{12}$, that is, $2$-elementary with $\delta=1$; there are $66$ such lattices (Appendix~\ref{app:nontrivial}, type $(12,20)$). Let $D=2H^{-1}$ for a Gram matrix $H$ and write $\chi|_H=b^t\bmod2$. Writing $y=2x$ for $x\in L\smallsetminus M$ in the form $(\sum a_ir_i+Dw)/2$ with all $a_i$ odd and $w\equiv b\pmod2$, the conditions $\chi(2u)=0$ for $u\in U$ and $(y,y)\equiv0\pmod8$ give
\[
Db\equiv\operatorname{diag}(D)\pmod2,\qquad k+b^tDb\equiv0\pmod8,
\]
and if some $u\equiv b\pmod 2$ had $u^tDu=16-k$, a vector $y'\in y+2M$ of norm $8$ would make $y'/2$ a root of $L$. Over the $66$ lattices $H$, the characters $b$ allowed by these conditions number $8\,613$; they fall into $579$ classes under explicit isometries of $H$ (each checked to satisfy $g^tHg=H$), and for one $b$ in each class an integer $20\times20$ matrix $F$ with $FHF^t=4I_{20}$ and $Fb\equiv0\pmod2$ was found and checked. Its rows are twenty orthogonal minimal vectors of $\ker\chi\cap H\subset L$, orthogonal to the $v_i$. This covers every TAL with a frame of size $12$, without knowing which characters actually occur.

\emph{The case $k(c)=13$.} Here $H$ has rank $19$ and determinant $2^{13}$. The form $(x,y)\bmod2$ on $H/2H$ has radical $2H^{\#}/2H$ of dimension $13$; the preimage $T$ of a Lagrangian subspace of the non-degenerate quotient of dimension $6$ has index $8$ in $H$, even inner products and $\det T=2^{19}$, so $T$ with its Gram matrix halved is an integral unimodular lattice of rank $19$ without vectors of norm~$1$. There are three such lattices: three examples were found, and the reciprocals of their automorphism group orders ($12\,485\,394\,432\,000$, $309\,013\,512\,192\,000$ and $1\,671\,768\,834\,048\,000$, by PARI) add up to $37\,813/450\,541\,700\,775\,936\,000$, the mass of the integral unimodular lattices of rank $19$ without vectors of norm $1$ (the mass of the genus $\mathrm{I}_{19}$, computed by Sage, minus the lattices with vectors of norm $1$, computed recursively). All rootless overlattices reached by three extensions of index $2$ from them, sorted by explicit integral isometries, give $3$, $6$, $9$ and finally $7$ lattices of determinant $2^{19},2^{17},2^{15},2^{13}$; these are the $7$ possible $H$. One omits one axis $r_i$ and looks for twenty orthogonal minimal vectors $(a r_i+v)/2$, $a\in\{0,1\}$, orthogonal to the other twelve axes. The class of $r_i/2$ is glued to a class $z_i/2$ of $H^{\#}/H$, and the thirteen $z_i\bmod2$ are orthonormal for the form $z^tHz'/2\bmod2$. For each of the $20$ classes of characters (out of $248$) and each candidate $z$, an integer matrix was checked as above, in $34\,872$ of the $34\,960$ cases. The remaining $88$ candidates occur for two characters only, and the form on them has rank $8$ and $4$. An orthonormal set has independent images and a non-degenerate Gram matrix, so at most $8$ of the thirteen $z_i$ lie among them, and at least $5$ axes can be omitted. (The rows with $a=1$ all have the same value of $\chi$, which can be made $0$ by replacing $r_i$ by $-r_i$.) No statement about the $88$ unsuccessful cases is used.

\emph{The lattice $L_{11}$.} Eleven lines of a frame of size $11$ were fixed. For each of the $11$ choices of an omitted line, an integer matrix of $22$ orthogonal minimal vectors, orthogonal to the other ten, was checked. With the $9!!=945$ matchings of the remaining ten lines this gives $11\cdot945=10\,395$ $4$-frames. They are distinct: the lines of such a $4$-frame in the span of the eleven lines are the ten from the matching, since a further one would be orthogonal to ten of the eleven and so a rational multiple of the omitted one, with ratio of norms $2$, which is not a rational square. So the $4$-frame determines the omitted line and the matching.
\end{proof}

The bound counts only the $4$-frames that contain a matching on one chosen frame; a TAL has many more. Codes over $\Z/4$ of length $32$ were constructed from lattices before \cite{Har11}; we do not know of a bound of this kind.

\section{Statements formalized in Lean}\label{app:lean}

The Lean code is in the directory \texttt{lean/} of the repository \cite{Code} and of the data \cite{Data}; it uses Lean~4 (v4.38.0-rc2) and Mathlib (commit \texttt{3b556f8}). It formalizes the logical part of the proof of Theorem~\ref{thm:classification}, the part that does not depend on computation: lattices are given by integral Gram matrices, and the computed values (the Gram matrices of $X$, the orders $|\Aut L|$, King's mass) enter as hypotheses. Table~\ref{tab:lean} lists the statements, in the namespace \texttt{Extremal32}. All of them are proved, without \texttt{sorry} and without \texttt{native\_decide}; the only axioms used are the three standard ones of Lean, \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

{\small
\begin{longtable}{@{}>{\raggedright\hspace{0pt}}p{0.26\textwidth}>{\raggedright\hspace{0pt}}p{0.28\textwidth}>{\raggedright\hspace{0pt}}p{0.19\textwidth}>{\raggedright\arraybackslash\hspace{0pt}}p{0.16\textwidth}@{}}
\caption{Statements of this paper formalized in Lean.}\label{tab:lean}\\
\toprule
statement & Lean name & file & status \\
\midrule
\endfirsthead
\caption[]{(continued)}\\
\toprule
statement & Lean name & file & status \\
\midrule
\endhead
Lemma~\ref{lem:mass}, abstract form: a subset of a finite set with the same sum of positive weights is the whole set & \texttt{list\_\allowbreak{}complete\_\allowbreak{}of\_\allowbreak{}mass}, \texttt{eq\_\allowbreak{}of\_\allowbreak{}sum\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}pos} & \texttt{Mass\allowbreak{}Completeness} & proved \\
Lemma~\ref{lem:mass} for the classes of extremal lattices & \texttt{complete\_\allowbreak{}of\_\allowbreak{}mass} & \texttt{Completeness} & proved \\
The same with the fingerprint, or any function of the frame distribution, as the invariant; its invariance is proved, not assumed & \texttt{complete\_\allowbreak{}of\_\allowbreak{}mass\_\allowbreak{}of\_\allowbreak{}frameDist} & \texttt{Completeness} & proved \\
Lemma~\ref{lem:same-coset}, for an even bilinear form of minimum $4$ & \texttt{norm8\_\allowbreak{}same\_\allowbreak{}coset\_\allowbreak{}orth} & \texttt{FrameCoset} & proved \\
Lemma~\ref{lem:same-coset} for a Gram matrix, and $k(c)\le32$ & \texttt{norm8\_\allowbreak{}same\_\allowbreak{}coset\_\allowbreak{}orth\_\allowbreak{}gram}, \texttt{frameSize\_\allowbreak{}le} & \texttt{FrameCoset} & proved \\
Lemma~\ref{lem:fp-invariant}: the frame distribution is an isometry invariant & \texttt{frameDist\_\allowbreak{}of\_\allowbreak{}isometric} & \texttt{Fingerprint} & proved \\
the orbit sum $\sum1/|\mathrm{Stab}|$ of Proposition~\ref{prop:frame-glue}(iii) & \texttt{sum\_\allowbreak{}orbits\_\allowbreak{}inv\_\allowbreak{}card\_\allowbreak{}stabilizer}, \texttt{orbit\_\allowbreak{}reps\_\allowbreak{}complete} & \texttt{OrbitSum} & proved \\
\S\ref{p1:sec:2.1} and the proof of Lemma~\ref{lem:Fj}: for an even unimodular lattice of dimension $32$, extremal is the same as having no vector of norm~$2$; if the theta series is a modular form of weight $16$ for $\mathrm{SL}_2(\mathbb{Z})$, an extremal lattice has $146\,880$ vectors of norm~$4$ & \texttt{extremal\_\allowbreak{}iff\_\allowbreak{}rootless}, \texttt{kissing\_\allowbreak{}number} & \texttt{Theta} & proved; modularity of the theta series assumed \\
the conditions of \ref{F1} decide extremality: a symmetric integer matrix with even diagonal and an $LDL^{\mathsf T}$ certificate with $d_i>0$ and $\prod d_i=1$, with no non-zero vector of norm at most $2$ (found by Fincke--Pohst enumeration), is the Gram matrix of an extremal lattice & \texttt{check\_\allowbreak{}sound}, \texttt{check\_\allowbreak{}correct} & \texttt{Checker} & proved; run on a sample of $1\,000$ entries (\ref{K-lean}) \\
\bottomrule
\end{longtable}
}

The definitions (\texttt{IsExtremal32}, \texttt{Isometric}, \texttt{Aut}, \texttt{frameSize}, \texttt{frameDist}, \texttt{mass}, \texttt{kingMass}) are in \texttt{Defs}; a definition that does not say what it should cannot be caught by a proof, so they are the part of the formalization to be read.

\section{Use of AI}\label{app:ai}

Large parts of this work were done by AI systems. This appendix states which systems were used and for what, what the author did, how the results were checked, and how much of the paper the author has checked and understood.

\paragraph{Systems.}
Two systems did this work, both as agents that read and write files and run programs: Claude (Anthropic; the models recorded are Opus~5.5 and Opus~5.6) and Codex (OpenAI; mainly the models GPT-6.3~Astra and GPT-6.2~Sol). ChatGPT (OpenAI) was also used occasionally, in an auxiliary role. The computations themselves were done by ordinary programs, which are described in Section~\ref{sec:data}. No proof uses the judgement of an AI system as a premise.

\paragraph{Role of the author.}
The author chose the problem, set the goal of a complete list, directed the work, and chose among the approaches that the AI systems proposed. The author also approved the computations that had to be paid for, and decided the scope and the form of the paper and of the published data. The author is responsible for the content of the paper.

\paragraph{Role of the AI systems.}
\begin{itemize}
\item \emph{Mathematics.} The AI systems worked out most of the arguments in detail and wrote the proofs. This includes the classification of the lattices with nontrivial automorphisms (Section~\ref{sec:nontrivial}) and the reduction of the enumeration to frames, complements and gluings (Section~\ref{sec:method}).
\item \emph{Programs and computations.} The AI systems wrote the programs and ran them. For the enumeration of Section~\ref{sec:method}, Claude wrote the main programs and ran the search; Codex contributed several of the methods that make the scan of $L/2L$ faster, and separate checks of intermediate results.
\item \emph{Text.} The text of the paper, including this appendix, was drafted by Claude, in part from two earlier papers that were also written with AI systems. The author gave instructions on content, structure and wording.
\item \emph{Literature.} Claude searched the literature and compared the published lattices with the list (Appendix~\ref{app:literature}).
\item \emph{Formalization.} The Lean statements and proofs of Appendix~\ref{app:lean} were written by Claude; Codex was not used for them. The proofs are checked by Lean.
\end{itemize}

\paragraph{Checking.}
Arguments and programs were also reviewed by AI systems, in sessions separate from the one that had produced them. Some of these reviews derived the statements again, or computed the values again with new programs, before comparing them with the original. Such a review is not a substitute for a check by a human expert: two AI systems, and even more so two sessions of the same system, can make the same mistake. The proof of Theorem~\ref{thm:classification} is therefore arranged so that it does not depend on how the list was found. It rests on the four facts of Section~\ref{sec:correctness}, which can be tested on the published data, and on the inputs listed in Table~\ref{tab:dependencies}. Among these inputs, Theorem~\ref{thm:nontrivial} has a long proof that has been reviewed only by AI systems. The further checks of Section~\ref{sec:checks} test the data and this theorem in other ways.

\paragraph{Human understanding.}
The author has checked and understood the statements of the main theorems and
the overall structure of the completeness proof: the listed lattices are
pairwise non-isometric, and the sum of $1/|\Aut L|$ over the list equals the
mass computed by King. The author has not checked every detail of the proofs
or of the code.

\end{document}